\documentclass[12pt,letterpaper]{article}
\usepackage{mathrsfs,amsmath,amssymb,amsfonts,mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm,enumitem,booktabs,needspace,etoolbox}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[backend=biber,style=alphabetic,sorting=nyt,maxnames=99,
  giveninits=true,doi=true,url=false,isbn=false,eprint=true]{biblatex}
\usepackage[T1]{fontenc}
\usepackage{microtype,xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\hypersetup{pdftitle={Stochastic Connections on Surface Bundles},
  pdfauthor={Zhenyu Sun},pdfkeywords={Yang-Mills, principal bundles, holonomy, stochastic quantisation}}
\AtBeginBibliography{\raggedright\interlinepenalty=10000}
\AddToHook{cmd/section/before}{\Needspace{7\baselineskip}}
\AddToHook{cmd/subsection/before}{\Needspace{7\baselineskip}}
\newcommand{\keepstatement}[1]{%
  \AddToHook{env/#1/before}{\Needspace{5\baselineskip}}}
\forcsvlist{\keepstatement}{maintheorem,theorem,proposition,lemma,corollary,definition,remark,proof}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{maintheorem}{Theorem}

\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}

\newtheorem{remark}[theorem]{Remark}

\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\ad}{ad}

\DeclareMathOperator{\HS}{HS}

\title{Stochastic Connections on Surface Bundles}
\author{Zhenyu Sun}
\date{}

\begin{document}
\maketitle
\begin{abstract}
Gauge fixing with a reference connection makes the stochastic
Yang--Mills equation parabolic.  We prove that changing this reference preserves the law
of the evolving gauge orbit on any principal bundle with compact
connected structure group over a closed oriented Riemannian surface.
For each smooth reference, spatial heat regularisation of the
additive noise gives a local limit without an added counterterm.
The coefficients of the logarithmic mass satisfy
$-1/4-3/4+1=0$.
Changing the reference produces a separate finite correction whose
Yang--Mills contraction vanishes in dimension two.  A predictable
rotation of the noise then couples the two solutions on their
common interval of existence.  Continuation through bounded
representatives gives a maximal local strong Markov family on the
rough orbit space.

At every surviving positive time, line integrals along regular
curves define Young parallel transport.  On a dense gauge-invariant
Borel domain, polygonal holonomies up to simultaneous conjugation
determine both the rough gauge orbit and the bundle class.
We also construct time integrals of first-order Gaussian currents
and exhibit a harmonic current whose integral has infinite
variation and zero quadratic variation.  In each Abelian sector
the diffusion is global, and we compute its unique reversible
invariant law and spectral gap.
\end{abstract}

\tableofcontents

\section{Introduction}

Fix a loop on a closed surface.  If two smooth connections differ
by a gauge transformation, their holonomies around the loop are
conjugate.  For a stochastic connection there are two earlier
questions.  Can we define the law of the gauge orbit without
choosing a preferred reference connection?  Does the random
connection admit line integrals from which we can compute its
holonomy?

Let $\Sigma$ be a connected closed oriented Riemannian surface and
$P\to\Sigma$ a smooth principal bundle with compact connected
structure group $G$.  Fix an $\Ad$-invariant inner product on its
Lie algebra.  For a smooth reference connection $B$ the difference
$a=A-B$ is a section of $E=T^*\Sigma\otimes\operatorname{ad}P$.
This gives a linear coordinate for the equation on each bundle,
including those that have no global frame.

For the action
\[
 S(A)=\frac12\int_\Sigma|F_A|^2\,\mathrm{vol}_g,
\]
the formal Langevin equation and its background DeTurck form are
\begin{align}
 dA&=-d_A^*F_A\,dt+\sigma\,dW,
                         \label{eq:intro-formal-langevin}\\
 dA&=\mathcal V_B(A)\,dt+\sigma\,dW,
 \qquad
 \mathcal V_B(A)=-d_A^*F_A-d_A d_B^*(A-B),
                         \label{eq:intro-background-equation}
\end{align}
where $B$ is any smooth reference connection and $W$ is cylindrical
Wiener noise on $L^2(E)$.  The extra drift is tangent to the
gauge orbit and gives \eqref{eq:intro-background-equation} a
Laplace-type principal part.  Even its linear stochastic convolution
has only negative spatial H\"older regularity.  The quadratic
derivative and cubic terms must therefore be defined together
with the limit of the equation.

On the two-dimensional torus, Chandra, Chevyrev, Hairer and
Shen constructed gauge-covariant dynamics with rough holonomy
\cite{ChandraChevyrevHairerShen2022}.  Bringmann and Cao gave a
paracontrolled construction and analysed the change of gauge
\cite{BringmannCao2026}.  On a general bundle even the spatial
cutoff depends on the reference.  Write
\[
 L_B=d_B^*d_B+d_Bd_B^*,\qquad
 \mathcal S_{B,\varepsilon}=e^{-\varepsilon(1+L_B)}.
\]
A predictable gauge rotation $U_t=\Ad_{u_t}$ preserves white noise.
After smoothing, comparison with a second reference $C$ leaves
the operator
\[
 U_t\mathcal S_{B,\varepsilon}U_t^{-1}-\mathcal S_{C,\varepsilon}.
\]
For fixed $U_t$ this difference tends strongly to zero on $L^2$.
That fact alone gives no estimate on its contraction with a
derivative of the random field.  We compute the surviving tensor
and show that the Yang--Mills drift annihilates it in dimension two.

\subsection{The main results}

We use nonnegative Laplacians and the $L^2$ pairing for the given
metrics.  The derivative $\nabla_B$ includes the Levi--Civita
connection on tensor indices.  Write $\mathcal C^r=B^r_{\infty,\infty}$
and let $\mathrm c^r$ be the closure of smooth sections in this
norm.  On the latter space the heat semigroup is strongly continuous.
Time has weight two in parabolic norms.  For $0<\kappa<1/16$ write
\[
 \mathcal A^{-\kappa}(P)=B+\mathrm c^{-\kappa}(E)
       =\mathcal A_\kappa(P),\qquad
 \mathcal G^{1-\kappa}(P)=\mathrm c^{1-\kappa}(\operatorname{Ad}P).
\]
Here $\operatorname{Ad}P$ is the group bundle.
The local formula $u\cdot A=uAu^{-1}-(du)u^{-1}$ defines the
gauge action since $1-2\kappa>0$.  Parallel transport integrates
$-A$.  For $U(1)$ we identify $r\in\mathbb R$ with $-ir$,
so that the real phase of a perturbation $a$ is $+\int a$.

The continuum construction and the current estimates use unit
noise.  In the Abelian equilibrium calculation $\sigma=\sqrt2$
gives the formal Gibbs weight $\exp(-S)$.  We retain $\sigma$
in the geometric identities.

\begin{maintheorem}[Fixed-reference continuum dynamics]
\label{main:fixed-reference}
Fix a smooth $B$, $0<\kappa<1/16$, and
$a_0\in\mathrm c^{-\kappa}(E)$.  The classical approximations
\begin{equation}
 da^\varepsilon
   =\mathcal V_B(B+a^\varepsilon)\,dt
       +\mathcal S_{B,\varepsilon}\,dW_t,
 \qquad
 a^\varepsilon(0)=\mathcal S_{B,\varepsilon}a_0
 \label{eq:main-heat-approximation}
\end{equation}
converge locally in probability in
$C_t\mathrm c^{-\kappa}(E)$ to a unique maximal solution in the
enhanced solution class constructed below.  The convergence has
localised $L^p$ bounds for every finite $p$.  The solution map is
locally Lipschitz in the initial state and the finite enhanced
data.

These solutions form a maximal local strong Markov family on
$\mathrm c^{-\kappa}(E)$.  They are causal functions of the
positive-time Wiener path, independent of the auxiliary negative-time
noise used in the stationary enhancement.  Their lifetime $\tau$
is a stopping time and satisfies
\[
 \tau<\infty\quad\Longrightarrow\quad
 \lim_{t\uparrow\tau}\|a_t\|_{\mathrm c^{-\kappa}}=\infty.
\]
With $S_t=e^{-t(1+L_B)}$, the nonlinear response
\[
 a_t-S_ta_0-\int_0^t S_{t-r}\,dW_r
\]
has parabolic regularity $\mathcal C_{\mathfrak s}^{1-4\kappa}$
locally up to the initial surface and vanishes there.
The construction is natural under simultaneous transport of the
bundle, reference connection, initial state and noise, and is
independent of the auxiliary charts, frames and kernel
decompositions used in its proof.
\end{maintheorem}

Theorem~\ref{thm:fixed-reference-continuum} gives the convergence,
Section~\ref{sec:causal-flow} supplies the restart at stopping
times, and Proposition~\ref{prop:fixed-reference-naturality}
proves naturality.  The distinction between transporting $B$ and
replacing it matters here.  In the first operation the heat
semigroup is conjugated along with the connection.  In the second
one must compare two different heat kernels on the same bundle.

\begin{maintheorem}[Continuum reference comparison]
\label{main:reference-comparison}
Let $B,C$ be arbitrary smooth reference connections on $P$,
$A_0\in\mathcal A^{-\kappa}(P)$, $0<\kappa<1/16$, and
$u_0\in\mathcal G^{1-\kappa}(P)$.  Couple the $B$-reference
continuum solution $A^B$ to the unique rough comparison gauge
starting at $u_0$, and set
\[
 \widetilde W_t=\int_0^t\operatorname{Ad}_{u_s}\,dW_s.
\]
Here the orthogonal integrand is continued by the identity after
the comparison interval, so $\widetilde W$ is cylindrical Wiener
noise for the original filtration.
The canonical $C$-reference solution driven by this noise satisfies
\begin{equation}
 A^C(u_0\cdot A_0,\widetilde W)_t=u_t\cdot A^B(A_0,W)_t
 \label{eq:main-continuum-reference}
\end{equation}
on the common local existence interval, and throughout every
common continuation on which the comparison is defined.  The
comparison gauges satisfy the strict reference cocycle, with the
same composition law for the rotated noises.

In particular the local orbit laws agree.  The comparison does
not require equality of the maximal lifetimes of the two DeTurck
representatives.
\end{maintheorem}

Section~\ref{sec:rough-reference-gauges} constructs the gauge by
cancelling the derivatives of the rough connection in its equation.
For smooth initial gauges we can then compare the transformed
stochastic products directly
(Section~\ref{sec:gauge-noise-transport}).  Weighted continuity
of the gauge and stability under predictable noise rotations
give \eqref{eq:main-continuum-reference} for rough initial gauges
and at restarts (Section~\ref{rft:section}).

The reference comparison also has an exact geometric form at
positive regularisation scale.  For the covariant smoother
$Q_\varepsilon(A)=e^{-\varepsilon\Delta_A}$, we construct maximal
$H^s$ strong solutions for every integer $s\ge4$ and every
$\varepsilon>0$.  A comparison gauge of finite time variation
transports the solution between reference gauges, and its adjoint
action rotates the cylindrical Wiener process.  The comparison
holds until the common lifetime of the representatives and hence
on common orbit localisations.  The main analytic estimate is
\[
 \|e^{-\varepsilon\Delta_A}-e^{-\varepsilon\Delta_C}\|
                  _{\operatorname{HS}(L^2,H^s)}
 \le C_R\varepsilon^{-s/2}\|A-C\|_{H^s}
 \quad(0<\varepsilon\le1)
\]
on bounded $H^s$ sets.  The nonlinear Coulomb reduction is derived
with its oblique projection and It\^o trace in
Section~\ref{sec:bundle-geometry}.  Existence and stochastic
reference comparison are established in
Section~\ref{sec:regularised-existence}.

Testing a quadratic derivative term against a harmonic form
removes the spatial variable.  The resulting scalar current
can still be a distribution in time.  To see what the time integral retains, we consider
the Gaussian field alone, started from zero.  The spatial
regularisation in this calculation may fail to commute with
the generator.

\begin{maintheorem}[Integrated Gaussian currents]
\label{main:currents}
Let $L$ be a nonnegative self-adjoint Laplace-type operator on a
metric vector bundle over $\Sigma$, and let $\Pi$ be an
orthogonal projection commuting with its heat semigroup, including
$\Pi=I$.  Set $X_t=\int_0^t e^{-(t-r)L}\Pi\,dW_r$, and let
$D$ be a formally symmetric differential operator of order at most one.  For the
admissible spatial regularisations $R_\varepsilon$ (denoted by $S_\varepsilon$ in
Section~\ref{cur:section}), the centred currents
\[
 H_D^\varepsilon(t)=\int_0^t
 \left(\langle R_\varepsilon X_r,D R_\varepsilon X_r\rangle
       -\mathbb E\langle R_\varepsilon X_r,
                                   D R_\varepsilon X_r\rangle\right)dr
\]
converge in $L^p(\Omega;C^\gamma([0,T]))$ for every
$1\le p<\infty$, $0<T<\infty$ and $0<\gamma<1$.  The limit is independent of
$R_\varepsilon$, commutes with transport by bundle isometries, and satisfies
an explicit restart identity at every finite stopping time.
There is also a distribution-valued version for first-order
quadratic bundle nonlinearities.

For an explicit non-Abelian harmonic Yang--Mills current on the
flat torus, the variance of small increments away from time zero is
comparable to $h^2\log(1/h)$.  Its integrated limit has almost
surely infinite variation on every nontrivial interval and zero
quadratic variation.  Its distributional time derivative has no
almost surely locally integrable representative.
\end{maintheorem}

The logarithmic covariance bound \eqref{cur:log-bound} is integrable
across the time diagonal.  It gives the convergence in
Theorem~\ref{cur:integrated-theorem} and the upper bound in
\eqref{cur:sharp-increments}.
The restart formula for bounded stopping times gives the
identity at a finite stopping time $\tau$ by applying it to
$\tau\wedge n$ on $\{\tau\le n\}$ and taking the union over $n$.

To recover the orbit from loops, we keep the holonomies
of all short-geodesic polygons based at one point.  A change of
frame conjugates them by a single element of $G$.  On the torus,
even smooth $SU(2)$ connections with different Wilson loops can
have representatives arbitrarily close in a negative norm
(Section~\ref{sec:orbit-separation}).  Holonomy retains the
distinction.  We first describe how it records the harmonic and
coexact components when conjugation is trivial.

\begin{maintheorem}[Abelian dynamics and holonomy states]
\label{main:abelian}
Let $P$ be a principal $U(1)$ bundle of degree $m\in\mathbb Z$, with $|-i|=1$ in $\mathfrak u(1)$.
For every $s>0$, its stochastic dynamics with noise amplitude
$\sqrt2$ is the global diffusion on the completed gauge quotient
\[
 \mathcal E_{m,s}=H^{-s}_{\mathrm{coex}}(\Sigma;T^*\Sigma)
                         \times J_g,
 \qquad
 J_g=\mathcal H^1(\Sigma)/\Lambda,
\]
where $\mathcal H^1(\Sigma)=\ker\Delta_1$ and $\Lambda$ is the
lattice of harmonic forms with periods in $2\pi\mathbb Z$.
In constant-curvature reference coordinates, the process consists
of a coexact Ornstein--Uhlenbeck process and independent Brownian
motion on the Jacobian.  It is strong Markov, strong
Feller and irreducible in this state topology, and its law is
independent of the smooth reference connection under the
corresponding affine coordinate change.

In the degree-$m$ holonomy completion there is a dense Borel set
$\mathscr H^{C^2}_{m,s}$, containing all smooth connection images,
which is Borel isomorphic to a Borel subset of $\mathcal E_{m,s}$ and
supports a continuous strong Markov family.  For every initial
state in $\mathcal E_{m,s}$, the associated holonomy process lies
in this domain simultaneously at all positive times almost surely.
Its completed holonomies recover the coexact
state, the Jacobian coordinate and the integer $m$.
The Wilson observables extend simultaneously to every piecewise
regular $C^2$ closed curve.  Their values depend jointly continuously on
positive time and on curves with a fixed finite parameter subdivision,
a positive lower speed bound, and bounded speed and acceleration.
For initial states in this holonomy domain, continuity
extends to time zero.
Geodesic interpolation with $N$ equal subintervals per piece
converges uniformly on these families and compact positive-time
intervals in every finite $L^p$ at rate $N^{-\theta}$ for every
$0<\theta<1/2$.

The unique invariant law in each sector is the image of
\[
 \mu_{m,s}=\mathcal N(0,\Delta_1^{-1}|_{\mathrm{coex}})
                                  \otimes \mathrm{Haar}_{J_g}.
\]
The covariance here acts on smooth coexact test forms and the
Gaussian law is carried by $H^{-s}_{\mathrm{coex}}$.  The diffusion
is reversible, and its $L^2$ spectral gap is
$\min\{\lambda_{\mathrm c},\lambda_J\}$,
where $\lambda_{\mathrm c}$ and $\lambda_J$ are the first positive
eigenvalues of the coexact Hodge Laplacian and of the Jacobian
Laplacian, respectively.  We take $\lambda_J=\infty$ in genus zero.
Under this law the curvature has the distribution
\[
 \left(\frac{2\pi m}{\operatorname{Vol}_g(\Sigma)}
                    +\text{mean-zero scalar white noise}\right)
                                      \mathrm{vol}_g.
\]
The statements extend to compact torus groups and every Chern
vector, with the covariance and harmonic metric determined by the
chosen invariant fibre inner product.
\end{maintheorem}

Section~\ref{sec:abelian-complete} proves the diffusion and
equilibrium statements in the Sobolev topology.
Theorem~\ref{thm:holonomy-borel-reconstruction} recovers the
coordinates and Corollary~\ref{cor:all-C2-holonomy-Markov-domain}
gives the continuous holonomy realisation.  An unbased loop may
be joined to the base point by any path followed in reverse
after the loop.  In the Abelian group the two extra transports
cancel, first for smooth fields and then by passage to the
limit.  For uniform estimates, cover $\Sigma$ by finitely many balls
and choose a point just outside each ball in a common convex
normal neighbourhood.  Join the base point to this auxiliary
point by a fixed polygon and then to the initial point of the
loop by a geodesic.  After shrinking the balls within the
neighbourhoods, the last segments vary continuously and their
lengths stay bounded away from zero.  The resulting based loops
belong to finitely many bounded families.  The two joining paths
also cancel in each polygonal approximation.

For a general $G$ we take the quotient by simultaneous
conjugation only after forming the entire family of holonomies.
The domain in the next theorem is defined by convergence of the
line primitives of heat-smoothed connections as the heat time
decreases to zero through all positive values.  Convergence is
in the little $\alpha$-H\"older norm, uniformly on the regular
curve families specified in Section~\ref{nah:section}.  On each
piece the speed has a positive lower bound and both speed and
acceleration have upper bounds.

\begin{maintheorem}[Non-Abelian holonomy and rough orbit recovery]
\label{main:nonabelian-holonomy}
Let $0<\kappa<1/16$ and $1/2<\alpha<1-\kappa$.
For every principal $G$-bundle $P\to\Sigma$ there is a dense
Borel full-heat trace domain
$\mathcal D^\alpha_\kappa(P)\subset\mathcal A^{-\kappa}(P)$,
independent of the reference connection and of local bundle
frames, with the following properties.
\begin{enumerate}
\item It carries Young parallel transport on every piecewise
regular $C^2$ path, continuously on bounded families with a fixed
finite parameter subdivision and uniform speed and acceleration bounds.
It is invariant under $\mathcal G^{1-\kappa}(P)$, and the
canonical transports obey the endpoint gauge identity.
\item Two domain connections have equal framed polygonal
holonomies exactly when they differ by a unique based rough
gauge.  Equality up to simultaneous conjugation is exactly full
rough gauge equivalence.  The realised holonomy images are
Borel subsets of the intrinsic Polish completions, and admit
Borel inverse representative maps.  Equality of data on two
bundles implies that the bundles are isomorphic.
\item The continuum solution belongs to this domain simultaneously
at all surviving positive times.  Its holonomy path is continuous,
and the classical heat-approximation holonomies converge uniformly
on bounded regular curve families and compact positive-time
intervals, locally in every finite $L^p$.  Geodesic interpolation
with $N$ equal subintervals per regular piece has error
$O(N^{-\theta})$ for every $0<\theta<1/4$, with locally bounded
moments.  If $\tau$ denotes the representative lifetime and
$\sigma$ is a stopping time with $0<\sigma<\tau$, the polygonal
holonomies at $\sigma$ determine the orbit at $\sigma$ and the
bundle class.
\end{enumerate}
If the initial connection lies in the trace domain, the limiting
holonomy path is continuous from time zero as well.
\end{maintheorem}

The Gaussian short-arc estimates, including the entropy argument
for entire regular curve families, are established in
Section~\ref{nah:section}.  Section~\ref{ros:section} proves
rough gauge covariance, orbit separation, closedness of the
rough gauge relation, and the Borel identification.  These results
concern the realised domain inside the completion.  The completion
may also contain limits without a representative in this domain.

\begin{maintheorem}[The maximal local orbit diffusion]
\label{main:orbit-markov}
The full rough orbit space
\[
 \mathcal Q_\kappa(P)
   =\mathcal A^{-\kappa}(P)/\mathcal G^{1-\kappa}(P),
 \qquad 0<\kappa<1/16,
\]
has a standard Borel structure and carries a time-homogeneous
maximal local strong Markov family with absorbing cemetery state.
Its local flow germs are those of the continuum equation above.
Its law and its orbit lifetime $\zeta$ are independent of the
smooth reference connection, the representative selections, and
the equivalent norms used in its construction.  Its surviving
paths are continuous in the rough state quotient topology.

For every smooth $B$, put
\[
 r_B([A])=\inf_{u\in\mathcal G^{1-\kappa}}
                       \|u\cdot A-B\|_{\mathrm c^{-\kappa}}.
\]
Almost surely the orbit process $Z$ satisfies
\[
 \zeta<\infty\quad\Longrightarrow\quad
 \limsup_{t\uparrow\zeta}r_B(Z_t)=\infty.
\]
Consequently no surviving orbit path extends through its death
as a continuous path in this rough quotient topology.
The orbit is continued by choosing successive bounded
representatives.  An individual DeTurck representative may reach
its lifetime before this continuation ends.

The realised unframed holonomy image of
Theorem~\ref{main:nonabelian-holonomy} is invariant for this
family, and every rough initial orbit enters it simultaneously
at all surviving positive times.  On that Borel image the family
has continuous surviving holonomy paths and is strong Markov.
It preserves the principal-bundle isomorphism class.
\end{maintheorem}

Section~\ref{om:section} constructs this continuation using
Borel representatives with nearly minimal rough norm.  A uniform
conditional survival probability prevents switching times from
accumulating at bounded orbit size.  Predictable gauge rotations
couple any two switching constructions, including a restart at an
arbitrary stopping time.  This proves reference independence and the strong Markov property
on the rough orbit space.

\subsection{Two cancellations and the recovery of an orbit}

There are two distinct cancellations in the passage to the
quotient.  The first occurs at a fixed $B$.  The heat kernel gains
two orders and its derivative gains one, so we solve simultaneously
for the connection and its derivative.  Only finitely many
stochastic products enter the resulting fixed point.  The source weight $-1-4\kappa$ exceeds the threshold $-2$
at the initial surface.  The weighted heat estimates then give
the factor $T^{1/4}$ in \eqref{eq:singular-contraction-constant}.
The three logarithmic mass coefficients in the reconstruction
are $-1/4$, $-3/4$ and $+1$.  Their sum vanishes.  The remaining
finite affine term restores the original equation
\eqref{eq:main-heat-approximation} when the stochastic products
are expressed in subtracted form.

The second cancellation occurs when $B$ is replaced by $C$.
A derivative of the gauge rotation enters the quadratic product.
The resulting finite tensor can be nonzero, but its contribution
to the drift has the factor $2-\dim\Sigma$.  Only the contractions
that enter the equation are needed for this comparison.  The
Gaussian field in this construction is massive and stationary.
Identity~\eqref{eq:fixed-reference-causal-linear} removes the
auxiliary past when the initial condition is imposed.
The integrated-current theorem concerns the Gaussian part of
the drift.  Its time integral cannot replace the local products
needed in the fixed point.

The orbit can be recovered without selecting a global smooth
gauge.  In the Abelian case, small loops give curvature and a
finite collection of periods gives the Jacobian coordinate.
In the general case an estimate uniform over short arcs makes the
line primitives regular enough for Young integration.  Equality
of all based polygonal holonomies then makes the comparison of
the two transports from the base point independent of the
chosen path.  The essential regularity step is to show that
this pointwise comparison is a $\mathrm c^{1-\kappa}$ gauge.

\subsection{Relation to other constructions}

For the trivial bundle on the two-dimensional torus,
Chevyrev and Shen established invariance of the Yang--Mills
measure and universality~\cite{ChevyrevShen2026}.  For a general
surface bundle our non-Abelian conclusion is local in time.

Hairer and Singh develop regularity structures on manifolds and vector
bundles~\cite{HairerSingh2023}.  We use their reconstruction,
product and integration estimates.  Section~\ref{enh:section}
constructs the finite stochastic model and establishes the
precision bounds needed for the derivative terms.  The general Euclidean regularity-structure and
paracontrolled theories originate in
\cite{Hairer2014,GubinelliImkellerPerkowski2015}.  Semigroup
formulations are developed in
\cite{BailleulBernicot2016,BailleulBernicot2019}.
Time-integrated singular nonlinearities also occur in the
energy-solution and controlled-process theory of
Gubinelli--Jara~\cite{GubinelliJara2013}.  Our current estimates
concern first-order quadratic bundle operators, noncommuting
regularisations, the stopping-time decomposition, and the sharp
harmonic Yang--Mills example.

For the surface Yang--Mills measure, L\'evy treats nontrivial
bundles~\cite{Levy2006}.  Dang and Nohra construct a distributional
surface measure and prove lattice universality~\cite{DangNohra2026}.  Chhaibi, Dang, Guedes Bonthonneau, Rivi\`ere and T\^o give a
Morse-theoretic construction~\cite{ChhaibiEtAl2026}.
Bringmann, Cao, Hairer and Zhao
construct the non-Abelian Yang--Mills--Higgs measure on the
two-dimensional torus by stochastic quantisation using a covariant
non-Markovian approximation~\cite{BringmannEtAl2026}.
The finite gauge-normalisation question has also been studied in
three-dimensional Yang--Mills--Higgs theory
\cite{ChevyrevShenGauge2026}.
Chevyrev, Klose and Mohamed introduce rough additive functions,
controlled gauge transformations and rough holonomy, and prove a
rough Uhlenbeck compactness theorem through a singular elliptic
Coulomb-gauge equation on the unit square
\cite{ChevyrevKloseMohamed2026}.  Their work concerns a rough-path
regime and an elliptic gauge construction.  The Gaussian line
primitives used here lie in the Young regime and are controlled
uniformly on regular curve families on arbitrary surface bundles.

\section{Principal bundles and reference connections}\label{sec:bundle-geometry}

We need two different coordinates near a smooth connection $B$.
The affine difference $A-B$ exhibits the parabolic part of the
drift.  A local Coulomb slice removes infinitesimal changes of gauge.
The derivative of the map to this slice determines the projected
noise, and its second derivative contributes a drift.

Keep the metrics and the bundle of the introduction, and write
$E_P=T^*\Sigma\otimes\operatorname{ad}P$ when we wish to indicate
the bundle explicitly.
Write $\mathcal A^\infty(P)$ for the affine space of smooth connections and
$\mathcal G^\infty(P)$ for the group of smooth gauge transformations.  For
$u\in\mathcal G^\infty(P)$, let $U_u$ denote its pointwise adjoint action on
adjoint-valued forms.  In a local trivialisation our convention is
\begin{equation}\label{eq:geom-gauge-convention}
 u\cdot A=uAu^{-1}-(\mathrm du)u^{-1}.
\end{equation}
The induced action on tangent vectors to $\mathcal A^\infty(P)$ is $U_u$.
The formulas below therefore define global bundle operations.

Choose a smooth reference connection $B$.  Every connection has the form
$A=B+a$ with $a\in\Omega^1(\operatorname{ad}P)$.  Define
\[
 \delta_B=d_B^*,\qquad
 \Delta_B=d_B\delta_B+\delta_Bd_B,\qquad
 \chi_B(A)=\delta_B(A-B).
\]
The degree of $\Delta_B$ is understood from its argument.  If $a$ is an
adjoint-valued one-form, the notation $[a\mathbin{\lrcorner}\,\cdot\,]$
means the formal adjoint of $[a\wedge\,\cdot\,]$.  In particular,
on one-forms $b$,
$[a\mathbin{\lrcorner}b]=-\sum_i[a_i,b_i]$ in an orthonormal frame.
Set
\begin{equation}\label{eq:geom-background-drift}
 \mathcal V_B(A)=-d_A^*F_A-d_A\chi_B(A).
\end{equation}

\begin{proposition}[The background DeTurck operator]\label{prop:geom-expansion}
For every smooth principal bundle $P$, reference connection $B$, and
$a\in\Omega^1(\operatorname{ad}P)$,
\begin{align}\label{eq:geom-full-expansion}
 \mathcal V_B(B+a)
 ={}&-\Delta_Ba-\delta_BF_B-[a\mathbin{\lrcorner}F_B]
       -\tfrac12\delta_B[a\wedge a]
       -[a\mathbin{\lrcorner}d_Ba] \notag\\
    &-[a,\delta_Ba]
       -\tfrac12[a\mathbin{\lrcorner}[a\wedge a]].
\end{align}
Its principal symbol is $-|\zeta|_g^2\operatorname{id}_{E_P}$.
For every smooth gauge transformation,
\begin{equation}\label{eq:geom-joint-covariance}
 \chi_{u\cdot B}(u\cdot A)=U_u\chi_B(A),\qquad
 \mathcal V_{u\cdot B}(u\cdot A)=U_u\mathcal V_B(A).
\end{equation}
If $C=B+b$ is another reference connection, then
\begin{align}
 \chi_C(A)-\chi_B(A)
   &=-\delta_Bb+[b\mathbin{\lrcorner}(A-B)],
       \label{eq:geom-gauge-function-difference}\\
 \mathcal V_C(A)-\mathcal V_B(A)
   &=-d_A\bigl(\chi_C(A)-\chi_B(A)\bigr).
       \label{eq:geom-drift-difference}
\end{align}
\end{proposition}

\begin{proof}
The identities
\[
 F_{B+a}=F_B+d_Ba+\tfrac12[a\wedge a],\qquad
 d_{B+a}=d_B+[a\wedge\,\cdot\,],\qquad
 d_{B+a}^*=\delta_B+[a\mathbin{\lrcorner}\,\cdot\,]
\]
give \eqref{eq:geom-full-expansion} by direct expansion.  The terms with two
derivatives of $a$ are $-\delta_Bd_Ba-d_B\delta_Ba$.
The Hodge-type operator $\Delta_B$ is elliptic with scalar principal
symbol $|\zeta|_g^2\operatorname{id}$, irrespective of the curvature of $B$.
The remaining terms in \eqref{eq:geom-full-expansion} contain at most one
derivative of $a$.  Gauge covariance of $d_B$, its adjoint, and curvature
proves \eqref{eq:geom-joint-covariance}.  Finally,
\[
 \chi_C(A)=(\delta_B+[b\mathbin{\lrcorner}\,\cdot\,])(A-B-b),
\]
and $[b\mathbin{\lrcorner}b]=0$.  This proves
\eqref{eq:geom-gauge-function-difference}.  Subtraction of
\eqref{eq:geom-background-drift} proves \eqref{eq:geom-drift-difference}.
\end{proof}

\begin{corollary}[Exact covariant polynomial form]
\label{cor:exact-covariant-polynomial}
Let $\nabla_B$ be the tensor-product connection induced by the
Levi-Civita connection and $B$.  In any orthonormal frame, define
\begin{align}
 f_B&=-\delta_BF_B,&
 (V_Ba)_i&=\sum_j[a_j,(F_B)_{ji}],
                                      \label{eq:exact-affine-coefficients}\\
 Q_B(a,b)_i&=\sum_j[a_j,2(\nabla_B)_j b_i-(\nabla_B)_i b_j],
                                      \label{eq:exact-quadratic-coefficient}\\
 C(a,b,c)_i&=\sum_j[a_j,[b_j,c_i]].
                                      \label{eq:exact-cubic-coefficient}
\end{align}
These are global tensor operations, and
\begin{equation}
 \mathcal V_B(B+a)=-\Delta_Ba+f_B+V_Ba+Q_B(a,a)+C(a,a,a).
 \label{eq:exact-polynomial-drift}
\end{equation}
The quadratic term consists entirely of the displayed parallel
bracket contraction of $a$ and $\nabla_Ba$.
\end{corollary}

\begin{proof}
At a point choose a normal orthonormal frame.  The three quadratic
terms in \eqref{eq:geom-full-expansion} have components
\begin{align*}
 -\tfrac12\bigl(\delta_B[a\wedge a]\bigr)_i
   &=\sum_j\bigl([(\nabla_B)_j a_j,a_i]
                         +[a_j,(\nabla_B)_j a_i]\bigr),\\
 -[a\mathbin{\lrcorner}d_Ba]_i
   &=\sum_j[a_j,(\nabla_B)_j a_i-(\nabla_B)_i a_j],\\
 -[a,\delta_Ba]_i&=-\sum_j[(\nabla_B)_j a_j,a_i].
\end{align*}
The first and third lines cancel their divergence terms, yielding
\eqref{eq:exact-quadratic-coefficient}.  The adjoint contraction
convention gives $-[a\mathbin{\lrcorner}F_B]_i=(V_Ba)_i$ and
$-\tfrac12[a\mathbin{\lrcorner}[a\wedge a]]_i=C(a,a,a)_i$.
The bracket is parallel and all spatial indices are contracted
with the metric, so the calculation is independent of the chosen
normal frame and proves the global identity.
\end{proof}

\begin{remark}\label{rem:geom-nonflat-hodge}
The operator $\Delta_B$ has a finite-dimensional smooth kernel and compact
resolvent.  When $F_B\ne0$, the identity
$d_B^2=[F_B\wedge\,\cdot\,]$ prevents $d_B$ from defining a complex in
general.  In particular, an orthogonal decomposition into
$d_B$-exact, $d_B^*$-exact, and $\Delta_B$-harmonic one-forms does not follow
from ellipticity.  Spectral decompositions of $\Delta_B$ remain available.
\end{remark}

\subsection{Relative Coulomb coordinates}

Fix an integer $s\ge2$.  Sobolev spaces below are defined using any smooth
auxiliary connection.  Different choices give equivalent norms.  Let
\[
 \mathfrak k_B=\ker\bigl(d_B:H^{s+1}(\operatorname{ad}P)
                          \longrightarrow H^s(E_P)\bigr),
 \qquad
 \mathcal K_B=\{u\in\mathcal G^\infty(P):u\cdot B=B\}.
\]
The space $\mathfrak k_B$ consists of smooth parallel sections.
Removing these infinitesimal stabilisers makes the linearised
Coulomb equation invertible.  Orthogonal complements below are
taken in $L^2$.

\begin{proposition}[Local relative Coulomb reduction]\label{prop:geom-relative-slice}
There are neighbourhoods $\mathcal U_B$ of $B$ in
$B+H^s(E_P)$ and $\mathcal W_B$ of zero in
$H^{s+1}(\operatorname{ad}P)\cap\mathfrak k_B^\perp$, and a smooth map
\[
 \varphi_B:\mathcal U_B\longrightarrow\mathcal W_B,
 \qquad \varphi_B(B)=0,
\]
such that
\begin{equation}\label{eq:geom-relative-slice-map}
 R_B(A)=\exp(\varphi_B(A))\cdot A,
 \qquad \delta_B(R_B(A)-B)=0.
\end{equation}
The solution $\varphi_B(A)\in\mathcal W_B$ is unique.  The neighbourhoods
may be chosen $\mathcal K_B$-invariant, and then
\begin{equation}\label{eq:geom-stabiliser-equivariance}
 R_B(k\cdot A)=k\cdot R_B(A),\qquad k\in\mathcal K_B.
\end{equation}
This reduction retains the action of $\mathcal K_B$ on the relative
Coulomb slice.
\end{proposition}

\begin{proof}
Consider
\[
 \mathcal F(\varphi,a)=
 \delta_B\bigl(\exp(\varphi)\cdot(B+a)-B\bigr).
\]
Its values lie in
$H^{s-1}(\operatorname{ad}P)\cap\mathfrak k_B^\perp$, since
$\langle\delta_Bv,z\rangle=\langle v,d_Bz\rangle=0$ for
$z\in\mathfrak k_B$.  In dimension two $H^s$ is a Banach algebra even at $s=2$.
The exponential is smooth on $H^{s+1}$, its spatial derivative
lies in $H^s$, and applying $\delta_B$ loses one derivative.
Thus $\mathcal F$ is smooth with the indicated target.  Its derivative in the first variable at $(0,0)$ is
$-\delta_Bd_B$.  The nonnegative elliptic operator $\delta_Bd_B$ has
kernel $\mathfrak k_B$ and is an isomorphism
\[
 H^{s+1}(\operatorname{ad}P)\cap\mathfrak k_B^\perp
 \longrightarrow
 H^{s-1}(\operatorname{ad}P)\cap\mathfrak k_B^\perp.
\]
Surjectivity follows from the spectral inverse on the orthogonal
complement and elliptic regularity.  The same estimate gives boundedness
of the inverse.  The Banach-space implicit function theorem proves
\eqref{eq:geom-relative-slice-map} and uniqueness.

Evaluation of a parallel gauge transformation at one point embeds
$\mathcal K_B$ into the compact group $G$ as the centraliser of the
holonomy group of $B$.  Thus $\mathcal K_B$ is compact.  It preserves
$\mathfrak k_B^\perp$, and the equation defining $\mathcal F$ is
$\mathcal K_B$-equivariant.  Choose invariant small neighbourhoods by
using an invariant norm, or averaging a norm over $\mathcal K_B$.
Uniqueness gives
$\varphi_B(k\cdot A)=U_k\varphi_B(A)$ and hence
\eqref{eq:geom-stabiliser-equivariance}.
\end{proof}

For $A\in\mathcal U_B$ with $\delta_B(A-B)=0$, define
\begin{equation}\label{eq:geom-oblique-projection}
 M_{B,A}=\delta_Bd_A\big|_{\mathfrak k_B^\perp},\qquad
 Q_{B,A}=I-d_AM_{B,A}^{-1}\delta_B.
\end{equation}
After shrinking $\mathcal U_B$, the first operator is an isomorphism
between the same spaces as $\delta_Bd_B$ in the preceding proof.  Indeed,
$M_{B,A}-\delta_Bd_B=\delta_B[A-B,\,\cdot\,]$ has operator norm bounded
by a constant times $\|A-B\|_{H^s}$ from $H^{s+1}$ to $H^{s-1}$.
The range remains in $\mathfrak k_B^\perp$.

\begin{proposition}[First and second derivatives of the reduction]
\label{prop:geom-slice-derivatives}
At a relative Coulomb point $A\in\mathcal U_B$, put
$\eta_h=M_{B,A}^{-1}\delta_Bh$ for $h\in H^s(E_P)$.  Then
\begin{align}
 DR_B(A)h&=Q_{B,A}h,\label{eq:geom-first-derivative}\\
 D^2R_B(A)[h,k]
 &=Q_{B,A}\left(
   [\eta_h,k]+[\eta_k,h]
   -\tfrac12[\eta_h,d_A\eta_k]
   -\tfrac12[\eta_k,d_A\eta_h]\right).
   \label{eq:geom-second-derivative}
\end{align}
In particular, $Q_{B,A}$ is a bounded projection onto $\ker\delta_B$.
Its kernel is $d_A(H^{s+1}\cap\mathfrak k_B^\perp)$.
\end{proposition}

\begin{proof}
At a slice point, uniqueness gives $\varphi_B(A)=0$.
Differentiating the Coulomb equation yields
$D\varphi_B(A)h=M_{B,A}^{-1}\delta_Bh$.
Differentiating the gauge action gives
$DR_B(A)h=h-d_A\eta_h$, proving
\eqref{eq:geom-first-derivative}.  The identities
$\delta_BQ_{B,A}=0$ and $Q_{B,A}h=h$ for $\delta_Bh=0$ prove the
range assertion.  Moreover $Q_{B,A}d_A\xi=0$ for
$\xi\in H^{s+1}\cap\mathfrak k_B^\perp$, while $Q_{B,A}h=0$
implies $h=d_A\eta_h$ with $\eta_h$ in that complement.  This
identifies the kernel.

For the second derivative, use the expansion
\[
 \exp(\varphi)\cdot(A+v)
 =A+v-d_A\varphi+[\varphi,v]
       -\tfrac12[\varphi,d_A\varphi]+O_3(\varphi,v),
\]
where the remainder has vanishing derivatives through order two at
$(0,0)$ as a map to $H^s$.  For $v=th$ write
$\varphi_B(A+th)=t\eta_h+\frac12t^2\zeta_h+o(t^2)$.
The second derivative of the reduction is
\[
 -d_A\zeta_h+2[\eta_h,h]-[\eta_h,d_A\eta_h].
\]
Applying $\delta_B$ and using the Coulomb condition determines
$\zeta_h=M_{B,A}^{-1}\delta_B(2[\eta_h,h]-[\eta_h,d_A\eta_h])$.
This proves \eqref{eq:geom-second-derivative} on the diagonal.  Polarisation gives its stated bilinear form.
\end{proof}

\subsection{It\^o reduction and the framing coordinate}

Let $\mathsf H$ be a separable real Hilbert space and $W$ a cylindrical
Brownian motion on $\mathsf H$.  Consider an $H^s(E_P)$-valued continuous
semimartingale, stopped inside $\mathcal U_B$,
\begin{equation}\label{eq:geom-general-semimartingale}
 \mathrm dA_t=V_t\,\mathrm dt+S_t\,\mathrm dW_t,
\end{equation}
where $V$ is locally integrable in $H^s$ and
$S_t\in\operatorname{HS}(\mathsf H,H^s(E_P))$ is predictable and locally
square integrable.

\begin{proposition}[It\^o formula in relative Coulomb coordinates]
\label{prop:geom-ito-slice}
For any orthonormal basis $(e_j)$ of $\mathsf H$,
\begin{align}\label{eq:geom-ito-slice}
 \mathrm dR_B(A_t)
 ={}&DR_B(A_t)V_t\,\mathrm dt+DR_B(A_t)S_t\,\mathrm dW_t\notag\\
 &+\tfrac12\sum_jD^2R_B(A_t)[S_te_j,S_te_j]\,\mathrm dt.
\end{align}
The series converges absolutely in $H^s$ almost everywhere in
time, and its sum is independent of the basis.  The convergence
is uniform when $D^2R_B(A)$ is bounded and $S$ ranges over a
compact set in Hilbert--Schmidt norm.
At a slice point $A$, the diffusion coefficient is $Q_{B,A}S$.  Its
It\^o correction is
\begin{equation}\label{eq:geom-ito-correction-explicit}
 Q_{B,A}\sum_j\left(
  [\eta_j,Se_j]-\tfrac12[\eta_j,d_A\eta_j]\right),
 \qquad \eta_j=M_{B,A}^{-1}\delta_B(Se_j).
\end{equation}
\end{proposition}

\begin{proof}
Apply the Hilbert-space It\^o formula to the smooth map $R_B$.
Let $P_N$ project onto the first $N$ basis vectors.  With the
norms in \eqref{eq:geom-general-semimartingale} we have
\[
 \sum_{j>N}\|D^2R_B(A)[Se_j,Se_j]\|_{H^s}
 \le \|D^2R_B(A)\|\,\|S(I-P_N)\|_{\HS}^2.
\]
The right-hand side tends to zero for fixed $S$, uniformly on
compact sets of coefficients by a finite covering argument.
After localisation of the derivative bound and of the time
integral of $\|S\|_{\HS}^2$, dominated convergence applies to the
integrated trace.  Pairing the series with a continuous linear
functional gives the scalar trace of $S^*KS$, where $K$ represents
the resulting bounded bilinear form.  This operator is trace class,
so its trace, and hence the vector sum, is basis independent.
The derivative formulas in
Proposition~\ref{prop:geom-slice-derivatives} give
\eqref{eq:geom-ito-correction-explicit}.
\end{proof}

The distinction between the full and based gauge groups enters at this
point.  Fix a point $p_0\in P$ and let
$\mathcal G_*(P)=\{u:u(p_0)=e\}$.  The reduction above normalises its
infinitesimal gauge parameter by $L^2$-orthogonality to
$\mathfrak k_B$.  It imposes no condition at $p_0$.  A description of the
based quotient must therefore retain the value of the reducing gauge at
$p_0$, together with the residual action of $\mathcal K_B$.
In particular, $R_B$ alone is not a coordinate on the based quotient.
For a differentiable gauge path with
$\vartheta_t=(\partial_tu_t)u_t^{-1}$,
\begin{equation}\label{eq:geom-frame-evolution}
 \partial_tu_t(p_0)=\vartheta_t(p_0)u_t(p_0).
\end{equation}
An initially based gauge path remains based exactly when its velocity
vanishes at $p_0$ throughout the interval.

\section{Covariant regularisation and changes of reference}
\label{sec:reference-comparison}

A heat cutoff formed from the evolving connection intertwines
the two gauge actions exactly at each positive scale.  This makes
it possible to isolate the equation for a change of reference
before dealing with the discrepancy of fixed heat kernels in
Theorem~\ref{main:reference-comparison}.

Set $H=L^2(\Sigma;E_P)$.  For a smooth connection $A$, let
\begin{equation}\label{eq:geom-covariant-smoothing}
 Q_\varepsilon(A)=\exp(-\varepsilon\Delta_A),\qquad\varepsilon>0,
\end{equation}
where $\Delta_A=d_Ad_A^*+d_A^*d_A$ acts on one-forms.
This operator smooths the noise using the evolving connection.
For smooth $A$, it is Hilbert--Schmidt from $H$ to $H^r(E_P)$
for every finite $r$.

\begin{proposition}[Covariance of the smoothing operator]
\label{prop:geom-heat-covariance}
For every smooth gauge transformation $u$,
\begin{equation}\label{eq:geom-heat-covariance}
 Q_\varepsilon(u\cdot A)
    =U_uQ_\varepsilon(A)U_u^{-1}.
\end{equation}
The same identity holds for any smooth bundle isomorphism covering an
isometry of the base, with the induced unitary map between the two
$L^2$ spaces.
\end{proposition}

\begin{proof}
The invariant fibre metric makes $U_u$ unitary on each $L^2$ space of
adjoint-valued forms.  Covariance of the covariant differential gives
$d_{u\cdot A}U_u=U_ud_A$.  Taking adjoints and composing gives
$\Delta_{u\cdot A}=U_u\Delta_AU_u^{-1}$ as self-adjoint operators.
The spectral functional calculus proves
\eqref{eq:geom-heat-covariance}.  Bundle isomorphisms covering isometries
also intertwine the covariant differential, its adjoint, and the $L^2$
inner product, so the same proof applies.
\end{proof}

We consider the regularised It\^o equation
\begin{equation}\label{eq:geom-regularised-ito}
 \mathrm dA_t=
 \bigl(-d_{A_t}^*F_{A_t}-d_{A_t}\chi_B(A_t)+J(A_t)\bigr)\,\mathrm dt
       +\sigma Q_\varepsilon(A_t)\,\mathrm dW_t.
\end{equation}
Here $\sigma\in\mathbb R$ is fixed and $J$ is a smooth drift satisfying
\begin{equation}\label{eq:geom-intrinsic-drift}
 J(u\cdot A)=U_uJ(A).
\end{equation}
The choice $J=0$ is included.  The comparison identities below
first apply to classical local solutions whose drift is integrable
in $H^s$, whose noise coefficient is locally square integrable in
$\operatorname{HS}(H,H^s)$, and whose spatial regularity permits
the gauge operations.  Smooth spatial paths with these properties
suffice.  Section~\ref{sec:regularised-existence} constructs the
maximal $H^s$ solutions for $J=0$ and extends the comparison through their
strong integral equations in $H^{s-2}$.

\subsection{The reference-change equation}

Let $B,C$ be smooth reference connections and let $A_t$ be a given
continuous path of sufficiently regular connections.  For a gauge path
$u_t$, write $\widetilde A_t=u_t\cdot A_t$.  Consider
\begin{equation}\label{eq:geom-reference-gauge-equation}
 (\partial_tu_t)u_t^{-1}
    =\chi_C(\widetilde A_t)-U_{u_t}\chi_B(A_t).
\end{equation}
The equation is intrinsic on $P$.

\begin{lemma}[Classical local solvability of the comparison gauge]
\label{lem:geom-comparison-gauge}
Suppose that $A_t$ is continuous in time and smooth in space, with its
spatial derivatives bounded on each compact time interval.  For every
smooth initial gauge $u_0$, equation
\eqref{eq:geom-reference-gauge-equation} has a unique classical local
solution.  It depends only on the past of $A$, and is therefore adapted
when $A$ is adapted.  On each compact interval of existence its paths have finite
variation in every fixed spatial $C^m$ norm.
\end{lemma}

\begin{proof}
Put $a=A-B$, $b=C-B$, and
$k=(d_Bu)u^{-1}$, where $d_Bu=\mathrm du+Bu-uB$ in a faithful matrix
representation.  Then
\[
 u\cdot A=B+U_ua-k.
\]
The product rule gives
\[
 \delta_B(U_ua)-U_u\delta_Ba
       =[k\mathbin{\lrcorner}U_ua].
\]
Consequently the right-hand side of
\eqref{eq:geom-reference-gauge-equation} is
\begin{equation}\label{eq:geom-comparison-expanded}
 -\delta_Bk-\delta_Bb
 +[k\mathbin{\lrcorner}U_ua]
 +[b\mathbin{\lrcorner}U_ua]
 -[b\mathbin{\lrcorner}k].
\end{equation}
In particular, no derivative of the evolving connection $a$ occurs in
this expression.  The highest-order term in $u$ is the connection
Laplacian with heat sign.  Write $u=\exp(\psi)u_0$ in a neighbourhood of
the initial section.  In these coordinates the equation takes the form
\[
 \partial_t\psi=-\Delta_B^{(0)}\psi
                      +N(t,x,\psi,\nabla_B\psi),\qquad \psi(0)=0,
\]
with smooth coefficients in the spatial variables and local variables
$(\psi,\nabla_B\psi)$, continuous time dependence, and at most first
derivatives of $\psi$ in $N$.  The principal second derivatives of
$\exp(\psi)$ are multiplied by the differential of the exponential on
both sides of the equation.  Applying its local inverse leaves the scalar
principal symbol of $\Delta_B^{(0)}$.

Spatial interpolation gives continuity of $A$ in each fixed
$C^m$ norm.  Fix a nonintegral $r>1$ and work in the little
H\"older spaces, on which the heat semigroup is strongly continuous.
The map $N$ is locally Lipschitz from $\mathrm c^r$ to
$\mathrm c^{r-1}$, uniformly on compact time intervals.  The bound
\[
 \sup_{t\le T}\left\|\int_0^t e^{-(t-v)\Delta_B^{(0)}}f(v)\,\mathrm dv
       \right\|_{\mathrm c^r}
 \le C T^{1/2}\sup_{v\le T}\|f(v)\|_{\mathrm c^{r-1}}
\]
gives a contraction on a small ball of paths starting at zero.
On this same interval the convolution gains $1+\delta$ derivatives
for $0<\delta<1$, since $(t-v)^{-(1+\delta)/2}$ is integrable.
Starting from the zero initial coordinate and iterating this
estimate with nonintegral target exponents gives all finite
spatial orders.  The equation now gives a continuous time
derivative in every $C^m$.  The argument restarts in a new chart
about any smooth value of $u$.  Uniqueness on restrictions gives
causality, and the Picard iterates give adaptedness.
\end{proof}

\begin{theorem}[Exact comparison of regularised It\^o solutions]
\label{thm:geom-reference-comparison}
Let $A$ be a local solution of
\eqref{eq:geom-regularised-ito} with reference $B$, satisfying the
regularity conditions above.  Let $u$ be an adapted finite-variation
solution of \eqref{eq:geom-reference-gauge-equation} with prescribed
smooth initial gauge $u_0$.  On their common interval of existence,
$\widetilde A=u\cdot A$ solves
\begin{equation}\label{eq:geom-transformed-ito}
 \mathrm d\widetilde A_t=
 \bigl(-d_{\widetilde A_t}^*F_{\widetilde A_t}
       -d_{\widetilde A_t}\chi_C(\widetilde A_t)
       +J(\widetilde A_t)\bigr)\,\mathrm dt
       +\sigma Q_\varepsilon(\widetilde A_t)\,\mathrm d\widetilde W_t,
\end{equation}
where
\begin{equation}\label{eq:geom-rotated-brownian}
 \widetilde W_t=\int_0^t U_{u_v}\,\mathrm dW_v
\end{equation}
is an $H$-cylindrical Brownian motion for the original filtration.
The two paths lie in the same full gauge orbit at every time.
\end{theorem}

\begin{proof}
For a differentiable gauge path and a smooth connection path the
derivative of the affine gauge action is
\[
 \partial_t(u\cdot A)=U_u\partial_tA
       -d_{u\cdot A}\bigl((\partial_tu)u^{-1}\bigr).
\]
The identity extends to semimartingales $A$ because the
finite-variation process $u$ has zero quadratic covariation with $A$.  Thus,
with $\vartheta=(\partial_tu)u^{-1}$,
\begin{align*}
 \mathrm d\widetilde A
 ={}&\bigl(-d_{\widetilde A}^*F_{\widetilde A}
       -d_{\widetilde A}(U_u\chi_B(A)+\vartheta)
       +J(\widetilde A)\bigr)\,\mathrm dt
       +\sigma U_uQ_\varepsilon(A)\,\mathrm dW.
\end{align*}
Equation \eqref{eq:geom-reference-gauge-equation} gives the required
drift.  Proposition~\ref{prop:geom-heat-covariance} gives
$U_uQ_\varepsilon(A)=Q_\varepsilon(\widetilde A)U_u$.
Continue the rotation by the identity beyond each localising
stopping time.  With this convention, for any $f,g\in H$ the
real martingales defined by
\eqref{eq:geom-rotated-brownian} have quadratic covariation
\[
 \int_0^t\langle U_{u_v}^{-1}f,U_{u_v}^{-1}g\rangle_H\,\mathrm dv
       =t\langle f,g\rangle_H.
\]
The finite-dimensional L\'evy characterisation, applied to every finite
family of test vectors, proves that $\widetilde W$ is cylindrical
Brownian motion.  This proves \eqref{eq:geom-transformed-ito}.
\end{proof}

For the next corollary, equality of orbit laws means equality of the
expectations of bounded measurable path functionals that are constant
under pointwise full gauge transformations.  Whenever a measurable orbit
path space is specified, this is equality of the corresponding
pushforward laws.

\begin{corollary}[Reference independence under classical uniqueness]
\label{cor:geom-regularised-reference-law}
Fix $T>0$.  Suppose the regularised equations with references $B$ and
$C$ are weakly well posed in the preceding regularity class on $[0,T]$,
and the comparison gauge exists on this interval.  Their laws on full
gauge orbits, started from the same orbit, coincide.  The assertion also
holds for a common killed problem whose stopping rule is a measurable
function of the orbit path, provided the comparison exists until that
stopping time.
\end{corollary}

\begin{proof}
Start the $B$ equation from $A_0$ and choose $u_0$ with
$u_0\cdot A_0=\widetilde A_0$.  Theorem~\ref{thm:geom-reference-comparison}
constructs a weak solution of the $C$ equation with initial condition
$\widetilde A_0$.  Weak uniqueness identifies its law with the given
$C$-solution law.  The constructed paths have identical full gauge
orbits.  An orbit-measurable stopping rule takes the same value on both
paths, which proves the stopped assertion.
\end{proof}

Taking $B=C$ gives the corresponding local gauge covariance in law for
a fixed reference.  The comparison gauge is generally not based, since
its value at $p_0$ evolves according to
\eqref{eq:geom-frame-evolution}.  The corollary concerns the full gauge
quotient.

\begin{remark}[Counterterms with a vertical transformation defect]
\label{rem:geom-vertical-defect}
The comparison extends to reference-dependent additional drifts
$J_B^\varepsilon$ whenever there is a specified smooth adjoint-valued
function $\rho_{B,C,u}^\varepsilon(A)$ satisfying
\begin{equation}\label{eq:geom-counterterm-defect}
 U_uJ_B^\varepsilon(A)-J_C^\varepsilon(u\cdot A)
       =d_{u\cdot A}\rho_{B,C,u}^\varepsilon(A).
\end{equation}
One adds $\rho_{B,C,u}^\varepsilon(A)$ to the right-hand side of
\eqref{eq:geom-reference-gauge-equation}.  Substitution into the preceding
proof gives exact cancellation of the defect.  Local existence of the
modified gauge equation is required separately if the defect changes
its differential order.  Thus \eqref{eq:geom-counterterm-defect} is a
precise sufficient compatibility condition for additional drifts.
\end{remark}

\subsection{Generators and stochastic conventions}

A smooth real function $f$ on a Sobolev neighbourhood of connections is
called gauge invariant if $f(u\cdot A)=f(A)$ whenever both sides are
defined.  Differentiation along gauge orbits gives
$Df(A)d_Az=0$ for smooth $z$.  At a smooth connection where its
derivatives are defined, the generator of
\eqref{eq:geom-regularised-ito} therefore acts by
\begin{equation}\label{eq:geom-invariant-generator}
 \mathcal L_\varepsilon f(A)
 =Df(A)(-d_A^*F_A+J(A))
   +\frac{\sigma^2}{2}\sum_j
       D^2f(A)[Q_\varepsilon(A)e_j,Q_\varepsilon(A)e_j].
\end{equation}
The series is absolutely convergent whenever $D^2f$ is bounded on a
Sobolev space into which $Q_\varepsilon(A)$ is Hilbert--Schmidt.
Formula \eqref{eq:geom-invariant-generator} is independent of $B$.
It is gauge invariant because the gauge action is affine,
$-d_A^*F_A+J(A)$ is equivariant, and
$Q_\varepsilon$ satisfies \eqref{eq:geom-heat-covariance}.  This gives the
same reference-independent operator on invariant observables as the
pathwise comparison theorem.

Equation \eqref{eq:geom-regularised-ito} uses the It\^o convention.  A
Stratonovich equation with the same displayed drift and noise coefficient
has the additional It\^o drift
\begin{equation}\label{eq:geom-stratonovich-correction}
 \Gamma_\varepsilon(A)
 =\frac{\sigma^2}{2}\sum_j
       DQ_\varepsilon(A)[Q_\varepsilon(A)e_j]e_j.
\end{equation}
For smooth $A$, this expression is defined as a nuclear contraction and
is independent of the orthonormal basis.  To see this, differentiate the
heat semigroup along a smooth tangent vector $v$ to obtain
\begin{equation}\label{eq:geom-duhamel-derivative}
 DQ_\varepsilon(A)[v]
 =-\int_0^\varepsilon e^{-(\varepsilon-r)\Delta_A}
       (D\Delta_A[v])e^{-r\Delta_A}\,\mathrm dr.
\end{equation}
The operator $D\Delta_A[v]$ has order at most one in its argument and
uses at most one derivative of $v$.  Splitting the integral at
$r=\varepsilon/2$ shows, for each integer $m\ge0$, that
$(v,h)\mapsto DQ_\varepsilon(A)[v]h$ is bounded from
$C^{m+1}(E_P)\times H$ to $H^m(E_P)$, with a constant depending on the
fixed smooth $A$ and on $\varepsilon$.
The operator $Q_\varepsilon(A):H\to C^{m+1}(E_P)$ is nuclear.  Indeed,
the first factor of heat time $\varepsilon/2$ is trace class on
$H$, and the second maps $H$ boundedly into $C^{m+1}$ by elliptic
smoothing.  If
$Q_\varepsilon(A)=\sum_n\lambda_n v_n\otimes w_n$ is a nuclear
representation, contraction of the bounded bilinear map gives
\[
 \sum_n\lambda_n DQ_\varepsilon(A)[v_n]w_n,
\]
an absolutely convergent series in $H^m$.  For finite-rank orthogonal
projections $P_N\to I$ in $H$, the corresponding basis sums equal
$\sum_n\lambda_n DQ_\varepsilon(A)[v_n]P_Nw_n$ and converge to the same
expression.  This proves the asserted basis independence.
Differentiation of \eqref{eq:geom-heat-covariance} and invariance of this
contraction show
\[
 \Gamma_\varepsilon(u\cdot A)=U_u\Gamma_\varepsilon(A).
\]
Whenever It\^o--Stratonovich conversion applies in the chosen solution
class, the comparison theorem thus also applies with the appropriate
drift $J+\Gamma_\varepsilon$.

The drift $\Gamma_\varepsilon$ comes from differentiating the noise
coefficient.  The trace in \eqref{eq:geom-ito-correction-explicit}
comes from changing coordinates on the space of connections and
is present even for an additive noise coefficient.

\section{Existence for the covariantly regularised equation}
\label{sec:regularised-existence}

At a fixed heat time $\varepsilon>0$ the noise coefficient depends
on the unknown connection.  To solve the equation in $H^s$ we
need Lipschitz continuity of this coefficient in Hilbert--Schmidt
norm up to order $s$.  The difficulty is the derivative of $A$
in $\Delta_A$.  We estimate the two halves of the Duhamel
integral in different Sobolev spaces.

Fix a smooth reference $B$ and an integer $s\ge4$.  We use
$E=T^*\Sigma\otimes\operatorname{ad}P$, $H=L^2(\Sigma;E)$ and
$\mathcal A_H^s(P)=B+H^s(E)$.  The subscript $H$ distinguishes
Sobolev regularity from the little H\"older regularity of the
continuum states.  The Sobolev norms defined using $1+\Delta_B$
are equivalent to those from a fixed smooth bundle atlas.

For $A\in\mathcal A_H^s(P)$, the operator $\Delta_A$ is defined by the
closed nonnegative quadratic form
\begin{equation}\label{reg:quadratic-form}
 \mathfrak q_A(v)=\|d_Av\|_{L^2}^2+\|d_A^*v\|_{L^2}^2,
 \qquad v\in H^1(E).
\end{equation}
Its principal symbol is fixed, and its lower-order coefficients contain
at most one derivative of $A$.  This permits uniform heat estimates
on $H^s$ balls by perturbing the smooth-reference operator.  We write
$S_A(t)=e^{-t\Delta_A}$ and
$Q_\varepsilon(A)=S_A(\varepsilon)$, and use heat estimates only
through Sobolev order $s$.

\subsection{Uniform heat estimates on Sobolev balls}

\begin{lemma}[Lower-order operator bounds]\label{reg:operator-bounds}
For $R<\infty$, let $A,C\in\mathcal A_H^s(P)$ satisfy
$\|A-B\|_{H^s}+\|C-B\|_{H^s}\le R$.  For
$j=0,\ldots,s-1$,
\begin{align}
 \|(\Delta_A-\Delta_B)v\|_{H^j}
    &\le C_R\|v\|_{H^{j+1}},\label{reg:perturbation-bound}\\
 \|(\Delta_A-\Delta_C)v\|_{H^j}
    &\le C_R\|A-C\|_{H^s}\|v\|_{H^{j+1}}.
       \label{reg:perturbation-difference}
\end{align}
In addition,
\begin{equation}\label{reg:negative-operator-bound}
 \|(\Delta_A-\Delta_C)v\|_{H^{-1}}
       \le C_R\|A-C\|_{H^s}\|v\|_{L^2}.
\end{equation}
The form in \eqref{reg:quadratic-form} is closed on $H^1(E)$.
Its self-adjoint operator on $H$ has compact resolvent and domain
$H^2(E)$.
\end{lemma}

\begin{proof}
Set $a=A-B$.  Expanding $d_A=d_B+[a\wedge\,\cdot\,]$ and its adjoint
shows that $\Delta_A-\Delta_B$ is a sum of terms of the forms
\[
 a\nabla_Bv,\qquad (\nabla_Ba)v,\qquad aav,
\]
with fixed smooth contractions and lower-order coefficients.  For
$0\le j\le s-1$, the coefficients $a\in H^s$ and
$\nabla_Ba\in H^{s-1}$ act as the required Sobolev multipliers on a
surface.  In particular $H^{s-1}$ is an algebra.  These product estimates
give \eqref{reg:perturbation-bound}.  Polarisation gives
\eqref{reg:perturbation-difference}.  Integration by parts in the
first-order terms gives \eqref{reg:negative-operator-bound}, using
$H^s\hookrightarrow W^{1,\infty}$.

The inequality $\|x+y\|^2\ge\frac12\|x\|^2-\|y\|^2$ gives
\begin{equation}\label{reg:form-comparison}
 \mathfrak q_A(v)
       \ge\tfrac12\mathfrak q_B(v)-C_R\|v\|_{L^2}^2.
\end{equation}
Together with the reverse bound and the elliptic estimate for the
smooth operator $\Delta_B$, this makes
$\mathfrak q_A(v)+\|v\|_{L^2}^2$ equivalent to the $H^1$ norm squared,
with constants depending only on $R$.  Closedness and compactness of
the form-domain embedding follow.  If $v$ belongs to the operator
domain, then $v\in H^1$ and
$(\Delta_A-\Delta_B)v\in L^2$ by
\eqref{reg:perturbation-bound} at $j=0$.  Hence $\Delta_Bv\in L^2$ and
$v\in H^2$ by elliptic regularity.  The converse follows from the
same operator bound.
\end{proof}

\begin{lemma}[Heat and Hilbert--Schmidt bounds]\label{reg:heat-bounds}
For $A\in\mathcal A_H^s(P)$ with $\|A-B\|_{H^s}\le R$ and
$0<t\le1$,
\begin{align}
 \|S_A(t)\|_{H^j\to H^{j+1}}&\le C_Rt^{-1/2},
                  &&0\le j\le s-1,\label{reg:one-order-heat}\\
 \|S_A(t)\|_{H^s\to H^s}&\le C_R,
                  \label{reg:top-order-boundedness}\\
 \|S_A(t)\|_{\operatorname{HS}(H,H^s)}
             &\le C_Rt^{-(s+1)/2},\label{reg:heat-hs}\\
 \|S_A(t)\|_{\operatorname{HS}(H^{-1},H^s)}
             &\le C_Rt^{-(s+2)/2}.
                  \label{reg:heat-negative-hs}
\end{align}
The Sobolev-space semigroups in these formulas agree with the
self-adjoint $L^2$ semigroup on their common domains.
\end{lemma}

\begin{proof}
Let $R_A=\Delta_A-\Delta_B$.  The Volterra equation
\begin{equation}\label{reg:linear-volterra}
 v(t)=S_B(t)f-\int_0^tS_B(t-r)R_Av(r)\,dr
\end{equation}
can first be solved in $C([0,T];H^{j+1})$ for
$f\in H^{j+1}$.  The smooth-background heat estimate and
\eqref{reg:perturbation-bound} make its integral operator locally
Lipschitz with norm at most $C_RT^{1/2}$.  This proves boundedness
on $H^{j+1}$ for small $T$, and iteration gives a uniform bound for
$T\le1$.

For $f\in H^j$, use the norm
$\sup_{0<t\le T}t^{1/2}\|v(t)\|_{H^{j+1}}$, together with continuity
in $H^j$.  The weighted integral is controlled by
\[
 t^{1/2}\int_0^t(t-r)^{-1/2}r^{-1/2}\,dr
       =\pi t^{1/2}.
\]
This proves \eqref{reg:one-order-heat}.  The preceding unweighted
argument at $j=s-1$ proves \eqref{reg:top-order-boundedness}.
The Volterra solutions agree with the $L^2$ semigroup by uniqueness
of the form evolution, first for smooth initial data and then by
density.  Thus the argument also proves strong continuity in the
Sobolev spaces used here.  Iterating \eqref{reg:one-order-heat} with
the semigroup identity gives
\begin{equation}\label{reg:many-order-heat}
 \|S_A(t)\|_{H\to H^s}\le C_Rt^{-s/2}.
\end{equation}
Self-adjointness and the case $j=0$ imply by duality that
$\|S_A(t)\|_{H^{-1}\to H}\le C_Rt^{-1/2}$.

By the min--max principle, \eqref{reg:form-comparison} implies
$\lambda_n(A)\ge\frac12\lambda_n(B)-C_R$, with eigenvalues repeated
according to multiplicity.  The two-dimensional counting bound for
the fixed smooth operator $\Delta_B$ therefore gives
\begin{equation}\label{reg:l2-heat-trace}
 \|S_A(t)\|_{\operatorname{HS}(H,H)}^2
       =\operatorname{Tr}e^{-2t\Delta_A}
       \le C_Rt^{-1},\qquad 0<t\le1.
\end{equation}
Factor $S_A(t)=S_A(t/2)S_A(t/2)$ and combine
\eqref{reg:many-order-heat} with \eqref{reg:l2-heat-trace} to obtain
\eqref{reg:heat-hs}.  A second factorisation, using
$S_A(t/2):H^{-1}\to H$ and
$S_A(t/2)\in\operatorname{HS}(H,H^s)$, proves
\eqref{reg:heat-negative-hs}.
\end{proof}

\begin{theorem}[Local Lipschitz continuity of the covariant smoother]
\label{reg:diffusion-lipschitz}
For $s\ge4$ and every $\varepsilon>0$, the map
\[
 Q_\varepsilon:\mathcal A_H^s(P)
       \longrightarrow\operatorname{HS}(H,H^s(E))
\]
is bounded and Lipschitz on every $H^s$ ball.  More precisely, for
$0<\varepsilon\le1$ and $A,C$ in the ball of
Lemma~\ref{reg:operator-bounds},
\begin{align}
 \|Q_\varepsilon(A)\|_{\operatorname{HS}(H,H^s)}
     &\le C_R\varepsilon^{-(s+1)/2},\label{reg:diffusion-size}\\
 \|Q_\varepsilon(A)-Q_\varepsilon(C)\|_{\operatorname{HS}(H,H^s)}
     &\le C_R\varepsilon^{-s/2}\|A-C\|_{H^s}.
       \label{reg:diffusion-difference}
\end{align}
If $u\in\mathcal G_H^{s+1}(P)$, then
\begin{equation}\label{reg:sobolev-heat-covariance}
 Q_\varepsilon(u\cdot A)=U_uQ_\varepsilon(A)U_u^{-1}.
\end{equation}
Here $\mathcal G_H^{s+1}(P)$ is the Sobolev gauge group with one more
derivative than the connections.
\end{theorem}

\begin{proof}
The size estimate is \eqref{reg:heat-hs}.  For the difference, use
\begin{equation}\label{reg:duhamel-difference}
 S_A(\varepsilon)-S_C(\varepsilon)
 =-\int_0^\varepsilon S_A(\varepsilon-r)
           (\Delta_A-\Delta_C)S_C(r)\,dr.
\end{equation}
This identity follows by differentiating
$S_A(\varepsilon-r)S_C(r)$ between positive endpoints and then
passing to the endpoints in the weak formulation.  The following
bounds also show that its integral converges in
$\operatorname{HS}(H,H^s)$.

For $0<r\le\varepsilon/2$, place the Hilbert--Schmidt factor on the
left.  Equations \eqref{reg:negative-operator-bound} and
\eqref{reg:heat-negative-hs}, and $L^2$ contractivity of $S_C(r)$,
give
\[
 \|S_A(\varepsilon-r)(\Delta_A-\Delta_C)S_C(r)\|_{\operatorname{HS}(H,H^s)}
 \le C_R\varepsilon^{-(s+2)/2}\|A-C\|_{H^s}.
\]
For $\varepsilon/2\le r<\varepsilon$, use the factorisation through
$H^s\to H^{s-1}\to H^s$.  Equations
\eqref{reg:perturbation-difference}, \eqref{reg:one-order-heat}, and
\eqref{reg:heat-hs} give
\[
 \|S_A(\varepsilon-r)(\Delta_A-\Delta_C)S_C(r)\|_{\operatorname{HS}(H,H^s)}
 \le C_R(\varepsilon-r)^{-1/2}
       \varepsilon^{-(s+1)/2}\|A-C\|_{H^s}.
\]
The two integrals have the same order.  Suppressing the common
factor $C_R\|A-C\|_{H^s}$, their bounds are
\begin{align*}
 \int_0^{\varepsilon/2}\varepsilon^{-(s+2)/2}\,dr
   &=\tfrac12\varepsilon^{-s/2},\\
 \int_{\varepsilon/2}^{\varepsilon}
   (\varepsilon-r)^{-1/2}\varepsilon^{-(s+1)/2}\,dr
   &=\sqrt2\,\varepsilon^{-s/2}.
\end{align*}
This proves \eqref{reg:diffusion-difference}.  The one derivative
lost to $\nabla A$ in the second factorisation costs only the
integrable power $(\varepsilon-r)^{-1/2}$.

For a fixed $\varepsilon>1$, the same argument uses the Sobolev
heat bounds on the finite interval $[0,\varepsilon]$.  Iteration of
the Volterra estimates supplies those bounds, and the same endpoint
split proves local Lipschitz continuity with a constant depending
on $\varepsilon$.

For the covariance identity, multiplication by $U_u$ preserves the
form domain $H^1$.  The covariant differential and its adjoint
intertwine under this unitary map on $L^2$.  The closed quadratic
forms, and hence their self-adjoint operators and functional
calculi, are unitarily conjugate.  This proves
\eqref{reg:sobolev-heat-covariance} at the stated Sobolev regularity.
\end{proof}

\subsection{Strong solutions at every fixed regularisation scale}

For the rest of the section fix $\varepsilon>0$ and
$\sigma\in\mathbb R$.  The equation to be solved is
\begin{equation}\label{reg:covariant-equation}
 dA_t=\mathcal V_B(A_t)\,dt
          +\sigma Q_\varepsilon(A_t)\,dW_t.
\end{equation}
The stochastic integral has the It\^o convention.  Write
\[
 N_B(a)=\mathcal V_B(B+a)+\Delta_Ba.
\]
The expansion in Proposition~\ref{prop:geom-expansion} and Sobolev
multiplication show that $N_B:H^s\to H^{s-1}$ is bounded and
Lipschitz on bounded sets.

We shall use the following maximal estimate.  With the spectral
$H^s$ norm defined by $1+\Delta_B$, the semigroup $S_B$ is a
contraction on $H^s$.  For predictable
$G_t\in\operatorname{HS}(H,H^s)$ and $p\ge2$,
\begin{equation}\label{reg:stochastic-maximal-estimate}
 \mathbb E\sup_{t\le T}
 \left\|\int_0^t S_B(t-r)G_r\,dW_r\right\|_{H^s}^{p}
 \le C_p\mathbb E\left(\int_0^T
            \|G_r\|_{\operatorname{HS}(H,H^s)}^2\,dr\right)^{p/2}.
\end{equation}
Apply It\^o's formula and the Burkholder--Davis--Gundy inequality
to the spectral Galerkin
equation $dZ=-\Delta_BZ\,dt+G\,dW$.  The generator contribution to
the $H^s$ energy is nonpositive.  Young's inequality absorbs the
martingale term containing $\sup\|Z\|_{H^s}$ and gives
\eqref{reg:stochastic-maximal-estimate}, with a constant independent
of the Galerkin dimension.  Apply the same estimate to differences
of Galerkin approximations.  Their diffusion coefficients converge
in the Hilbert--Schmidt norm, so the stochastic convolution has a
continuous $H^s$-valued version and the estimate passes to the limit.

\begin{theorem}[Maximal strong covariantly regularised dynamics]
\label{reg:local-existence}
For every $A_0\in\mathcal A_H^s(P)$, equation
\eqref{reg:covariant-equation} has a unique maximal local strong
solution
\[
 A\in C([0,\tau);\mathcal A_H^s(P)),\qquad\tau>0\quad\hbox{almost surely}.
\]
The lifetime is a stopping time.  If $\tau<\infty$, then
\begin{equation}\label{reg:explosion-criterion}
 \limsup_{t\uparrow\tau}\|A_t-B\|_{H^s}=\infty.
\end{equation}
The solution is pathwise unique, its law is uniquely determined by
$A_0$, and the resulting maximal family is strong Markov.  On bounded
sets and before exit, it depends locally Lipschitz continuously on
the initial state in $L^p(\Omega;C_tH^s)$ for every finite $p\ge2$.

In affine coordinates its mild equation is
\begin{align}\label{reg:mild-equation}
 a_t={}&S_B(t)a_0+\int_0^tS_B(t-r)N_B(a_r)\,dr\notag\\
       &+\sigma\int_0^tS_B(t-r)Q_\varepsilon(B+a_r)\,dW_r.
\end{align}
It also satisfies the strong integral equation
\eqref{reg:covariant-equation} in $H^{s-2}$ on its stochastic interval
of existence.
\end{theorem}

\begin{proof}
Choose a Lipschitz cutoff $\chi_R$ that is one on
$\{\|a\|_{H^s}\le R\}$ and zero on
$\{\|a\|_{H^s}\ge2R\}$.  The maps
\[
 N_{B,R}(a)=\chi_R(a)N_B(a),\qquad
 G_{\varepsilon,R}(a)=\sigma\chi_R(a)Q_\varepsilon(B+a)
\]
are globally Lipschitz and bounded into $H^{s-1}$ and
$\operatorname{HS}(H,H^s)$ respectively.  The latter assertion is
Theorem~\ref{reg:diffusion-lipschitz}.

For the truncated mild equation use the Banach space of predictable
continuous processes with norm
$(\mathbb E\sup_{t\le T}\|a_t\|_{H^s}^p)^{1/p}$.
For two such processes, the deterministic convolution satisfies
\[
 \left\|\int_0^tS_B(t-r)
       (N_{B,R}(a_r)-N_{B,R}(b_r))\,dr\right\|_{L^p(\Omega;C_TH^s)}
 \le C_RT^{1/2}\|a-b\|_{L^p(\Omega;C_TH^s)}.
\]
Equation \eqref{reg:stochastic-maximal-estimate} gives the analogous
bound $C_{p,\varepsilon,R}T^{1/2}$ for the stochastic convolution.
For small deterministic $T$ their sum is less than one.  Picard
iteration proves existence, pathwise uniqueness and measurability
with respect to the initial state and driving Wiener process.
Iteration on successive deterministic intervals gives a global
solution of the truncated equation.

Two truncations agree up to their first common exit from the
smaller ball.  Indeed, insert the indicator of the interval
before that exit in the differences of the integrands.  The
resulting convolutions agree with the solution difference up
to the exit for equal initial conditions.  The preceding bounds
on the whole deterministic interval are controlled by the norm
of the difference up to the exit, so the same contraction gives
uniqueness there.  Letting $R\uparrow\infty$ gives the maximal
solution and \eqref{reg:explosion-criterion}.

For two initial values $x,y$ use a common truncation and let
$\rho$ be the earlier of the two exits.  On a short interval the
difference of the linear terms has norm at most $\|x-y\|_{H^s}$.
Absorbing the two convolution bounds and iterating over $[0,T]$
gives
\[
 \left(\mathbb E\sup_{t\le T\wedge\rho}
    \|A_t^x-A_t^y\|_{H^s}^p\right)^{1/p}
 \le C_{T,p,\varepsilon,R}\|x-y\|_{H^s}.
\]
On any space carrying the driving noise the Picard construction
has the same joint law with that noise.  Local uniqueness
therefore also gives uniqueness in law.

The truncated solution maps satisfy the restart
identity at deterministic times by pathwise uniqueness and
independence of future Wiener increments.  Their initial-state
stability gives the Feller property on $H^s$.  Approximate a bounded
stopping time from above by dyadic stopping times.  Path continuity
and the Feller property pass the deterministic-time Markov identity
to this limit for bounded continuous test functions.  A monotone
class argument gives bounded Borel functions.  The consistent
cutoff construction transfers this strong Markov property to the
maximal family up to its lifetime.

Finally, $\Delta_B:H^s\to H^{s-2}$ is bounded.  The drift is
therefore locally integrable in $H^{s-2}$, and the diffusion is
locally square integrable into that space.  The semigroup identity
in the deterministic convolution and stochastic Fubini in the
stochastic convolution turn \eqref{reg:mild-equation} into the
strong integral equation in $H^{s-2}$.  All these operations are
justified after stopping on an $H^s$ ball by the preceding bounds.
\end{proof}

The loss of two derivatives in the strong equation determines
where to apply the change of coordinates.  Put $r=s-2\ge2$.
Stop inside the $H^r$ slice neighbourhood of
Proposition~\ref{prop:geom-relative-slice} and on an $H^s$ ball.
The drift is integrable in $H^r$ and the diffusion is
Hilbert--Schmidt into $H^s\hookrightarrow H^r$.
Proposition~\ref{prop:geom-ito-slice} therefore applies at order
$r$.  Near $B$ the two slice maps agree on their common $H^s$
neighbourhood by uniqueness in $H^{r+1}\cap\mathfrak k_B^\perp$.
Differentiating this restriction identifies the derivatives
on $H^s$ directions.  Thus at a slice point in this neighbourhood
the trace contribution to the drift is
\[
 \sigma^2 Q_{B,A}\sum_j
    \bigl([\eta_j,q_j]-\tfrac12[\eta_j,d_A\eta_j]\bigr),
 \quad q_j=Q_\varepsilon(A)e_j,\quad
 \eta_j=M_{B,A}^{-1}\delta_B q_j,
\]
where $(e_j)$ is an orthonormal basis of $H$.  The trace itself
converges in $H^s$, while the drift identity holds in $H^{s-2}$.

\begin{remark}\label{reg:additional-drifts}
The same existence theorem holds with an additional drift
$J:\mathcal A_H^s(P)\to H^{s-1}(E)$ that is bounded and Lipschitz on
bounded sets.  For the reference comparison below, that drift must
also satisfy $J(u\cdot A)=U_uJ(A)$, or a specified vertical-defect
identity as in \eqref{eq:geom-counterterm-defect}.
\end{remark}

\subsection{Sobolev gauge comparison and common stopping times}

Let $C$ be another smooth reference connection.  For a given path
$A\in C([0,T];\mathcal A_H^s(P))$, consider
\begin{equation}\label{reg:gauge-comparison}
 (\partial_tu)u^{-1}
       =\chi_C(u\cdot A)-U_u\chi_B(A),\qquad
       u(0)=u_0\in\mathcal G_H^{s+1}(P).
\end{equation}

\begin{lemma}[Sobolev comparison gauges]\label{reg:gauge-existence}
Equation \eqref{reg:gauge-comparison} has a unique maximal local
solution with
\begin{equation}\label{reg:gauge-regularity}
 u\in C_t\mathcal G_H^{s+1}(P)\cap C^1_tH^{s-1},
\end{equation}
where the second space is taken in a faithful matrix representation.
It is causal as a function of $A$.  On a time interval on which
$\|A-B\|_{H^s}$ remains bounded, continuation can fail only if
$\|u\|_{H^{s+1}}$ becomes unbounded.

Moreover, if $\widetilde A=u\cdot A$ and both
$\|A-B\|_{H^s}$ and $\|\widetilde A-B\|_{H^s}$ are bounded by $R$,
then
\begin{equation}\label{reg:gauge-bound-from-connections}
 \|u\|_{H^{s+1}}\le C_R.
\end{equation}
\end{lemma}

\begin{proof}
The expansion \eqref{eq:geom-comparison-expanded} is valid at the
present regularity.  With $a=A-B$, $b=C-B$ and
$k=(d_Bu)u^{-1}$, its coefficients contain $a$ and $b$, and no
derivative of $a$.
Choose a smooth gauge $v$ such that $u_0v^{-1}$ lies in a fixed
pointwise exponential neighbourhood of the identity.  Such a $v$
exists by smooth approximation of Sobolev sections of the compact
group bundle.  Write $u=\exp(\psi)v$ in this neighbourhood.  The
equation has the form
\begin{equation}\label{reg:gauge-local-equation}
 \partial_t\psi=-\Delta_B^{(0)}\psi
        +\mathcal N_v(a_t,\psi,\nabla_B\psi).
\end{equation}
Here $\psi_0\in H^{s+1}$, and the nonlinear map on bounded sets is
locally Lipschitz from $H^s\times H^{s+1}$ to $H^s$.
Indeed its variable factors are $a\in H^s$, first derivatives of
$\psi\in H^{s+1}$, and smooth pointwise functions of $\psi$.  $H^s$ is an algebra.  Derivatives of the fixed smooth gauge $v$
are fixed coefficients.  The heat estimate from $H^s$ to $H^{s+1}$
has the integrable kernel $(t-r)^{-1/2}$.  A pathwise contraction
therefore solves \eqref{reg:gauge-local-equation} locally in
$C_tH^{s+1}$.  Its right-hand side is continuous in $H^{s-1}$,
giving the second regularity in \eqref{reg:gauge-regularity}.
Uniqueness proves causality and allows successive charts to be
joined.

We justify the asserted continuation criterion.  On a bounded
$H^{s+1}$ set, the smooth centres $v$ can be chosen with uniform
coefficient bounds.  Embed the group bundle in the endomorphism
bundle of a faithful orthogonal representation.  Smooth $u$ by a
fixed auxiliary heat operator for a sufficiently small time
depending only on its $H^{s+1}$ bound.  The approximation is
uniformly close in $C^0$, so fibrewise nearest-point projection in
a fixed tubular neighbourhood gives a smooth gauge $v$.  Its
$H^{s+2}$ norm is bounded by a constant depending only on that
bound and the chosen smoothing time.  The initial logarithm
$\log(u v^{-1})$ has a bounded $H^{s+1}$ norm and stays in a
strictly smaller exponential neighbourhood.  The linear heat
evolution of this logarithm differs from its initial value in
$C^0$ by at most $Ct\|\psi_0\|_{H^{s+1}}$ using
$\Delta_B^{(0)}:H^{s+1}\to H^{s-1}$ and
$H^{s-1}\hookrightarrow C^0$.  The nonlinear convolution has
$H^{s+1}$ norm bounded by $C\sqrt t$ on the contraction ball.
Consequently the solution stays in that chart for a positive
time controlled by the two stated Sobolev bounds.  This proves
the continuation criterion.

For \eqref{reg:gauge-bound-from-connections}, put
$\widetilde a=\widetilde A-B$.  The gauge identity is
\begin{equation}\label{reg:gauge-first-order-identity}
 d_Bu=u a-\widetilde a\,u.
\end{equation}
The matrix-valued function $u$ is pointwise bounded because $G$ is
compact.  Equation \eqref{reg:gauge-first-order-identity} first
bounds $u$ in $H^1$.  Differentiating once and using the $L^\infty$
bounds of $a,\widetilde a$ bounds $u$ in $H^2$.  For
$2\le j\le s$, the algebra estimate in $H^j$ gives
\[
 \|u a-\widetilde a u\|_{H^j}
       \le C_R\|u\|_{H^j}.
\]
The fixed-connection estimate
$\|u\|_{H^{j+1}}\le C(\|d_Bu\|_{H^j}+\|u\|_{L^2})$
then proves \eqref{reg:gauge-bound-from-connections} by induction.
\end{proof}

\begin{theorem}[Comparison of the constructed regularised solutions]
\label{reg:actual-comparison}
Fix smooth references $B,C$, an initial connection
$A_0\in\mathcal A_H^s(P)$ and an initial gauge
$u_0\in\mathcal G_H^{s+1}(P)$.  The maximal solution with reference
$B$ and initial condition $A_0$ can be coupled to the maximal
solution with reference $C$ and initial condition $u_0\cdot A_0$
so that
\begin{equation}\label{reg:actual-gauge-relation}
 A_t^C=u_t\cdot A_t^B,
       \qquad 0\le t<\tau_B\wedge\tau_C,
\end{equation}
where $u$ satisfies \eqref{reg:gauge-comparison} and
\eqref{reg:gauge-regularity}.  The Wiener process driving the second
solution is the predictable orthogonal rotation
\begin{equation}\label{reg:actual-noise-rotation}
 W_t^C=\int_0^t U_{u_r}\,dW_r^B
\end{equation}
on the comparison interval.  Consequently the full gauge orbits
agree pathwise on every common stopped interval contained in both
lifetimes.
\end{theorem}

\begin{proof}
Construct $A^B$ by Theorem~\ref{reg:local-existence}, and solve the
pathwise gauge equation by Lemma~\ref{reg:gauge-existence} up to
its maximal time $\tau_u$.  Its solution is adapted and has finite
variation in $H^{s-1}$.  The strong integral equation for $A^B$
holds in $H^{s-2}$.  Since $s\ge4$, multiplication by
$H^{s-1}$ coefficients is bounded on $H^{s-2}$.  The product rule
for a finite-variation process and a semimartingale therefore
applies in this latter Hilbert space to the affine gauge action and gives

\[
 d(u\cdot A^B)=U_u\,dA^B
       -d_{u\cdot A^B}\bigl((\partial_tu)u^{-1}\bigr)\,dt.
\]
There is no quadratic-covariation term.  Equations
\eqref{reg:gauge-comparison} and
\eqref{reg:sobolev-heat-covariance} turn this identity into the
$C$-equation, with noise \eqref{reg:actual-noise-rotation}.
The transformed path is continuous in $H^s$.  The variation-of-constants
identity in $H^{s-2}$ recovers its mild equation, so the uniqueness
statement of Theorem~\ref{reg:local-existence} applies to it.
Extend the orthogonal integrand by the identity after $\tau_u$.
The resulting cylindrical process is Brownian on the whole
probability space by the finite-dimensional L\'evy characterisation.
Theorem~\ref{reg:local-existence} constructs its maximal
$C$-solution.  Pathwise uniqueness identifies that solution with
$u\cdot A^B$ on the initial common interval.

The comparison gauge cannot terminate strictly before
$\tau_B\wedge\tau_C$.  If it did, both connection paths would have
bounded $H^s$ norms on a compact interval containing its terminal
time.  Equation \eqref{reg:gauge-bound-from-connections} would bound
the gauge in $H^{s+1}$ there, contradicting its continuation
criterion.  This proves \eqref{reg:actual-gauge-relation} throughout
the asserted interval.  Uniqueness in law gives the prescribed maximal $C$-solution law
for the second marginal.
\end{proof}

For example, on this coupling one may use the explicit common
stopping times
\begin{equation}\label{reg:common-stopping}
 \sigma_R=T\wedge
 \inf\{t:\|A_t^B-B\|_{H^s}\ge R\}
 \wedge\inf\{t:\|A_t^C-C\|_{H^s}\ge R\},
\end{equation}
with $R$ larger than both initial norms.  The two orbit paths agree
up to $\sigma_R$.  These are common stopping times in the coupling.  Their
definition does not provide an intrinsic killing rule on
gauge orbits.

\begin{corollary}[Reference-independent laws on common orbit localisations]
\label{reg:common-orbit-laws}
Suppose a bounded stopping rule is a measurable function of the full
gauge-orbit path and occurs within both lifetimes in the coupling
of Theorem~\ref{reg:actual-comparison}.  The stopped orbit laws for
the two reference equations coincide.  The same conclusion applies
to different initial representatives of one orbit.  Bundle
isomorphisms covering base isometries transport the constructed
regularised laws to the corresponding laws on the target bundle.
\end{corollary}

\begin{proof}
The stopped orbit paths agree under
\eqref{reg:actual-gauge-relation}, and an orbit-measurable stopping
rule has the same value on those paths.  Initial representatives
are handled by the prescribed $u_0$.  For a bundle isomorphism,
the drift, closed forms and heat operators intertwine with its
unitary action on $L^2$.  Transporting the Wiener process and using
uniqueness in law proves the last assertion.
\end{proof}

\begin{remark}[Localisation and the regularisation parameter]
\label{reg:scope}
The comparison uses the maximal Sobolev solutions of
Theorem~\ref{reg:local-existence}.  Their explosion times are defined in the Sobolev norm of the
chosen representative.  The fixed-scale reference comparison is
therefore stated on common orbit localisations.
Moreover, \eqref{reg:diffusion-size}--\eqref{reg:diffusion-difference}
have explicit negative powers of $\varepsilon$.  A continuum limit
requires estimates in the rough state and model norms, in addition
to the fixed-scale existence proved here.
\end{remark}

\section{Parabolic analysis and the finite stochastic rule}
\label{sec:analysis}

The quadratic term loses one spatial derivative, while rough initial
data produce a singularity at time zero.  Both effects must be
controlled by the same heat estimate.  The weighted norms below
first give a classical local solution and then a contraction for an
admissible model of the singular equation.

Throughout this section $B$ is a smooth connection on $P$ and
$E=T^*\Sigma\otimes\operatorname{ad}P$.  Sobolev and H\"older--Besov
spaces of sections are defined by a finite smooth trivialising cover
and a subordinate partition of unity.  Changing this auxiliary data
gives equivalent norms.  Equivalently, one can use the spectral
resolution of $1+L_B$, where
\[
 L_B=d_B^*d_B+d_Bd_B^*\quad\hbox{on }\Omega^1(\operatorname{ad}P).
\]
This nonnegative self-adjoint operator of Laplace type satisfies
the bundle heat-kernel and pseudodifferential estimates
of~\cite{BerlineGetzlerVergne2004,Taylor1991}.  Since
$d_B^2=[F_B,\cdot]$ in general, the non-Abelian analysis uses these
elliptic estimates without an exact/coexact Hodge decomposition.

\subsection{Classical weighted local existence}

Write the full DeTurck equation in affine coordinates as
\begin{equation}
 (\partial_t+L_B)a=f_B+V_Ba+Q_B(a,a)+C(a,a,a)+\xi,
 \label{eq:analytic-full-dt}
\end{equation}
with the coefficients of Corollary~\ref{cor:exact-covariant-polynomial}.
In particular $f_B$ is smooth, $V_B$ has order zero, and $Q_B(a,a)$
is the parallel contraction in
\eqref{eq:exact-quadratic-coefficient}.  The following classical
estimate controls the first spatial derivative and the initial
time singularity in the same weighted norm.

\begin{theorem}[Weighted local equation with a smooth driving path]
\label{thm:weighted-local}
Let $s>2$, $0\leq\theta<1/2$, and $0<T\leq1$.  Suppose
$a_0\in H^{s-\theta}(E)$ and
$z\in C([0,T];H^{s-\theta})\cap C((0,T];H^s)$, with $z(0)=0$ and
\[
 \|z\|_{s,\theta;T}:=
 \sup_{0<t\leq T}t^{\theta/2}\|z(t)\|_{H^s}<\infty.
\]
For some positive $T_*$ depending on these norms and on $B$, there is a
unique mild solution in the same weighted class to
\begin{equation}
 a(t)=e^{-tL_B}a_0+z(t)+
 \int_0^t e^{-(t-r)L_B}
       \{f_B+V_Ba(r)+Q_B(a(r),a(r))+C(a(r),a(r),a(r))\}\,dr.
 \label{eq:weighted-mild}
\end{equation}
It is continuous at zero in $H^{s-\theta}$ and depends locally
Lipschitz continuously on $(a_0,z)$, using the sum of the
$C_TH^{s-\theta}$ norm and the weighted $H^s$ norm for $z$.
On a ball of
weighted radius $R$, the contraction constant is bounded by
\begin{equation}
 C_B\bigl(T^{1/2}+RT^{(1-\theta)/2}
                  +R^2T^{1/2-\theta}\bigr).
 \label{eq:weighted-contraction-constant}
\end{equation}
The same result holds for time-dependent smooth coefficients with
bounded coefficient norms on the interval in question.
\end{theorem}

\begin{proof}
The product theorem on a two-dimensional compact manifold gives
\begin{align*}
 \|V_Bu\|_{H^{s-1}}&\leq C_B\|u\|_{H^s},\\
 \|Q_B(u,v)\|_{H^{s-1}}&\leq C_B\|u\|_{H^s}\|v\|_{H^s},\\
 \|C(u,v,w)\|_{H^{s-1}}&\leq C\|u\|_{H^s}\|v\|_{H^s}\|w\|_{H^s}.
\end{align*}
For example $H^{s-1}$ is an algebra because $s-1>1$, so the
derivative in $Q_B$ costs exactly one Sobolev order.  The heat estimate
\[
 \|e^{-rL_B}\|_{H^{s-1}\to H^s}\leq C_Br^{-1/2}
 \qquad(0<r\leq1)
\]
therefore controls a degree-$j$ term on a weighted ball by
\begin{align}
 t^{\theta/2}\int_0^t(t-r)^{-1/2}r^{-j\theta/2}\,dr
 &=\mathrm B(1-j\theta/2,1/2)
       t^{1/2-(j-1)\theta/2}.
 \label{eq:beta-weight-integral}
\end{align}
For $j=1,2,3$ all beta integrals are finite, and all displayed time
powers are positive.  Polarisation gives exactly the difference
estimate \eqref{eq:weighted-contraction-constant}.  The smooth forcing
contributes $C_BT^{(1+\theta)/2}$.  Finally,
\[
 \sup_{0<t\leq T}t^{\theta/2}
       \|e^{-tL_B}a_0\|_{H^s}\leq C_B\|a_0\|_{H^{s-\theta}}.
\]
Choosing $R$ larger than twice the linear-data bound and then choosing
$T_*$ so that the contraction constant is less than $1/2$ proves
existence and uniqueness by the Banach theorem.

To check the initial condition, use the heat estimate from $H^{s-1}$
to $H^{s-\theta}$ instead.  For the worst, cubic term its bound is
\[
 C R^3\int_0^t(t-r)^{-(1-\theta)/2}r^{-3\theta/2}\,dr
       =C'R^3t^{1/2-\theta}\longrightarrow0.
\]
The other time exponents are at least as large, with equality at $\theta=0$.  Continuity away from
zero follows from the same integrable kernels.  The contraction
estimate applied to two data sets proves the stated Lipschitz bound.
\end{proof}

\begin{corollary}[Fixed-cutoff additive dynamics]
For every $\varepsilon>0$, the equation
\[
 da=(-L_Ba+f_B+V_Ba+Q_B(a,a)+C(a,a,a))\,dt
                   +\sigma e^{-\varepsilon L_B}\,dW
\]
has a unique maximal local mild solution for the initial data of
Theorem~\ref{thm:weighted-local}.  Its lifetime is a stopping time, and
the solution is strong with respect to the given cylindrical Wiener
process.  The statement is local and contains no estimate uniform as
$\varepsilon\downarrow0$.
\end{corollary}

\begin{proof}
The stochastic convolution with $e^{-\varepsilon L_B}$ has continuous
paths in $H^r$ for every finite $r$ because its covariance is trace class
there, and the usual Gaussian increment estimate follows from the
spectral theorem. Write $z$ for this convolution. Restart at
$s$ with the current state and $z(s+t)-e^{-tL_B}z(s)$.
On each bounded interval the contraction has a common positive
lifespan while the state and convolution norms stay bounded.
Picard iteration uses only the past. Local uniqueness patches
the stopped solutions, and increasing the state and noise
thresholds gives the maximal lifetime as a limit of stopping times.
\end{proof}

This cutoff is convenient for analytic existence.  It is attached to
$B$ and does not itself commute with an arbitrary gauge transformation
of $A$.  The covariant comparison in Section~\ref{sec:reference-comparison}
uses a different, explicitly stated equivariance hypothesis on the
diffusion coefficient.

\subsection{Reference changes in the Gaussian coordinate}

The affine bundle of connections has a canonical translation space
$\Omega^1(\operatorname{ad}P)$.  In particular the $L^2$ space in which
the white noise lives does not change when $B$ is replaced by another
connection $C$.  This allows the Gaussian coordinates to be compared
using one Wiener process.

\begin{proposition}[A one-order improvement under a reference change]
\label{prop:gaussian-reference}
Let
\[
 X_B(t)=\int_0^t e^{-(t-r)L_B}\,dW_r,
 \qquad X_C(t)=\int_0^t e^{-(t-r)L_C}\,dW_r.
\]
For every $\kappa>0$, these fields have versions in
$C([0,T];\mathcal C^{-\kappa}(E))$.  For every $0<\delta<2$ their
difference satisfies
\begin{equation}
 X_B-X_C\in C([0,T];\mathcal C^{1-\kappa-\delta}(E)),
 \qquad
 \|X_B-X_C\|_{C_T\mathcal C^{1-\kappa-\delta}}
 \leq C_{B,C,\kappa,\delta}T^{\delta/2}
                \|X_C\|_{C_T\mathcal C^{-\kappa}}
 \label{eq:reference-gaussian-estimate}
\end{equation}
for $0<T\leq1$.  Estimates in a lower target regularity follow by
embedding from a choice $0<\delta_0<2$, with time factor
$T^{\delta_0/2}$.
\end{proposition}

\begin{proof}
For completeness, a dyadic spectral block at frequency $2^j$ of
$X_B(t)$ has pointwise variance bounded uniformly in $j,t$, since a
surface has $O(2^{2j})$ modes at that scale while the covariance of
each mode is $O(2^{-2j})$.  The local spectral-function estimate for
Laplace-type operators gives this statement in any bundle chart.
Gaussian moment estimates and the Bernstein inequality, with an
arbitrarily small loss of spatial regularity, yield
$X_B\in C_T\mathcal C^{-\kappa}$.  Time increments are treated with
$|1-e^{-h\lambda}|\lesssim(h\lambda)^\eta$ and then the Kolmogorov
criterion.  This argument also gives every finite moment of the
displayed norm.  It is unchanged by the finite-dimensional zero-mode
part.  Taking the spatial estimates first at a strictly larger
regularity and then embedding into $\mathcal C^{-\kappa}$ puts these
paths in the closure of smooth sections and gives strong continuity
in that norm.

The principal symbols of $L_B$ and $L_C$ coincide, so
$D_{BC}=L_C-L_B$ has order at most one.  Subtracting their linear
equations, or first doing so after a common finite-dimensional noise
cutoff, gives
\[
 X_B(t)-X_C(t)=\int_0^t e^{-(t-r)L_B}D_{BC}X_C(r)\,dr.
\]
The operator $D_{BC}$ maps $\mathcal C^{-\kappa}$ continuously to
$\mathcal C^{-1-\kappa}$.  The heat operator from the latter space to
$\mathcal C^{1-\kappa-\delta}$ has norm at most
$C(t-r)^{-1+\delta/2}$.  Integration proves
\eqref{eq:reference-gaussian-estimate}, including continuity at zero.
Approximation and the same bound justify the distributional identity.
\end{proof}

The estimate gives almost one extra derivative for the linear
stochastic convolution under a smooth reference change.  The product
$(X_B-X_C)\nabla X_C$ still has a negative sum of regularities.  Its use in a nonlinear reference comparison therefore requires a
compatible enhanced product.

\subsection{The finite stochastic rule}

Use parabolic scaling $(2,1,1)$ and assign white noise homogeneity
$|\Xi|=-2-\kappa$, where $0<\kappa<1/8$.  Write $\mathcal I$ for
integration of order two.  The stochastic solution trees are
generated by
\begin{equation}
 X=\mathcal I\Xi,\qquad
 \mathcal I Q(U,V),\qquad
 \mathcal I C(U,V,W),
 \label{eq:finite-tree-rule}
\end{equation}
where every $Q$ vertex differentiates exactly one of its two inputs
once, and every $C$ vertex is trilinear without differentiation.
There are finitely many tensor types at each vertex, determined by
the rank of $E$.  Linear zero-order vertices and nonnegative
polynomial decorations may be included.  In this rule neither a
free derivative nor a product of arbitrary previously generated
words is a new solution symbol.

\begin{proposition}[Nominal degrees and the negative nonlinear trees]
\label{prop:finite-rule}
An undecorated solution tree with $n$ noise leaves, $b$ binary vertices, and $c$
cubic vertices, and no zero-order linear vertices, satisfies
\begin{equation}
 n=1+b+2c,\qquad |\tau|=n(1-\kappa)-1.
 \label{eq:tree-count}
\end{equation}
There are only finitely many such typed trees below any fixed
homogeneity.  The same is true after adjoining zero-order linear
vertices and polynomial decorations.  Among the undecorated purely stochastic
nonlinear right-hand-side trees, the negative-homogeneity ones have
two or three noise leaves.  Up to tensor types and permutation of
the inputs, they are
\begin{equation}
 Q(X,X),\qquad C(X,X,X),\qquad Q(X,Y),\qquad Q(Y,X),
 \quad Y=\mathcal I Q(X,X).
 \label{eq:negative-tree-list}
\end{equation}
Their homogeneities are $-1-2\kappa$ and $-3\kappa$, respectively.
Partial products such as $X\otimes X$ and differentiated edges are
retained when the corresponding algebra is closed under subtrees.
\end{proposition}

\begin{proof}
Counting edges in a rooted tree gives $n=1+b+2c$.  Each leaf $X$
contributes $-\kappa$, each integrated binary derivative vertex
contributes $2-1=1$, and each integrated cubic vertex contributes
$2$.  This gives \eqref{eq:tree-count}.  A homogeneity bound bounds
$n$, hence $b+c$, and there are only finitely many rooted typed trees
with bounded numbers of vertices.  A linear zero-order integrated
vertex adds two to the degree, and a polynomial decoration adds its
nonnegative parabolic degree.  Their counts below a fixed threshold
are therefore also bounded.  The zero polynomial decoration is not
counted as an extra vertex.

Removing the root integration subtracts two.  Consequently a
right-hand-side tree with $n$ leaves has degree
$n(1-\kappa)-3$.  For $n\geq4$ this is positive because
$\kappa<1/8$.  A tree with two leaves is a binary vertex.  A tree
with three leaves is either a cubic vertex or two binary vertices.
These are exactly \eqref{eq:negative-tree-list}. A decoration of
positive degree can preserve negativity only at the binary
two-noise tree. Its first spatial decoration has degree
$-2\kappa$ and is included in the $JQ$ family below.
\end{proof}

\begin{center}
\begin{tabular}{lll}
\toprule
Symbol or expression&Homogeneity&Role\\
\midrule
$X$&$-\kappa$&linear stochastic field\\
$\nabla X$&$-1-\kappa$&differentiated input\\
$X\otimes X$&$-2\kappa$&quadratic partial product\\
$Q(X,X)$&$-1-2\kappa$&quadratic derivative forcing\\
$Y=\mathcal I Q(X,X)$&$1-2\kappa$&first nonlinear response\\
$C(X,X,X),Q(X,Y),Q(Y,X)$&$-3\kappa$&cubic-order forcing\\
$Z=\mathcal I\{\text{cubic-order forcing}\}$&$2-3\kappa$&next response\\
\bottomrule
\end{tabular}
\end{center}

Derivative-input jets are essential to the nonlinear construction.
A derivative on the high-frequency input in $R\prec\nabla X$ leaves
regularity $-1-\kappa$ even when $R$ is bounded, and heat integration
then gives only $1-\kappa$.  The coupled modelled equation below
retains the corresponding derivative-control symbols.  Their
stochastic realisations and convergence are established in
Section~\ref{enh:section}.

These are nominal heat-order-two degrees.  The analytic bundle
model uses a slightly smaller nonresonant abstract kernel order,
specified in Subsection~\ref{subsec:singular-contraction}.  Its
small downward degree shifts preserve finiteness and the list of
singular stochastic products.  The actual heat estimates and all
physical contraction coefficients still use the heat operator of
order two.

\subsection{Bundle models and weighted norms}
\label{subsec:model-conventions}

The model norms below distinguish a symbol's homogeneity from its
reexpansion precision.  We use the bundle calculus
of~\cite{HairerSingh2023}, Sections~4--9.

On $\mathbb R\times\Sigma$ put
\[
 \rho((t,x),(s,y))=|t-s|^{1/2}+d_g(x,y).
\]
Local test sections $\varphi_z^\lambda$ have support in a
parabolic ball of radius $\lambda$, volume normalisation
$\lambda^{-4}$, and a fixed sufficiently large rescaled
$C^r$ bound.  Changes of charts and smooth bundle frames give
equivalent testing families.  We write $\mathcal C_{\mathfrak s}^a$
for the corresponding parabolic H\"older--Besov space.

Each output type $\ell$ has a finite collection of graded symbol
bundles $\mathcal T_{\alpha,\delta}^{\ell}$.  The index $\alpha$
is the homogeneity and $\delta$ is the precision.  The latter may
be infinite.  The output bundle is denoted by $E^\ell$.
Jets of smooth sections form the polynomial part, and $Q_{<r}$
denotes projection onto homogeneities below $r$.
A model consists of linear realisations
\[
 \Pi_z:\mathcal T_z^\ell\longrightarrow
                  \mathcal D'(\mathbb R\times\Sigma;E^\ell)
\]
and reexpansion maps $\Gamma_{z,w}$ between the corresponding
fibres.  For a unit vector in the indicated source fibre, the
three local model bounds are
\begin{align}
 |\langle\Pi_z\tau,\varphi_z^\lambda\rangle|
       &\lesssim\lambda^\alpha,
                                      \label{eq:model-realisation-bound}\\
 |\Gamma_{z,w}\tau|_a
       &\lesssim\rho(z,w)^{(\alpha-a)\vee0},
                                      \label{eq:model-reexpansion-bound}\\
 |\langle(\Pi_z\Gamma_{z,w}-\Pi_w)\tau,
                           \varphi_z^\lambda\rangle|
       &\lesssim\lambda^\delta.
                                      \label{eq:model-precision-bound}
\end{align}
In the first estimate $\tau\in\mathcal T_{z,\alpha,\delta}$, and in the other two $\tau\in\mathcal T_{w,\alpha,\delta}$.
For $\delta=+\infty$ the last bound means an exactly zero
defect.  The constants are uniform on compact cylinders and the specified
finite symbol collection.  The model distance is obtained by
subtracting two models in these three estimates and taking the
corresponding normalised suprema.  The graded product and
integration rules determine the precision of each symbol.

Let $V$ be a sector with lowest homogeneity $\alpha_0$ and let
$\eta<\gamma$, $\gamma>0$, and $0<T\leq1$.  The space
$\mathcal D_Z^{\gamma,\eta}(V)$ consists of sections with
components of homogeneity $a<\gamma$ and precision greater than
$\gamma$, with finite norm
\begin{align}
 \|U\|_{\gamma,\eta;T}
 ={}&\sup_{\substack{z=(t,x),\ 0<t\le T\\a<\gamma}}
       \frac{|U(z)|_a}{t^{((\eta-a)\wedge0)/2}}
       \notag\\
 &+\sup_{\substack{z=(t,x),\ w=(s,y),\ 0<s,t\le T\\
                 0<\rho(z,w)\le1\wedge\sqrt{s}\wedge\sqrt{t}\\a<\gamma}}
 \frac{|U(z)-Q_{<\gamma}\Gamma_{z,w}U(w)|_a}
      {\rho(z,w)^{\gamma-a}(s\wedge t)^{(\eta-\gamma)/2}}.
 \label{eq:weighted-model-norm}
\end{align}
Negative $\eta$ allows the initial-time singularities occurring in
this paper.  For sections over two models, the two-model distance
uses the difference of their first terms and the difference of
their respective reexpansion increments in the second term.
All norms below are taken over the displayed sectors.  The smooth
geometric data are fixed.

The reconstruction, product and integration estimates used below
have the following parameters.

\begin{enumerate}[label=\textup{(\roman*)},leftmargin=3em]
\item If $\alpha_0\leq0$ and $\alpha_0\wedge\eta>-2$,
weighted reconstruction gives
\[
 \mathcal R_ZU\in\mathcal C_{\mathfrak s}^{\alpha_0\wedge\eta}
\]
across the initial surface.  On cylinders away from that surface,
the reconstruction is characterised by
$\langle\mathcal R_ZU-\Pi_zU(z),\varphi_z^\lambda\rangle
 =O(\lambda^\gamma)$.
The corresponding two-model reconstruction bound is locally
Lipschitz.  The lower threshold $-2$ is the negative parabolic
codimension of $\{t=0\}$.

\item A precise typed product of sectors with triples
$(\alpha_i,\gamma_i,\eta_i)$ maps to indices
\begin{align*}
 \alpha&=\alpha_1+\alpha_2,\\
 \gamma&=(\gamma_1+\alpha_2)\wedge(\gamma_2+\alpha_1),\\
 \eta&=(\eta_1+\alpha_2)\wedge(\eta_2+\alpha_1)
                              \wedge(\eta_1+\eta_2).
\end{align*}
Here $\gamma_i>0$, $\eta_i<\gamma_i$, and the displayed
target $\gamma$ is positive in every application below.
The factors and their retained products have precision
greater than $\gamma$. For pairs of total degree below
$\gamma$, the reexpansions of the model obey locally
\[
 Q_{<\gamma}\Gamma(\tau_1\star\tau_2)
   =Q_{<\gamma}(\Gamma\tau_1\star\Gamma\tau_2).
\]
The realisation of a singular product is part of the enhanced
model.  Products and their two-model differences satisfy
the usual bilinear bounds with these indices.

\item Let a full causal kernel have abstract order $b>0$, with an
admissible integration map of precision $\delta_0$.  If the input
sector has regularity $\alpha>-2$,
$\alpha\wedge\eta>-2$, and $\gamma+b<\delta_0$, then, for a
weight loss $0<\nu\leq2$,
\begin{equation}
 \|\mathscr K_Z\mathbf1_+F\|
       _{\gamma+b,(\eta\wedge\alpha)+b-\nu;T}
 \lesssim T^{\nu/2}\|F\|_{\gamma,\eta;T}.
 \label{eq:general-weighted-schauder}
\end{equation}
The full lift includes the smooth kernel remainder.  Its
reconstruction is the causal convolution of the reconstructed
forcing.  The two-model bound has the same time factor and an
additional term controlled by the model distance.  The kernel
and its smooth remainder are both non-anticipative and satisfy
the local dyadic derivative bounds of their assigned order.
The input satisfies $\eta<\gamma$, and the shifted homogeneities,
shifted precisions after truncation at the jet precision,
$\gamma+b$, and $\eta+b$ avoid the integer resonances in the
integration theorem.  These are finitely many conditions in
the working sectors.
\end{enumerate}

We use \eqref{eq:weighted-model-norm} also for $\eta<0$, as in the parameter
ranges of \cite[Propositions~8.5 and~8.9]{HairerSingh2023}.
For the nonlinear forcing $\eta\le\alpha\le0$.
On a ball of radius $r$ comparable to the square root of the
distance in time to zero, the reconstruction estimate at scales
$\lambda\le r$ has error $C\lambda^\gamma r^{\eta-\gamma}$.
This is the local reconstruction estimate applied on the ball,
since the increment norm there is bounded by
$Cr^{\eta-\gamma}$. At scale $r$ the component estimates also
give $Cr^\eta$. To test across zero at scale $\lambda$, cover
the part with $t\asymp r^2$, $r\lesssim\lambda$, by
$O((\lambda/r)^2)$ such balls, using a rescaled smooth partition
of unity. The sum is bounded by
\[
 C\sum_{r\lesssim\lambda}
 (\lambda/r)^2(r/\lambda)^4r^\eta
 \lesssim \lambda^\eta
\]
over dyadic radii since $\eta>-2$. This gives reconstruction by
zero extension and uniqueness in the stated regularity, by the
same estimate on a shrinking boundary strip. Differences satisfy
the same bounds. In the weighted Schauder proof the small kernel
scales use the local estimate above and the scales crossing the
initial surface use the extension bound. These are the two
inputs in the proof of Proposition~8.9, valid also for these
negative weights.

These are the reconstruction, product and short-time integration
estimates of~\cite{HairerSingh2023}, Proposition~8.5, Lemma~8.6,
and Theorem~9.3 with Lemma~9.4, specialised to parabolic dimension
four.  The finite typed model in Subsection~\ref{mod:assembly}
supplies their algebraic and analytic hypotheses.  The following
subsection verifies the nonlinear indices and the two different
kernel orders needed by the equation.

\subsection{The singular contraction for an admissible bundle model}
\label{subsec:singular-contraction}

The nonlinear fixed point uses two unknowns to represent a
connection and its covariant derivative.  Their abstract heat integrations have
different orders and separate jet corrections.  We use the bundle
model, product and integration conventions of~\cite{HairerSingh2023},
Sections~6--9, and the differentiated kernel types of Section~14,
equation~(14.5) and Propositions~14.7 and~14.9.  The resulting local
solution theorem applies to any admissible model with the sectors
and weights specified below.  Section~\ref{enh:section} constructs
the required stochastic model.
All regularities in this subsection are parabolic, with scaling
$\mathfrak s=(2,1,1)$.

Fix $0<\kappa<1/16$ and choose a generic $\vartheta\in(0,\kappa)$.
We use the abstract heat order $\beta=2-\vartheta$ and noise degree
$|\Xi|=-\beta-\kappa<-2$, so $|X|=-\kappa$.
The actual kernel still gains two analytic orders.  Assigning it
the slightly smaller abstract order is permitted by
\cite{HairerSingh2023}, Remark~7.5, and avoids integer resonances,
including those from pure-jet inputs.  The finitely many forbidden
values of $\vartheta$ and of the precision parameters are excluded.
Set
\begin{equation}
 \begin{aligned}
 \alpha=-\kappa,\quad \gamma=3/2,\quad \eta=-2\kappa,
 \\
 \bar\alpha=-1-2\kappa,\quad
 \bar\gamma=1/2-\kappa,\quad \bar\eta=-1-4\kappa.
 \end{aligned}
 \label{eq:singular-parameters}
\end{equation}
Set $L_+=1+L_B$ and $S_t=e^{-tL_+}$.  Moving the added identity to
the right-hand side replaces $V_B$ by $V_B+I$ and changes none of
the derivative estimates.  This rearrangement permits a stationary linear field while
preserving the underlying equation.

\paragraph{Jets in the rule.}
Alongside $X=\mathcal I\Xi$, include jet inputs, of nonnegative
parabolic degree, at the solution slots of the quadratic and cubic
vertices.  The nominal heat-order-two degrees are those used in
Proposition~\ref{prop:finite-rule}.  In the working grading,
integration of a quadratic vertex gains $1-\vartheta$ and
integration of a cubic or zero-order unary vertex gains
$2-\vartheta$.  Multiplication by a coefficient is the prescribed
smooth bundle morphism at that vertex.  Arbitrary repeated products
are not additional rules.  A degree-zero jet used as an input is
counted as one leaf, and the unit is never duplicated as a new
decoration.

\begin{lemma}[Finiteness with solution jets]
\label{lem:finite-rule-jets}
If an integrated connection-output tree has $n$ noise leaves,
$p$ jet leaves, adjusted total jet degree $j$, $b$ binary vertices,
$c$ cubic vertices,
and $\ell$ zero-order unary vertices, then
\begin{equation}
 |\tau|=n(1-\kappa)+p-1+j+2\ell
                         -\vartheta(b+c+\ell).
 \label{eq:tree-count-jets}
\end{equation}
Here $j$ is the sum of ordinary jet degrees plus one for every
jet leaf in a first-derivative input slot.  Equivalently, a
degree-$k$ derivative-input jet is counted as the derivative of
a degree-$(k+1)$ connection jet.  For an output of the derivative
kernel type, subtract one from the displayed degree.
Consequently the typed rule, its necessary partial products, and its
Taylor and contraction subexpressions have finitely many shapes in
every fixed precision window.  The solution sector below $\gamma$
contains, in addition to jets and $X$, the quadratic response $Y$
and the symbols obtained by inserting a degree-zero connection jet
in the undifferentiated slot of $\mathcal I Q$.  The latter include the derivative
control $\mathcal I\nabla X$, of degree $1-\kappa-\vartheta$.
\end{lemma}

\begin{proof}
If $b$ and $c$ count binary and cubic vertices, the leaf identity is
$n+p=1+b+2c$.  With the derivative-slot convention, summing the nominal degrees gives
$-\kappa n+j+b+2c+2\ell$.  Each non-noise integration then
subtracts $\vartheta$, proving \eqref{eq:tree-count-jets}.
Since $b+c\le n+p-1$, its right side is at least
\[
 n(1-\kappa-\vartheta)+(1-\vartheta)p-1+\vartheta
                                      +j+(2-\vartheta)\ell.
\]
All coefficients of the counting variables are positive.  A degree bound bounds each of
$n,p,j,\ell$, and hence also $b,c$.  The coefficient bundles have
finite rank and only finitely many types occur.  Passing to a
partial product or a differentiated edge is a prescribed operation
at one of these vertices, and involves at most the differentiation
orders of that finite tree.  Taylor decorations are bounded by the
chosen precision.  Extracting and contracting a subtree reduces
the number of vertices.  These observations prove finiteness also
for the operations needed by the model.  They do not allow free
iteration of differentiation on the output sector.

For the last assertion, $|Y|=1-2\kappa-\vartheta<\gamma$, and an integrated
binary vertex with differentiated $X$ and a degree-zero
undifferentiated jet input has
degree $1-\kappa-\vartheta<\gamma$.  These inputs represent coefficients of
the unknown solution.  Omitting them would omit the response to a
coefficient multiplying the differentiated Gaussian field.
\end{proof}

Let $V$ be the connection sector of this jet-completed rule, of lowest
degree $\alpha$, let $V_1$ be the first-derivative kernel sector of
lowest degree $\alpha-1$, and let $\bar V$ be the sector of the
nonlinear right-hand side, of lowest degree $\bar\alpha$.  Include all tensor
types on $E$, $T^*\Sigma\otimes E$, and their prescribed products.
Use a common lower bound $\delta_0>4$ for the precisions of
these sectors. Individual products may have smaller precision
than the underlying jets, as quantified in
\eqref{mod:precision-table}.
The two integration types realise the causal heat kernel $K$
and its covariant derivative in the output variable, $K_1=\nabla_BK$,
with abstract orders $\beta$ and $\beta-1$.  Each has its own
bundle jet correction and admissible integration map.  An
\emph{admissible typed model} below means a bundle model
with these operations and their compatibility and analytic bounds.
Its nonlinear products are specified by the model and need not be
pointwise products of distributions.  Convergence of the stochastic
models is proved in Theorem~\ref{mod:restricted-model}.
Only the model restriction generated by solution degrees below
$\gamma$, derivative-sector degrees below $\gamma-1$, forcing
degrees below $\bar\gamma$, their reexpansion descendants,
and their typed heat integrals
is used.  A high jet precision does not require adding every
nonlinear tree whose homogeneity is below that precision.

For such a model $Z$, write
\[
 \mathcal F_B(U,U_1)=\mathbf f_B+(V_B+I)U
                    +\mathfrak q_B(U,U_1)+\mathcal C(U,U,U),
\]
where $\mathfrak q_B$ is the parallel tensor contraction in
\eqref{eq:exact-quadratic-coefficient}, with $U_1$ in place of
$\nabla_Ba$.
The bold forcing and all coefficient morphisms are lifted by jets
and each product is truncated at its target degree.  The additive
noise is incorporated in the prescribed linear modelled paths,
outside $\mathcal F_B$.  Equip
\[
 \mathcal X_Z(T)=\mathcal D_Z^{\gamma,\eta}(V)
       \times\mathcal D_Z^{\gamma-1,\eta-1}(V_1)
\]
with the sum norm.

\begin{proposition}[All nonlinear weights and derivative losses]
\label{prop:singular-nonlinearity}
For the parameters in \eqref{eq:singular-parameters},
\begin{equation}
 \mathcal F_B:\mathcal X_Z(T)
           \longrightarrow
       \mathcal D_Z^{\bar\gamma,\bar\eta}(\bar V)
 \label{eq:singular-map}
\end{equation}
is strongly locally Lipschitz.  On a model-norm bound $M$ and a
solution-norm bound $R\geq1$, its Lipschitz constant is at most
$C_{B,M}(1+R+R^2)$, uniformly for $0<T\leq1$.
\end{proposition}

\begin{proof}
The second unknown is assigned the triple
$(\alpha-1,\gamma-1,\eta-1)$, as required by the output-derivative
kernel.  The two convolution identities will identify its
reconstruction with the derivative of the first unknown.  No
abstract differential map on curved jets is needed.

For two factors with triples $(\alpha_i,\gamma_i,\eta_i)$,
the product estimate uses modelled regularity
$\min(\gamma_1+\alpha_2,\gamma_2+\alpha_1)$ and weight
$\min(\eta_1+\alpha_2,\eta_2+\alpha_1,\eta_1+\eta_2)$
(see \cite[Lemma~8.6]{HairerSingh2023}). For the binary term
we use $U$ and $U_1$ at their full regularities. For the cubic
term put
\[
 d=\bar\gamma+2\kappa=\tfrac12+\kappa,\qquad
 \widehat U=Q_{<d}U .
\]
Only $X$ and the constant jet can occur in $\widehat U$, since
$1-2\kappa-\vartheta>d$. A deleted factor of degree $a\ge d$
can contribute to the triple product only in degrees at least
$a-2\kappa\ge\bar\gamma$. Thus the projection gives exactly
the required cubic coefficients.

Here is the weighted estimate for this projection. Write $r$
for the smaller distance to the time boundary, capped at one,
and $h\le r$ for the parabolic distance between the two points.
At degree $e<d$ the transport of an omitted component costs at most
\[
 C h^{a-e}r^{\eta-a}
 \le C h^{d-e} r^{\eta-d}.
\]
The original increment satisfies the same inequality with $a$
replaced by $\gamma$. For two models split the transported
difference into a coefficient difference and a difference of
transports. Both terms have the same powers. This proves the
projection estimate without assuming triangular transport.
Applying the product bound twice to $\widehat U$ gives the last
two rows below.
\begin{center}
\begin{tabular}{llll}
\toprule
Expression & Lowest degree & Modelled regularity & Boundary weight\\
\midrule
$U$ & $-\kappa$ & $3/2$ & $-2\kappa$\\
$U_1$ & $-1-\kappa$ & $1/2$ & $-1-2\kappa$\\
$UU_1$ & $-1-2\kappa$ & $1/2-\kappa$ & $-1-4\kappa$\\
$\widehat U^2$ & $-2\kappa$ & $1/2$ & $-4\kappa$\\
$\widehat U^3$ & $-3\kappa$ & $1/2-\kappa$ & $-6\kappa$\\
\bottomrule
\end{tabular}
\end{center}
Here is a direct verification that only the products below each
indicated target are needed. Put $h=\rho(z,w)$ and
$r=\sqrt{s\wedge t}$, so $h\le r$ and the two time scales are
comparable. In every row $\eta_i\le\alpha_i$, also for a smooth
coefficient taken with $\eta_i=\alpha_i=0$ and sufficiently large
modelled regularity. A component of degree $a_i$ and its
reexpansion at that degree are bounded by $Cr^{\eta_i-a_i}$.
This follows from \eqref{eq:model-reexpansion-bound} even for
upward changes of degree. For a product of two factors put
$g=(\gamma_1+\alpha_2)\wedge(\gamma_2+\alpha_1)$ and
$e=\eta_1+\eta_2$. At degree $a=a_1+a_2<g$ a term containing
the first increment is bounded by
\[
 C h^{\gamma_1-a_1}r^{e-\gamma_1-a_2}
 \le C h^{g-a}r^{e-g}.
\]
Interchange the factors for the second increment. For source
degrees $b_1+b_2\ge g$ omitted before reexpansion, the two
reexpansion factors give at least $h^{b_1+b_2-a}$. Thus these
terms cost at most
$C h^{b_1+b_2-a} r^{e-b_1-b_2}\le C h^{g-a}r^{e-g}$.
For the retained source degrees use the projected product identity
of Subsection~\ref{subsec:model-conventions}. This proves the
estimate, including the pointwise part by multiplication.
Subtraction gives the two-model estimate. Taking one factor smooth
with weight and lowest degree zero gives the tensor contractions.  In particular the cubic weight is greater than
$\bar\eta$, because $1-2\kappa>0$, and its modelled regularity is
exactly $\bar\gamma$.  The linear and smooth terms satisfy
the same target bounds by embedding.
This proves \eqref{eq:singular-map}.  Polarisation replaces one
factor at a time by a difference, giving the factors $1$, $R$ and
$R^2$.  The corresponding two-model product estimates give strong
local Lipschitz continuity, including variation of $Z$.
\end{proof}

Let $\mathscr K_Z$ and $\mathscr K_{1,Z}$ denote the abstract lifts
of the full causal kernels $K$ and $K_1$, including their smooth
remainders.  Thus $K_1=\nabla_BK$ is an identity for the full
kernels even if their chosen local singular parts require
different smooth corrections.  Write $\mathbf1_+$ for
restriction to positive times and extension across time zero in
the weighted reconstruction sense.

\begin{lemma}[A uniform small-time factor]
\label{lem:singular-time-factor}
For the spaces above and a bounded model norm,
\begin{equation}
 \|\mathscr K_Z\mathbf1_+F\|_{\gamma,\eta;T}
 +\|\mathscr K_{1,Z}\mathbf1_+F\|_{\gamma-1,\eta-1;T}
       \leq C_{B,M}T^{1/4}\|F\|_{\bar\gamma,\bar\eta;T}.
 \label{eq:singular-time-factor}
\end{equation}
The analogous estimate between two models has the same time factor
and an additional term proportional to their model distance.
\end{lemma}

\begin{proof}
The forcing threshold is integrable at the initial surface since
\[
 \bar\eta\wedge\bar\alpha=-1-4\kappa>-2.
\]
Apply the weighted short-time Schauder estimate
of~\cite{HairerSingh2023}, Theorem~9.3, with abstract heat gain
$\beta=2-\vartheta$ and a
loss of $1/2$ in the output weight.  Its output indices are
\begin{align*}
 \gamma_*&=\bar\gamma+\beta=5/2-\kappa-\vartheta,\\
 \eta_*&=(\bar\eta\wedge\bar\alpha)+\beta-1/2
                         =1/2-4\kappa-\vartheta,
\end{align*}
and its time factor is $T^{(1/2)/2}=T^{1/4}$.  The hypothesis on
precision holds because $\bar\gamma+\beta<\delta_0$.
Both $\gamma_*>\gamma$ and $\eta_*>\eta$, so projection and the
weighted-space embedding are bounded uniformly for $T\leq1$.
For $K_1$ we can see the time factor directly. Proposition~8.9
of~\cite{HairerSingh2023} with gain $\beta-1$ gives regularity
$\gamma_*-1$ and weight $w=-4\kappa-\vartheta$. Its hypotheses
hold since the source weight exceeds $-2$ and $w$ is nonintegral.
Every output degree is at least $-2\kappa-\vartheta>w$.
Decreasing the weight to $w-1/2$ therefore gains $r^{1/2}$
both for coefficients and for increments, where $r\le\sqrt T$
is the boundary distance. The same computation applies to model
differences. The indices $\gamma_*-1$ and $w-1/2$ exceed
$\gamma-1$ and $\eta-1$, respectively.
The smooth kernel remainder is causal and smooth across the time
diagonal, hence flat there.  Its weighted estimate has a factor
$T$, which is at most $T^{1/4}$ on this interval even with the
displayed negative source weight.  The two-model versions of these same
estimates prove the last assertion.
\end{proof}

\begin{theorem}[Singular local solution map with explicit weights]
\label{thm:singular-local}
Fix an admissible typed bundle model $Z$ of the rule above.
For every prescribed $\mathbf v=(v,v_1)\in\mathcal X_Z(T)$ there is a
unique local solution on some $0<T_*\le T$ of
\begin{equation}
 \begin{aligned}
 U&=v+\mathscr K_Z\mathbf1_+\mathcal F_B(U,U_1),\\
 U_1&=v_1+\mathscr K_{1,Z}\mathbf1_+\mathcal F_B(U,U_1),
 \end{aligned}
 \qquad (U,U_1)\in\mathcal X_Z(T_*).
 \label{eq:singular-fixed-point}
\end{equation}
In this and subsequent paired fixed-point equations the
convolution lifts include the projections $Q_{<\gamma}$ and
$Q_{<\gamma-1}$, respectively. These preserve reconstruction,
since the discarded degrees are at least the corresponding
positive target regularity. On a trial interval of length $T$
and a ball of radius $R$, the contraction constant is bounded by
\begin{equation}
 C_{B,M}T^{1/4}(1+R+R^2).
 \label{eq:singular-contraction-constant}
\end{equation}
Solutions depend locally jointly Lipschitz continuously on the
model and on $(v,v_1)$, up to a common local lifetime.
If $\mathcal R_Zv_1=\nabla_B\mathcal R_Zv$, then
$\mathcal R_ZU_1=\nabla_B\mathcal R_ZU$ as distributions.

Suppose, in addition, that $Z$ carries typed lifts $\mathbf X$
and $\mathbf X_1$ of the linear convolution $X$ and $\nabla_BX$, with
$X\in C([0,T];\mathcal C^{-\kappa}(E))$, and that these lifts have the
weighted modelled bounds of the rule.  If
$a_0\in\mathcal C^{-\kappa}(E)$, one may take
\begin{equation}
 v=\mathbf X+\mathscr S\bigl(a_0-X(0)\bigr),
 \qquad
 \mathcal R_Zv(t)=X(t)+S_t\bigl(a_0-X(0)\bigr),
 \label{eq:singular-linear-data}
\end{equation}
and $v_1=\mathbf X_1+\mathscr S_1(a_0-X(0))$, where
$\mathscr S$ and $\mathscr S_1$ are the jet lifts of $S_t$
and $\nabla_BS_t$, respectively.
Then the reconstructed solution belongs to
$C([0,T_*];\mathcal C^{-2\kappa}(E))$, has initial value $a_0$,
and its nonlinear response satisfies
\begin{equation}
 \mathcal R_Z(U-v)\in\mathcal C_{\mathfrak s}^{1-4\kappa}
                  ([0,T_*]\times\Sigma),
 \label{eq:singular-response-bound}
\end{equation}
with value zero at time zero.  On compact subintervals of
$(0,T_*]$ the exponent improves to $1-2\kappa$.
\end{theorem}

\begin{proof}
The product proposition and the short-time lemma give
\eqref{eq:singular-contraction-constant}.  On a bounded model set,
$\|\mathcal F_B(U,U_1)\|\leq C_{B,M}(1+R+R^2+R^3)$.
Choose $R>2\|\mathbf v\|+1$ and then $T>0$ so that both the ball invariance
and contraction bounds hold.  For example a sufficiently small
multiple, depending on $B,M$, of $R^{-8}$ suffices.  The Banach
fixed-point theorem gives existence and uniqueness.  Applying the
two-model estimates and absorbing the contraction term proves
joint local Lipschitz continuity.  Local uniqueness makes the
constructions at different radii consistent and gives a maximal
continuation with the usual norm blow-up alternative.

The heat lifts satisfy the required initial-time bounds.  For
$b\in\mathcal C^{-\kappa}$, the heat estimates give
$\|\nabla^jS_tb\|_\infty\lesssim
t^{(-\kappa-j)/2}\|b\|_{\mathcal C^{-\kappa}}$.
Parabolic Taylor estimates give the corresponding jet reexpansion
bound.  They imply
$\mathscr S b\in\mathcal D^{\gamma,-2\kappa}$, with a strictly
positive $\kappa$ margin at time zero.  Taking one more covariant
derivative in these classical heat estimates gives
$\mathscr S_1b\in\mathcal D^{\gamma-1,-1-2\kappa}$.
Moreover
$S_tb\to b$ in $\mathcal C^{-2\kappa}$ since the high-frequency tail is
bounded by $2^{-j\kappa}$ times the $\mathcal C^{-\kappa}$ norm,
and every finite set of frequency blocks converges strongly.
The loss of regularity gives strong continuity without requiring
it at the exact H\"older--Besov exponent.

The weighted reconstruction theorem extends
$\mathbf1_+\mathcal F_B(U,U_1)$ to a distribution of parabolic
regularity $-1-4\kappa$ across time zero, because this index exceeds
the negative time codimension $-2$.  Admissibility identifies
the reconstruction of its abstract integral with its causal heat
convolution.  The second kernel type similarly reconstructs to
$K_1*(\mathbf1_+\mathcal R_Z\mathcal F_B(U,U_1))$.
Since $K_1=\nabla_BK$, these identities and the prescribed relation
between $v$ and $v_1$ prove the distributional derivative relation.
They include the respective bundle jet corrections and do not
require $\mathscr D\Gamma=\Gamma\mathscr D$ for a separately
postulated abstract differential map.
The first convolution is the actual heat kernel, so it gains two
orders despite the smaller abstract grading.  It vanishes for negative
times, proving \eqref{eq:singular-response-bound} and the zero
initial value.  Away from the initial surface the forcing has
regularity $\bar\alpha=-1-2\kappa$, giving the improved exponent.
Combining this response with \eqref{eq:singular-linear-data} proves
the stated continuous time trace and its initial condition.
\end{proof}

The theorem gives, in particular, convergence of solutions whenever
their admissible models and initial data converge in the displayed
norms.  It also permits restart on a time interval on which the
model is consistently restricted.  To restart, replace the linear datum by
$\mathbf X(t)+\mathscr S_{t-s}(a(s)-X(s))$, replace the second
datum by its typed derivative lift, and use the causal heat
identity.  Section~\ref{sec:causal-flow} proves causal measurability,
independence of the auxiliary past and the strong Markov property
for the stochastic model constructed below.

The explicit inequalities behind the construction are
\begin{equation}
 \label{eq:rs-weights}
 \begin{aligned}
 \eta=-2\kappa&<1-4\kappa-\vartheta=\bar\eta+\beta,\\
 \gamma=3/2&<5/2-\kappa-\vartheta=\bar\gamma+\beta,
 \qquad \bar\eta>-2.
 \end{aligned}
\end{equation}
The response in \eqref{eq:singular-response-bound} has positive
regularity approaching one, with a loss at time zero.  No unstructured remainder of
order $2-3\kappa$ is used.  Its higher modelled regularity is
carried by $Y$ and the degree-$1-\kappa-\vartheta$ derivative-control symbols
already retained in the sector.

\section{Local counterterms and covariance tests}
\label{sec:counterterms}

A counterterm must be globally defined on the bundle, but this
condition alone neither determines its stochastic contraction
coefficient nor gives gauge-covariant dynamics.  The algebraic tests
below constrain its possible form.  The heat-kernel calculation then
determines the divergent part for the specified spatial regularisation.

\subsection{Global endomorphisms and universal geometric form}

\begin{proposition}[Equivariant endomorphisms of the adjoint bundle]
\label{prop:adjoint-endomorphisms}
A linear map $M:\mathfrak g\to\mathfrak g$ defines a canonical fibrewise
endomorphism of $\operatorname{ad}P$ on every principal $G$-bundle if
and only if $M\operatorname{Ad}_g=\operatorname{Ad}_gM$ for every
$g\in G$.  If $G$ is connected and compact and
\[
 \mathfrak g=\mathfrak z\oplus\mathfrak g_1\oplus\cdots\oplus
                    \mathfrak g_N
\]
is its decomposition into its centre and compact simple ideals, then
\begin{equation}
 \operatorname{End}_G(\mathfrak g)
 =\operatorname{End}(\mathfrak z)\oplus
             \bigoplus_{j=1}^N\mathbb R\operatorname{Id}_{\mathfrak g_j}.
 \label{eq:adjoint-commutant}
\end{equation}
For disconnected $G$, one takes the subalgebra in
\eqref{eq:adjoint-commutant} fixed by the component-group action.
\end{proposition}

\begin{proof}
In two overlapping trivialisations, a section transforms by
$a_i=\operatorname{Ad}_{g_{ij}}a_j$.  Thus $M a_i$ transforms in the
same way precisely when $M$ commutes with these transition actions.
Requiring the construction for all bundles and all changes of frame
is equivalent to commutation with every element of $G$.

For a connected compact group the centre is the trivial summand.
Each simple ideal is an irreducible real adjoint module whose
complexification is the adjoint module of a complex simple Lie
algebra.  Its commutant is therefore real scalar.  There are no
intertwiners between different simple ideals because the action of one ideal
on itself is nontrivial, while its action on the other ideals is zero.
There are likewise none between a simple ideal and the centre.
This proves \eqref{eq:adjoint-commutant}.  Commutation with the full
group imposes exactly the remaining component-group invariance.
\end{proof}

On an oriented surface the rotation $J=*:\Omega^1\to\Omega^1$ is
also invariant under oriented orthonormal frame changes.  Thus, in
the restricted class of zero-order expressions linear in $a$, at
most linear in the Gaussian curvature $K$, and involving no other
background tensor, the universal geometric form is
\begin{equation}
 R_g(a)=M_0a+N_0Ja+K(M_1a+N_1Ja),
 \qquad M_i,N_i\in\operatorname{End}_G(\mathfrak g).
 \label{eq:geometric-mass-class}
\end{equation}
This follows from the commutant of the real standard $SO(2)$ module,
which is spanned by $\operatorname{Id}$ and $J$.  If covariance under
orientation reversal is required, the $J$ terms are absent.  This classification concerns only the stated geometric class,
which excludes dependence on $F_B$ and its derivatives.  Determining
the renormalisation group also requires the contraction analysis.  On a single constant-curvature surface the representation
$M_0+KM_1$ determines only the sum.  Separating the two
coefficients requires varying the curvature.

\subsection{A computable Lie-algebra contraction}

Let $(e_\alpha)$ be an orthonormal basis of $\mathfrak g$ and define
the nonpositive adjoint Casimir
\[
 \mathcal C_{\mathrm{ad}}v=
                \sum_\alpha[e_\alpha,[e_\alpha,v]].
\]
It is independent of the orthonormal basis, belongs to
$\operatorname{End}_G(\mathfrak g)$, and vanishes on the centre.

\begin{lemma}[The cubic Wick contraction]
\label{lem:cubic-contraction}
Let $X_1,\ldots,X_d$ be centred Gaussian $\mathfrak g$-valued variables
with covariance
$\mathbb E[X_i^\alpha X_j^\beta]
     =c\,\delta_{ij}\delta_{\alpha\beta}$.  For
$T_i(X)=\sum_j[X_j,[X_j,X_i]]$ one has
\begin{equation}
 T_i(X)=:T_i(X):+(d-1)c\,\mathcal C_{\mathrm{ad}}X_i.
 \label{eq:cubic-wick}
\end{equation}
\end{lemma}

\begin{proof}
Contracting the first two entries gives
$dc\,\mathcal C_{\mathrm{ad}}X_i$.  Contracting the first and third
entries forces $j=i$ and gives
$c\sum_\alpha[e_\alpha,[X_i,e_\alpha]]
 =-c\,\mathcal C_{\mathrm{ad}}X_i$.  Contracting the second and third
entries gives $c[X_i,\sum_\alpha[e_\alpha,e_\alpha]]=0$.
The Wick expansion is the sum of these three contractions and the
third-chaos component.
\end{proof}

For unprojected unit-amplitude white noise and heat regularisation
$X^\varepsilon=e^{-\varepsilon L}X$, the covariance on the diagonal
at any fixed $t>0$ has leading term
\begin{equation}
 \mathbb E[X^\varepsilon(t,x)\otimes X^\varepsilon(t,x)]
   =\frac{1}{8\pi}\log(1/\varepsilon)\operatorname{Id}_{E_x}
       +O_t(1).
 \label{eq:diagonal-covariance}
\end{equation}
Indeed it is the diagonal kernel of
$\int_0^t e^{-2(r+\varepsilon)L}\,dr$.  The leading heat coefficient
on a surface is $(8\pi(r+\varepsilon))^{-1}\operatorname{Id}$.
The bounded term depends on the geometry, on $L$ and on the cutoff.
Curvature enters later heat coefficients, so the leading logarithmic
term in this particular covariance is independent of the reference
connection.  A noise amplitude $\sigma$ multiplies it by $\sigma^2$.

The cubic contraction is only one diagram.  Quadratic derivative
vertices and their iterates produce other diagrams, and the sum can
cancel a contribution found in \eqref{eq:cubic-wick}.  Consequently
neither \eqref{eq:geometric-mass-class} nor the cubic Wick calculation
selects the finite mass of a nonlinear equation.  In particular,
bracket contractions do not produce an arbitrary endomorphism on
the Abelian centre.  In the spatial regularisation treated by
Bringmann--Cao~\cite{BringmannCao2026}, the prescribed torus equation
needs no additional counterterm.  This does not identify the answer
for every heat-kernel or space--time regularisation on a curved bundle.

\subsection{Affine reference consistency and two necessary tests}

\begin{proposition}[The affine consistency equation]
\label{prop:affine-counterterm}
Suppose an additional drift is written in a reference $B$ as
$R_B(a)=Ma+r_B$, where $M$ is fixed and $r_B$ is independent of $a$.
The same drift is a reference-independent vector field on the affine
space of connections if and only if, for $C=B+b$,
\begin{equation}
 r_C=r_B+Mb.
 \label{eq:counterterm-affine-law}
\end{equation}
In particular the prescription $R_B(a)=Ma$ in every reference is
reference independent only when $M=0$.
\end{proposition}

\begin{proof}
The coordinates of the same connection are $a=A-B$ and
$a'=A-C=a-b$.  Equality $R_C(a-b)=R_B(a)$ is exactly
\eqref{eq:counterterm-affine-law}.  The conclusion follows by allowing
all smooth $b$.
\end{proof}

There is a related pointwise gauge test.  A gauge transformation equal
to the identity at $x$ can have arbitrary first derivative at $x$.
It changes the local coefficient of a connection there by an
arbitrary $\mathfrak g$-valued covector.  Hence a zeroth-jet function
of the connection coefficient that transforms tensorially must be
independent of that coefficient.  A nonzero bare linear mass fails
this test.  This observation concerns a separately defined local
vector field.  It does not exclude a finite term in a renormalised
DeTurck equation whose covariance is recovered only after combining
the term with the limiting noise transformation.

\begin{proposition}[Large gauge transformations rule out an Abelian OU mass]
\label{prop:abelian-mass-obstruction}
Suppose $\Sigma$ has positive genus and let $\Lambda$ be its integral
harmonic lattice.  The linear diffusion
\[
 dh=-Mh\,dt+\sigma\,dB^{\mathcal H}_t
 \quad\hbox{on }\mathcal H^1(\Sigma;\mathbb R)
\]
descends through the quotient by $\Lambda$ for all initial data only
if $M=0$.  More generally a spatially varying scalar mass $k(x)a$
fails even the small-gauge test when $dk\ne0$.
\end{proposition}

\begin{proof}
The quotient identifies $h_0$ and $h_0+\lambda$ for every
$\lambda\in\Lambda$.  Their solutions under the same Brownian path
differ by $e^{-tM}\lambda$.  Equality of the projected transition laws
also forces this difference to lie in $\Lambda$, since the wrapped Gaussian
has nonzero Fourier coefficients at every dual-lattice frequency,
so none of its nonlattice translations preserves its law.
The continuous map $t\mapsto e^{-tM}\lambda$ into the discrete lattice
must be constant.  Differentiating at zero gives $M\lambda=0$.
Because the lattice spans the harmonic space, $M=0$.

For the second assertion choose a smooth real $f$ with
$dk\wedge df\not\equiv0$.  The initial one-forms $0$ and $df$ are
gauge equivalent.  A drift difference $k\,df$ has exterior derivative
$dk\wedge df\ne0$, so their curvature derivatives are different.
Gauge equivalence cannot persist, even infinitesimally.
\end{proof}

These necessary tests constrain the counterterms through explicit
observables.  A universal finite-counterterm theorem for the
non-Abelian singular equation also requires control of all
contraction diagrams and of the regularised noise commutator in a
time-dependent gauge.

\subsection{Cancellation of the logarithmic mass in two dimensions}
\label{subsec:log-cancellation}

We regularise the noise in space by $e^{-\varepsilon L_+}$
and use the same heat time in every contraction.  The stationary linear field has unit noise
amplitude and covariance $(2L_+)^{-1}$.  The parameter $\varepsilon$
is heat time, consistently with \eqref{enh:cutoffs}.
The conclusions in this subsection concern divergent
contractions of the DeTurck nonlinearity.  The finite contraction
needed for predictable reference comparison is analysed separately
in Section~\ref{sec:gauge-noise-transport}.

In an orthonormal frame the highest-order local terms are
\begin{equation}
 q_i(a,b)=\sum_{j=1}^2[a_j,2\partial_j b_i-\partial_i b_j],
 \qquad
 c_i(a)=\sum_{j=1}^2[a_j,[a_j,a_i]].
 \label{eq:flat-principal-qc}
\end{equation}
The principal symbol of the heat operator is $|k|^2I$.
For a constant external one-form $v$, linearising $q$ gives
\begin{equation}
 (P_v(k))_{i\ell}
       =\mathrm i\bigl(2\delta_{i\ell}\ad(v\cdot k)
                         -k_i\ad(v_\ell)\bigr),
 \qquad
 \Psi_v=K(P_vX).
 \label{eq:constant-external-response}
\end{equation}
The three coefficients below determine whether the cubic and
iterated quadratic contractions leave a logarithmic mass.  The
calculation is consistent with the spatially regularised torus
construction of~\cite{BringmannCao2026}.  Keeping the tensor indices
will also identify the leading term on a curved bundle.
The term $q(X,v)$ vanishes for constant $v$.  Its nonconstant
counterpart has one fewer singular derivative in its contraction
and will be integrable below.

\begin{lemma}[The three leading contractions]
\label{lem:flat-log-cancellation}
Let $m_\varepsilon(k)$ be a uniformly bounded real even scalar spatial
cutoff tending pointwise to one, with sufficient decay for the
displayed integrals to be finite.  The heat cutoff is the case used
below.  Set
\[
 c_\varepsilon^{\rm uv}
   =\int_{|k|\geq1}
      \frac{|m_\varepsilon(k)|^2}{2|k|^2}
                                  \frac{dk}{(2\pi)^2}.
\]
For $m_\varepsilon(k)=e^{-\varepsilon(1+|k|^2)}$, polar
coordinates give
\[
 c_\varepsilon^{\rm uv}
 =\frac{e^{-2\varepsilon}}{8\pi}
     \int_{2\varepsilon}^\infty e^{-u}\frac{du}{u}
 =\frac{1}{8\pi}\log(1/\varepsilon)+O(1).
\]
For radial cutoffs the constant external-field contractions
in dimension two satisfy
\begin{align}
 \mathbb E q_i(X_\varepsilon,\Psi_{v,\varepsilon})
       &=-\tfrac14 c_\varepsilon^{\rm uv}\mathcal C_{\rm ad}v_i
                      +\text{a convergent ultraviolet remainder},
       \notag\\
 \mathbb E q_i(\Psi_{v,\varepsilon},X_\varepsilon)
       &=-\tfrac34 c_\varepsilon^{\rm uv}\mathcal C_{\rm ad}v_i
                      +\text{a convergent ultraviolet remainder},
       \label{eq:two-derivative-log-coefficients}\\
 \mathbb E\,\bigl[\text{the part of }c(v+X_\varepsilon)
                              \text{ linear in }v\bigr]_i
       &=c_\varepsilon^{\rm uv}\mathcal C_{\rm ad}v_i
                      +\text{a convergent ultraviolet remainder}.
       \notag
\end{align}
The coefficients of $c_\varepsilon^{\rm uv}$ sum to zero.  The cancellation in the sum of the
two derivative terms takes place before angular integration.
\end{lemma}

\begin{proof}
The high-frequency covariance of $X(k)$ is
$|m_\varepsilon(k)|^2/(2|k|^2)$.  The equal-time cross covariance
with its response $\Psi_v$ has the additional integral
$\int_0^\infty e^{-2r|k|^2}\,dr$, giving the factor
$|m_\varepsilon(k)|^2/(4|k|^4)$ times $P_v(k)$.
Replacing $|k|^2$ by $1+|k|^2$ changes the resulting integrands by
an integrable order at infinity.

Use the two identities
\[
 \sum_\alpha[e_\alpha,[v,e_\alpha]]=-\mathcal C_{\rm ad}v,
 \qquad
 \sum_\alpha[[v,e_\alpha],e_\alpha]=\mathcal C_{\rm ad}v.
\]
Substitution of \eqref{eq:constant-external-response} in the first
two contractions gives, at frequency $k$, respectively
\begin{align*}
 &-\frac{|m_\varepsilon(k)|^2}{4|k|^4}
                       k_i\mathcal C_{\rm ad}(v\cdot k),\\
 &\frac{|m_\varepsilon(k)|^2}{4|k|^4}
        \left\{k_i\mathcal C_{\rm ad}(v\cdot k)
                         -2|k|^2\mathcal C_{\rm ad}v_i\right\}.
\end{align*}
The $k_i(v\cdot k)$ contributions cancel exactly in their sum,
leaving $-c_\varepsilon^{\rm uv}\mathcal C_{\rm ad}v_i$ after
integration.  For a radial cutoff the angular identity
$\int k_ik_\ell f(|k|)\,dk
  =\tfrac12\delta_{i\ell}\int |k|^2f(|k|)\,dk$
gives the separate fractions $-1/4$ and $-3/4$.
The cubic coefficient is Lemma~\ref{lem:cubic-contraction} with
$d=2$.  Adding the three coefficients proves the cancellation.
\end{proof}

The external-field calculation also identifies the coefficient
shared by the noise-leaf and solution-jet subtractions.  To compute the coefficient of an uncontracted leaf, replace
that leaf by a constant $v$.  The response $\Psi_v$ in
\eqref{eq:constant-external-response} is linear in $X$ and hence
belongs to the first Wiener chaos.  Each of $q(X,\Psi_v)$ and
$q(\Psi_v,X)$ is quadratic in $X$.  Its expectation is precisely
the coefficient obtained by contracting the two remaining noise
leaves.  Restoring the leaf by multiplication recovers the frozen
local term. For example, in \eqref{enh:full-chaos-decomposition}
the remaining first-chaos terms are
\[
 A_{p,q,\varepsilon}\nabla X_\varepsilon+
 (B_{p,q,\varepsilon}-M_{p,q,\varepsilon})X_\varepsilon .
\]
Both have finite limits and remain in the enhanced product.

\begin{proposition}[No curvature-dependent ultraviolet divergence]
\label{prop:bundle-log-cancellation}
Let $P$ be any smooth principal $G$-bundle on the closed surface and
let $B$ be smooth.  Use the tensor-product connection induced by
$B$ and the Levi-Civita connection, which is the Bochner connection
of the Hodge Laplacian $L_B$ by its Weitzenb\"ock formula.
For the stationary $L_+$ heat regularisation
specified above, the divergent zeroth-order contraction coefficients
of the nonlinear DeTurck rule have the same leading terms as in
Lemma~\ref{lem:flat-log-cancellation}.  Their total logarithmic
coefficient vanishes.  Curvature, derivatives of the reference
connection, and the topology of $P$ introduce no additional
divergent coefficient at these negative homogeneities.

More precisely, after subtracting the displayed flat logarithms,
each degree-zero contraction coefficient has a limit in $C^r$ for
every finite $r$.  The quadratic one-vertex expectation also has a
finite smooth limit.  For the heat cutoff,
\begin{equation}
 c_\varepsilon^{\rm uv}
       =\frac{1}{8\pi}\log(1/\varepsilon)+O(1).
 \label{eq:uv-log-normalisation}
\end{equation}
The finite limits depend on the specified kernel decomposition and
subtraction convention.  This proposition does not identify them
with a gauge-covariant finite normalisation.
\end{proposition}

\begin{proof}
Only the negative trees in the finite rule and their solution-jet
replacements can require a subtraction.  A complete Gaussian contraction of an odd number of noise leaves
is zero.  The cubic one-vertex
contraction is the covariance on the diagonal.  The two-vertex
contractions with a constant external leaf have, after moving the
outer derivative onto the heat kernel, the local kernel types
\[
 \nabla K(z,w)\nabla C_\varepsilon(z,w),
 \qquad K(z,w)\nabla_z\nabla_wC_\varepsilon(z,w).
\]
Here $C_\varepsilon$ is the covariance of the smoothed stationary
linear field and $K$ is the causal heat kernel, localised near the
diagonal when defining the subtraction.  Both displayed kernels
have critical order $\rho(z,w)^{-4}$ in parabolic dimension four.
A derivative on the external leaf, or its first Taylor remainder,
improves this order by at least one.  Products without the outer
derivative have the integrable order
$\rho^{-3}(1+|\log\rho|)$.

To identify the critical coefficients, choose normal coordinates
and a frame obtained by radial parallel transport from the
basepoint.  In this frame the principal metric
is Euclidean at the basepoint, its first derivatives vanish, and
the connection form vanishes there.  The heat parametrix has leading
term the scalar Euclidean kernel times parallel transport.  The
remaining terms gain a strictly positive power of parabolic
distance in each of the critical contractions above.  The same
statement follows directly for the covariance from
\[
 C_\varepsilon(t,x;s,y)
   =\frac12\int_{|t-s|+2\varepsilon}^{\infty}
                         e^{-rL_+}(x,y)\,dr.
\]
To see the positive gain quantitatively, write the local heat
parametrix as
\[
 H_r(x,y)=\frac{e^{-d(x,y)^2/(4r)}}{4\pi r}
       \bigl(a_0(x,y)+r a_1(x,y)+\cdots+r^Na_N(x,y)\bigr)
                   +\mathcal E_N(r,x,y).
\]
In the radial frame $a_0=I+O(d(x,y)^2)$ and
$\nabla a_0=O(d(x,y))$.  Gaussian polynomial factors can be
absorbed by slightly weakening the exponential.  Hence the
differences from the frozen leading heat kernel at derivative
orders zero and one are bounded by
$C e^{-d^2/(Cr)}$ and $Cr^{-1/2}e^{-d^2/(Cr)}$, respectively,
up to the harmless smooth localisation terms.  At order two the
bound is $Cr^{-1}e^{-d^2/(Cr)}$.  Integrating these bounds in the
covariance formula shows that the residual first covariance
derivative is bounded and the residual second derivative is at
most logarithmic.  Long-time parts are smooth.  The same bounds
hold with arbitrary fixed centre derivatives, after taking $N$
large enough.  It follows that the differences of the critical
contraction kernels are bounded, uniformly in the cutoff,
by
\begin{equation}
 C_r\rho(z,w)^{-3}
                     (1+|\log\rho(z,w)|)^N
 \label{eq:curvature-integrable-remainder}
\end{equation}
in a fixed neighbourhood of the diagonal.  The same estimate
holds after $r$ derivatives in the basepoint, when the freezing
frame is transported with that basepoint.  One can use the
stronger second-order gain in normal frames, but the displayed
one-order gain already suffices.  All coefficients and their
basepoint derivatives are uniformly bounded on the finite cover.

The bound \eqref{eq:curvature-integrable-remainder} is integrable since
an annulus of parabolic radius $2^{-n}$ contributes at most
$C_r2^{-n}(1+n)^N$.  Off the diagonal the regularised heat kernels
converge with all derivatives.  The massive kernel controls large
time separations.  Dominated convergence therefore gives the
asserted $C^r$ limits of the residual two-vertex coefficients.
This argument also covers the smooth cutoff used to localise
the singular kernel and the parallel transports used for its
tensor indices.

For the one-vertex covariance, the diagonal heat expansion is
$(4\pi r)^{-1}I+O(1)$, with smooth uniform remainder after any
number of basepoint derivatives.  Its integral gives
\eqref{eq:uv-log-normalisation} and a smooth finite remainder.
For the one-derivative diagonal covariance the covariant derivative
of the leading term vanishes in the freezing frame.  The next
diagonal heat coefficients are bounded as $r\downarrow0$ before
integration, so the quadratic expectation has a smooth finite
limit.  These are the usual local bundle heat-parametrix bounds
\cite{BerlineGetzlerVergne2004,Taylor1991}.

Finally the Lie bracket and the Riemannian contractions are parallel
tensor operations.  At the freezing point they are exactly
\eqref{eq:flat-principal-qc}.  Any variation contributes to the
integrable remainders already estimated.  Lemma~\ref{lem:flat-log-cancellation}
therefore cancels the entire logarithmic part on every chart.
Transition functions conjugate these tensors, so the calculation
glues on $\operatorname{ad}P$.  Global topology affects the finite
heat kernel and cannot alter its local leading singularity.
\end{proof}

This calculation fixes the divergent part for the stated spatial
heat scheme.  The separate diagrams retain finite terms, whose
compatibility with a change of reference and a time-dependent
random gauge requires the transformed-noise comparison.

\section{Time-integrated quadratic currents on vector bundles}
\label{cur:section}

A quadratic Gaussian expression with one spatial derivative can
fail to exist at a fixed time even after spatial testing.  Its time
integral nevertheless has every H\"older exponent below one.  The
logarithmic covariance bound below explains this gain and gives a
limit independent of the admissible spatial regularisation.

Let $E\to\Sigma$ be a smooth real metric vector bundle over a closed
Riemannian surface.  Write $\mathcal H=L^2(\Sigma;E)$ and let $L$ be a
nonnegative self-adjoint operator of Laplace type.  Set
\[
 P_t=e^{-tL},\qquad A=1+L.
\]
The Sobolev spaces defined by $A$ agree, with equivalent norms, with the
usual bundle Sobolev spaces.  We allow a fixed orthogonal projection
$\Pi$ on $\mathcal H$ which commutes with $P_t$.  The choice $\Pi=1$
applies to an arbitrary bundle.  On the trivial bundle, $\Pi$ may also
be the coexact Hodge projection.

Let $W$ be a cylindrical Brownian motion on $\mathcal H$ and define
\begin{equation}\label{cur:convolution}
 X_t=\int_0^t P_{t-r}\Pi\,\mathrm dW_r.
\end{equation}
For $\beta>0$, this process has a continuous $H^{-\beta}(E)$-valued
version.  Its covariance operators are
\begin{equation}\label{cur:covariance}
 Q_t=\int_0^tP_{2r}\Pi\,\mathrm dr,
 \qquad
 C_{t,s}=\mathbb E[X_t\otimes X_s]
          =P_{|t-s|}Q_{t\wedge s}.
\end{equation}
At a zero eigenvalue, the scalar function defining $Q_t$ takes the value
$t$.  Thus these formulas include the finite-dimensional kernel of $L$.

\subsection{Regularisation and the covariance estimate}

\begin{definition}[Spatial regularisations]\label{cur:regularisations}
A family $(S_\varepsilon)_{0<\varepsilon\le1}$ is admissible if each
$S_\varepsilon$ has a smooth real Schwartz kernel, the family is uniformly
bounded on $L^2(E)$ and $H^1(E)$, and
\[
 S_\varepsilon v\longrightarrow v\quad\hbox{in }H^1(E),
 \qquad
 S_\varepsilon^*w\longrightarrow w\quad\hbox{in }L^2(E)
\]
for every $v\in H^1(E)$ and $w\in L^2(E)$.
\end{definition}

Heat regularisations, smooth spectral cutoffs, and finite spectral
projections satisfy this definition.  Local convolution regularisations
assembled with smooth bundle trivialisations and a partition of unity
also qualify when their adjoints form an approximate identity.  The
definition allows $S_\varepsilon$ to fail to commute with $L$ or $\Pi$.

Let $D$ be a smooth first-order differential operator on $E$.  Replacing
$D$ by $(D+D^*)/2$ leaves $\langle v,Dv\rangle_{L^2}$ unchanged.  We
therefore assume throughout that $D$ is formally symmetric and put
\[
 m_D=\|DA^{-1/2}\|_{\mathcal H\to\mathcal H}.
\]
For an admissible regularisation define
\begin{align}
 D_\varepsilon&=S_\varepsilon^*DS_\varepsilon,
 \label{cur:regularised-operator}\\
 J_D^\varepsilon(t)
  &=\langle S_\varepsilon X_t,DS_\varepsilon X_t\rangle_{L^2}
       -\mathbb E\langle S_\varepsilon X_t,
                              DS_\varepsilon X_t\rangle_{L^2},
 \label{cur:regularised-current}\\
 H_D^\varepsilon(t)&=\int_0^tJ_D^\varepsilon(r)\,\mathrm dr.
 \label{cur:regularised-primitive}
\end{align}
The expectation in \eqref{cur:regularised-current} specifies the Wick
ordering relative to the covariance \eqref{cur:covariance}.

\begin{lemma}[A logarithmic covariance bound]\label{cur:log-covariance}
Fix $T<\infty$.  For two formally symmetric first-order operators $D,F$
and two admissible regularisation families, there is a constant $C_T$
such that, for $0\le s,t\le T$ with $s\ne t$,
\begin{equation}\label{cur:log-bound}
 \bigl|\mathbb E[J_D^\varepsilon(t)J_F^\delta(s)]\bigr|
 \le C_Tm_Dm_F
       \left(1+\log_+\frac1{|t-s|}\right).
\end{equation}
The constant may depend on the uniform $L^2$ and $H^1$ bounds of the
regularisations.  It is independent of $\varepsilon,\delta,s,t$.
\end{lemma}

\begin{proof}
The eigenvalue counting function of a Laplace-type operator on a closed
surface satisfies $N_L(\lambda)\le C(1+\lambda)$.  Moreover,
\begin{equation}\label{cur:cov-operator-bounds}
 0\le Q_r\le c_TA^{-1},\qquad
 \|A^{1/2}C_{t,s}^{1/2}\|^2\le c_T,
\end{equation}
and, with $a=|t-s|>0$,
\begin{equation}\label{cur:trace-bound}
 \operatorname{Tr}C_{t,s}
 \le c_T\operatorname{Tr}(A^{-1}e^{-aL})
 \le C_T\left(1+\log_+\frac1a\right).
\end{equation}
Indeed, the last estimate follows by integrating
$(1+\lambda)^{-1}e^{-a\lambda}$ against the counting function.  Its
contribution from $1\le\lambda\le a^{-1}$ is bounded by a constant
times $\log(a^{-1})$, and the remaining contributions are bounded.

The regularisation assumptions and elliptic norm equivalence imply
\begin{equation}\label{cur:relative-bound}
 \sup_\varepsilon\|D_\varepsilon A^{-1/2}\|
 \le C m_D.
\end{equation}
For $C=C_{t,s}$, which is positive and self-adjoint, this gives
\begin{align}
 \|C^{1/2}D_\varepsilon C^{1/2}\|_{\mathrm{HS}}
 &\le \|C^{1/2}\|_{\mathrm{HS}}
       \|D_\varepsilon A^{-1/2}\|
       \|A^{1/2}C^{1/2}\|\nonumber\\
 &\le C_Tm_D
       \left(1+\log_+\frac1{|t-s|}\right)^{1/2}.
 \label{cur:HS-bound}
\end{align}
Here $\mathrm{HS}$ denotes the Hilbert--Schmidt norm.

The Gaussian fourth-moment formula yields
\begin{equation}\label{cur:wick-trace}
 \mathbb E[J_D^\varepsilon(t)J_F^\delta(s)]
 =2\operatorname{Tr}(D_\varepsilon C_{t,s}
                       F_\delta C_{s,t}).
\end{equation}
This identity follows first in a finite eigenbasis from the two
cross-pairings of four centred Gaussian coordinates.  Approximation then
gives the displayed trace formula.  Since $C_{s,t}=C_{t,s}$, the
right-hand side is twice the Hilbert--Schmidt inner product of
$C^{1/2}D_\varepsilon C^{1/2}$ and
$C^{1/2}F_\delta C^{1/2}$.  Cauchy--Schwarz and
\eqref{cur:HS-bound} prove the result.
\end{proof}

\begin{theorem}[Canonical integrated currents]\label{cur:integrated-theorem}
For every $T<\infty$, $1\le p<\infty$, and $0<\gamma<1$, there is a
centred second-Wiener-chaos process $H_D$ such that
\begin{equation}\label{cur:convergence}
 H_D^\varepsilon\longrightarrow H_D
 \quad\hbox{in }L^p\bigl(\Omega;C^\gamma([0,T])\bigr).
\end{equation}
The limit is independent of the admissible spatial regularisation.
It is adapted, starts from zero, depends linearly on $D$, and satisfies
\begin{align}
 \|H_D(t)-H_D(s)\|_{L^p(\Omega)}
 &\le C_{p,T}m_D|t-s|
       \left(1+\log_+\frac1{|t-s|}\right)^{1/2},
 \label{cur:increment}\\
 \|H_D\|_{L^p(\Omega;C^\gamma([0,T]))}
 &\le C_{p,T,\gamma}m_D.
 \label{cur:holder-bound}
\end{align}
The same statements hold jointly for every finite collection of
operators and regularisations.
\end{theorem}

\begin{proof}
For a fixed $t$, the Gaussian fourth-moment formula gives
\begin{equation}\label{cur:cauchy-integral}
 \mathbb E|H_D^\varepsilon(t)-H_D^\delta(t)|^2
 =2\int_0^t\!\int_0^t
 \|C_{r,q}^{1/2}(D_\varepsilon-D_\delta)
                         C_{r,q}^{1/2}\|_{\mathrm{HS}}^2
                          \,\mathrm dr\,\mathrm dq.
\end{equation}
The two regularisations in this formula may belong to different
admissible families.  Their relative operators converge strongly in the sense that
\begin{equation}\label{cur:relative-strong}
 D_\varepsilon A^{-1/2}\longrightarrow DA^{-1/2}
 \quad\hbox{strongly on }\mathcal H.
\end{equation}
To see this, apply $S_\varepsilon$ to $A^{-1/2}v$ in $H^1$, then $D$
into $L^2$, and finally $S_\varepsilon^*$ in $L^2$.

For $r\ne q$, the positive heat-time factor in $C_{r,q}$ makes
$A^{1/2}C_{r,q}^{1/2}$ Hilbert--Schmidt.  Strong convergence in \eqref{cur:relative-strong},
together with uniform boundedness, therefore implies
\[
 \|C_{r,q}^{1/2}(D_\varepsilon-D_\delta)
                          C_{r,q}^{1/2}\|_{\mathrm{HS}}
 \longrightarrow0.
\]
One can verify this implication by approximating the rightmost
Hilbert--Schmidt operator by finite-rank operators.  Estimate
\eqref{cur:HS-bound} supplies the integrable majorant
$C(1+\log_+(|r-q|^{-1}))$ for the squared norm.  Dominated convergence
in \eqref{cur:cauchy-integral} proves $L^2$ convergence at every fixed
time and independence of the regularisation.

For an interval of length $h\le1$, \eqref{cur:log-bound} gives
\begin{align}
 \mathbb E|H_D^\varepsilon(t+h)-H_D^\varepsilon(t)|^2
 &\le C_Tm_D^2
       \int_0^h\!\int_0^h
       \left(1+\log_+\frac1{|r-q|}\right)
                       \,\mathrm dr\,\mathrm dq\nonumber\\
 &\le C_Tm_D^2h^2(1+|\log h|).
 \label{cur:increment-second}
\end{align}
All these random variables lie in the second homogeneous Wiener chaos.
For each finite $p$, their $L^p$ norms are bounded by a constant
depending only on $p$ times their $L^2$ norms.  For completeness, this
moment bound follows by diagonalising a finite-rank quadratic form as
$\sum_n a_n(g_n^2-1)$ and expanding
\[
 \mathbb E\exp\left(z\sum_n a_n(g_n^2-1)\right)
 =\prod_n e^{-za_n}(1-2za_n)^{-1/2}.
\]
For $|z|(\sum_n a_n^2)^{1/2}$ sufficiently small the logarithm is
bounded by $Cz^2\sum_n a_n^2$.  Integration of the resulting tail
bound proves the moment estimate.  Finite-rank approximation gives it
for every second-chaos variable.

It follows from \eqref{cur:increment-second} that, for every $\eta<1$
and every finite $p$,
\[
 \|H_D^\varepsilon(t)-H_D^\varepsilon(s)\|_{L^p}
 \le C_{p,T,\eta}m_D|t-s|^\eta.
\]
Choose $\gamma<\gamma'<\eta<1$ and then a moment order so large that
$\gamma'<\eta-1/p$.  The quantitative Kolmogorov criterion gives
uniform moments of the $C^{\gamma'}$ norms.  Fixed-time $L^p$
convergence on a finite time grid, followed by the uniform
$C^{\gamma'}$ bound, gives convergence in $L^p(C^0)$.  Finally use
\[
 \|f\|_{C^\gamma}
 \le C\|f\|_{C^0}^{1-\gamma/\gamma'}
          \|f\|_{C^{\gamma'}}^{\gamma/\gamma'}
\]
and higher moments to obtain \eqref{cur:convergence} for the prescribed
$p$.  The estimates pass to the limit and give
\eqref{cur:increment}--\eqref{cur:holder-bound}.  Linearity and
adaptedness pass from the regularised processes to the limit.
\end{proof}

\subsection{Bundle-valued nonlinearities and Yang--Mills currents}

Let $F\to\Sigma$ be another metric vector bundle and let
\[
 q:E\otimes(T^*\Sigma\otimes E)\longrightarrow F,
 \qquad q_0:E\otimes E\longrightarrow F
\]
be smooth bilinear bundle maps.  Put
$\mathcal Q(v)=q(v,\nabla v)+q_0(v,v)$.
For every $h\in C^\infty(F)$ there is a formally symmetric first-order
operator $D_h$ such that
\begin{equation}\label{cur:tested-operator}
 \int_\Sigma\langle h,\mathcal Q(v)\rangle\,\mathrm{vol}_g
       =\langle v,D_hv\rangle_{L^2}.
\end{equation}
Indeed, express the first term as
$\langle v,a_h^j\nabla_jv\rangle$ and take the formal symmetric part.
The resulting zero-order coefficients include derivatives of $h$.
In particular,
\begin{equation}\label{cur:test-bound}
 \|D_hA^{-1/2}\|\le C\|h\|_{C^1}.
\end{equation}

\begin{corollary}[Distribution-valued integrated fields]
\label{cur:distribution-field}
For every $s>3$, $0<\gamma<1$, and $1\le p<\infty$, the fields
\[
 \mathcal K^\varepsilon(t)
   =\int_0^t\left(\mathcal Q(S_\varepsilon X_r)
                    -\mathbb E\mathcal Q(S_\varepsilon X_r)\right)
                                                    \,\mathrm dr
\]
converge in $L^p(\Omega;C^\gamma([0,T];H^{-s}(F)))$ to a limit
$\mathcal K$.  It is independent of the admissible regularisation and
satisfies $\langle\mathcal K(t),h\rangle=H_{D_h}(t)$.
\end{corollary}

\begin{proof}
Take an orthonormal eigensection basis $(f_n)$ of a positive Laplace-type
operator on $F$, with eigenvalues $\mu_n$.  Sobolev embedding and
elliptic regularity give, for any $\eta>0$,
\[
 \|f_n\|_{C^1}\le C_\eta(1+\mu_n)^{1+\eta/2}.
\]
Choose $0<\eta<s-3$.  Weyl's bound implies
\[
 \sum_n(1+\mu_n)^{-s}\|f_n\|_{C^1}^2<\infty.
\]
Apply \eqref{cur:holder-bound} and \eqref{cur:test-bound} to each
coefficient, and sum the squares with weights $(1+\mu_n)^{-s}$.
Minkowski's inequality proves the assertion for $p\ge2$.  Smaller
moments follow by inclusion.  Dominated convergence in this summation
proves convergence and regularisation independence.
\end{proof}

For a principal bundle $P\to\Sigma$ with compact structure group and a
smooth reference connection $B$, take
\[
 E=T^*\Sigma\otimes\operatorname{ad}P,
 \qquad L=d_B^*d_B+d_Bd_B^*,\qquad\Pi=1.
\]
This is a nonnegative self-adjoint operator of Laplace type even when
$d_B^2\ne0$.  The quadratic part of the augmented Yang--Mills operator is
\begin{equation}\label{cur:YM-quadratic}
 \mathcal Q_B(a)
 =-\tfrac12d_B^*[a\wedge a]
       -[a\mathbin{\lrcorner}d_Ba]-[a,d_B^*a].
\end{equation}
It has the form used in \eqref{cur:tested-operator}.  Consequently every
smooth test one-form, including any element of $\ker L$, determines a
canonical integrated quadratic current.  This construction does not
require a trivialisation of $P$ or a coexact decomposition.

\begin{proposition}[Naturality]\label{cur:naturality}
Let $U$ be an orthogonal bundle isomorphism, covering a Riemannian
isometry, and transport the data by
\[
 \widetilde L=ULU^{-1},\quad
 \widetilde\Pi=U\Pi U^{-1},\quad
 \widetilde D=UDU^{-1},\quad
 \widetilde W=UW.
\]
Then $H_{\widetilde D}(\widetilde W)=H_D(W)$ under this coupling.
For \eqref{cur:YM-quadratic}, this includes simultaneous gauge
transformation of the reference connection, the noise and the test
one-form.
\end{proposition}

\begin{proof}
The convolution transforms as $\widetilde X=UX$.  With transported
regularisations $\widetilde S_\varepsilon=US_\varepsilon U^{-1}$,
the quadratic forms and their expectations agree at every positive
$\varepsilon$.  Pass to the limit using
Theorem~\ref{cur:integrated-theorem}.  Regularisation independence
removes the restriction to transported regularisations.
\end{proof}

\subsection{Restarting the integrated current}

Restarting an integrated current produces an old-field term and a
mixed term.  The following identity holds at stopping times.

\begin{theorem}[Restart formula]\label{cur:restart}
Fix $S,T<\infty$ and let $\sigma\le S$ be a stopping time for the
completed Brownian filtration.  Write
\[
 W_r^{(\sigma)}=W_{\sigma+r}-W_\sigma,
 \qquad Z_r^{(\sigma)}
       =\int_0^rP_{r-v}\Pi\,\mathrm dW_v^{(\sigma)}.
\]
Let $H_D^{(\sigma)}$ be the current of
Theorem~\ref{cur:integrated-theorem} constructed from $Z^{(\sigma)}$.
It is independent of the past and has the same law as $H_D$ on $[0,T]$.
Almost surely, for $0\le t\le T$,
\begin{equation}\label{cur:restart-identity}
 H_D(\sigma+t)-H_D(\sigma)
   =\mathcal A_D(\sigma,X_\sigma;t)
       +\mathcal M_D(X_\sigma,W^{(\sigma)};t)
       +H_D^{(\sigma)}(t),
\end{equation}
where
\begin{align}
 \mathcal A_D(s,x;t)
 &=\int_0^t\left(
        \langle P_rx,DP_rx\rangle
          -\operatorname{Tr}(DP_{2r}Q_s)\right)\,\mathrm dr,
 \label{cur:old-term}\\
 \mathcal M_D(x,W';t)
 &=2\int_0^t\langle DP_rx,Z_r'\rangle\,\mathrm dr.
 \label{cur:mixed-term}
\end{align}
Both integrals exist as ordinary time integrals and define paths of
finite variation.  In \eqref{cur:mixed-term}, the inner product is the
distributional pairing with the smooth field $DP_rx$ for $r>0$.
For a stopping time, the trace in \eqref{cur:old-term} is evaluated at
the random parameter $s=\sigma$.  It is the prescribed Wick centring.
In particular,
\begin{equation}\label{cur:restart-conditional-mean}
 \mathbb E\bigl[H_D(\sigma+t)-H_D(\sigma)\mid\mathcal F_\sigma\bigr]
       =\mathcal A_D(\sigma,X_\sigma;t).
\end{equation}
The trace in \eqref{cur:old-term} does not assert a conditional
Gaussian law for $X_\sigma$.
\end{theorem}

\begin{proof}
Choose $0<\beta<1/2$.  The eigenfunction expansion of
\eqref{cur:convolution} gives
\[
 \mathbb E\|X_t-X_s\|_{H^{-\beta}}^2
 \le C_T|t-s|^\beta
 \quad(0<\beta<1).
\]
Gaussian moment bounds and the Kolmogorov criterion give a continuous
$H^{-\beta}$-valued version and finite moments of its supremum on
compact time intervals.  Thus $X_\sigma\in H^{-\beta}$ almost surely.

For deterministic $x\in H^{-\beta}$, semigroup smoothing yields
\begin{equation}\label{cur:old-integrability}
 |\langle P_rx,DP_rx\rangle|
 \le C r^{-1/2-\beta}\|x\|_{H^{-\beta}}^2,
 \qquad 0<r\le1.
\end{equation}
Indeed, the left-hand side is bounded by
$m_D\|P_rx\|_{L^2}\|P_rx\|_{H^1}$, up to a fixed Sobolev norm
equivalence constant.  The same argument holds uniformly for
$D_\varepsilon$, using \eqref{cur:relative-bound}.
The exponent is integrable because $\beta<1/2$.  Using an eigenbasis
of $L$, the relative bound on $D$, and $Q_s\le c_SA^{-1}$ gives
\begin{equation}\label{cur:trace-integrability}
 |\operatorname{Tr}(DP_{2r}Q_s)|
 \le C_S\sum_n e^{-2r\lambda_n}(1+\lambda_n)^{-1/2}
 \le C_S(1+r^{-1/2}).
\end{equation}
The possible projection $\Pi$ only decreases this bound.  This proves
absolute integrability in \eqref{cur:old-term}.

Conditionally on $x$, the integrand in \eqref{cur:mixed-term} is
Gaussian and
\begin{align}
 \mathbb E|\langle DP_rx,Z_r'\rangle|^2
 &=\langle DP_rx,Q_rDP_rx\rangle\nonumber\\
 &\le C_T\|A^{-1/2}DP_rx\|_{L^2}^2
 \le C_T r^{-\beta}\|x\|_{H^{-\beta}}^2.
 \label{cur:mixed-integrability}
\end{align}
We used formal symmetry to obtain boundedness of $A^{-1/2}D$.
Integration of the square root proves that the mixed term has an
$L^1$ time integrand, conditionally almost surely, with finite
moments after averaging over $X_\sigma$.

At every regularisation level the exact identities
\[
 X_{\sigma+r}=P_rX_\sigma+Z_r^{(\sigma)},
 \qquad Q_{s+r}=P_rQ_sP_r+Q_r
\]
give \eqref{cur:restart-identity} with $D$ replaced by
$D_\varepsilon$.  There is no mixed expectation term, since
$W^{(\sigma)}$ is independent of the past.  In the deterministic
centring, the covariance identity is simply evaluated at $s=\sigma$.

For $r>0$, relative strong convergence
\eqref{cur:relative-strong} implies convergence of the old and mixed
integrands.  Estimates \eqref{cur:old-integrability}--
\eqref{cur:mixed-integrability} hold uniformly with
$D_\varepsilon$ in place of $D$.  They therefore give convergence of
the corresponding primitives, uniformly in $t$, by dominated
convergence.  For the trace, use the absolutely summable bound at each
$r>0$ and then \eqref{cur:trace-integrability}.  Conditional Gaussian
moments handle the mixed term.  The full current converges uniformly
in time by Theorem~\ref{cur:integrated-theorem}, so it may be evaluated
at $\sigma+t$ and $\sigma$.  The fresh current converges by the same
theorem and the Brownian strong Markov property.  Passing to the
limit proves \eqref{cur:restart-identity}.
The mixed term and the fresh current have zero conditional mean given
$\mathcal F_\sigma$, whereas the old term is
$\mathcal F_\sigma$-measurable.  Their integrability, proved above,
therefore also gives \eqref{cur:restart-conditional-mean}.
\end{proof}

\begin{remark}\label{cur:restart-meaning}
The fresh current in \eqref{cur:restart-identity} is an independent
copy.  The mixed term depends on both the initial field and the new
noise.  These two contributions have different conditioning
properties and both enter a restarted enhanced equation.
\end{remark}

\subsection{Sharp harmonic currents on the flat torus}

A quadratic Yang--Mills current attains the logarithm in
\eqref{cur:increment}.  Let
$\Sigma=(\mathbb R/2\pi\mathbb Z)^2$ with normalised area measure.
For this subsection take the Lie algebra to be compact, simple and
three-dimensional, and choose an orthonormal basis $T_1,T_2,T_3$ with
$[T_1,T_2]=cT_3$, $c\ne0$.  Thus the structure group may be taken to be
$\mathrm{SU}(2)$.  Let $X$ be the coexact convolution,
so $\Pi=P_{\mathrm{coex}}$ and $L$ is the ordinary Hodge Laplacian.
Choose a half lattice $\mathbb Z^2_+\subset\mathbb Z^2\setminus\{0\}$
containing one element from each nonzero pair $\{k,-k\}$, put
$\lambda_k=|k|^2$, and set
$e(k)=k^\perp/|k|$.

For $r=1,2$, the Lie algebra components of $X$ have the expansion
\begin{equation}\label{cur:fourier-expansion}
 X_i^r(t,x)=\sqrt2\sum_{k\in\mathbb Z^2_+}e_i(k)
   \left(a_k^r(t)\cos(k\cdot x)+b_k^r(t)\sin(k\cdot x)\right),
\end{equation}
where all the real Ornstein--Uhlenbeck coordinates are independent and
\begin{equation}\label{cur:OU-covariance}
 \mathbb E[a_k^r(t)a_k^r(s)]
 =\mathbb E[b_k^r(t)b_k^r(s)]
 =q_k(t,s)
 =\frac{e^{-\lambda_k|t-s|}-e^{-\lambda_k(t+s)}}{2\lambda_k}.
\end{equation}
In particular $v_k(t)=q_k(t,t)=(1-e^{-2\lambda_kt})/(2\lambda_k)$.

The quadratic Yang--Mills expression is
\[
 \mathfrak B_j(X,\nabla X)
 =2\sum_i[X_i,\partial_iX_j]
       -\sum_i[X_i,\partial_jX_i].
\]
Its harmonic coefficient in the direction $T_3\,\mathrm dx_j$,
after heat regularisation, equals
\begin{equation}\label{cur:flat-current}
 J_j^\varepsilon(t)
 =-2c\sum_{k\in\mathbb Z^2_+}
   e^{-2\varepsilon\lambda_k}k_j
     \left(a_k^1(t)b_k^2(t)-b_k^1(t)a_k^2(t)\right).
\end{equation}
Indeed, the spatial integral of the first term in $\mathfrak B_j$
vanishes by $\operatorname{div}X=0$, and integration by parts turns
the remaining bracket into $-2c\sum_i\int X_i^1\partial_jX_i^2$.
Orthogonality of the trigonometric functions gives
\eqref{cur:flat-current}.  Its expectation is zero.

\begin{theorem}[Sharp regularity and infinite variation]
\label{cur:sharp-theorem}
Let $H_j$ be the limit of $\int_0^\cdot J_j^\varepsilon(r)\,\mathrm dr$
given by Theorem~\ref{cur:integrated-theorem}.  Then the following hold.
\begin{enumerate}
\item For every fixed $t>0$,
\begin{equation}\label{cur:instant-variance}
 \operatorname{Var}J_j^\varepsilon(t)
 =8c^2\sum_{k\in\mathbb Z^2_+}
         e^{-4\varepsilon\lambda_k}k_j^2v_k(t)^2
 \asymp_t\log(1/\varepsilon).
\end{equation}
The family $(J_j^\varepsilon(t))_\varepsilon$ is not tight.
\item For every $0<a<b<T$, there are $h_0,c_1,c_2>0$ such that
\begin{equation}\label{cur:sharp-increments}
 c_1h^2\log(1/h)
 \le\mathbb E|H_j(t+h)-H_j(t)|^2
 \le c_2h^2\log(1/h)
\end{equation}
for $a\le t\le b$ and $0<h<h_0$.
\item Almost surely $H_j\in C^\gamma([0,T])$ for every $\gamma<1$,
and $H_j$ has infinite total variation on every nontrivial time
interval.
\end{enumerate}
\end{theorem}

\begin{proof}
Set $d_k(t)=a_k^1(t)b_k^2(t)-b_k^1(t)a_k^2(t)$.  The variables
indexed by distinct $k$ are independent, and
\[
 \mathbb E[d_k(t)d_k(s)]=2q_k(t,s)^2.
\]
Formula \eqref{cur:instant-variance} follows immediately.  For fixed
$t>0$, its large-frequency summands are comparable to
$e^{-4\varepsilon|k|^2}k_j^2/|k|^4$.  Their sum is comparable to
$\log(1/\varepsilon)$.

Every $J_j^\varepsilon(t)$ belongs to the second homogeneous Wiener
chaos.  A centred quadratic Gaussian variable $Z$ satisfies
$\mathbb E Z^4\le15(\mathbb E Z^2)^2$ because diagonalisation reduces the
assertion to
\[
 \mathbb E\left(\sum_n a_n(g_n^2-1)\right)^4
 =12\left(\sum_n a_n^2\right)^2+48\sum_n a_n^4.
\]
Paley--Zygmund applied to $Z^2$ consequently gives
\[
 \mathbb P\bigl(|Z|\ge\|Z\|_{L^2}/\sqrt2\bigr)\ge1/60.
\]
This and \eqref{cur:instant-variance} prove lack of tightness.

For $t\in[a,b]$ define
\[
 Y_h(t)=\frac{H_j(t+h)-H_j(t)}h.
\]
The covariance formula and $L^2$ convergence of the integrated
series give
\begin{equation}\label{cur:average-variance}
 \mathbb E|Y_h(t)|^2
 =\frac{8c^2}{h^2}
   \sum_{k\in\mathbb Z^2_+}k_j^2
       \int_t^{t+h}\!\int_t^{t+h}q_k(r,s)^2
                                            \,\mathrm dr\,\mathrm ds.
\end{equation}
If $\lambda_ka$ is sufficiently large and $\lambda_kh\le1$, then
$q_k(r,s)\ge c_a/\lambda_k$ throughout the integration square.
Consequently the terms with
$R_a\le|k|\le h^{-1/2}$ yield a lower bound
$c\sum k_j^2/|k|^4\ge c'\log(1/h)$.
The upper bound follows from \eqref{cur:increment-second}.
This proves \eqref{cur:sharp-increments} uniformly on $[a,b]$.

It remains to prove infinite variation.  Fix a closed interval
$I\subset(0,T)$ of positive length and a smaller closed interval
$I_0$ contained in its interior.  For sufficiently small $h$, set
\[
 V_h=\int_{I_0}|Y_h(t)|\,\mathrm dt.
\]
The second-chaos fourth-moment bound and interpolation imply
$\mathbb E|Y_h(t)|\ge15^{-1/2}\|Y_h(t)\|_{L^2}$.
Together with \eqref{cur:average-variance}, this gives
\[
 \mathbb EV_h\ge c|I_0|\sqrt{\log(1/h)},
 \qquad
 \mathbb EV_h^2\le C|I_0|^2\log(1/h).
\]
Paley--Zygmund applied to $V_h$ shows that the family $(V_h)_{h>0}$
is not tight.  If $H_j$ had bounded variation on $I$ almost surely,
then Fubini's inequality for its variation measure would give
\[
 V_h
 \le\frac1h\int_{I_0}|\mathrm dH_j|([t,t+h])\,\mathrm dt
 \le |\mathrm dH_j|(I)
\]
for all sufficiently small $h$.  This would make $(V_h)$ tight.
Thus the event of bounded variation on $I$ has probability less
than one.

For the zero--one argument, take the Fourier projections
onto increasing balls.  They form an admissible family by
Definition~\ref{cur:regularisations}, so their integrated currents
converge to $H_j$ in $L^p(C^\gamma)$.  For any fixed finite set
$F$ of half-lattice modes, all sufficiently large projections
include $F$.  From each of these partial sums subtract
\[
 -2c\sum_{k\in F}k_j\int_0^t d_k(r)\,\mathrm dr.
\]
This is a $C^1$ function, so the subtraction preserves the event
of bounded variation of the limit.  Enumerate the independent mode Brownian paths.
For every $N$, the limit of the integrated series over modes with
index greater than $N$ is measurable with respect to those modes and
agrees almost surely with $H_j$ minus the finite $C^1$ sum above.
The bounded-variation subset of $C(I)$ is Borel, since continuity
allows the supremum in total variation to be taken over partitions
with rational interior points and the two fixed endpoints of $I$.
Consequently its event agrees, up to a null set, with an event in each
tail sigma-field.  Kolmogorov's zero--one law and the preceding
paragraph show that its probability is zero.  Apply this argument to
the countable collection
of rational intervals contained in $(0,T)$.  Every nontrivial interval
contains one of them.  Finally, the asserted H\"older regularity is
Theorem~\ref{cur:integrated-theorem}, applied to a countable sequence
of exponents tending to one.
\end{proof}

\begin{corollary}[Zero quadratic variation and failure of the
semimartingale property]\label{cur:nonsemimartingale}
The process $H_j$ has zero quadratic variation along every sequence of
partitions whose mesh tends to zero.  It is not a semimartingale with
respect to any filtration satisfying the usual conditions to which
it is adapted.  In particular its distributional time derivative has
no almost surely locally integrable representative.
\end{corollary}

\begin{proof}
Choose $1/2<\gamma<1$.  On every compact interval, every partition
$\mathcal P$ satisfies
\[
 \sum_{[u,v]\in\mathcal P}|H_j(v)-H_j(u)|^2
 \le\|H_j\|_{C^\gamma}^2
       |\mathcal P|^{2\gamma-1}\sum_{[u,v]\in\mathcal P}(v-u),
\]
which tends to zero.  A continuous semimartingale with zero quadratic
variation has a constant local-martingale part and therefore finite
variation.  This contradicts Theorem~\ref{cur:sharp-theorem}.
A locally integrable derivative would make $H_j$ locally absolutely
continuous and hence locally of finite variation, giving the same
contradiction.
\end{proof}

\begin{remark}[Relation to the nonlinear equation]\label{cur:nonlinear-scope}
For the stationary massive field of Section~\ref{enh:section},
use $\Pi=1$ and replace \eqref{cur:covariance} by
$C_{t,s}=(2A)^{-1}e^{-|t-s|A}$. The trace proof applies unchanged
since the variance of mode $\lambda$ is now $1/(2+2\lambda)$.
For each smooth spatial test, integrate the centred quadratic
term as in \eqref{cur:regularised-primitive}. Its distributional
time derivative agrees with the tested quadratic forcing of the
next section. Indeed the two pairings agree by integration by
parts at every cutoff, and each converges against smooth compactly
supported time tests. The restart
identity above retains the old-field and mixed contributions
explicitly, even though the new-noise current has no finite-variation
drift density in the harmonic example.
\end{remark}

\section{A finite Gaussian enhancement for the derivative nonlinearity}
\label{enh:section}

The integrated current controls a time primitive of the quadratic
Gaussian forcing.  The nonlinear equation also requires products of
the Gaussian field with the derivative of its heat response.  Their
third-chaos part converges, while their first-chaos part contains a
local mass term.  The bundle heat kernel identifies this term and
the finite contribution that remains after subtraction.  Global
and pointed products have different regularities.  Both are needed
to construct the local model.

Let $E$ be a real metric vector bundle over a closed Riemannian surface,
let $L\geq0$ be a self-adjoint operator of Laplace type, and put
$A=1+L$.  Write $K(z,w)$ for the causal kernel of $\partial_t+A$ on
$\mathbb R\times\Sigma$, where $z=(t,x)$ and $w=(s,y)$, and set
\begin{equation}\label{enh:stationary-field}
 X(t)=\int_{-\infty}^t e^{-(t-r)A}\,\mathrm dW_r.
\end{equation}
All tensor contractions below are smooth bundle morphisms.  We fix a
metric connection $\nabla$ for their derivatives.  It need not be flat.
The parabolic distance and homogeneous dimension are
\[
 \rho(z,w)=|t-s|^{1/2}+d(x,y),\qquad |\mathfrak s|=4.
\]
The notation $\mathcal C_{\mathfrak s}^\alpha$ denotes the local
parabolic Besov space $B_{\infty,\infty}^\alpha$.  Statements on a
compact time interval refer to restriction from a slightly larger
open interval.  Every convergence assertion below holds in
$L^p$ of the indicated local norm, for every finite $p$.

\subsection{The cutoff class and covariance bounds}

We use spatial heat cutoffs
\begin{equation}\label{enh:cutoffs}
 S_\varepsilon=\int_{a_0}^{a_1}e^{-a\varepsilon A}\,\mu_\varepsilon(\mathrm da),
 \qquad X_\varepsilon=S_\varepsilon X,
 \qquad 0<a_0<a_1<\infty,
\end{equation}
where $\mu_\varepsilon$ is a probability measure.  The measures may
depend on $\varepsilon$ and need not converge.  A single heat cutoff
is included by taking a point mass.  The parameter $\varepsilon$
is heat time, and the associated length scale is $\sqrt\varepsilon$.
The wider class in Definition~\ref{cur:regularisations} suffices for
weak integrated currents.  Local enhanced distributions require the
covariance-kernel control supplied by \eqref{enh:cutoffs}.

For two such families on the same probability space, let
$C_{\varepsilon,\delta}(z,w)=\mathbb E[X_\varepsilon(z)\otimes
X_\delta(w)]$.  Functional calculus gives
\begin{equation}\label{enh:cross-covariance}
 C_{\varepsilon,\delta}(t,x;s,y)
 =\frac12\iint\left[A^{-1}
 e^{-(|t-s|+a\varepsilon+b\delta)A}\right](x,y)
                 \,\mu_\varepsilon(\mathrm da)\nu_\delta(\mathrm db).
\end{equation}
In particular, all cutoff comparisons below are coupled through the
same white noise.

\begin{lemma}[Uniform local covariance estimates]
\label{enh:covariance-lemma}
For $\rho(z,w)\leq1$, uniformly over \eqref{enh:cutoffs},
\begin{align}
 |C_{\varepsilon,\delta}(z,w)|
 &\leq C\bigl(1+\log_+(\rho(z,w)+\sqrt\varepsilon+\sqrt\delta)^{-1}\bigr),
                                      \label{enh:cov-zero}\\
 |\nabla_x^a\nabla_y^b C_{\varepsilon,\delta}(z,w)|
 &\leq C_{a,b}(\rho(z,w)+\sqrt\varepsilon+\sqrt\delta)^{-a-b},
 \qquad a+b\geq1.                    \label{enh:cov-derivatives}
\end{align}
The kernels and their spatial derivatives converge off the parabolic
diagonal to those of
$C(z,w)=\tfrac12[A^{-1}e^{-|t-s|A}](x,y)$.
On the causal region $t>s$, the corresponding bounds also hold for
time derivatives, a time derivative counting as two orders.  In
coordinates $(x;r,v)$ with $r=t-s$ and $y=x-v$, derivatives in the
centre variable $x$ do not increase the singular order.  The same
assertions hold for the heat kernel, with singular order $2$ in
place of $0$, and order $3$ for its spatial derivative.
\end{lemma}

\begin{proof}
The bundle heat-kernel parametrix, with any prescribed finite number
of derivatives, gives
\[
 |\nabla_x^a\nabla_y^b e^{-uA}(x,y)|
 \leq C_{a,b}u^{-1-(a+b)/2}e^{-d(x,y)^2/(Cu)}
 \qquad(0<u\leq1).
\]
For $u\geq1$ all these norms decrease exponentially.  Integrate this
bound over $u\geq |t-s|+a\varepsilon+b\delta$ in
\eqref{enh:cross-covariance}.  At order zero the integral is
logarithmic, and at positive order $m$ it is bounded by
$C(\sqrt{|t-s|+a\varepsilon+b\delta}+d(x,y))^{-m}$.
This proves the first two assertions.  Off-diagonal convergence
follows from the same integral formula and dominated convergence.

For the centre-derivative assertion, write the leading parametrix
in a fixed chart as a Gaussian in $v$, with covariance given by
the metric at $x$, times a smooth transport amplitude.  A centre
derivative of its exponent produces a factor bounded by a polynomial
in $|v|/\sqrt u$, which a slightly wider Gaussian absorbs
uniformly in $u$.  The
same is true of every parametrix coefficient and of its remainder,
after increasing the expansion order.  This proves the centre
derivative assertion, including the volume-density and bundle-frame
factors.  Differentiation in $r>0$ has parabolic order two.  No claim
of smoothness across $t=s$ is needed for the cutoff covariance.  In the causal
kernels used below its multiplication by $K$ is smooth
away from the parabolic diagonal.
\end{proof}

We will repeatedly use the following elementary Gaussian criterion.
If random distributions in a fixed finite sum of Wiener chaoses have
mixed covariance kernels bounded by $C\rho^{-2a}$, with $2a<4$, and
those kernels converge off the diagonal, then they converge locally
in $L^p(\mathcal C_{\mathfrak s}^{-a-\eta})$ for every $\eta>0$.
Indeed a test at parabolic scale $\lambda$ has second moment at most
$C\lambda^{-2a}$.  Gaussian chaos moment equivalence gives the same
scaling in every finite moment.  A parabolic wavelet grid has
$O(2^{4n})$ elements on a compact set at scale $2^{-n}$.  Using a
moment order greater than $4/\eta$ makes the weighted supremum
summable.  Mixed covariance convergence gives convergence of each
of the finitely many wavelet coefficients below a fixed scale.
The uniformly summable tail then gives norm convergence, using a
slightly smaller regularity loss for the tail bound.  This argument
also shows that the versions take values in the closure of smooth
functions in the stated, slightly weaker, Besov norms.

\subsection{The first two nonlinear levels}

Write $P_\varepsilon(z)=C_{\varepsilon,\varepsilon}(z,z)$ and define
the tensor Wick powers
\[
 W_{2,\varepsilon}=X_\varepsilon^{\otimes2}-P_\varepsilon,
 \qquad
 W_{3,\varepsilon}=X_\varepsilon^{\otimes3}
                -\operatorname{Sym}(P_\varepsilon\otimes X_\varepsilon),
\]
where $\operatorname{Sym}$ denotes the sum over the three pair
contractions.  Let $q:E\otimes(T^*\Sigma\otimes E)\to E$ be smooth,
and put
\begin{align}
 Q_{q,\varepsilon}
 &=q(X_\varepsilon,\nabla X_\varepsilon)
                   -\mathbb E q(X_\varepsilon,\nabla X_\varepsilon),
                                                 \label{enh:Q-def}\\
 Y_{q,\varepsilon}&=KQ_{q,\varepsilon}.
                                                 \label{enh:Y-def}
\end{align}
The time convolution in \eqref{enh:Y-def} extends over the past.  It
is well defined by the exponential decrease of the massive kernel.

\begin{proposition}[Quadratic and cubic fields]
\label{enh:basic-enhancement}
For $0<\kappa<1/16$, jointly on every compact cylinder,
\begin{align}
 X_\varepsilon&\longrightarrow X
                         &&\text{in }\mathcal C_{\mathfrak s}^{-\kappa},
                                                        \notag\\
 W_{2,\varepsilon}&\longrightarrow W_2
                         &&\text{in }\mathcal C_{\mathfrak s}^{-2\kappa},
                                                        \notag\\
 Q_{q,\varepsilon}&\longrightarrow Q_q
                         &&\text{in }\mathcal C_{\mathfrak s}^{-1-2\kappa},
                                                   \label{enh:basic-spaces}\\
 Y_{q,\varepsilon}&\longrightarrow Y_q=KQ_q
                         &&\text{in }\mathcal C_{\mathfrak s}^{1-2\kappa},
                                                        \notag\\
 W_{3,\varepsilon}&\longrightarrow W_3
                         &&\text{in }\mathcal C_{\mathfrak s}^{-3\kappa}.
                                                        \notag
\end{align}
The limits are independent of the cutoff family
\eqref{enh:cutoffs}.  The conclusions hold simultaneously for any
finite list of tensor contractions $q$, and for zeroth-order
quadratic contractions as well.
\end{proposition}

\begin{proof}
Wick's formula gives the following bounds for mixed covariances
\begin{align*}
 |\mathbb E[W_{2,\varepsilon}(z)W_{2,\delta}(w)]|
       &\lesssim (1+\log_+\rho^{-1})^2,\\
 |\mathbb E[W_{3,\varepsilon}(z)W_{3,\delta}(w)]|
       &\lesssim (1+\log_+\rho^{-1})^3,\\
 |\mathbb E[Q_{q,\varepsilon}(z)Q_{q,\delta}(w)]|
       &\lesssim \rho^{-2}(1+\log_+\rho^{-1}).
\end{align*}
Tensor norms are understood, and $\rho=\rho(z,w)\leq1$.
The last line consists of $C\nabla\nabla C$ and
$\nabla C\nabla C$.  Each bound is locally integrable in
parabolic dimension four.  Replace each logarithm by an arbitrarily
small power, apply the Gaussian criterion above, and use the mixed
covariance formula to obtain cutoff-independent convergence.
Parabolic Schauder estimates give the assertion for $Y_q$.
For this last application, split the time convolution into a compact
past interval and its complement.  The latter has summable
exponential bounds in every derivative and every finite moment.
\end{proof}

\begin{remark}\label{enh:no-instantaneous-Q}
The convergence of $Q_q$ is in spacetime. To see why a
fixed-time cutoff limit can fail, use the flat torus and
the harmonic test in Theorem~\ref{cur:sharp-theorem}. Condition
the centred current of the full stationary field on its coexact
modes. Independence and centring remove all other terms. In
\eqref{cur:instant-variance} replace $v_k(t)$ by
$1/(2+2\lambda_k)$ and the heat weight by
$e^{-4\varepsilon(1+\lambda_k)}$. The variance still grows
logarithmically and bounds the full variance from below.
The full current is in the second chaos, so the same fourth
moment and Paley--Zygmund argument rules out tightness.
\end{remark}

\subsection{A compensated critical-kernel estimate}

A first-chaos contraction produces a kernel of order four, equal
to the parabolic dimension.  Subtracting its local zeroth moment
leaves a logarithmic frequency growth.  The next estimate absorbs
that growth into an arbitrarily small loss of regularity.

\begin{lemma}[Logarithmic-order compensated operators]
\label{enh:critical-operator}
Let $B_\varepsilon(z,w)$ be a causal bundle kernel invariant under
time translations, smooth away from
the parabolic diagonal and integrable for each $\varepsilon>0$.
Suppose, in centre and difference coordinates, that
\begin{equation}\label{enh:critical-kernel-estimate}
 |\partial_x^m\partial_{(r,v)}^\ell B_\varepsilon(x;r,v)|
       \leq C_{m,\ell}\rho(r,v)^{-4-|\ell|_{\mathfrak s}}
\end{equation}
locally, uniformly in $\varepsilon$, and that these derivatives
converge away from the diagonal.  Assume smooth integrable bounds
for the remaining kernel.  Choose a smooth cutoff $\chi(z,w)$ equal
to one near the diagonal and supported where spatial parallel
transport $\tau_{y\leftarrow x}:E_x\to E_y$ is defined.  Set
\begin{align}
 M_\varepsilon(z)
   &=\int B_\varepsilon(z,w)\chi(z,w)\tau_{y\leftarrow x}\,\mathrm dw,
                                                 \label{enh:mass-def}\\
 R_\varepsilon f(z)
   &=\int B_\varepsilon(z,w)f(w)\,\mathrm dw-M_\varepsilon(z)f(z).
                                                 \label{enh:compensated-def}
\end{align}
After localisation of both variables to fixed compact cylinders,
for every finite $\alpha$ and every $\eta>0$, the operators
$R_\varepsilon$ converge in operator norm
\begin{equation}\label{enh:critical-mapping}
 \mathcal C_{\mathfrak s}^\alpha
       \longrightarrow\mathcal C_{\mathfrak s}^{\alpha-\eta}.
\end{equation}
Massive tails can be added when the input is controlled in a
corresponding weighted norm.  In the stochastic applications their
moments are estimated separately.  The limiting operator depends
only on the off-diagonal limit kernel
and the chosen $\chi,\tau$.

For a kernel $A_\varepsilon$ invariant under time translations,
replace the right-hand bound by
\[
 \rho^{-3-|\ell|_{\mathfrak s}}(1+\log_+\rho^{-1}).
\]
Then $A_\varepsilon$ converges locally in operator norm from
$\mathcal C_{\mathfrak s}^{\alpha-1}$ to
$\mathcal C_{\mathfrak s}^{\alpha-\eta}$.
\end{lemma}

\begin{proof}
Partition the diagonal kernel into annuli $\rho\asymp2^{-k}$,
$k\geq0$.  In a local frame, replacing parallel transport in the
subtracted term by the identity changes the operator by a smooth
coefficient of uniformly finite size, since $\tau-I=O(\rho)$ makes this
correction integrable, with all centre derivatives.  It suffices to
consider the symbol of the $k$th compensated piece,
\[
 b_{\varepsilon,k}(x;\omega,\xi)
  =\int B_{\varepsilon,k}(x;r,v)
                 (e^{-i(\omega r+\xi\cdot v)}-1)\,\mathrm dr\,\mathrm dv.
\]
For parabolic frequency $|\omega|^{1/2}+|\xi|\asymp2^n$, its
centre derivatives satisfy
\begin{equation}\label{enh:annulus-symbol}
 |\partial_x^m b_{\varepsilon,k}|
        \leq C_m\min\{2^{n-k},1\}.
\end{equation}
When $n\leq k$, use
$|e^{-i(\omega r+\xi\cdot v)}-1|
 \lesssim2^{n-k}+2^{2(n-k)}$.
When $n>k$, the uniform $L^1$ bound of the annular kernel suffices.
After a frequency derivative of parabolic order $j\geq1$, the
corresponding bound is $C2^{-nj}\min\{2^{n-k},1\}$.
For $n\leq k$ this follows from the annular moments.  For $n>k$
integrate the smooth annular kernel by parts.

These estimates also give, for local parabolic Littlewood--Paley
blocks and arbitrary $N$,
\begin{equation}\label{enh:almost-diagonal}
 \|\Delta_m R_{\varepsilon,k}\Delta_n\|_{L^\infty\to L^\infty}
 \leq C_N2^{-N|m-n|}\min\{2^{n-k},1\}.
\end{equation}
One way to verify this estimate is to insert the two block kernels,
rescale the frequency annulus to unit size, and integrate by parts
in the frequency variable to bound the resulting kernel in $L^1$.
Off-diagonal block interactions require centre frequencies of size
$2^{\max(m,n)}$.  Repeated centre differentiation in
\eqref{enh:annulus-symbol} gives the displayed decay.  Smooth localisation factors satisfy the same centre-derivative
bounds and preserve these estimates.

Summing over the annuli gives
\[
 \sum_{k\geq0}\min\{2^{n-k},1\}\leq n+2.
\]
Consequently
\begin{equation}\label{enh:log-frequency}
 \|\Delta_m R_\varepsilon f\|_\infty
 \leq C_N\sum_{n\geq0}2^{-N|m-n|}(n+2)\|\Delta_nf\|_\infty.
\end{equation}
Since $\sup_n(n+2)2^{-\eta n}<\infty$, this proves
\eqref{enh:critical-mapping}.  It also proves operator-norm
convergence.  First discard input frequencies $n>N$, using the
small factor $(n+2)2^{-\eta n}$.  For the finitely many remaining
frequencies, the annuli $k>K$ contribute at most $C2^{N-K}$.
On the finitely many annuli left over, the kernel and its needed
derivatives converge uniformly.  Taking these limits in this order proves convergence using only
the stated kernel bounds.

For $A_\varepsilon$ the annular $L^1$ size is
$C(k+1)2^{-k}$.  Integration by parts when $n>k$ and direct summation
when $n\leq k$ give an operator symbol bounded at frequency $2^n$
by $C(n+2)2^{-n}$, with the same off-diagonal estimates.  This
proves its stated one-order gain with an arbitrary small loss and
the same convergence argument applies.
\end{proof}

\subsection{The third-chaos estimate}

Let $p:E\otimes(T^*\Sigma\otimes E)\to E$ be another smooth
contraction.  Denote by
\[
 T_{p,q,\varepsilon}
   =\operatorname{Proj}_3 p(X_\varepsilon,\nabla Y_{q,\varepsilon})
\]
the projection onto the third homogeneous Wiener chaos.  The full
renormalised product also contains the first-chaos terms identified
below.

\begin{lemma}[The two-vertex contraction graphs]
\label{enh:third-chaos}
For every $\eta>0$, $T_{p,q,\varepsilon}$ converges locally in
$L^p(\mathcal C_{\mathfrak s}^{-\eta})$, for all finite $p$.
Its limit is the same for all cutoff families
\eqref{enh:cutoffs}.
\end{lemma}

\begin{proof}
Fix a sufficiently small $d>0$.  In all estimates below replace
$1+\log_+\rho^{-1}$ by $C_d\rho^{-d}$.  The covariance of two
third-chaos trees is a sum of the six pairings joining their three
noise leaves.  Let $z,z'$ be the roots and $u,v$ their respective
inner vertices.  Each differentiated heat kernel has order $3$.

If the two outer leaves are paired, the other two pairings have
absolute value at most
\[
 \rho(z,z')^{-d}\iint
 \rho(z,u)^{-3}\rho(z',v)^{-3}\rho(u,v)^{-2-2d}
                    \,\mathrm du\,\mathrm dv
 \lesssim\rho(z,z')^{-3d}.
\]
For the inequality, twice use the parabolic convolution bound
$\rho^{-a}*\rho^{-b}\lesssim\rho^{-(a+b-4)}$ when
$a,b<4<a+b$, with smooth tail terms understood.

In each remaining pairing one outer leaf is paired with a leaf at
the opposite inner vertex.  The bound is
\begin{equation}\label{enh:cross-graph}
 \iint\frac{\mathrm du\,\mathrm dv}
 {\rho(z,u)^3\rho(z',v)^3
  \rho(z,v)^a\rho(z',u)^b\rho(u,v)^c},
\end{equation}
where, including the case with $a,b$ exchanged,
\[
 (a,b,c)=(d,d,2+d),\quad(d,1+d,1+d),\quad(1+d,1+d,d).
\]
The two derivatives at the inner vertices give exactly this list.
In every case $a+b+c=2+3d$.  The integral in
\eqref{enh:cross-graph} is at most
$C_d\rho(z,z')^{-3d}$.

To estimate \eqref{enh:cross-graph}, rescale by $R=\rho(z,z')$
so that the roots have distance one, and separate collisions of
integration vertices from escape to infinity.  A single
integration vertex has exponent $3$, $a$, $b$ or $c$, all less than
$4$.  A two-vertex cluster at either root has exponent
$3+a+c$ or $3+b+c$, both less than $8$.  A collision $u=v$ away
from the roots has exponent $c<4$.  At infinity the simultaneous
scaling exponent is $8+3d>8$.  When only $u$ or only $v$ escapes,
the respective exponent is $3+b+c>4$ or $3+a+c>4$.
For the remaining region $u,v$ far from the roots but close to each
other, integrating their difference up to the distance to the
roots again gives the simultaneous exponent $8+3d$.
Splitting these regions into dyadic annuli gives convergent
geometric series.  The rescaling contributes $R^{-3d}$.
These checks work in every chart, while the massive tails are
smooth and integrable.

The bounds are uniform for mixed cutoff covariances.  All proper
collisions are integrable for fixed $z\ne z'$, so dominated
convergence proves off-diagonal covariance convergence.  The
Gaussian criterion with $a=3d/2$, and then sufficiently small $d$,
proves the assertion.
\end{proof}

\subsection{Keeping the first chaos and subtracting a local mass}

The first-chaos terms are determined by two contraction kernels.
In local orthonormal frames write
\[
 p(X,\nabla Y)^r=p^r_{aid}X^a\nabla_iY^d,
 \qquad q(X,\nabla X)^e=q^e_{bjc}X^b\nabla_jX^c.
\]
With $C_\varepsilon=C_{\varepsilon,\varepsilon}$, put
\begin{align}
 A_{p,q,\varepsilon}^{\,r}{}_{jc}(z,w)
 &=p^r_{aid}(x)(\nabla_{x_i}K)^d{}_e(z,w)
                  q^e_{bjc}(y)C_\varepsilon^{ab}(z,w),
                                             \label{enh:A-contraction}\\
 B_{p,q,\varepsilon}^{\,r}{}_{b}(z,w)
 &=p^r_{aid}(x)(\nabla_{x_i}K)^d{}_e(z,w)
                  q^e_{bjc}(y)(\nabla_{y_j}C_\varepsilon)^{ac}(z,w).
                                             \label{enh:B-contraction}
\end{align}
All indices are contracted tensorially, so these formulas define
global bundle kernels.  Choose the cutoff and spatial parallel
transport in \eqref{enh:mass-def} to be invariant under simultaneous
time translations of $z$ and $w$.  Define $M_{p,q,\varepsilon}$ from
$B_{p,q,\varepsilon}$ with these same choices at every occurrence
of the contraction.  It is then a time-independent smooth
endomorphism on $\Sigma$.

\begin{theorem}[The renormalised derivative response]
\label{enh:third-order-theorem}
Let $0<\kappa<1/16$.  The distributions
\begin{equation}\label{enh:Z-def}
 Z_{p,q,\varepsilon}
   =p(X_\varepsilon,\nabla Y_{q,\varepsilon})
                           -M_{p,q,\varepsilon}X_\varepsilon
\end{equation}
converge, jointly with \eqref{enh:basic-spaces}, in
$L^p(\mathcal C_{\mathfrak s}^{-3\kappa})$ on compact cylinders,
for all finite $p$.  Their limits are independent of
\eqref{enh:cutoffs}.  The counterterm is multiplication by a smooth
endomorphism, and
\begin{equation}\label{enh:mass-growth}
 \|M_{p,q,\varepsilon}\|_{C^m(\Sigma)}
          \leq C_m(1+\log(1/\varepsilon)),\qquad 0<\varepsilon\leq1/2.
\end{equation}
Changing the fixed transport or cutoff changes the limiting product
by a finite smooth endomorphism times $X$.
\end{theorem}

\begin{proof}
Wick's formula, remembering the centring already present in $Y_q$,
gives the exact decomposition
\begin{equation}\label{enh:full-chaos-decomposition}
 p(X_\varepsilon,\nabla Y_{q,\varepsilon})
 =T_{p,q,\varepsilon}
       +A_{p,q,\varepsilon}\nabla X_\varepsilon
       +B_{p,q,\varepsilon}X_\varepsilon.
\end{equation}
The first contraction pairs the outer $X$ with the undifferentiated
inner $X$.  The second pairs it with the differentiated inner $X$.
There are no other contractions, since the inner pair has already
been removed by \eqref{enh:Q-def}.

Lemma~\ref{enh:covariance-lemma} gives all the hypotheses of
Lemma~\ref{enh:critical-operator} since $A_{p,q,\varepsilon}$ has order
$3$ with a logarithm, and $B_{p,q,\varepsilon}$ has order $4$.
For fixed $\varepsilon$, the latter is integrable at the diagonal,
because $\nabla C_\varepsilon$ is spatially smooth and $\nabla K$
is locally integrable.  The same lemma therefore gives
\[
 A_{p,q,\varepsilon}\nabla X_\varepsilon\longrightarrow A_{p,q}\nabla X,
 \qquad
 (B_{p,q,\varepsilon}-M_{p,q,\varepsilon})X_\varepsilon
                                      \longrightarrow R_{p,q}X
\]
in any negative regularity, after choosing sufficiently small
regularity losses for $X$ and for the operators.  Localisation of
the infinite past is justified by the exponential tail estimates
as before.  Combine this with Lemma~\ref{enh:third-chaos} in
\eqref{enh:full-chaos-decomposition}.

For \eqref{enh:mass-growth}, use the sharper bound
$|B_{p,q,\varepsilon}(z,w)|
 \lesssim\rho(z,w)^{-3}(\rho(z,w)+\sqrt\varepsilon)^{-1}$.
Its integral over $\rho\leq1$ is at most
$C\int_0^1(r+\sqrt\varepsilon)^{-1}\,\mathrm dr$.
Centre derivatives satisfy the same estimate.  Finally, the
difference between two choices of cutoff and transport vanishes
to positive order at the diagonal.  Its contraction against the
limiting order-four kernel is therefore integrable, with all centre
derivatives.  This proves the final assertion.
\end{proof}

\begin{remark}\label{enh:local-not-total-wick}
The limit in Theorem~\ref{enh:third-order-theorem} contains the
finite first-chaos terms $A_{p,q}\nabla X+R_{p,q}X$.
Deleting the entire first chaos would produce a different,
generally nonlocal modification of the equation.  The counterterm
used here is local in the evolving field.  No assertion is made at
this stage that its finite part is a finite-jet function of the
background geometry, or that it is the finite part selected by
gauge covariance of a nonlinear equation.
\end{remark}

\subsection{Solution jets and compatible two-noise products}

Let $v$ be a smooth, possibly time-dependent section of the pullback
of $E$ to $\mathbb R\times\Sigma$, with bounded derivatives, and set
\begin{equation}\label{enh:Psi-def}
 \Psi_{q,v,\varepsilon}
 =K\{q(v,\nabla X_\varepsilon)+q(X_\varepsilon,\nabla v)\}.
\end{equation}
Either of the two terms can be retained separately.  In particular
the first term gives the symbol $\mathcal I(\mathbf1\,\nabla X)$
when $v$ realises a degree-zero solution jet.  For jet families on a fixed working cylinder, extend the local jet
realisations to the past using fixed smooth cutoffs.  Their mixed
parameter and spacetime derivatives are then bounded uniformly on
compact parameter sets.  The massive kernel makes the corresponding
tail integrals finite.

\begin{proposition}[The jet response uses the same counterterm]
\label{enh:jet-enhancement}
For $0<\kappa<1/16$,
\begin{align}
 \Psi_{q,v,\varepsilon}&\longrightarrow\Psi_{q,v}
             &&\text{in }\mathcal C_{\mathfrak s}^{1-\kappa},
                                                       \notag\\
 U_{p,q,v,\varepsilon}
   :=p(X_\varepsilon,\nabla\Psi_{q,v,\varepsilon})
                         -M_{p,q,\varepsilon}v
 &\longrightarrow U_{p,q,v}
             &&\text{in }\mathcal C_{\mathfrak s}^{-2\kappa}.
                                             \label{enh:jet-convergence}
\end{align}
The conclusions hold in every finite moment, independently of
\eqref{enh:cutoffs}, and locally uniformly with all parameter
derivatives for smooth finite-dimensional families $v_\lambda$
whose mixed parameter and spacetime derivatives are uniformly
bounded on $K\times\mathbb R\times\Sigma$ for every compact
parameter set $K$.
\end{proposition}

\begin{proof}
Schauder estimates give the first assertion.  More explicitly, the
noise kernel of $\nabla\Psi_{q,v}$ is a convolution of an order-three
kernel with an order-three kernel, plus a smoother term.  The
parabolic convolution bound makes it an order-two kernel, with
smooth massive tails.  Its covariance with itself or with $X$ is
therefore bounded by $C(1+\log_+\rho^{-1})$.  Wick's formula shows
that the centred product
\[
 p(X_\varepsilon,\nabla\Psi_{q,v,\varepsilon})
       -\mathbb E p(X_\varepsilon,\nabla\Psi_{q,v,\varepsilon})
\]
converges in every strictly negative parabolic regularity, by the
same mixed-covariance argument as for $W_2$.

The contraction formulas identify its expectation as
\begin{equation}\label{enh:jet-mean}
 \mathbb E p(X_\varepsilon,\nabla\Psi_{q,v,\varepsilon})
    =A_{p,q,\varepsilon}\nabla v+B_{p,q,\varepsilon}v.
\end{equation}
Subtracting the same $M_{p,q,\varepsilon}v$ as in
\eqref{enh:Z-def} leaves a quantity converging to
$A_{p,q}\nabla v+R_{p,q}v$ by
Lemma~\ref{enh:critical-operator}.  This proves
\eqref{enh:jet-convergence}, including compatibility of the
counterterms under replacement of an inner noise leaf by a
solution jet.  Parameter derivatives act only on $v$.  The assumed bounds on
mixed derivatives make the local estimates and the exponentially
decaying past-tail bounds uniform on compact parameter sets.
Applying these estimates at arbitrarily high parameter derivative
orders, followed by local Sobolev embedding in the parameters,
proves the final assertion.
\end{proof}

\subsection{Derivative placement and pointed bounds}

Products with the derivative on the rough factor are defined by
the covariant Leibniz rule.  Suppress tensor contractions for a
moment.  Since $X\in\mathcal C_{\mathfrak s}^{-\kappa}$ and
$Y_q\in\mathcal C_{\mathfrak s}^{1-2\kappa}$, the ordinary product
$X\otimes Y_q$ exists.  Define
\begin{equation}\label{enh:reverse-derivative}
 ((\nabla X)\otimes Y_q)^{\mathrm{ren}}
   =\nabla(X\otimes Y_q)-(X\otimes\nabla Y_q)^{\mathrm{ren}},
\end{equation}
where the second term is constructed componentwise by
Theorem~\ref{enh:third-order-theorem}.  Smooth coefficient
derivatives in a contracted Leibniz rule multiply the already
defined product $X\otimes Y_q$.
At cutoff level \eqref{enh:reverse-derivative} adds the opposite
local mass counterterm to the reversed derivative product.  The
two derivative placements therefore use one local renormalisation
convention.

\begin{proposition}[Pointed derivative estimates]
\label{enh:pointed-bound}
The global distribution in \eqref{enh:reverse-derivative} converges
in $\mathcal C_{\mathfrak s}^{-1-\kappa}$, with an arbitrarily small
additional loss if needed.  For a base point $z$, however, put
$Y_{q,z}(w)=Y_q(w)-\tau_{y\leftarrow x}Y_q(z)$ near $z$.
Then the renormalised pointed product satisfies
\begin{equation}\label{enh:pointed-test}
 \left|\left\langle((\nabla X)\otimes Y_{q,z})^{\mathrm{ren}},
                         \varphi_z^\lambda\right\rangle\right|
 \leq C\lambda^{-3\kappa},\qquad 0<\lambda\leq1,
\end{equation}
uniformly over bounded test families and base points in compact
sets.  The random constant has every finite moment.  The pointed
fields converge in this bound if the exponent is weakened by any
positive amount.  The analogous statement for $\Psi_{q,v}$ has
exponent $-2\kappa$.
\end{proposition}

\begin{proof}
Continuity of multiplication
$\mathcal C^{-\kappa}\times\mathcal C^{1-2\kappa}
 \to\mathcal C^{-\kappa}$ proves the global assertion from
\eqref{enh:reverse-derivative}.
For the pointed bound we need the gain from a vanishing factor.
If $f\in\mathcal C^{-a}$, $g\in\mathcal C^b$, $0<a<b<1$, and
$g(z)=0$, then
\[
 |\langle fg,\varphi_z^\lambda\rangle|
       \leq C\|f\|_{\mathcal C^{-a}}
              \|g\|_{\mathcal C^b}\lambda^{b-a}.
\]
For blocks below scale $\lambda$ this uses
$\sup_{B(z,\lambda)}|g|\lesssim\lambda^b$.  For finer blocks the
resonant sum is
\[
 \sum_{2^{-n}\leq\lambda}2^{-n(b-a)}\lesssim\lambda^{b-a}.
\]
The other two paraproduct sums obey the same bound.  This also
proves the estimate with a derivative on the test function, with
one power of $\lambda$ lost.

Apply this with $a=\kappa$, $b=1-2\kappa$ and
$g=Y_{q,z}$.  The derivative of $X\otimes Y_{q,z}$ has the bound
$\lambda^{-3\kappa}$.  The other term in the Leibniz identity is
$X\otimes\nabla Y_q$, already in
$\mathcal C_{\mathfrak s}^{-3\kappa}$, together with the smooth
transport correction.  Parallel transport has vanishing covariant
first derivative on the diagonal, so this correction has a better
bound.  Mere smooth boundedness would also suffice for the negative
target exponent.  This proves \eqref{enh:pointed-test}.
Difference estimates follow from the same bilinear bounds and the
convergence already proved.  Replacing $1-2\kappa$ by $1-\kappa$
and using Proposition~\ref{enh:jet-enhancement} proves the jet case.
\end{proof}

\subsection{The finite analytic enhancement}

For a finite list of the tensor contractions in the Yang--Mills
quadratic and cubic terms, the preceding results give a joint,
cutoff-independent enhancement consisting of
\begin{equation}\label{enh:finite-data}
 \bigl(X,W_2,Q_q,Y_q,W_3,Z_{p,q},
                 \Psi_{q,v},U_{p,q,v}\bigr),
\end{equation}
with the derivative placements supplied by
\eqref{enh:reverse-derivative} and the pointed bounds
\eqref{enh:pointed-test}.  The smooth jet families $v$ represent the coefficient multiplying
$\nabla X$ in the singular fixed point and are therefore included
in the enhancement.  All estimates use finitely many coefficient and
geometric seminorms, and are uniform on bounded smooth families
of these data.

For $E=T^*\Sigma\otimes\operatorname{ad}P$ and
$L=d_B^*d_B+d_Bd_B^*$, the tensor contractions are global on any
principal bundle.  No topological trivialisation of $P$ and no
coexact decomposition is used.  A simultaneous bundle isometry of
$A,\nabla,p,q$, the noise and the chosen transport sends every
formula above to the corresponding formula for the transformed
data.  This gives joint gauge naturality under transformation of
the reference connection.  It does not identify the laws produced
by two different references held fixed in two nonlinear equations.

Two separate mathematical steps connect
\eqref{enh:finite-data} with dynamics.  Theorem~\ref{mod:restricted-model}
embeds these products and their jet replacements into an admissible
bundle model on the equation's working sectors, including its
reexpansion precision defects and the identities for both heat
kernel types.  Together with the singular fixed point and the affine
counterterm calculation, this gives the fixed-reference continuum
equation in Theorem~\ref{thm:fixed-reference-continuum}.
Sections~\ref{sec:gauge-noise-transport}--\ref{rft:section}
identify its finite normalisation under a predictable nonlinear
gauge and a change of reference.  That argument uses the
equation-generated enhancement after Yang--Mills contraction.  The comparison requires the first-chaos contractions as well
as the third-chaos terms.

This distinction is also necessary when invoking general theorems.
The analytic BPHZ theorem of Chandra--Hairer~\cite{ChandraHairer2018}
uses convolution kernels
and spatially stationary noise in its stated hypotheses
(Definition~2.7 and Definition~2.17 of their paper).  The
Hairer--Steele formulation~\cite{HairerSteele2023} likewise assumes
translation-stationary random models in Definition~2.27 of
arXiv:2301.10081v3.  Hairer--Singh~\cite{HairerSingh2023}
develop the bundle
algebra and deterministic analysis, but explicitly describe a
general stochastic convergence theorem of that scope as a desired
extension before their equation-specific stochastic estimates in
Section~16.2.1.  The estimates above prove convergence of the listed enhanced
distributions directly on the bundle.

The stationary construction also separates the initial condition
from the singular stochastic products.  A convolution started from
zero has covariance
\[
 \tfrac12 A^{-1}
       \bigl(e^{-|t-s|A}-e^{-(t+s)A}\bigr).
\]
On every time interval bounded away from zero, the second term is
smooth and all arguments above apply.  The initial surface is
handled by the stationary decomposition
$X(t)+e^{-tA}(a_0-X(0))$ and the weighted bounds in
Theorems~\ref{thm:singular-local} and
\ref{thm:fixed-reference-continuum}.  Interior enhancement estimates
alone would not give that boundary statement.

\subsection{Assembly of the model on the equation's working sectors}
\label{mod:assembly}

The local equation uses a restricted model whose retained degrees
are distinct from the jet precision.  We retain the solution
sector below $\gamma=3/2$, the nonlinear forcing sector below
$\bar\gamma=1/2-\kappa$, their reexpansion descendants and jet
decorations, and the planted integrations of those forcing
symbols.  We use separate planted kernel types $K$ and $\nabla K$
of abstract orders $\beta$ and $\beta-1$, as in Section~14
of~\cite{HairerSingh2023}.  Their solution and derivative
components are retained below $\gamma$ and $\gamma-1$,
respectively.  No exact abstract differentiation map on curved
jet realisations is assumed.  The planted outputs above those
thresholds are not fed back into new nonlinear products.  This restriction to the sectors used by the equation follows the
same principle as~\cite{HairerSingh2023}, Proposition~16.10.

Use the nonresonant abstract heat order
$\beta=2-\vartheta$, where $0<\vartheta<\kappa<1/16$, and assign
$|\Xi|=-\beta-\kappa$.  The actual kernel still gains two analytic
orders.  Choose $\vartheta$ outside the finitely many resonances
of the retained degrees.  A sufficiently large nonintegral jet
precision, for example $D=15/2$ with an arbitrarily small generic
perturbation if necessary, is used in the construction.  We can
then restrict to a common working precision greater than $4$.
The precision of a product is understood recursively, as in
Section~12.6 of~\cite{HairerSingh2023}.  It is not identified with
the precision of a single jet.

The noise is intrinsic and additive.  Its abstract generator is
a trivial scalar line, realised as the $E$-valued distribution
$\Xi$, with $\Pi_p\Xi=\Xi$ and $\Gamma_{q,p}\Xi=\Xi$.
The rule contains the source $\Xi$ itself, without an arbitrary
coefficient-jet edge at that node.  The noise is outside the
nonlinear map.  Normalisation of this additive rule does not add
such an edge.  Both $K\Xi$ and $\nabla K\Xi$ have negative
working degree, no $J$ or $E$ correction, and a basepoint-independent
realisation.  This convention does not claim a model theorem for
an arbitrary multiplicative noise coefficient.

\paragraph{Tensor response families.}
All constructions in Section~\ref{enh:section} are polarised before
contracting tensor indices.  On each member of a finite trivialising
cover choose a frame, extend its elements smoothly using a cutoff,
and construct the response and its enhanced product for each such
element.  Scalar coefficients of a general smooth section can then
be pulled through a kernel by a commutator.  This gives a finite
list of response tensors.  It does not require a global frame of
$E$, or commutation of a matrix-valued coefficient with the bundle
heat kernel.

Moving a coefficient through a heat kernel produces a commutator.
When the coefficient is a jet remainder, its order of vanishing
must become the corresponding power of the testing scale.  The
following estimate gives this power for both kernel types.

\begin{lemma}[Jet commutators and their pointed remainder]
\label{mod:jet-commutator}
For $\sigma\in\{1,2\}$ put $T_1=\nabla K$ and $T_2=K$, and let
$f\in\mathcal C_{\mathfrak s}^{-1-a}$, where $0<a<1$.
Localise all kernels to a fixed compact cylinder.  Smooth tails can be added separately.  For a smooth scalar
coefficient $v$, the commutator
\[
 [T_\sigma,v]f(z)
   =\int T_\sigma(z,w)(v(w)-v(z))f(w)\,\mathrm dw
\]
is interpreted by the kernel acting on the distribution $f$ and
belongs to $\mathcal C_{\mathfrak s}^{\sigma-a}$.  Its norm is bounded
by finitely many smooth norms of $v$ times
$\|f\|_{\mathcal C^{-1-a}}$.

Suppose $r$ has zero parabolic jets of orders less than the positive
integer $N$ at $q$.  Then $[T_\sigma,r]f$ has pointed Taylor
coefficients of integer orders less than $N+\sigma-1$ at $q$,
defined by convergent weighted kernel integrals and, when
$\sigma=2$, the value $(Kf)(q)$.  Write
\[
 h_\sigma=[T_\sigma,r]f
       -\mathcal T_q^{<N+\sigma-1}[T_\sigma,r]f.
\]
Let $\|\cdot\|_{\sigma-a;q,\lambda}$ be the usual
$\mathcal C_{\mathfrak s}^{\sigma-a}$ norm after rescaling
$B_{\mathfrak s}(q,\lambda)$ to a unit ball.  Thus, for
$\sigma=1$, it is equivalent to
$\|h\|_\infty+\lambda^{1-a}[h]_{\mathcal C^{1-a}}$.  For $\sigma=2$ it also includes
$\lambda\|\nabla h\|_\infty$ and the corresponding top
H\"older seminorm.  Then
\begin{equation}\label{mod:scaled-commutator}
 \|h_\sigma\|_{\sigma-a;q,\lambda}
 \leq C\lambda^{N+\sigma-1-a}\|f\|_{\mathcal C^{-1-a}},
 \qquad 0<\lambda\leq1.
\end{equation}
The constant is uniform for bounded smooth families of $r$.
This statement concerns pointed Taylor coefficients.  It does not
assert higher classical regularity in a neighbourhood of $q$.

If $G_\sigma\in\mathcal C_{\mathfrak s}^{1-\sigma-b}$ with
$0<b<1-a$, then $G_\sigma h_\sigma$ is a classical product and
\begin{equation}\label{mod:commutator-product}
 |\langle G_\sigma h_\sigma,\varphi_q^\lambda\rangle|
 \leq C\lambda^{N-a-b}
          \|G_\sigma\|_{\mathcal C^{1-\sigma-b}}
          \|f\|_{\mathcal C^{-1-a}}.
\end{equation}
All statements are locally Lipschitz in the displayed data.
\end{lemma}

\begin{proof}
The difference $v(w)-v(z)$ improves the kernel of $T_\sigma$
by one order.  Its centre derivatives obey the same improvement.
The resulting kernel gains $\sigma+1$ orders and maps
$\mathcal C^{-1-a}$ to $\mathcal C^{\sigma-a}$ by the dyadic Schauder
estimate.  This proves the first assertion.

For the pointed estimate, decompose the kernel into annuli centred
at $q$.  On an annulus of radius $R$, differentiation to parabolic order
$j<N+\sigma-1$ and multiplying by $r(w)$ gives, when paired
with $f$, a bound $CR^{N+\sigma-1-j-a}$.  Its sum as
$R\downarrow0$ converges.  In differentiating $rT_\sigma f$,
all terms vanish for $\sigma=1$.  For $\sigma=2$ the only
additional terms, at order $N$, are derivatives of $r$ of that
order times the well-defined continuous value $(Kf)(q)$.
These formulas define the claimed Taylor coefficients.

For $z\in B_{\mathfrak s}(q,\lambda)$, split the kernel at radius
$2\lambda$.  In the near part,
$|r(w)-r(z)|\lesssim\lambda^{N-1}\rho(z,w)$, and the
order-$(\sigma+1)$ Schauder estimate, rescaled to radius $\lambda$, gives
the right side of \eqref{mod:scaled-commutator}.
In the far part subtract the Taylor polynomial in $z$ through
order $N+\sigma-2$.  An annulus of radius $R\geq\lambda$ contributes at
most $C\lambda^{N+\sigma-1}R^{-a}$.  Thus
\[
 \lambda^{N+\sigma-1}\sum_{R=2^{-j}\geq\lambda}R^{-a}
       \lesssim\lambda^{N+\sigma-1-a}.
\]
Differentiating on that far part and interpolating to order
$\sigma-a$ gives its scaled norm in
\eqref{mod:scaled-commutator}.  The same bounds apply to the
subtracted near-scale Taylor coefficients.  A formulation using
parabolic Taylor monomials gives the same calculation, since the
$\ell$th term has kernel $(w-z)^\ell T_\sigma(z,w)$, gains
$\sigma+|\ell|_{\mathfrak s}$ orders, and is multiplied by a derivative
of $r$ vanishing to order $N-|\ell|_{\mathfrak s}$.
The Taylor-remainder kernel gains $N+\sigma$ orders.  These descriptions
also show that smooth bundle transport and coordinate corrections
have the same or better estimates.

The local paraproduct estimate gives
\[
 |\langle G_\sigma h_\sigma,\varphi_q^\lambda\rangle|
 \leq C\lambda^{1-\sigma-b}
      \|G_\sigma\|_{\mathcal C^{1-\sigma-b}}
      \|h_\sigma\|_{\sigma-a;q,\lambda}.
\]
Insert \eqref{mod:scaled-commutator} to get
\eqref{mod:commutator-product}.  Applying the same linear and
bilinear estimates to differences proves the final assertion.
\end{proof}

\paragraph{Inner jet remainders.}
For a fixed first-order response $\Psi=Kf$ and its enhanced
product $U=(X\nabla\Psi)^{\rm ren}$, use the same local
counterterm for the scalar coefficient $v$.  At each cutoff,
and therefore in the limit,
\begin{equation}\label{mod:response-commutator}
 (X\nabla K(vf))^{\rm ren}
                 =vU+X[\nabla K,v]f.
\end{equation}
The last product is classical.  For the Gaussian jet response
$f=DX$, take $a=\kappa$, $b=\kappa$.  For an inner variation of
$Y=KQ$, take $f=Q$, $a=2\kappa$, $b=\kappa$.
Thus a jet remainder vanishing to order $N$ produces respective
precision errors $N-2\kappa$ and $N-3\kappa$, after the
corresponding far-response Taylor jets are included in the
reexpansion.  For the reversed placement write $X_1=\nabla X$.
The exact coefficient identity is instead
\begin{equation}\label{mod:reverse-commutator}
 (X_1K(vf))^{\rm ren}
       =v(X_1Kf)^{\rm ren}+X_1[K,v]f.
\end{equation}
The last product is classical by the $\sigma=2$ case of the
lemma since its exponents are $-1-b$ and $2-a$, whose sum is
$1-a-b>0$.  This proves the reverse-placement precision estimate
without differentiating an abstract reexpansion map.

One additional Taylor coefficient is essential in this case.
With $Y=Kf$, the identity
\begin{equation}\label{mod:top-K-jet}
 \mathcal T_q^{<N+1}K(rf)
 =\mathcal T_q^{<N+1}[K,r]f
    +\mathcal T_q^{<N+1}\bigl(r\,\tau_{\cdot\leftarrow q}Y(q)\bigr)
\end{equation}
follows because $r(Y-\tau Y(q))$ has pointed order $N+1-a>N$.
The last term can contain a degree-$N$ polynomial.  After its
subtraction, the first term in \eqref{mod:reverse-commutator}
uses the pointed product $X_1(Y-\tau Y(q))$, whose bound is
$\lambda^{-a-b}$ by Proposition~\ref{enh:pointed-bound}.
Multiplication by $r$ and the $\sigma=2$ commutator remainder
therefore both give $\lambda^{N-a-b}$.  The top polynomial in
\eqref{mod:top-K-jet} must be retained whenever the prescribed
jet truncation includes degree $N$.

In a frame, derivatives of the coefficient or of the frame add
zeroth-order sources to $f$.  Their heat responses gain an extra
order and their products with $X$ are classical.  These additional sources extend the scalar commutator identities
to tensor coefficients.  Root coefficient remainders
multiply $X$, $W_2$, $Q$, $W_3$ or $Z$ directly, giving the
corresponding pointed power by multiplication by a smooth
function vanishing to order $N$.

For completeness, moving a smooth scalar multiplier through a
noise convolution has the analytic identity
\begin{equation}\label{mod:noise-coefficient}
 K(r\Xi)=rX-K\bigl([\partial_t+A,r]X\bigr).
\end{equation}
For a scalar coefficient, or componentwise in a finite tensor
frame, $[\partial_t+A,r]$ has spatial order at most one.  Its
coefficients contain at most two derivatives of $r$.  Formula
\eqref{mod:noise-coefficient} follows by applying $\partial_t+A$.  The massive past convolution, or a compact localisation with a
smooth boundary term, fixes the inverse.  This identity is useful
for localisation but does not introduce independent weighted-noise
generators into our rule.  If it is used inside a stochastic
product, all induced Wick and local contractions must be retained.  The
local prescription below is not a prescription for
arbitrary multiplicative-noise equations.  Bundle chart changes
do not create this issue because the transformation of the noise at the
inner endpoint cancels the inverse transformation of the bundle
kernel at that endpoint.  Localisation cutoffs may be kept in the
test functions and kernels.

\paragraph{A coefficient-compatible subtraction convention.}
When a nonlinear contraction is regarded as a variable tensor
coefficient, its value inside \eqref{enh:mass-def} is transported
from the root before defining the local subtraction tensor.
This is the coefficient-frozen convention.  Its difference from
the convention with the actual inner coefficient at $y$ has a
factor $O(d(x,y))$ against an order-four kernel.  The difference
therefore has a cutoff-independent limit in every $C^m$ norm.
Replacing the corresponding finite mass term in
Theorem~\ref{enh:third-order-theorem} implements this convention
without changing any estimate.  With it, multiplication of an
inner coefficient by $v$ multiplies its local subtraction by
$v(z)$, so \eqref{mod:response-commutator} is an exact identity.
For the parallel bracket and metric contractions of Yang--Mills
the two conventions agree under the compatible transports.

\begin{theorem}[A convergent admissible model on the working sectors]
\label{mod:restricted-model}
For the intrinsic additive-noise rule, the massive bundle
Laplacian and the heat cutoffs of Section~\ref{enh:section}, the finite analytic enhancement,
polarised over the tensor response families and with the
coefficient-compatible local subtractions just described,
generates admissible typed bundle models on the working
sectors specified above.  These restricted models converge locally
in every finite moment in the model norms required by the singular
fixed point.  Their limits are independent of the heat-mixture
cutoffs \eqref{enh:cutoffs}.

The model bounds control the bundle precision defect
$\Pi_q\Gamma_{q,p}-\Pi_p$, which may be nonzero.  The two kernel types have their own canonical jet
subtractions.  As in the paired formulation of
\cite[Section~14]{HairerSingh2023}, the derivative is taken on the
kernel. The assertion concerns only the products in the working
sectors, with the local identities of
Subsection~\ref{subsec:model-conventions}.
\end{theorem}

\begin{proof}
We construct the maps on the required spaces directly. We use the
analytic model bounds and the kernel realisation of
\cite[Definitions~4.13 and~7.7]{HairerSingh2023}.
The projected product and integration identities below are
required of the actual maps $\Gamma_{q,p}$ of each model. There
is no cocycle assumption on these maps. The use of this convention
in the analytic estimates is specified below.

\emph{Spaces and jets.}
Take $D=15/2$ and use radial Taylor representatives of jets
through degree seven in normal coordinates and parallel frames,
cut off smoothly outside a smaller normal neighbourhood. Denote
realisation by $R_p$ and reexpansion by $Q_{<D}j_qR_p$. Allow
one coefficient jet per vertex, with values in the bundle of
multilinear maps from the remaining ordered slots to the output.
A vertex with only jet inputs is represented by a single jet of
the output. Several jets at one vertex are combined by taking the
jet of their tensor product and the indicated contractions.
For homogeneous jets of total degree at most seven this is exact
near their common centre, by the radial polynomial formula.
When the total exceeds seven the projected jet vanishes and the
discarded product vanishes to order eight. This convention gives
a single degree-zero bundle for each output type. Tensor products
with free slots can be retained before the final contraction.

Start with exact scalar generators $\Xi,X,X_1$ realised by the
additive noise, its massive convolution and its covariant
derivative, respectively. Their reexpansion is the identity.
Both $X_1=\nabla_B X$ and $\Xi=(\partial_t+A)X$ are
determined by the enhanced data. We use the full massive kernel
for $X$ and reserve the two abstract integration maps for the
nonlinear forcing. Write $J$ for a coefficient jet and suppress contractions.
The first forcing spaces have representatives
\[
 J,\quad JX,\quad JX_1,\quad JW_2,\quad JQ,\quad JW_3,
\]
where $Q$ at free indices denotes the centred pair
$X\otimes X_1$. The inner sources are $H=JQ$ or $H=JX_1$. Let $I_2,I_1$ plant the local parts of $K,\nabla K$,
of orders $b_2=\beta,b_1=\beta-1$, respectively.
Adjoin $I_i H$ and, at the next forcing level, the types
\[
 J I_1 H,\qquad JX I_1 H,\qquad JX_1 I_2 H .
\]
Include $J I_2H$ if a regular single-factor response is retained.
Finally plant the forcing spaces by both kernels and identify
each repeated planting of the same source. Terminal outputs are
used only in the linear convolution. In particular the forcing
spaces do not contain products of terminal outputs.

To check the enumeration, below $3/2$ the connection inputs are
jets, $X$ and $I_2 H$ with an inner value jet. Below $1/2$ the
derivative inputs are value jets, $X_1$ and $I_1 H$ with an inner
value jet. Two nontrivial responses in a quadratic vertex have
degree at least $1-4\kappa-2\vartheta>\bar\gamma$.
An undifferentiated response times a derivative jet also lies
above $\bar\gamma$. The cubic term uses the projection proved
in Proposition~\ref{prop:singular-nonlinearity}.
Replacing a response by an output jet in a reexpansion leaves
a first-level type. Allowing all degrees of each coefficient
jet therefore closes the list, subject to the truncations below.

\emph{Kernel step.}
In the planting formulas take $T_2=\chi K$ and $T_1=\nabla T_2$.
Choose $\chi$ equal to one on a neighbourhood of the support
of the smaller cutoff in \eqref{enh:mass-def}. Then the frozen
subtractions agree exactly with those of the full kernels.
The remaining causal kernels are smooth and are lifted by jets
as in Remark~\ref{mod:kernel-convention}. To check
Assumption~7.1 of \cite{HairerSingh2023}, cut the singular part
into smooth parabolic annuli of radius $R=2^{-n}$, starting
below a uniform normal radius. A derivative of parabolic order
$m$ costs $O(R^{i-4-m})$ for $T_i$. The adjoint moment bound
in that assumption follows by writing the output integration
variable as the input plus a displacement in local coordinates.
After this change, differentiating the integral differentiates
the kernel in the centre variable only, or differentiates smooth
densities, jet representatives and frames. Derivatives of an
annular cutoff in the centre variable have order zero, using
a fixed chart for the displacement. The volume is $O(R^4)$,
giving $O(R^i)$ for each such moment and hence $O(R^{b_i})$.
Use cutoffs and a finite partition with these properties.

At an input of degree $a$ and precision $\delta$, put $I_i=0$
if $a\ge D-b_i$. Otherwise assign degree $a+b_i$ and precision
$(\delta+b_i)\wedge D$ to a new planted symbol. With kernel
pieces $T_{i,n}$ set
\begin{align}
 J^i_p\tau&=\sum_n Q_{<a+b_i}j_p T_{i,n}\Pi_p\tau,\notag\\
 E^i_q\tau&=\sum_n Q_{<(\delta+b_i)\wedge D}
 j_q T_{i,n}(\Pi_p-\Pi_q Q_{<D-b_i}\Gamma_{q,p})\tau,
 \label{mod:E-correction}\\
 \Pi_p I_i\tau&=T_i\Pi_p\tau-R_p J^i_p\tau,\notag\\
 \Gamma_{q,p} I_i\tau&=I_i\Gamma_{q,p}\tau+
 J^i_q\Gamma_{q,p}\tau-\Gamma_{q,p}J^i_p\tau+E^i_q\tau.
 \notag
\end{align}
Extend $J^i$ by zero on the excluded input degrees. These are the
formulas of Section~7, in particular (7.2) and (7.4), of
\cite{HairerSingh2023}. The upper cutoff in $J^i$ is the shifted
homogeneity. The one in $E^i$ is the shifted precision.
For an already estimated input space, Lemmas~7.15, 7.17 and
7.18 there give the three bounds for the new symbols, as in the
proof of Theorem~7.19. In particular the jet part of the last
line has the distance powers of Lemma~7.18. For the defect,
the two terms to estimate are
\[
 T_i(\Pi_p-\Pi_qQ_{<D-b_i}\Gamma_{q,p})\tau-R_qE^i_q\tau,
 \qquad (R_q\Gamma_{q,p}-R_p)J^i_p\tau.
\]
They have orders $(\delta+b_i)\wedge D$ and $D$, respectively.
All shifted homogeneities and finite precisions in these steps
avoid integer resonances by the choice of $\vartheta$ and $D$.
These estimates and their differences involve only the actual
maps in the four displayed formulas.

\emph{Realisations and precisions.}
Choose $0<\rho<\kappa-\vartheta$ in the preceding stochastic
estimates. A root jet is realised by multiplying by $R_pJ$.
The first-level realisations are the centred pairs and Wick
cubic of Proposition~\ref{enh:basic-enhancement}, and ordinary
multiplication for a single factor. The reexpansion acts on
the coefficient jet and fixes the underlying random tensor.
Thus a jet of degree $m$ gives a gain $\lambda^m$ at its centre
and a reexpansion remainder gives $\lambda^8$ at the new centre.
For the white noise itself,
$\mathbb E|\langle\Xi_\varepsilon,\varphi_z^\lambda\rangle|^2
=\|S_\varepsilon^*\varphi_z^\lambda\|_2^2\lesssim\lambda^{-4}$.
Strong convergence on each test and the Gaussian wavelet argument
give convergence in $\mathcal C^{-2-\rho}_{\mathfrak s}$, sufficient
for $|\Xi|=-\beta-\kappa$. Apply the kernel step to the two
inner sources.

Write $H=vf$ in a finite family of local tensor frames as in
the discussion preceding Lemma~\ref{mod:jet-commutator}.
Here $f$ is a fixed projected copy of $Q$ or $X_1$, so
$f\in\mathcal C^{-1-a}_{\mathfrak s}$ with $a=l\rho$,
$l=2$ or $1$, respectively. The symbols $G_1=X$ and $G_2=X_1$
have regularities $1-i-\rho$ for $i=1,2$. Define
$G_i I_iH$ by the global renormalised product
$[G_i T_i(vf)]^{\rm ren}$ minus the ordinary product
$G_i R_pJ^i_pH$. For $i=1$ the global product subtracts the
frozen critical contraction, and for $i=2$ it adds the same
contraction with the indices interchanged. Thus the global
products are precisely \eqref{enh:Z-def}, \eqref{enh:jet-convergence}
and \eqref{enh:reverse-derivative} with free indices. At an
inner $Q$ the critical subtraction multiplies the surviving $X$.
No subtraction is made for the convergent $A$ contraction.

For a homogeneous inner jet of degree $m$ the $J^i$ subtraction
retains integer orders $<m+i-1$, since
$0<l\kappa+\vartheta<1$. For $m=0$ use
Proposition~\ref{enh:pointed-bound} for the reversed placement
and the global bound for the forward placement. For $m\ge1$,
apply \eqref{mod:response-commutator} or
\eqref{mod:reverse-commutator} with $N=m$ at $p$.
The jet of $T_i(vf)$ through the indicated orders is exactly
the commutator jet, supplemented for $i=2$ by
\eqref{mod:top-K-jet}. Consequently the two remaining terms
are the degree-$m$ multiplier times the basic pointed product
and the commutator remainder in \eqref{mod:commutator-product}.
Both are bounded on a scale-$\lambda$ test by
$C\lambda^{m-(l+1)\rho}$. A root jet adds its own degree.
This proves the realisation bound including positive decorations.

Use the following precisions for the coefficient families, writing
$Y_i=I_i(JQ)$ and $P_i=I_i(JX_1)$:
\begin{equation}\label{mod:precision-table}
\begin{array}{c|c@{\quad}c|c}
 JX&D-\kappa&JX_1&D-1-\kappa\\
 JW_2&D-2\kappa&JQ&D-1-2\kappa\\
 JW_3&D-3\kappa&Y_2,\ P_2&D\\
 Y_1&D-2\kappa-\vartheta&P_1&D-\kappa-\vartheta\\
 JXY_1&D-3\kappa-\vartheta&JXP_1&D-2\kappa-\vartheta\\
 JX_1Y_2&D-1-\kappa&JX_1P_2&D-1-\kappa .
\end{array}
\end{equation}
A single response with an extra root coefficient keeps its
response precision. Root products are kept below their indicated
precision. Reexpand by multiplying the reexpanded factors,
combining jets at each vertex and projecting at this precision.
The distance powers follow from
$\sum_j(a_j-b_j)_+\ge(\sum_j a_j-\sum_j b_j)_+$.
The two-model bound follows by telescoping. The projected
product identity holds below the target degree for every
retained input pair of total degree below that target.
Indeed the coefficients combined at such a vertex have total
degree at most seven and radial multiplication commutes with
reexpansion locally. For pairs a fixed distance apart only
boundedness is needed in the product estimate, since then $h$
and $r$ in its proof are bounded below. Terms dropped after
reexpansion already have the required pointed order by the
realisation estimates.

\emph{Precision at a critical product.}
For $\tau=H_p$ the input difference
$(\Pi_p-\Pi_q Q_{<D-b_i}\Gamma_{q,p})\tau$ is $rf$
in each scalar component. For $i=1$ every degree through seven
survives and $r$ vanishes to order $N=8$ at $q$.
For $i=2$ degree seven is discarded since
$7-1-l\kappa>D-b_2$ and degree six is retained.
Here $r$ vanishes to order $N=7$. In both cases the $E^i_q$
correction in \eqref{mod:E-correction} retains precisely the
integer orders $<8=N+i-1$. In particular the extra degree-seven
term for $i=2$ is included.

Before the final root projection, subtracting the two
realisations of the reexpanded critical product gives, up to
the choice of overall sign,
\[
 [G_iT_i(rf)]^{\rm ren}-G_iR_qE^i_q\tau
       +G_i(R_q\Gamma_{q,p}-R_p)J^i_p\tau .
\]
This identity follows by linearity in the inner coefficient,
the frozen contraction convention and cancellation of
$J^i_q\Gamma_{q,p}$ in the two formulas for the planted symbol.
By the same pointed calculation as above the first two terms
together have order $N-(l+1)\rho$. The last term has order
$8+1-i-\rho$. These powers exceed the corresponding entries
of \eqref{mod:precision-table}. Changing an outer coefficient
or combining its jet with an output jet leaves a smooth
remainder vanishing through degree seven, multiplying at worst a
global distribution of regularity $-1-\rho$. This gives order
$7-\rho$, sufficient for the reversed product. In the forward
case the global distribution has regularity at least
$-(l+1)\rho$, giving order $8-(l+1)\rho$. The single-response
products follow directly from the kernel step and the same
outer coefficient estimate. This exhausts the coefficient
positions. Apply the kernel step once more to the terminal
integrations.

Equip the spaces for the estimates with
all linear maps preserving the indicated input and output
subspaces, their jet subspaces and the successive construction
levels. This class is closed under composition. The product
calculation in Proposition~\ref{prop:singular-nonlinearity} uses
only the actual local projected identities. In the Schauder
argument of \cite[Theorem~7.22, Proposition~8.9]{HairerSingh2023}
the reexpansion of a planted term is used only in the displayed
formula for $\Gamma_{q,p}I_i$ and its jet estimate. Indeed in
reexpanding $(I_i+J^i)F(p)$ that formula leaves exactly
$(I_i+J^i)\Gamma_{q,p}F(p)+E^i_qF(p)$, which is the cancellation
used there against the reconstruction remainder. Thus these
proofs apply with the identities imposed on each model. No
identity on compositions of distinct reexpansions is used.

Every displayed bound has its difference version by the same
linear estimates and telescoping of products. The kernel bounds
are finite sums of products of earlier norms times convergent
geometric series, as in the cited lemmas. The resulting
polynomial bounds and the finite-moment convergence of the
enhancement prove convergence in the three model estimates.
Continuity of the maps in the base points follows first at
smooth cutoff and then by these locally uniform estimates,
using a subsequence for almost sure convergence. All fixed
spatial cutoffs can equivalently be obtained by removing an
auxiliary time smoothing, since the spatially smoothed convolution
and its spatial derivatives converge locally in time H\"older
norms of every order below $1/2$.
\end{proof}

\begin{remark}[Local kernels and the full massive heat kernel]
\label{mod:kernel-convention}
In applying the deterministic bundle theorems, split the full
massive kernel into a singular kernel supported near the diagonal
and a smooth remainder.  The latter is lifted by smooth jets in
the abstract convolution.  Replacing a heat response by its
singular-kernel response changes it by a smooth random section.  Its outer products with $X$ or $\nabla X$ are classical.
With the nested cutoffs used above the frozen counterterm is
unchanged. More generally, changing a cutoff away from the
diagonal changes this term by a finite smooth endomorphism.  If the same split is made in the Gaussian field,
the change is a smooth Gaussian field.  Expanding the Wick
polynomials and the derivative products then uses only smooth
multiplication, the tensor response families $\Psi_v,U_v$, and
their commutator identities.  These identities hold pathwise also
for a random smooth coefficient, since they were proved as
identities continuous in its smooth norms.  Thus the full-kernel
convention in the enhancement and the local-kernel convention in
the model construction describe equivalent finite data, with
all finite corrections kept explicit.
\end{remark}

\begin{proposition}[The affine correction in the cutoff equation]
\label{mod:affine-equation}
For the prescribed local subtractions, the equation reconstructed
from a smooth cutoff model has the original DeTurck polynomial
drift minus a smooth affine correction
\begin{equation}\label{mod:affine-drift}
 \mathfrak C_B^\varepsilon(a)=b_B^\varepsilon+M_B^\varepsilon a.
\end{equation}
Its three contributions are the quadratic one-vertex expectation,
the cubic pair contractions, and the two placements of the
two-vertex critical contraction.  The last coefficient acts on
the full solution, including its nonlinear response.
No derivative of the evolving field is subtracted by this scheme.
Adding a smooth affine map $\mathfrak D(a)=d+Na$ to the abstract
drift leaves the subtraction \eqref{mod:affine-drift} unchanged because
its reconstructed classical drift is
$F_B+\mathfrak D-\mathfrak C_B^\varepsilon$.  In particular, taking
$\mathfrak D=\mathfrak C_B^\varepsilon$ represents the uncorrected
classical approximation in the same renormalised model.
The Leibniz prescription for the reversed derivative placement
differs from its direct zeroth-moment subtraction by a coefficient
converging in every smooth norm.  Hence the convergence and
cancellation of the total coefficient can be tested with either
of these two conventions.
\end{proposition}

\begin{proof}
Work first with smooth noise and positive time. At a base point
$p$ the reconstruction of a modelled distribution of positive
modelled regularity equals the diagonal evaluation
$(\Pi_p F(p))(p)$. Indeed, testing the reconstruction bound
against a shrinking approximate identity gives this value at
every Lebesgue point, and the locally uniform bound and continuity
of the cutoff realisations give the same identity as distributions.
Each planted symbol of positive degree vanishes on the diagonal
by its own $J^i_p$ subtraction. The same is true of positive
pure jets.

Write $x=X(p)$ and $u$ for the degree-zero jet of $U(p)$.
The linear lift has coefficient one on $X$ and on $X_1$ in
the respective equations. Hence $a(p)=x+u$. The contributions
of both inner sources $H$ in the planted part of the solution
are determined by the components of the forcing of degrees
$-1-2\kappa$ and $-1-\kappa$. These components are exactly
\[
 q(X,X_1)\quad\hbox{and}\quad q(u,X_1),
\]
with the first pair centred and the coefficients realised by
their value jets at $p$. They occur with identical coefficients
in both kernel types. All remaining forcing components have
degree above $\gamma-\beta=\gamma-1-(\beta-1)$.
Thus the only non-jet terms besides $X_1$ that can have nonzero
diagonal evaluations in $U_1$ are the two $I_1H$ terms.
Their ordinary values, together with $X_1(p)$ and the derivative
value jet, sum to $\nabla_B a(p)$ by the two reconstruction
identities. The $I_2H$ terms in $U$ have zero ordinary diagonal
value, but their contracted products must still be evaluated.

The ordinary parts of all retained products therefore give the
classical polynomial. Indeed every omitted product has a positive
jet or a positive planted factor with zero ordinary diagonal
value. All pair corrections at this point can be read off
separately.
\begin{enumerate}[leftmargin=2em]
\item The pair $X,X_1$ at the quadratic vertex gives the
subtracted expectation $b_B^\varepsilon$.
\item At the cubic vertex the Wick cubic subtracts the three
pair contractions with survivor $x$. The three terms with two
copies of $X$ and one value jet subtract those same contractions
with survivor $u$. By trilinearity this gives the contractions
on $a(p)$.
\item In the product of $X$ with $I_1H$, the frozen subtraction
for the first inner source acts on $x$, and for the second it
acts on $u$, by \eqref{enh:Z-def} and \eqref{enh:jet-convergence}.
For the product of $X_1$ with $I_2H$ the ordinary diagonal part
vanishes and the opposite insertion survives by
\eqref{enh:reverse-derivative}. Again the surviving arguments
are $x$ and $u$. Contracting the free indices with the outer
quadratic tensor gives the two linear corrections on $a(p)$.
\end{enumerate}
A positive coefficient jet vanishes at the diagonal, including
in the frozen subtraction. This exhausts the products in the
preceding construction and gives \eqref{mod:affine-drift}. In
particular the convergent contraction with kernel $A_\varepsilon$
has not been removed. An additional affine term $d+NU$ has
lowest possible degree $-\kappa$, so it leaves both leading
inner sources unchanged. Its own diagonal evaluation is $d+Na$.
This proves the stated identity also with an affine addition.

To compare reversed-derivative conventions, add the two
derivative placements before contracting. Their sum differentiates
the contraction of the undifferentiated pair response. In
displacement coordinates this differentiates the centre variable
of an integrable kernel of order at most
$\rho^{-3}(1+|\log\rho|)$. Derivatives of the transport,
coefficients or cutoff obey the same integrable bound, also after
any number of centre derivatives. Dominated convergence proves
the smooth convergence of the difference. Finally remove the
auxiliary time smoothing at fixed spatial cutoff. Both the
classical equation and the finite model converge there, so
the same identity holds for the spatially smoothed equations.
\end{proof}

\subsection{The fixed-reference local continuum equation}
\label{subsec:fixed-reference-continuum}

We combine the model construction, the explicit contraction, and
the cancellation of divergent coefficients.  The approximation
in this subsection is the additive, fixed-reference heat scheme.
Write $\varepsilon$ for its heat-time parameter and put
$\mathcal S_\varepsilon=e^{-\varepsilon L_+}$.
For a real exponent $r$, let $\mathrm c^r(E)$ denote the closure
of smooth sections in $\mathcal C^r(E)$.

\begin{theorem}[Local convergence of the uncorrected heat approximation]
\label{thm:fixed-reference-continuum}
Let $B$ be any smooth connection on an arbitrary principal bundle
$P$ over the closed surface.  Fix $0<\kappa<1/16$ and
$a_0\in\mathrm c^{-\kappa}(E)$, and set
$a_0^\varepsilon=\mathcal S_\varepsilon a_0$.  Consider the classical
local equations with unit noise amplitude
\begin{equation}
 \begin{aligned}
 da^\varepsilon={}&
 \{-L_Ba^\varepsilon+f_B+V_Ba^\varepsilon
       +Q_B(a^\varepsilon,a^\varepsilon)
       +C(a^\varepsilon,a^\varepsilon,a^\varepsilon)\}\,dt
                      +\mathcal S_\varepsilon\,dW_t,\\
 a^\varepsilon(0)={}&a_0^\varepsilon.
 \end{aligned}
 \label{eq:bare-heat-approximation}
\end{equation}
There is a unique local limit in the solution class of
Theorem~\ref{thm:singular-local}.  It has continuous paths in
$\mathrm c^{-\kappa}(E)$ and initial value $a_0$.
The convergence is in probability in
$C([0,T],\mathrm c^{-\kappa})$ on common local intervals of
existence.  More precisely, there are data sizes $D,D_\varepsilon$
with uniformly bounded moments of every finite order, and
deterministic times $T_R>0$, decreasing in $R$, such that, for
$\Omega_R^\varepsilon=\{D\leq R,\ D_\varepsilon\leq R\}$,
both solutions exist on $[0,T_R]$ and
\begin{equation}
 \mathbb E\!\left[\mathbf1_{\Omega_R^\varepsilon}
       \|a^\varepsilon-a\|_{C([0,T_R],\mathrm c^{-\kappa})}^{p}
             \right]\longrightarrow0,
 \qquad 1\leq p<\infty.
 \label{eq:fixed-reference-local-convergence}
\end{equation}
The norm inside the indicator is evaluated only on this common
existence event.  The limiting-data events $\{D\leq R\}$ increase
to the whole probability space and supply a positive local
lifetime.  Moreover, for every finite $q\geq1$,
$\sup_{0<\varepsilon\leq\varepsilon_0}
\mathbb P((\Omega_R^\varepsilon)^c)\leq C_qR^{-q}$.
The solution map is locally Lipschitz in the initial and enhanced
data in the norms of Theorem~\ref{thm:singular-local}.

For the subtraction convention of Proposition~\ref{mod:affine-equation},
there are smooth limits
\begin{equation}
 b_B^\varepsilon\longrightarrow b_B,\qquad
 M_B^\varepsilon\longrightarrow M_B
                         \quad\text{in every }C^j\text{ norm}.
 \label{eq:finite-affine-limit}
\end{equation}
If $\widehat Z_B$ is its limiting model, the limit of
\eqref{eq:bare-heat-approximation} is the reconstruction of the
first component of the paired equation
\begin{equation}
 \begin{aligned}
 U&=v+\mathscr K_{\widehat Z_B}\mathbf1_+
       \{\mathcal F_B(U,U_1)+\mathbf b_B+M_BU\},\\
 U_1&=v_1+\mathscr K_{1,\widehat Z_B}\mathbf1_+
       \{\mathcal F_B(U,U_1)+\mathbf b_B+M_BU\}.
 \end{aligned}
 \label{eq:bare-limit-modelled-equation}
\end{equation}
Here the linear data satisfy
$\mathcal Rv_1=\nabla_B\mathcal Rv$.  The full-kernel identities
then give $\mathcal RU_1=\nabla_B\mathcal RU$.
The finite affine terms in this representation compensate the
chosen model subtractions.  They are not extra terms added to
\eqref{eq:bare-heat-approximation}.

\end{theorem}

\begin{proof}
The initial approximants are smooth, and the noise is spatially
smooth at each fixed $\varepsilon$.  The classical local existence
result in Section~\ref{sec:analysis} therefore applies to
\eqref{eq:bare-heat-approximation}.  Moving the mass between the
two sides writes its linear part as $\partial_t+L_+$ without
changing the equation.

Theorem~\ref{mod:restricted-model} gives the convergent restricted
models $\widehat Z_B^\varepsilon\to\widehat Z_B$.  The affine
equation identity of Proposition~\ref{mod:affine-equation} says
that using $\mathcal F_B$ alone in the renormalised model
subtracts
$\mathfrak C_B^\varepsilon(a)=b_B^\varepsilon+M_B^\varepsilon a$
from the classical polynomial drift.  Consequently the
uncorrected classical equation is represented by the same model
with $\mathcal F_B(U,U_1)+\mathbf b_B^\varepsilon+M_B^\varepsilon U$
as the common forcing in both kernel types.
This identity concerns the full solution coefficient in the
two-vertex diagrams.  Replacing it by the Gaussian coordinate
alone would not produce the classical equation.

The coefficient list in that proposition is precisely the list
estimated in Proposition~\ref{prop:bundle-log-cancellation}.
The quadratic expectation has a smooth finite limit.  The three
linear logarithmic contributions have coefficients
$-1/4$, $-3/4$ and $+1$ and cancel in their sum.  Each residual
coefficient converges smoothly by the integrable heat-parametrix
bound.  This proves \eqref{eq:finite-affine-limit}.  In particular
the extra affine maps and their Lipschitz constants are bounded
uniformly as $\varepsilon\downarrow0$.

Extend the driving Wiener process to negative times and use its
massive stationary convolution.  With $S_t=e^{-tL_+}$, the common
noise coupling gives $X^\varepsilon=\mathcal S_\varepsilon X$ and the
exact identity
\begin{equation}
 X^\varepsilon(t)-S_tX^\varepsilon(0)
       =\int_0^t S_{t-r}\mathcal S_\varepsilon\,dW_r.
 \label{eq:fixed-reference-causal-linear}
\end{equation}
Thus the stationary decomposition
\begin{align*}
 v^\varepsilon&=\mathbf X^\varepsilon+
       \mathscr S(a_0^\varepsilon-X^\varepsilon(0)),\\
 v_1^\varepsilon&=\mathbf X_1^\varepsilon+
       \mathscr S_1(a_0^\varepsilon-X^\varepsilon(0))
\end{align*}
has precisely the linear solution of the stated initial-value
problem and its covariant derivative as its reconstructions.
The derivative is realised by the output-derivative kernel.  No commutation of $\nabla_B$ with $S_t$ is used.
The auxiliary past does not
alter the cutoff equation.

For $0<\kappa'<\kappa$, the Gaussian spectral argument of
Proposition~\ref{prop:gaussian-reference}, applied to the
stationary covariance, gives
$X\in L^p(\Omega;C([0,1],\mathrm c^{-\kappa'}))$ for every
finite $p$.  The heat estimate consequently gives
\[
 \|X^\varepsilon-X\|_{L^p(C_1\mathrm c^{-\kappa})}
 \lesssim \varepsilon^{(\kappa-\kappa')/2}
               \|X\|_{L^p(C_1\mathcal C^{-\kappa'})}.
\]
The heat semigroup is strongly continuous on the closure of
smooth sections since its uniform boundedness and its convergence on
smooth sections imply
$a_0^\varepsilon\to a_0$ in $\mathrm c^{-\kappa}$.

The canonical construction also gives convergence of the abstract
linear lifts.  The degree-$-\kappa$ and degree-$-1-\kappa$
noise-integration symbols have coefficient one.  We use the full massive
linear symbols, so their lifts require no further smooth jet.
Together with model convergence this proves
$\|\mathbf X^\varepsilon;\mathbf X\|_{\gamma,\eta;1}
 +\|\mathbf X_1^\varepsilon;\mathbf X_1\|_{\gamma-1,\eta-1;1}
 \to0$ in
every finite moment.  The pure-jet heat-lift estimate in
Theorem~\ref{thm:singular-local} yields, on bounded model sets,
\begin{align*}
 \|(v^\varepsilon,v_1^\varepsilon);(v,v_1)\|_{\mathcal X;1}
 \lesssim_R{}&
   \|\mathbf X^\varepsilon;\mathbf X\|_{\gamma,\eta;1}\\
 &+\|\mathbf X_1^\varepsilon;\mathbf X_1\|_{\gamma-1,\eta-1;1}
   +\|a_0^\varepsilon-a_0\|_{\mathcal C^{-\kappa}}\\
 &+\|X^\varepsilon(0)-X(0)\|_{\mathcal C^{-\kappa}}.
\end{align*}
The margins $\eta=-2\kappa<-\kappa$ and
$\eta-1<-1-\kappa$ make this bound uniform
down to time zero.  This verifies the required two-model
convergence of the prescribed linear data.

Fix a compact model cylinder containing $[0,1]\times\Sigma$.
Let $D$ be one plus the limiting model norm, the $\mathcal X$
norm of $(v,v_1)$ on this cylinder, the Gaussian time-trace norm,
and the finitely many
smooth coefficient norms used by the contraction.  Define
$D_\varepsilon$ from the approximating data in the same way.
The initial norm is included in these sizes.  The preceding
estimates and model construction give
\[
 \mathbb E D^q+
 \sup_{0<\varepsilon\leq\varepsilon_0}\mathbb E D_\varepsilon^q<\infty
                       \qquad(q<\infty).
\]
On $\Omega_R^\varepsilon$, the contraction estimate
\eqref{eq:singular-contraction-constant} holds uniformly in the
cutoff and in the limiting model, including the added affine
terms.  Choose its deterministic local time $T_R$, decreasing
with $R$.  At fixed cutoff, spatial parabolic bootstrapping gives
a classical reconstructed solution because the linear field is spatially
smooth and the nonlinear response starts above regularity $1/2$.
The affine reconstruction identity and classical
local uniqueness therefore identify the reconstructed cutoff solution
with $a^\varepsilon$ in \eqref{eq:bare-heat-approximation} on this
interval.
Compare the two paired fixed-point systems, use the two-model
Schauder and product bounds, and absorb their contraction term.
This bounds the solution difference by a constant depending on
$R$ times the sum of the model, initial-data and smooth
coefficient differences.  All of those differences tend to zero
in every finite moment on the common bounded-data event.
The same argument gives local uniqueness and stability.

Reconstruction of the nonlinear response is controlled in
$\mathcal C_{\mathfrak s}^{1-4\kappa}$ by the weighted
reconstruction and the actual order-two heat kernel, as in
\eqref{eq:singular-response-bound}.  Its difference has the same
bound in any fixed slightly weaker positive exponent.  Such a
parabolic H\"older bound embeds into
$C([0,T_R],\mathrm c^{-\kappa})$.  Its causal response vanishes
at time zero.  Together with the preceding linear convergence,
this proves \eqref{eq:fixed-reference-local-convergence} and the
claimed initial trace.

The increasing events $\Omega_R=\{D\leq R\}$ exhaust the
probability space.  Uniqueness identifies the limiting
constructions on their overlapping intervals, yielding a
positive local lifetime.  The same causal equation gives maximal
continuation in the modelled solution class.  Markov's
inequality and the uniform moment bound give
\[
 \sup_{0<\varepsilon\leq\varepsilon_0}
   \mathbb P((\Omega_R^\varepsilon)^c)\leq C_qR^{-q}.
\]
This proves the stated localisation in probability.
Section~\ref{sec:causal-flow} gives the causal continuation and
identifies its lifetime as the state-norm explosion time.
\end{proof}

The same argument permits a prescribed finite smooth affine
modification of the limiting model equation.  Such a modification
specifies a different finite renormalisation unless compensated
at the approximation level.  In particular, the above local
existence theorem first supplies a fixed-reference continuum
process.  Sections~\ref{sec:rough-reference-gauges}--\ref{rft:section}
then compare its actual bare heat normalisation under changes of
reference, including the finite noise contractions.

\section{Causality, restart, and the maximal Markov family}
\label{sec:causal-flow}

The stationary enhancement uses noise on the whole time line, whereas an
initial-value solution must depend only on future increments.  We first obtain a
restart time controlled by the current state and local enhanced norms.  A single
shift-invariant set of noise paths then allows restart at arbitrary stopping
times and removes the auxiliary past.

Throughout this section the reference connection $B$ is fixed.  The equation is
the limit of the uncorrected additive heat approximations in
Theorem~\ref{thm:fixed-reference-continuum}.
In particular its modelled representation includes the finite
affine compensation in \eqref{eq:bare-limit-modelled-equation}.
Set
\[
 \mathsf E=\mathrm c^{-\kappa}(E),\qquad
 A=L_+=1+L_B,\qquad S_t=e^{-tA}.
\]
The Banach space $\mathsf E$ is separable since a countable set of smooth
sections is dense in its defining closure.  Throughout, solutions
are reconstructions of the paired modelled equation
\eqref{eq:bare-limit-modelled-equation}.

Choose the auxiliary time cutoffs and jet realisations to commute
with translations of the time variable.  This is possible on the
product $\mathbb R\times\Sigma$ since the reference geometry is independent
of time, and time Taylor polynomials and their cutoffs can be centred
at the base time.  The stationary enhancement, its counterterms and
the paired kernel construction then commute with time translation.

\subsection{Uniform restart and a state-space explosion criterion}

Write $\mathbf z$ for the enhanced data consisting of the restricted
model, its stationary linear fields and their time traces, and the
finite affine coefficients.  Use slightly weaker exponents than
those in the stochastic estimates, with sufficient margin for the
working degrees.  The data can be placed in a separable complete
metric space $\mathfrak Z$ by taking the closure of compatible smooth
enhanced tuples in the finite enhancement spaces on an increasing
sequence of compact time cylinders, including
$C_{\mathrm{loc}}(\mathbb R,\mathsf E)$ for the linear trace.
The model assembly and the linear lifts extend as locally
Lipschitz maps of these data.  The local seminorms and the resulting
solution maps are consequently Borel measurable.

Let $\theta_s\mathbf z$ denote time translation by $s$.  On every
bounded set of shifts, its local seminorms are controlled by those
of $\mathbf z$ on a larger compact cylinder.  Translation is
continuous in the slightly weaker local norms, as one sees by first checking this
for smooth data and then using their density and the uniform bounds
for translations.

\begin{lemma}[Uniform restart in the rough state norm]
\label{causal:deterministic-restart}
For admissible enhanced data $\mathbf z$, the paired equation
\eqref{eq:bare-limit-modelled-equation} defines a maximal reconstructed
path
\[
 \mathsf S(t;x,\mathbf z)\in\mathsf E,
 \qquad 0\le t<\zeta(x,\mathbf z),\qquad x\in\mathsf E.
\]
It has the following properties.

\begin{enumerate}[label=(\roman*),leftmargin=*]
\item For every finite $T$ and $R$, a bound $M$ for the enhanced
data on a fixed larger cylinder containing $[-2,T+2]\times\Sigma$
gives a positive time $h(R,M)$ on which every restart at
$s\in[0,T]$, with initial state of norm at most $R$, exists.
The time and the local stability constants are uniform in $s$.

\item For every $s<\zeta(x,\mathbf z)$, the restart identity holds
throughout the common interval of existence, namely
\begin{equation}\label{causal:deterministic-cocycle}
 \mathsf S(s+t;x,\mathbf z)
 =\mathsf S\bigl(t;\mathsf S(s;x,\mathbf z),\theta_s\mathbf z\bigr).
\end{equation}
The remaining maximal lifetimes are equal.

\item If $\zeta(x,\mathbf z)<\infty$, then
\begin{equation}\label{causal:state-explosion}
 \lim_{t\uparrow\zeta(x,\mathbf z)}
        \|\mathsf S(t;x,\mathbf z)\|_{\mathsf E}=\infty.
\end{equation}

\item The lifetime and the solution are jointly Borel measurable
in the initial and enhanced data.  On each compact time interval
strictly before the lifetime, the solution is continuous in these
data in $C_t\mathsf E$, and the lifetime is lower semicontinuous.
\end{enumerate}
\end{lemma}

\begin{proof}
At a new initial time $s$, the prescribed linear pair is the lift of
\[
 X(s+t)+S_t\{x-X(s)\},\qquad
 \nabla_BX(s+t)+\nabla_BS_t\{x-X(s)\}.
\]
The pure-jet heat estimates in Theorem~\ref{thm:singular-local}
bound this pair in
$\mathcal D^{\gamma,\eta}\times
 \mathcal D^{\gamma-1,\eta-1}$ by a constant depending only on
$R$ and $M$.  The time-trace bound on $X(s)$ and the separate
gradient heat lift give these estimates for rough initial states.
The strict weight margins
$\eta<-\kappa$ and $\eta-1<-1-\kappa$ are uniform under time
translation.  The contraction with factor $T^{1/4}$ therefore
gives the time $h(R,M)$ and the corresponding stability bound.

To prove restart, split the common nonlinear forcing $F$ of the paired equation
at time $s$.  Its past and future parts are weighted restrictions in the
reconstruction sense since their boundary
regularity exceeds $-2$, the negative time codimension.
At a time strictly after $s$, the abstract integral of the past restriction has
zero nonjet component, because the restricted modelled forcing vanishes there.
Its remaining component is the canonical jet lift of its
reconstructed heat convolution.  The causal heat identity gives
\[
 K*(\mathbf1_{(0,s]}\mathcal RF)(s+t)
       =S_t\bigl(K*(\mathbf1_{(0,s]}\mathcal RF)(s)\bigr).
\]
The value at $s$ exists since the nonlinear response has positive
regularity.  The second full kernel gives the covariant derivative
of the same identity.  Combining these past contributions with
the old initial heat extension gives exactly the linear pair
displayed above with $x=\mathsf S(s;x_0,\mathbf z)$.
The future contributions are the two integrals in the restarted
equation.  Its uniqueness proves
\eqref{causal:deterministic-cocycle}.  This deterministic argument
applies simultaneously to every real $s$ in the interval.
Maximality then identifies the remaining
lifetimes.

Suppose a finite maximal lifetime admits times $s_n$ increasing to
it with $\|\mathsf S(s_n;x,\mathbf z)\|_{\mathsf E}\le R$.
The enhanced data have a finite bound on a compact cylinder
containing that lifetime.  The first part supplies a common
positive extension time $h(R,M)$ from every $s_n$.  Restart and
uniqueness would extend the path beyond its lifetime, a
contradiction.  This proves the limit in
\eqref{causal:state-explosion}.

The local contraction is jointly continuous in initial and
enhanced data on each of its bounded-data domains.  Picard
iteration also gives measurability there.  For a compact interval
before a given lifetime, finitely many of the preceding uniform
restart intervals suffice.  Iterating local stability proves
continuity on that interval and existence there for all
sufficiently close data.  This proves lower semicontinuity of the
lifetime.  A countable cover by bounded-data domains, integer
radii and rational time intervals gives the joint Borel
assertions for the maximal continuation.
\end{proof}

The bounded-data times provide uniform analytic continuation
intervals and may depend on future enhanced norms.  Stochastic
localisation below uses the state exit times of the reconstructed
$\mathsf E$-valued path, whose limit is its maximal lifetime.

\subsection{A simultaneous set of regular noise paths}

Choose an integer $m>2$ and put $\mathsf U=H^{-m}(E)$.  The
embedding $L^2(E)\hookrightarrow\mathsf U$ is Hilbert--Schmidt.
Consequently the cylindrical Wiener process can be realised as
a continuous $\mathsf U$-valued Wiener process.  Its distributional
time derivative is the given $L^2$ space--time white noise.
Use the canonical space of two-sided continuous paths anchored
at zero.  A path is called polynomially bounded if, for some
finite $C,k$,
\[
 \|w(t)\|_{\mathsf U}\le C(1+|t|)^k,
          \qquad t\in\mathbb R.
\]
These paths form a Borel, time-shift-invariant set
$\mathcal W_{\mathrm{pol}}$.  Two-sided Wiener measure gives it
full mass since moment bounds for the supremum on consecutive unit
intervals and the Borel--Cantelli lemma give such a polynomial
bound on both half-lines.
For $s\in\mathbb R$ set
\[
 (\theta_sw)(t)=w(s+t)-w(s).
\]

At every fixed spatial heat scale, all approximating objects can
be defined as Borel functions of $w\in\mathcal W_{\mathrm{pol}}$.
For example, with $\mathcal S_\varepsilon=e^{-\varepsilon A}$,
\begin{equation}\label{causal:pathwise-stationary}
 X^\varepsilon[w](t)
 =\mathcal S_\varepsilon w(t)
 -\int_{-\infty}^t
       A S_{t-r}\mathcal S_\varepsilon w(r)\,dr.
\end{equation}
The integral is a classical integral of smooth sections.  Spatial
smoothing controls its upper endpoint, and the mass controls the
infinite past.  On Wiener paths it equals the stationary It\^o
convolution by integration by parts.  Its time-translation
identity holds for every polynomially bounded path.  The
cutoff Wick products, their causal responses and the finite
subtraction tensors are treated in the same way.  At fixed
$\varepsilon$ the noise itself is the distribution
$\mathcal S_\varepsilon\partial_tw$.  Auxiliary temporal smoothing
defines the same model as its limit.  Thus the approximating
enhanced data $\mathbf z^\varepsilon[w]$ are Borel and satisfy
\begin{equation}\label{causal:approximate-shift}
 \mathbf z^\varepsilon[\theta_sw]=\theta_s\mathbf z^\varepsilon[w].
\end{equation}

\begin{lemma}[A universal regular set and pathwise cutoff convergence]
\label{causal:regular-set}
There is a deterministic sequence $\varepsilon_n\downarrow0$ and
a Borel set $\mathcal G\subset\mathcal W_{\mathrm{pol}}$ with
full two-sided Wiener measure such that
\begin{enumerate}[label=(\roman*),leftmargin=*]
\item $\mathbf z^{\varepsilon_n}[w]$ converges in all required local
enhancement and time-trace norms for every $w\in\mathcal G$.  Write $\mathbf z[w]$ for its limit.
\item For every real $s$, $\theta_s\mathcal G=\mathcal G$ and
$\mathbf z[\theta_sw]=\theta_s\mathbf z[w]$.
\item For every $w\in\mathcal G$, every $x\in\mathsf E$, and
every sequence of smooth initial states $x_n\to x$ in
$\mathsf E$, the uncorrected classical solutions with data
$(\varepsilon_n,x_n,w)$ converge in $C([0,T],\mathsf E)$ whenever
$T<\zeta(x,\mathbf z[w])$.  In particular, they exist on that
interval for all sufficiently large $n$.
\end{enumerate}
The exceptional set is independent of the initial state.
\end{lemma}

\begin{proof}
The enhancement convergence in every finite moment and the
Gaussian time-trace convergence permit a deterministic subsequence
which converges almost surely on every integer compact cylinder.
Choose it by a diagonal summability argument.  Define $\mathcal G$
as the set of polynomially bounded paths for which this sequence
converges in the separable complete local data space.  The Cauchy
criterion makes this a Borel set, and the stochastic estimates
give full measure.

Equation \eqref{causal:approximate-shift} and the bounds for
translation on compact cylinders show that convergence for one
path implies convergence for each of its real shifts.  This is
a deterministic implication since a bounded range of shifted
cylinders is contained in one larger cylinder.  Applying the
same argument to the inverse shift proves invariance, including
simultaneous invariance under all real shifts.

Fix a good path.  Its approximating data are bounded on every
compact cylinder and converge there.  On the common contraction
interval, deterministic stability gives convergence for any
smooth sequence $x_n\to x$.  Smoothness identifies the
approximating equation with its classical solution.
On a compact interval before the limiting lifetime, the limiting
state path is bounded.  Lemma~\ref{causal:deterministic-restart}
gives a uniform restart length there.  Finitely many restarts,
using the convergent approximating states at their left
endpoints, extend the convergence to the whole interval.
Once the enhanced data converge, this deterministic stability argument
applies to all initial states and all convergent initial sequences
on the same set $\mathcal G$.
\end{proof}

\subsection{Prefix locality and independence of the auxiliary past}

Introduce a cemetery state $\dagger$ for finite explosion.
We use a Polish topology in which norm explosion converges to this
state.  For $x,y\in\mathsf E$ put
\[
 d_0(x,y)=1\wedge\|x-y\|_{\mathsf E},\qquad
 h(x)=(1+\|x\|_{\mathsf E})^{-1},
\]
and define a metric on $\mathsf E_\dagger=\mathsf E\cup\{\dagger\}$ by
\begin{equation}\label{causal:cemetery-metric}
 d_\dagger(x,y)=d_0(x,y)\wedge\{h(x)+h(y)\},
 \qquad d_\dagger(x,\dagger)=h(x).
\end{equation}
Since $h$ is $1$-Lipschitz for $d_0$, the triangle inequality
follows by allowing a path through $\dagger$.  A Cauchy sequence
either has $h$ tending to zero and converges to $\dagger$, or is
eventually Cauchy for $d_0$.  Thus the metric is complete and
separable, and it induces the original topology on $\mathsf E$.
Its Borel sets are those of $\mathsf E$ together with the added
point.  By \eqref{causal:state-explosion}, a maximal path extended
by $\dagger$ at and after its lifetime is continuous in this
metric.  We write $\overline{\mathsf S}$ for this extension.

\begin{proposition}[Pathwise prefix locality]
\label{causal:prefix}
Let $w,\widetilde w\in\mathcal G$ and suppose that their
increments agree on $[0,T]$.  For every $x\in\mathsf E$,
\begin{equation}\label{causal:prefix-equality}
 \overline{\mathsf S}(\cdot;x,\mathbf z[w])
   =\overline{\mathsf S}(\cdot;x,\mathbf z[\widetilde w])
       \quad\hbox{on }[0,T].
\end{equation}
In particular the two survival events at $T$ coincide.  If the
increments agree on the whole positive half-line, their maximal
killed paths and lifetimes are identical.
\end{proposition}

\begin{proof}
Use the same smooth initial approximants
$\mathcal S_{\varepsilon_n}x$.  At every cutoff, the uncorrected
initial-value equations have identical driving increments on
$[0,T]$.  Classical pathwise uniqueness therefore identifies
their solutions on the common interval in $[0,T]$.  The identity
\eqref{eq:fixed-reference-causal-linear} shows that their stationary
pasts do not enter these equations.

Lemma~\ref{causal:regular-set} passes this equality to the limits
on every compact interval before both lifetimes.  Suppose one
lifetime were at most $T$ and strictly smaller than the other.
The second path would be bounded and continuous on a compact
interval containing the first lifetime.  Equality before that
time would contradict \eqref{causal:state-explosion} for the
first path.  Thus differing survival is impossible, including
at the endpoint $T$.  Extending by the absorbing state proves
\eqref{causal:prefix-equality}.  Applying the argument to all
integer $T$ proves the assertion for a common future.
\end{proof}

\subsection{A jointly measurable causal solution map}

Let $\Omega_+=C_0([0,\infty),\mathsf U)$ with its Wiener law
$\mathbb P_+$, and let $\Omega_-$ be the analogous space for the
negative half-line.  Pasting two independent paths gives the
two-sided Wiener law.  By Fubini's theorem, one can fix a single
past path $w^-_*$ such that
\begin{equation}\label{causal:good-future}
 \Omega_*:=\{w^+:(w^-_*\mathbin{\sqcup}w^+)\in\mathcal G\}
\end{equation}
is Borel and has full $\mathbb P_+$ measure.  The choice is made
once, independently of the initial state.  Define
\begin{equation}\label{causal:solution-functional}
 \Phi(x,w^+)
 =\overline{\mathsf S}
       (\cdot;x,\mathbf z[w^-_*\mathbin{\sqcup}w^+])
       \in C([0,\infty),\mathsf E_\dagger)
\end{equation}
on $\Omega_*$, and define it to be the constant cemetery path on
the null complement.  Set $\Phi(\dagger,w^+)$ equal to that
constant path as well.  The preceding measurability statements
make $\Phi$ jointly Borel.  Borel measurability into the continuous
path space can also be checked at rational evaluation times.

\begin{proposition}[Causal measurability and stopping lifetimes]
\label{causal:adaptedness}
For every $x\in\mathsf E$, the path $a^x=\Phi(x,W)$ is adapted
to the usual augmented filtration of the positive-time Wiener
process, is continuous in $\mathsf E$ before its lifetime, and
has initial value $x$.  The exceptional set can be chosen
independently of $x$.  The same statement holds for an
$\mathcal F_0$-measurable initial state when $W$ is Wiener with
respect to that filtration.

Its lifetime $\tau^x$ is a stopping time.  With
$\|\dagger\|_{\mathsf E}=\infty$, set
\begin{equation}\label{causal:announcing-stops}
 \tau_R^x=\inf\{t\ge0:\|a_t^x\|_{\mathsf E}\ge R\}.
\end{equation}
Then $\tau_R^x$ are stopping times and
$\tau_R^x\uparrow\tau^x$.  On finite explosion,
$\tau_R^x<\tau^x$ for $R>\|x\|_{\mathsf E}$.
\end{proposition}

\begin{proof}
Measurable factorisation of prefixes proves adaptation.
Fix a rational $t\ge0$.  A Wiener path decomposes
into its prefix up to $t$ and an independent future increment
path.  Fubini supplies one fixed future tail for which pasting
with almost every prefix gives a member of $\Omega_*$.
Evaluate \eqref{causal:solution-functional} on this pasted path.
This is a jointly Borel function of $x$ and the prefix.
Proposition~\ref{causal:prefix} says that it equals the original
killed solution through time $t$ for almost every Wiener path,
simultaneously for all $x$.  There are only countably many
rational $t$, so these statements hold on a common full-measure
set.  Continuity of the killed paths and right continuity of
the augmented filtration give adaptation at every real time.
The prefix factorisation and its exceptional set were chosen independently of
$x$.  Substituting an $\mathcal F_0$-measurable random initial state into this
jointly Borel factorisation therefore proves the same assertion for that state.

The cemetery state $\dagger$ is absorbing, and its singleton
is closed in the metric \eqref{causal:cemetery-metric}.
Its first hitting time is the lifetime.
The exit times from the open sets
$\{x\in\mathsf E:\|x\|_{\mathsf E}<R\}$ are likewise stopping
times.  The explosion criterion and continuity on each compact
pre-explosion interval prove all assertions about
\eqref{causal:announcing-stops}.
\end{proof}

The fixed auxiliary past in \eqref{causal:solution-functional}
provides a measurable representative.  For every other good
two-sided extension with the same positive-time
increments, Proposition~\ref{causal:prefix} identifies its
solution with $\Phi$ for every initial state.  In particular an
independent random stationary past gives exactly the same
maximal process and lifetime.

\subsection{Restart at stopping times and the strong Markov property}

\begin{theorem}[The maximal fixed-reference strong Markov family]
\label{causal:strong-markov}
The processes $\{a^x:x\in\mathsf E_\dagger\}$ form a
time-homogeneous strong Markov family on $\mathsf E_\dagger$.
For every finite stopping time $\sigma$ of the Wiener filtration,
\begin{equation}\label{causal:random-restart}
 a^x_{\sigma+t}
       =\Phi_t(a^x_\sigma,\theta_\sigma W),
                    \qquad t\ge0,
\end{equation}
almost surely as an identity of killed continuous paths.  On
$\{\sigma<\tau^x\}$ the lifetime on the right is
$\tau^x-\sigma$.  The same assertion holds, in particular, for
deterministic times and for the state exit times in
\eqref{causal:announcing-stops} when finite.

For bounded Borel $f:\mathsf E_\dagger\to\mathbb R$, define
\[
 P_tf(x)=\int_{\Omega_+}f(\Phi_t(x,w))\,\mathbb P_+(dw).
\]
Then $P_t$ is a Borel transition semigroup, $\dagger$ is
absorbing, and
\begin{equation}\label{causal:strong-markov-identity}
 \mathbb E[f(a^x_{\sigma+t})\mid\mathcal F_\sigma]
                  =P_tf(a^x_\sigma).
\end{equation}
It also holds for the usual augmented natural filtration of the
state process.  Restricted to $\mathsf E$, this is the
sub-Markov family killed at its state-norm explosion time.
\end{theorem}

\begin{proof}
Paste the fixed past $w^-_*$ to the positive-time Wiener path.
This two-sided path belongs to $\mathcal G$ almost surely.
The invariance in Lemma~\ref{causal:regular-set} is under every
real shift.  Hence its shift by the random value $\sigma$ is
still in $\mathcal G$.  Deterministic restart, valid for every
real starting time for this fixed good path, describes the
future solution using this shifted enhanced model and the state
$a^x_\sigma$.

By the strong Markov property of the driving Hilbert-space
Wiener process, the future increment process $\theta_\sigma W$
has Wiener law and is independent of $\mathcal F_\sigma$.
This property follows directly by approximating bounded $\sigma$ from
above by dyadic stopping times, using independence at those
times and continuity of Wiener paths for bounded cylindrical
future functions.  A monotone-class argument gives the whole
future path, and localisation removes boundedness of $\sigma$.
In particular $\theta_\sigma W\in\Omega_*$ almost surely.

The shifted original path and $w^-_*\mathbin{\sqcup}(\theta_\sigma W)$
are now two good two-sided paths with identical futures.  The pathwise assertion in
Proposition~\ref{causal:prefix}, valid for every initial state,
identifies their maximal solutions starting at the random state
$a^x_\sigma$.  Together with deterministic restart, this proves
\eqref{causal:random-restart} and the lifetime identity on
$\{\sigma<\tau^x\}$.  On its complement both killed paths are
the constant cemetery path.

Joint Borel measurability of $\Phi$ and independence of the future
Wiener path now give \eqref{causal:strong-markov-identity} by
conditioning.  Deterministic stopping times give the semigroup
identity.  A stopping time of the state filtration is also a
stopping time of the Wiener filtration.  Conditioning once more
gives the claimed natural-filtration statement.
\end{proof}

\begin{remark}[The fixed-reference Markov state]
\label{causal:scope}
For the autonomous fixed-reference equation on $B+\mathsf E$,
the current state and future Wiener increments determine the
maximal continuation.  Proposition~\ref{causal:prefix} makes
this continuation independent of the auxiliary stationary past,
including its survival events.  The state exit times
\eqref{causal:announcing-stops} localise the process up to its
explosion time.

The subsequence in Lemma~\ref{causal:regular-set} constructs a
simultaneous pathwise version.  For each initial state, $\Phi$
is a version of the full heat-family local probability limit in
Theorem~\ref{thm:fixed-reference-continuum}, with the common
bounded-data existence intervals specified there.  It supplies
the causal maximal continuation of that limit.
\end{remark}

\section{Comparison gauges for distributional connections}
\label{sec:rough-reference-gauges}

Cancellation of the derivatives of the evolving connection extends
the reference-change equation to the rough state space.  We construct
the comparison gauge from rough initial data and prove stability of
its action and of the rotated noise.  On the flat torus, a separate
gauge equation also enters the covariance argument in
\cite[Section~7]{BringmannCao2026}.  Here the construction allows
arbitrary smooth reference connections on any surface bundle.

Let $P\to\Sigma$ be a smooth principal bundle with compact structure
group $G$, and put $E=T^*\Sigma\otimes\operatorname{ad}P$.
Fix smooth connections $B,C$, write $b=C-B$, and use the convention
$u\cdot A=uAu^{-1}-(du)u^{-1}$.  Fix a faithful unitary representation
of $G$ and its associated vector bundle.  Gauge transformations are
sections of the corresponding group subbundle of its endomorphism
bundle.  All norms below use this embedding and a fixed smooth
connection.  Different such choices give equivalent local norms.
For $r>0$, let $\mathcal G^r(P)$ denote the gauge sections of
regularity $\mathrm c^r$, the closure of smooth sections in
$\mathcal C^r=B^r_{\infty,\infty}$.  In particular these are
continuous sections with values in $G$.

\subsection{Products and the endpoint heat estimate}

The cancelled gauge equation couples a negative-regularity connection to one
spatial derivative of the gauge.  The product estimate below defines this
coupling.  The endpoint heat estimate then recovers the two spatial derivatives
needed to interpret the gauge equation at positive times.

If $0<\kappa<\rho$ and $v,f$ are sections of suitable tensor bundles,
then every fixed smooth fibrewise bilinear contraction satisfies
\begin{equation}\label{rg:negative-product}
 \|vf\|_{\mathcal C^{-\kappa}}
       \leq C\|v\|_{\mathcal C^\rho}
                  \|f\|_{\mathcal C^{-\kappa}}.
\end{equation}
The product extends continuously to the corresponding little spaces.
To see the estimate in a bundle chart, write
$vf=v\prec f+v\circ f+v\succ f$.
The first paraproduct has regularity $-\kappa$.  The other two terms
have regularity $\rho-\kappa>0$.  A finite partition of unity gives
the bundle assertion.  Approximation by smooth sections gives the
little-space assertion and the usual distributional Leibniz rule
whenever the products on its two sides have these exponents.

Let $L$ be a fixed nonnegative smooth connection Laplacian, on any of
the bundles used below, and set
\[
 H_tf=e^{-tL}f,\qquad
 (\mathcal Kf)(t)=\int_0^tH_{t-s}f(s)\,ds.
\]
Adding a smooth zeroth-order term, or adding a positive mass, changes
only the constants on bounded time intervals.

\begin{lemma}[Heat integration in little H\"older spaces]
\label{rg:heat-estimates}
For $0<T\leq1$ and $0\leq r+\kappa<2$,
\begin{equation}\label{rg:heat-small-time}
 \|\mathcal Kf\|_{C_T\mathrm c^r}
 \leq C T^{1-(r+\kappa)/2}
             \|f\|_{C_T\mathrm c^{-\kappa}}.
\end{equation}
At the endpoint, $f\in C([0,T];\mathrm c^{-\kappa})$ implies
\begin{equation}\label{rg:heat-endpoint}
 \mathcal Kf\in C([0,T];\mathrm c^{2-\kappa})
                   \cap C^1([0,T];\mathrm c^{-\kappa}),
 \qquad
 \|\mathcal Kf\|_{C_T\mathrm c^{2-\kappa}}
       \leq C\|f\|_{C_T\mathrm c^{-\kappa}}.
\end{equation}
Here $\mathcal Kf(0)=0$ in the endpoint space.
If instead $f$ is continuous for positive time and
$\|f(t)\|_{\mathrm c^{-\kappa}}\leq Mt^{-\beta}$ with
$0\leq\beta<1$, then
\begin{align}
 \|\mathcal Kf(t)\|_{\mathrm c^r}
    &\leq CM t^{1-\beta-(r+\kappa)/2},
                  &&0\leq r+\kappa<2,\label{rg:weighted-heat}\\
 \|\mathcal Kf(t)\|_{\mathrm c^{2-\kappa}}
       +\|\partial_t\mathcal Kf(t)\|_{\mathrm c^{-\kappa}}
    &\leq CMt^{-\beta}, &&t>0.\label{rg:weighted-endpoint}
\end{align}
\end{lemma}

\begin{proof}
Use a smooth dyadic spectral decomposition $(\Delta_j)_{j\geq-1}$
of $1+L$.  Its frequency-localised heat kernels satisfy, for $j\geq0$,
\[
 \|H_t\Delta_j\|_{L^\infty\to L^\infty}
           \leq Ce^{-ct2^{2j}}.
\]
One may enlarge each spectral annulus by a fixed factor in this
estimate.  The bound follows by integrating the frequency-localised
heat kernel.  Its kernel bounds follow from the smooth elliptic
parametrix.  Consequently
\[
 \|H_t\|_{\mathcal C^{-\kappa}\to\mathcal C^r}
       \leq Ct^{-(r+\kappa)/2}
\]
when $r+\kappa>0$, with the usual bounded version for nonpositive
gain.  Integration gives \eqref{rg:heat-small-time} and, by the
Beta integral, \eqref{rg:weighted-heat}.

For the endpoint, estimate each block before taking the supremum to obtain
\begin{equation}\label{rg:endpoint-block}
 2^{(2-\kappa)j}\|\Delta_j\mathcal Kf(t)\|_\infty
 \leq C\sup_{s\leq t}
                 2^{-\kappa j}\|\Delta_jf(s)\|_\infty.
\end{equation}
The low block has a bound $CT\|f\|_{C_T\mathrm c^{-\kappa}}$.
The image of a continuous path in $\mathrm c^{-\kappa}$ on a
compact interval is compact.  Its little-Besov tails therefore
vanish uniformly in time.  Equation \eqref{rg:endpoint-block}
gives the same uniform tail property in $\mathrm c^{2-\kappa}$.
Each finite set of blocks is continuous and vanishes at time zero.
This proves endpoint continuity, including the initial trace.
The identity $\partial_t\mathcal Kf=-L\mathcal Kf+f$, first tested
against smooth sections, now has a continuous right-hand side in
$\mathrm c^{-\kappa}$ and proves the asserted time differentiability.

For \eqref{rg:weighted-endpoint}, split the integral at $t/2$.
The first part has norm at most
$Ct^{-1}\int_0^{t/2}Ms^{-\beta}\,ds\leq CMt^{-\beta}$.
For the second part use \eqref{rg:endpoint-block}, with
$s^{-\beta}\leq2^\beta t^{-\beta}$.  The derivative identity gives
the remaining estimate.  The same argument on compact positive-time
intervals proves continuity there.  All estimates pass to little
spaces by the uniform-tail argument or by smooth approximation.
\end{proof}

\subsection{The cancelled equation and its weighted solution}

For a gauge section $u$ and a connection $A=B+a$, set
\[
 k=(d_Bu)u^{-1},\qquad U=\Ad_u,
 \qquad \widetilde a=Ua-k,
 \qquad \widetilde A=B+\widetilde a.
\]
Here $d_Bu=du+Bu-uB$ in a local unitary frame.  The right logarithmic
derivative $k$ is an intrinsic adjoint-valued one-form.
Write $\delta_B=d_B^*$, and use the contraction convention
$[v\mathbin{\lrcorner}w]=-\sum_i[v_i,w_i]$ on one-forms.

\begin{proposition}[Cancellation of derivatives of the connection]
\label{rg:cancelled-equation}
For smooth sections the reference-change equation is exactly
\begin{equation}\label{rg:gauge-equation}
 (\partial_tu)u^{-1}
 =-\delta_B k-\delta_B b
       +[k\mathbin{\lrcorner}Ua]
       +[b\mathbin{\lrcorner}Ua]
       -[b\mathbin{\lrcorner}k].
\end{equation}
If $0<\kappa<1/2$, $a\in\mathrm c^{-\kappa}$ and
$u\in\mathcal G^{2-\kappa}(P)$, all terms on this right-hand side
are defined in $\mathrm c^{-\kappa}$.  In distributions it also equals
\[
 \chi_C(u\cdot(B+a))-U\chi_B(B+a),
 \qquad \chi_D(A)=\delta_D(A-D).
\]
\end{proposition}

\begin{proof}
The product rule gives
\[
 \delta_B(Ua)-U\delta_Ba=[k\mathbin{\lrcorner}Ua].
\]
Substitute $u\cdot(B+a)=B+Ua-k$ and
$\delta_C=\delta_B+[b\mathbin{\lrcorner}\,\cdot\,]$.
The term $[b\mathbin{\lrcorner}b]$ vanishes, giving
\eqref{rg:gauge-equation}.  For the asserted rough inputs,
$k\in\mathrm c^{1-\kappa}$ and $1-\kappa>\kappa$, so
\eqref{rg:negative-product} defines the products in the expanded
formula.  The individual product $U\delta_Ba$ is also defined,
because $(2-\kappa)+(-1-\kappa)=1-2\kappa>0$.
Smooth approximation extends the identity, and hence the cancellation,
to distributions.
\end{proof}

Set
\begin{equation}\label{rg:exponents}
 r_0=1-\kappa,\qquad r_1=3/2,\qquad
 \alpha=\frac14+\frac\kappa2,
 \qquad \theta=\frac14-\frac\kappa2>0.
\end{equation}
For a time-dependent section $v$ define
\[
 \|v\|_{\mathcal X_T}
   =\sup_{0\leq t\leq T}\|v(t)\|_{\mathrm c^{r_0}}
       +\sup_{0<t\leq T}t^\alpha
                         \|v(t)\|_{\mathrm c^{r_1}}.
\]
The space $\mathcal X_T$ consists of sections continuous in the
first norm, continuous in the second norm for positive time, and
satisfying $t^\alpha\|v(t)\|_{\mathrm c^{r_1}}\to0$ at zero.
In exponential coordinates this is a Banach space.

\begin{theorem}[Local comparison gauges in the rough state topology]
\label{rg:local-gauge}
Let $0<\kappa<1/2$, let
$a\in C([0,T_a);\mathrm c^{-\kappa}(E))$, and let
$u_0\in\mathcal G^{1-\kappa}(P)$.
Equation \eqref{rg:gauge-equation}, with $u(0)=u_0$, has a unique
maximal local solution in the class $\mathcal X$.
Write $\tau_u\in(0,T_a]$ for its lifetime.  For $T<\tau_u$,
\begin{align}
 u&\in C([0,T];\mathcal G^{1-\kappa}(P))
           \cap C((0,T];\mathcal G^{2-\kappa}(P)),\notag\\
 \partial_tu&\in C((0,T];\mathrm c^{-\kappa}),\notag\\
 \sup_{0<t\leq T}t^{1/2}
    \left(\|u(t)\|_{\mathrm c^{2-\kappa}}
                 +\|\partial_tu(t)\|_{\mathrm c^{-\kappa}}\right)
       &<\infty.\label{rg:weighted-gauge-regularity}
\end{align}
In particular $u$ has finite variation in $\mathrm c^{-\kappa}$
on every such interval, including its initial endpoint.
The solution is causal and locally Lipschitz in
$(u_0,a)\in\mathcal G^{1-\kappa}\times C_T\mathrm c^{-\kappa}$,
both in $\mathcal X_T$ and in the weighted norms in
\eqref{rg:weighted-gauge-regularity}, on common local existence
intervals.

For bounded initial $\mathrm c^{1-\kappa}$ norm and bounded input
$C_T\mathrm c^{-\kappa}$ norm there is a uniform positive local
existence time.  Consequently, if $\tau_u<T_a$ is finite, then
\begin{equation}\label{rg:gauge-explosion}
 \lim_{t\uparrow\tau_u}\|u(t)\|_{\mathrm c^{1-\kappa}}=\infty.
\end{equation}
If $u_0\in\mathcal G^{2-\kappa}(P)$, the stronger conclusion is
\begin{equation}\label{rg:unweighted-gauge}
 u\in C([0,T];\mathcal G^{2-\kappa}(P))
             \cap C^1([0,T];\mathrm c^{-\kappa}),
\end{equation}
with local Lipschitz dependence in these unweighted norms when
the initial gauge is varied in $\mathrm c^{2-\kappa}$.
\end{theorem}

\begin{proof}
\emph{Coordinates on the group bundle.}
Choose a smooth gauge $u_*$ uniformly close to $u_0$ and write
$u=\exp(\psi)u_*$ in a fixed fibrewise exponential neighbourhood.
This choice is available on every bundle, since one can smooth the ambient
endomorphism section and project to the group subbundle inside
a conjugation-invariant tubular neighbourhood.  For initial
norm bounded by $R$, a smoothing scale depending only on $R$
makes the uniform error smaller than a fixed exponential radius.
The smooth centre $u_*$ then has bounds in every fixed smooth
norm depending only on $R$, since
\[
 \|e^{-hL}u_0-u_0\|_\infty
       \leq Ch^{(1-\kappa)/2}\|u_0\|_{\mathcal C^{1-\kappa}}.
\]
The logarithm $\psi_0$ has bounded $\mathrm c^{1-\kappa}$ norm
and lies strictly inside that exponential neighbourhood.
For local stability, one fixed smooth centre works for all
sufficiently close initial gauges.

In these coordinates the equation becomes
\begin{equation}\label{rg:coordinate-equation}
 \partial_t\psi+\Delta_B^{(0)}\psi
                =N(\psi,\nabla_B\psi;a),\qquad \psi(0)=\psi_0.
\end{equation}
The coefficients of $N$ depend smoothly on $B,b,u_*$ and on
$\psi$.  It contains at most two first derivatives of $\psi$,
is affine in $a$, and contains at most one first derivative of
$\psi$ in each term involving $a$.  This description follows
directly from \eqref{rg:gauge-equation}.  To check its principal
part, the top second derivatives of $\exp(\psi)$ in
$-\delta_B((d_Bu)u^{-1})$ are multiplied by the same differential
of the exponential as $\partial_t\psi$ on the left.  Inverting
that differential leaves $-\Delta_B^{(0)}\psi$.  Every remaining
term has the derivative structure just stated.  The construction
is equivariant under a change of bundle frame, so $\psi$ is a
global section of $\operatorname{ad}P$.

\emph{The tame bound.}
On a bounded $\mathrm c^{r_0}$ set contained in the coordinate
neighbourhood, smooth functions of $\psi$ have uniformly bounded
$\mathrm c^{r_0}$ norms.  Since $r_0>\kappa$ and
$r_1-1=1/2>\kappa$, \eqref{rg:negative-product} gives
\begin{equation}\label{rg:gradient-square}
 \|\nabla_B\psi\,\nabla_B\psi\|_{\mathrm c^{-\kappa}}
 \leq C\|\psi\|_{\mathrm c^{r_0}}
                 \|\psi\|_{\mathrm c^{r_1}}.
\end{equation}
Here one derivative is measured in $\mathrm c^{-\kappa}$ and
the other in $\mathrm c^{1/2}$.  The same product estimate gives
$\|a\nabla_B\psi\|_{\mathrm c^{-\kappa}}
\leq C\|a\|_{\mathrm c^{-\kappa}}\|\psi\|_{\mathrm c^{r_1}}$.
It follows that, for $\|a\|_{C_T\mathrm c^{-\kappa}}\leq M$,
\begin{equation}\label{rg:tame-nonlinearity}
 \|N(\psi,\nabla_B\psi;a)(t)\|_{\mathrm c^{-\kappa}}
     \leq C_{R,M}(1+\|\psi(t)\|_{\mathrm c^{r_1}}).
\end{equation}
Polarising the gradient square and taking differences of its
smooth coefficients proves, for $\psi,\varphi$ in a bounded
$\mathcal X_T$ ball,
\begin{align}
 &\|N(\psi,\nabla_B\psi;a)(t)
             -N(\varphi,\nabla_B\varphi;\bar a)(t)
                          \|_{\mathrm c^{-\kappa}}\notag\\
 &\hspace{1cm}\leq C_{R,M}t^{-\alpha}
   \left(\|\psi-\varphi\|_{\mathcal X_T}
              +\|a-\bar a\|_{C_T\mathrm c^{-\kappa}}\right).
 \label{rg:tame-difference}
\end{align}
For example, the difference of two gradient squares is bounded
by the sum of a low norm times a high difference and a high
norm times a low difference.  This proves the time weight in
\eqref{rg:tame-difference} without squaring $t^{-\alpha}$.

\emph{Contraction and regularity.}
The heat extension of $\psi_0$ belongs to $\mathcal X_T$.
The vanishing weighted high norm at zero follows by smooth
density in $\mathrm c^{r_0}$.  If
$\|f(t)\|_{\mathrm c^{-\kappa}}\leq Mt^{-\alpha}$, then
\eqref{rg:weighted-heat} gives
\begin{equation}\label{rg:weighted-contraction}
 \|\mathcal K f\|_{\mathcal X_T}
       \leq CMT^\theta.
\end{equation}
Indeed the low-norm integral has exponent
$1-\alpha-(r_0+\kappa)/2=1/2-\alpha=\theta$.  After multiplication by $t^\alpha$, the high-norm integral has
exponent $1-(r_1+\kappa)/2=\theta$.  Both Beta integrals are
finite.  Equations \eqref{rg:tame-nonlinearity}--
\eqref{rg:weighted-contraction} give a contraction in a bounded
$\mathcal X_T$ ball for sufficiently small $T$.
The nonlinear increment is small in $\mathrm c^{r_0}$, and the
heat extension converges uniformly to $\psi_0$, so the coordinate
neighbourhood is preserved.  Exponentiation keeps the solution
in the group bundle.

The forcing is continuous for positive time with norm bounded
by $C_{R,M}t^{-\alpha}$.  The initial heat extension satisfies
\[
 \|H_t\psi_0\|_{\mathrm c^{2-\kappa}}
      +\|\partial_tH_t\psi_0\|_{\mathrm c^{-\kappa}}
          \leq Ct^{-1/2}\|\psi_0\|_{\mathrm c^{1-\kappa}}.
\]
Lemma~\ref{rg:heat-estimates} bounds the nonlinear contribution
by $Ct^{-\alpha}$ in the two endpoint norms.  Since
$\alpha<1/2$, this proves \eqref{rg:weighted-gauge-regularity}.
Composition with the smooth exponential preserves the spatial
estimates.  Its time derivative is the corresponding smooth
multiplier applied to $\partial_t\psi$, a valid
$\mathrm c^{-\kappa}$ product.  This chain rule follows at
positive time by a Taylor expansion, in which the remainder is bounded
by a $\mathrm c^{-\kappa}$ increment times a positive-regularity
increment tending to zero.  Its integrable $t^{-1/2}$ bound
then extends the fundamental theorem of calculus to time zero.
Thus $u$ is absolutely continuous in $\mathrm c^{-\kappa}$.

Taking differences in the contraction proves local Lipschitz
dependence in $\mathcal X_T$.  Applying
\eqref{rg:weighted-endpoint} to \eqref{rg:tame-difference}
proves it in the endpoint weighted norms as well.  If the initial
gauge belongs to $\mathrm c^{2-\kappa}$, perform the same
contraction first in $C_T\mathrm c^{3/2}$.  Its forcing is then
continuous in $\mathrm c^{-\kappa}$, and
\eqref{rg:heat-endpoint} gives \eqref{rg:unweighted-gauge} and
the stated unweighted stability.  Uniqueness identifies this
solution with the weighted one.

\emph{Continuation and causality.}
The coordinate choice and all contraction constants above are
uniform on bounded initial $\mathrm c^{1-\kappa}$ sets and
bounded input sets.  Restart therefore gives a maximal solution.
If its norm stayed bounded along a sequence increasing to a
finite time strictly below $T_a$, the input would also be
bounded on a larger compact interval.  The uniform restart
time would extend the solution through that time.  This proves
the full limit in \eqref{rg:gauge-explosion}.
The Volterra equation and uniqueness identify solutions driven
by equal input prefixes.  The same continuation argument
identifies their survival through the endpoint of a prefix.
This proves causality of the maximal solution and its lifetime.
\end{proof}

\subsection{Rough gauge action, continuation, and parallel transport}

\begin{proposition}[The action and a bound from two representatives]
\label{rg:action-and-continuation}
For $0<\kappa<1/2$ the map
\begin{equation}\label{rg:rough-action}
 \mathcal G^{1-\kappa}(P)\times
      \bigl(B+\mathrm c^{-\kappa}(E)\bigr)
       \longrightarrow B+\mathrm c^{-\kappa}(E),
 \qquad (u,B+a)\longmapsto B+Ua-(d_Bu)u^{-1},
\end{equation}
is locally Lipschitz and is a group action.  Moreover
\begin{equation}\label{rg:gauge-from-two-states}
 \|u\|_{\mathcal C^{1-\kappa}}
 \leq C_B\left(1+
   \bigl(\|a\|_{\mathcal C^{-\kappa}}
       +\|u\cdot(B+a)-B\|_{\mathcal C^{-\kappa}}\bigr)^p\right),
 \qquad p=\frac{2(1-\kappa)}{1-2\kappa}.
\end{equation}
The norms of gauge sections include their ambient zeroth-order
norms.  In particular a comparison gauge cannot terminate while
both connection representatives remain bounded in the rough
state norm.  If $\tau_u<T_a$ in Theorem~\ref{rg:local-gauge},
then
\[
 \lim_{t\uparrow\tau_u}
    \|u_t\cdot(B+a_t)-B\|_{\mathrm c^{-\kappa}}=\infty.
\]
\end{proposition}

\begin{proof}
The derivative $d_Bu$ has regularity $-\kappa$, and
$1-\kappa>\kappa$.  Thus \eqref{rg:negative-product} defines
each term and gives its local Lipschitz bound.  Smooth density,
using the tubular projection for gauges, passes the classical
composition law to these spaces.

Put $\widetilde a=u\cdot(B+a)-B$.  The action identity gives
\[
 d_Bu=ua-\widetilde a\,u.
\]
The elliptic estimate for the full covariant gradient and
\eqref{rg:negative-product}, used with $\rho=1/2$, give
\[
 M:=\|u\|_{\mathcal C^{1-\kappa}}
       \leq C_B(1+R\|u\|_{\mathcal C^{1/2}}),
 \qquad R=\|a\|_{\mathcal C^{-\kappa}}
                 +\|\widetilde a\|_{\mathcal C^{-\kappa}}.
\]
The $L^\infty$ norm of a $G$-valued section is uniformly bounded.
Interpolation yields
$\|u\|_{\mathcal C^{1/2}}\leq C M^{1/(2(1-\kappa))}$.
Since $1-1/(2(1-\kappa))=(1-2\kappa)/(2(1-\kappa))>0$, Young's inequality absorbs
$R M^{1/(2(1-\kappa))}$ into half the left-hand side at the cost of $C
R^{2(1-\kappa)/(1-2\kappa)}$.  This proves \eqref{rg:gauge-from-two-states}.  The
continuation conclusions
follow from \eqref{rg:gauge-explosion} and local boundedness of
the input path.
\end{proof}

\begin{corollary}[Composition of reference changes]
\label{rg:reference-cocycle}
Let $B,C,D$ be smooth references.  Suppose $u$ is the comparison
gauge from $B$ to $C$ along $A$, and $v$ is the comparison gauge
from $C$ to $D$ along $u\cdot A$.
Then $vu$ is the comparison gauge from $B$ to $D$ along $A$,
with initial value $v_0u_0$, throughout their common interval.
The inverse $u^{-1}$ is the reverse comparison from $C$ to $B$
along $u\cdot A$.
\end{corollary}

\begin{proof}
At positive times the gauges have spatial regularity
$2-\kappa$, and their time derivatives have regularity
$-\kappa$.  The product rule is therefore valid in
$\mathrm c^{-\kappa}$ and gives
\[
 (\partial_t(vu))(vu)^{-1}
       =(\partial_tv)v^{-1}
                    +\Ad_v\bigl((\partial_tu)u^{-1}\bigr).
\]
Use the distributional $\chi$ expression from
Proposition~\ref{rg:cancelled-equation} on the right.
The two $\Ad_v\chi_C(u\cdot A)$ terms cancel, leaving
$\chi_D(vu\cdot A)-\Ad_{vu}\chi_B(A)$.
The product $vu$ belongs to the same weighted solution class,
and its initial value follows by continuity in
$\mathcal G^{1-\kappa}$.  Uniqueness proves the composition
assertion.  Differentiating $u^{-1}$ gives the reverse equation,
or equivalently one may apply the same cancellation to the
identity gauge.
\end{proof}

\begin{corollary}[Convergence of comparison gauges]
\label{rg:gauge-convergence}
Suppose $a_n\to a$ in $C_T\mathrm c^{-\kappa}$ and
$u_{0,n}\to u_0$ in $\mathcal G^{1-\kappa}$.
On every compact interval before the limiting gauge lifetime,
the comparison gauges exist for all sufficiently large $n$ and
converge in the local weighted norms of
Theorem~\ref{rg:local-gauge}.  Their transformed connections
converge in $C_t\mathrm c^{-\kappa}$.
With initial convergence in $\mathcal G^{2-\kappa}$, the gauge
convergence is also in $C_t\mathrm c^{2-\kappa}$ and
$C_t^1\mathrm c^{-\kappa}$ on common initial intervals.
The same conclusions hold in probability under the corresponding
common bounded-data localisations.
\end{corollary}

\begin{proof}
Local stability proves convergence on the first common
contraction interval.  A compact limiting interval is covered
by finitely many uniform restart intervals, so induction proves
the first assertion.  Proposition~\ref{rg:action-and-continuation}
then gives convergence of the transformed connections.
The probabilistic assertion follows by restricting to bounded
data sets, applying the deterministic estimates, and exhausting
these sets.  This argument concerns compact intervals before
the limiting lifetime and does not require convergence of
explosion times.
\end{proof}

\begin{proposition}[Covariance of existing path observables]
\label{rg:transport-covariance}
Let $A_n\to A$ in $\mathrm c^{-\kappa}$ and
$u_n\to u$ in $\mathcal G^{1-\kappa}$ be smooth spatial
approximations, and let $\mathcal K$ be any family of
piecewise smooth paths for which their parallel transports
$T_{A_n}(\gamma)$ converge uniformly.  Then the parallel
transports of $u_n\cdot A_n$ converge uniformly and their limit is
\begin{equation}\label{rg:transport-formula}
 T_{u\cdot A}(\gamma)
    =u(\gamma(1))\,T_A(\gamma)\,u(\gamma(0))^{-1}.
\end{equation}
The formula is intrinsic as a map between endpoint fibres.
For closed paths it is conjugation at the base point, so every
conjugation-invariant holonomy observable has the same value.
\end{proposition}

\begin{proof}
At the smooth level \eqref{rg:transport-formula} follows by
differentiating $u_n(\gamma(s))T_{A_n}(\gamma|_{[0,s]})$.
Use a bi-invariant metric on the compact group $G$.
The distance between the two sides at different approximation
indices is bounded by the transport distance and the two
endpoint gauge distances.  Taking a supremum over $\mathcal K$
proves the assertion.  The same argument applies uniformly in
time whenever the hypotheses hold uniformly in time.
\end{proof}

The proposition transports any independently constructed path observable to
gauge-equivalent approximations.  Defining that observable for the original
connection remains a separate trace problem.  The comparison equation evolves a
full gauge transformation, whose value at a chosen point can move.  Its orbit
interpretation therefore uses the full gauge group.  For example, with
$u_0=1$ and $a_0=0$, its initial velocity for smooth data is
$-\delta_Bb$, which need not vanish at the chosen point.

\subsection{Time regularity and the leading controlled term}

\begin{proposition}[Pointwise time regularity]
\label{rg:time-regularity}
On an interval where the norms in \eqref{rg:unweighted-gauge}
are bounded, the comparison gauge satisfies
\begin{align}
 \|u(t)-u(s)\|_\infty
       &\leq C|t-s|^{1-\kappa/2},\label{rg:point-time}\\
 \|\nabla_Bu(t)-\nabla_Bu(s)\|_\infty
       &\leq C|t-s|^{(1-\kappa)/2}.
       \label{rg:gradient-time}
\end{align}
Consequently $u$ has parabolic regularity
$\mathcal C_{\mathfrak s}^{2-\kappa}$ there, and
$k=(d_Bu)u^{-1}$ has regularity
$\mathcal C_{\mathfrak s}^{1-\kappa}$.
For initial gauges in $\mathcal G^{1-\kappa}$ these conclusions
hold on every compact positive-time interval.  Their spatial
gradient also obeys
\begin{equation}\label{rg:initial-gradient-weight}
 \|\nabla_Bu(t)\|_\infty\leq Ct^{-\kappa/2},\qquad t>0,
\end{equation}
on the local weighted existence interval.
\end{proposition}

\begin{proof}
For $h=|t-s|\leq1$, the time derivative and spatial endpoint
bounds give
\[
 \|\Delta_j(u(t)-u(s))\|_\infty
   \leq C\min\{h2^{\kappa j},2^{-(2-\kappa)j}\}.
\]
Sum the first bound over $2^j\leq h^{-1/2}$ and the second
over the remaining blocks.  Both geometric sums are bounded
by $Ch^{1-\kappa/2}$.  This proves the $L^\infty$ bound, including the low block.  Multiplying each block estimate by
$2^j$ before summation proves \eqref{rg:gradient-time}.
Together with the spatial $\mathcal C^{2-\kappa}$ bound these
are the parabolic H\"older estimates.  Smooth composition and
the ordinary positive-regularity product give the assertion for
$k$.  Finally, the two spatial bounds in
Theorem~\ref{rg:local-gauge} give
\[
 \|\Delta_j\nabla_Bu(t)\|_\infty
 \leq C\min\{2^{\kappa j},
                    t^{-1/2}2^{-(1-\kappa)j}\}.
\]
Splitting at $2^j=t^{-1/2}$ and summing proves
\eqref{rg:initial-gradient-weight}.
\end{proof}

The following controlled expansion identifies the additional
stochastic products in a reference comparison.  It holds on interior
cylinders.  The initial heat extension retains its boundary weights.

\begin{lemma}[The leading term of the adjoint gauge]
\label{rg:controlled-adjoint}
Suppose $0<\kappa<1/3$ and, on a compact cylinder strictly after
the initial time, write
$a=X+r$ with
$X\in\mathcal C_{\mathfrak s}^{-\kappa}(E)$ and
$r\in\mathcal C_{\mathfrak s}^{1-2\kappa}(E)$.
Let $U=\Ad_u$, and let $\Delta_B^{\mathrm{End}}$ denote the
connection Laplacian on $\operatorname{End}(\operatorname{ad}P)$.
Define the linear tensor map $H:E\to
\operatorname{End}(\operatorname{ad}P)$ by
\begin{equation}\label{rg:adjoint-coefficient}
 H(v)=-\sum_j\ad_{[k_j+b_j,Uv_j]}U.
\end{equation}
Then $H\in\mathcal C_{\mathfrak s}^{1-\kappa}$ and
\begin{equation}\label{rg:adjoint-equation}
 (\partial_t+\Delta_B^{\mathrm{End}})U
      =H(a)+R_0,
 \qquad
 R_0=\ad_{-\delta_Bb+\sum_j[b_j,k_j]}U
                     -\sum_j\ad_{k_j}^2U.
\end{equation}
For a space--time paraproduct in smooth bundle charts and the
massive heat integration $K_E$ on $E$, this gives the local
expansion
\begin{equation}\label{rg:controlled-U}
 U=H\prec(K_E X)+U^\sharp,
 \qquad U^\sharp\in\mathcal C_{\mathfrak s}^{3-2\kappa}.
\end{equation}
Its estimates, on a smaller compact cylinder, are locally
Lipschitz in the displayed fields and their norms.
\end{lemma}

\begin{proof}
The identity $\nabla_BU=\ad_kU$ gives
\[
 \Delta_B^{\mathrm{End}}U
     =\ad_{\delta_Bk}U-\sum_j\ad_{k_j}^2U.
\]
Also $\partial_tU=\ad_{(\partial_tu)u^{-1}}U$.
Substitution of \eqref{rg:gauge-equation} proves
\eqref{rg:adjoint-equation}.  The products have positive total
regularity by Proposition~\ref{rg:time-regularity}.
Thus $R_0$ has regularity $1-\kappa$, and
$H(r)$ has regularity $1-2\kappa$.  Adding the mass puts $U$
itself into this regular remainder.  After a smooth time and
space localisation, the heat representation therefore writes
$U=K_{\mathrm{End}}(HX)$ plus a term of regularity $3-2\kappa$.
Localisation commutators contain at most one derivative of $U$
and have sufficient regularity for the same conclusion.

Decompose $HX=H\prec X+H\circ X+H\succ X$.
The last two terms have regularity $1-2\kappa>0$.
The heat paraproduct commutator satisfies
\[
 K_{\mathrm{End}}(H\prec X)-H\prec(K_EX)
              \in\mathcal C_{\mathfrak s}^{3-2\kappa}.
\]
At parabolic frequency $2^j$, its kernel receives a gain $2^{-2j}$ from heat integration and a gain
$2^{-(1-\kappa)j}$ from the increment of $H$, whereas the
$X$ block is bounded by $2^{\kappa j}$.
Their product is $2^{-(3-2\kappa)j}$.  Off-diagonal frequency
blocks have arbitrarily fast decay.  In bundle charts the two
heat kernels have the same leading scalar metric kernel.
Their differing parallel transports and lower-order terms
supply at least one additional order in their kernel difference,
which is stronger than the required $1-\kappa$ gain.
These block estimates prove the commutator bound on a smaller
localisation.  Polarisation proves its difference bound.
Combining the three terms proves \eqref{rg:controlled-U}.
\end{proof}

For the fixed-reference stochastic solution, the stationary
linear field and the interior response in
Theorem~\ref{thm:singular-local} meet the hypotheses of this
lemma.  The expansion identifies a leading coefficient for
random-gauge noise products.  It does not assign their stochastic
contractions.  In particular, multiplying the leading
$K_EX$ term by space--time white noise still requires a joint
construction.

\subsection{Predictable rotation and the linear heat-noise defect}

\begin{proposition}[Rotated Wiener noise]
\label{rg:noise-rotation}
Let the input path $a$ be adapted and continuous in
$\mathrm c^{-\kappa}$, globally or up to a stopping lifetime,
and let $u_0$ be measurable at the initial time.
The comparison gauge is adapted and its lifetime is a
stopping time.  The multiplication operator
$U_t=\Ad_{u_t}$ on $H=L^2(E)$ is predictable and orthogonal.
After extending it by the identity beyond its local lifetime,
\begin{equation}\label{rg:rotated-W}
 \widetilde W_t=\int_0^tU_s\,dW_s
\end{equation}
is an $H$-cylindrical Wiener process for the original filtration.

Suppose a sequence of such gauges converges in probability
uniformly in space and time on a common bounded stopped interval $[0,\sigma]$, $\sigma\le T<\infty$,
with all noise rotations taken against the same $W$.
For every $m>1$, the corresponding
rotated noises converge in
$L^2(\Omega;C_tH^{-m}(E))$ on that interval.
\end{proposition}

\begin{proof}
The Volterra Picard iterates are measurable functions of the
input prefix.  Uniform local existence on bounded data sets
and restart show that the local solution is adapted.
Its norm exit times in $\mathrm c^{1-\kappa}$ are stopping
times.  Their increasing limit is the lifetime by
\eqref{rg:gauge-explosion}, with the input lifetime included.
One can equivalently first stop the input at a norm exit, apply
the deterministic Picard construction on its uniform interval,
and iterate this procedure.  Continuity of $u$ in the uniform
spatial norm implies predictability of its multiplication
operator.  The invariant fibre metric makes this operator
orthogonal.  An identity extension after the lifetime gives a
predictable version modulo $dt\,d\mathbb P$ null sets.

For any $f,g\in H$, the real martingales in
\eqref{rg:rotated-W} have covariation
\[
 \int_0^t\langle U_s^{-1}f,U_s^{-1}g\rangle_H\,ds
             =t\langle f,g\rangle_H.
\]
The finite-dimensional L\'evy characterisation proves the Wiener
assertion from the predictability and orthogonality of $U$.

Let $I_m:H\to H^{-m}(E)$ be the natural embedding.  It is
Hilbert--Schmidt in dimension two when $m>1$.
For a common stopping time $\sigma\leq T$, the Hilbert-space
martingale inequality gives
\begin{align*}
 &\mathbb E\sup_{t\leq T}
  \left\|\int_0^{t\wedge\sigma}
       I_m(U_s^n-U_s)\,dW_s\right\|_{H^{-m}}^2\\
 &\qquad\leq4\|I_m\|_{\operatorname{HS}}^2
      \mathbb E\int_0^{T\wedge\sigma}
                           \|U_s^n-U_s\|_{H\to H}^2\,ds.
\end{align*}
Uniform gauge convergence implies convergence in probability of
the integrand to zero.  It is bounded by four, so the expectation
tends to zero.  This proves the convergence assertion.
\end{proof}

We next estimate the linear defect produced by rotating an additive
heat cutoff.  Put
$S_{D,\varepsilon}=e^{-\varepsilon(1+L_D)}$ for a smooth reference
$D$, where $L_D$ acts on adjoint-valued one-forms.

\begin{lemma}[Operator bound for the conjugated heat cutoff]
\label{rg:heat-commutator}
For a $C^1$ gauge $u$ and $0<\varepsilon\leq1$,
\begin{equation}\label{rg:commutator-bound}
 \|US_{B,\varepsilon}U^{-1}-S_{C,\varepsilon}\|_{H\to H}
    \leq C_{B,C}\varepsilon^{1/2}
                      (1+\|\nabla_BU\|_\infty).
\end{equation}
\end{lemma}

\begin{proof}
Write $L_B=\nabla_B^*\nabla_B+V_B^{\mathrm{W}}$ with smooth
Weitzenb\"ock potential.  The weak commutator form obeys
\begin{align*}
 |\langle g,[L_B,U]f\rangle|
 \leq{}&C\|\nabla_BU\|_\infty
       \bigl(\|\nabla_Bg\|_2\|f\|_2
                    +\|g\|_2\|\nabla_Bf\|_2\bigr)\\
       &+C_B\|g\|_2\|f\|_2.
\end{align*}
This follows by expanding the two gradient forms.  Only first
derivatives of $U$ occur.  Insert
$f=S_{B,s}f_0$ and $g=S_{B,\varepsilon-s}g_0$ into the
Duhamel formula for $[S_{B,\varepsilon},U]$.
The gradient heat estimate is
$\|\nabla_BS_{B,s}\|_{H\to H}\leq C(1+s^{-1/2})$.
Integration of $s^{-1/2}+(\varepsilon-s)^{-1/2}$ gives
$C\varepsilon^{1/2}$, proving the required commutator bound.
Smooth approximation gives the formula for $C^1$ multipliers.

The difference $L_B-L_C$ is a first-order operator with smooth
coefficients, and hence is bounded from $H^1$ to $H$.
Its Duhamel formula gives
$\|S_{B,\varepsilon}-S_{C,\varepsilon}\|_{H\to H}
\leq C_{B,C}\varepsilon^{1/2}$.
Finally write
\[
 US_{B,\varepsilon}U^{-1}-S_{C,\varepsilon}
    =[U,S_{B,\varepsilon}]U^{-1}
                           +S_{B,\varepsilon}-S_{C,\varepsilon}.
\]
Since $U^{-1}$ is unitary, \eqref{rg:commutator-bound} follows.
\end{proof}

\begin{lemma}[A stochastic heat estimate for small operator noise]
\label{rg:small-noise-heat}
Let $D_t$ be a predictable operator on $H=L^2(E)$ with
$\|D_t\|_{H\to H}\leq d$ almost surely, and let
\[
 Z_t=\int_0^t e^{-(t-s)(1+L_C)}D_s\,dW_s.
\]
For every $q>0$, $p<\infty$ and finite $T$,
\begin{equation}\label{rg:small-noise-estimate}
 \|Z\|_{L^p(\Omega;C([0,T];\mathrm c^{-q}))}
                       \leq C_{p,q,T}d.
\end{equation}
The same statement holds after stopping the integrand at any
stopping time.
\end{lemma}

\begin{proof}
Let $\Delta_j$ be spectral blocks for $1+L_C$.
The squared $L^2$ norm of a point-evaluation row of
$\Delta_je^{-r(1+L_C)}$ is bounded by
$C2^{2j}e^{-cr2^{2j}}$.  For the row difference with an
additional time increment $h$, the bound acquires the factor
$\min\{1,h2^{2j}\}^2$.
The scalar martingale moment inequality and
$\|D_s^*f\|_2\leq d\|f\|_2$ therefore give, for $p\geq2$,
\begin{align*}
 \mathbb E\|\Delta_jZ_t\|_{L^p_x}^p&\leq C_pd^p,\\
 \mathbb E\|\Delta_j(Z_t-Z_s)\|_{L^p_x}^p
      &\leq C_pd^p\min\{1,(|t-s|2^{2j})^{p/2}\}.
\end{align*}
No independence between $D$ and the noise is used.
Choose $1/p<\gamma<1/2$.
Integrating the second estimate against
$|t-s|^{-1-\gamma p}$ and using the one-dimensional fractional
Sobolev embedding gives
\[
 \mathbb E\sup_{t\leq T}\|\Delta_jZ_t\|_{L^p_x}^p
                   \leq C_{p,\gamma,T}d^p2^{2\gamma pj}.
\]
The spatial Bernstein inequality contributes $2^{2j/p}$ on
passing from $L^p$ to $L^\infty$.  Choose $p$ large enough and
$\gamma>1/p$ close enough to $1/p$ that
$2\gamma+2/p<q$.  The sum
\[
 \sum_{j\geq0}2^{-qpj}
       \mathbb E\sup_{t\leq T}\|\Delta_jZ_t\|_\infty^p
\]
then converges and is bounded by $C d^p$.
The low block has the same bound by the elementary martingale
estimate.  The summable tails prove continuity in the little
space, since the finite-frequency paths are continuous.
Larger moments followed by Jensen's inequality give every
specified finite $p$.  A stopped integrand has the same operator
bound, so the proof is unchanged.
\end{proof}

\begin{corollary}[Vanishing of the linear rotated-noise defect]
\label{rg:linear-defect-vanishes}
Let $u^\varepsilon$ be predictable comparison gauges, localised
on a common interval where
$\sup_t\|\nabla_B\Ad_{u_t^\varepsilon}\|_\infty\leq R$
uniformly in $\varepsilon$.  Put
\[
 D_t^\varepsilon
 =\Ad_{u_t^\varepsilon}S_{B,\varepsilon}
                   \Ad_{u_t^\varepsilon}^{-1}-S_{C,\varepsilon}.
\]
For the rotated Wiener processes $\widetilde W^\varepsilon$,
every $q>0$ and every finite $p$,
\begin{equation}\label{rg:linear-defect-rate}
 \left\|\int_0^t e^{-(t-s)(1+L_C)}
                    D_s^\varepsilon\,d\widetilde W_s^\varepsilon
       \right\|_{L^p(\Omega;C_T\mathrm c^{-q})}
          \leq C_{p,q,T,B,C}(1+R)\varepsilon^{1/2}.
\end{equation}
In particular such a localisation is supplied on initial
intervals by bounded data in Theorem~\ref{rg:local-gauge} with
$u_0\in\mathcal G^{2-\kappa}$, including $u_0=1$.
For rough initial gauges it is available on compact
positive-time intervals.  The initial gradient has the explicit
weight \eqref{rg:initial-gradient-weight}.
\end{corollary}

\begin{proof}
Combine Lemmas~\ref{rg:heat-commutator} and
\ref{rg:small-noise-heat}.  When the interval is specified by a
stopping time, first stop the defect coefficient and extend the
orthogonal noise integrand as in
Proposition~\ref{rg:noise-rotation}.  On the common interval
the resulting integrals equal the original ones.
\end{proof}

\begin{remark}[The nonlinear comparison]
\label{rg:nonlinear-boundary}
Applied to convergent fixed-reference heat approximations,
Corollary~\ref{rg:gauge-convergence} gives the limiting gauge and
transformed connection.  Proposition
\ref{rg:noise-rotation} identifies its rotated Wiener noise, and
\eqref{rg:linear-defect-rate} removes the diffusion defect after
one heat integration.  Identifying that transformed connection
with the prescribed $C$-reference continuum solution also
requires comparison of the critical enhanced products and their
finite contractions.

The time regularity proved here explains this remaining step.
Although $u$ has finite variation in $\mathrm c^{-\kappa}$,
the formal differential of the affine gauge action contains
$(\partial_tu)a$.  Both factors can have spatial regularity
$-\kappa$, so their ordinary product is not defined by
\eqref{rg:negative-product}.  Low-topology finite variation
therefore does not supply a classical It\^o change-of-variables
formula for the singular equation.  The controlled expansion
\eqref{rg:controlled-U} identifies the stochastic products
involved.  Section~\ref{sec:gauge-noise-transport} constructs
the required comparison directly from predictable heat-kernel
remainders and their finite contractions.
\end{remark}

\section{Predictable gauge transport of the heat enhancement}
\label{sec:gauge-noise-transport}

Rotating the driving Wiener process also conjugates its heat cutoff.  The
resulting error vanishes after one heat integration, but its quadratic products
can retain a finite mean.  We compute that mean and show that the Yang--Mills
contraction cancels it.  The remaining products then converge in the model norms
used by the equation.  We first work with predictable gauges having smooth
initial value because their additional spatial derivative makes the kernel
remainder accessible to It\^o isometry and Burkholder--Davis--Gundy estimates.

Throughout this section $B,C$ are smooth reference connections on the
same principal bundle over a closed Riemannian surface,
$E=T^*\Sigma\otimes\operatorname{ad}P$, and
$A_C=1+\Delta_C$.  We write $S_{C,\epsilon}=e^{-\epsilon A_C}$ and
$\mathcal K_C=(\partial_t+A_C)^{-1}$ for the causal massive heat
integration operator.  All comparisons use the same heat time
$\epsilon$.  Spatial H\"older spaces are denoted by $\mathcal C_x^a$, and
$C_T\mathcal C_x^a$ denotes $C([0,T],\mathcal C_x^a)$, with an
arbitrarily small loss in the exponent when strong continuity is needed.
The paraproduct $f\prec g$ is spatial.  A finite collection of coordinate
charts, bundle frames, and smooth Littlewood--Paley operators may be
fixed to define it.  Changes of this collection give the usual smoother
commutators and do not alter the limits proved below.

\subsection{The one finite quadratic contraction}

\begin{proposition}[Change of the connection in the spatial heat cutoff]
\label{gnt:fixed-cutoff-contraction}
Let $X_{B,C}^\epsilon$ be the stationary solution of
\[
 dX_{B,C}^\epsilon=-A_BX_{B,C}^\epsilon\,dt
                         +S_{C,\epsilon}\,dW_t,
\]
and set $b=C-B$.  In a normal orthonormal frame and a radial $B$-frame,
the difference of the equal-time differentiated covariance has the
following limit, intrinsically interpreted on the diagonal
\begin{equation}
 \mathbb E\bigl[(X_{B,C}^\epsilon)_i^a
       (\nabla_B)_\ell(X_{B,C}^\epsilon)_j^b\bigr]
 -\mathbb E\bigl[(X_{B,B}^\epsilon)_i^a
       (\nabla_B)_\ell(X_{B,B}^\epsilon)_j^b\bigr]
 \longrightarrow
       \frac{\delta_{ij}}{8\pi}(\operatorname{ad}b_\ell)^{ab}.
 \label{gnt:finite-tensor-anomaly}
\end{equation}
Convergence holds in every smooth diagonal coefficient norm.  In
particular, with the nonpositive convention $\mathcal C_{\rm
ad}=\sum_a\operatorname{ad}(e_a)^2$ used in Section~\ref{sec:counterterms},
\begin{equation}
 \Delta\mathbb E[X_i^\epsilon,
                       (\nabla_B)_\ell X_j^\epsilon]
       \longrightarrow
       \frac{\delta_{ij}}{8\pi}\mathcal C_{\rm ad}b_\ell.
 \label{gnt:finite-bracket-anomaly}
\end{equation}
Its Yang--Mills contraction is zero since
\begin{equation}
 \Delta\mathbb E\,Q_B(X^\epsilon,X^\epsilon)_i
       \longrightarrow
       \frac{2-\dim\Sigma}{8\pi}\mathcal C_{\rm ad}b_i=0.
 \label{gnt:two-dimensional-ward}
\end{equation}
\end{proposition}

\begin{proof}
The equal-time covariance operator is
\[
 R_{B,C}^\epsilon
   =\int_0^\infty e^{-rA_B}e^{-2\epsilon A_C}e^{-rA_B}\,dr.
\]
At the centre of a normal radial frame,
$A_C-A_B=-2\operatorname{ad}(b_j)\partial_j+V$, where $V$ has order
zero.  Variations of the principal coefficients are common to the two
operators.  Duhamel's formula for the middle heat operator shows that
the only term contributing to a differentiated diagonal limit is
\[
 4\epsilon\,\operatorname{ad}(b_j(x))
              \int_0^\infty\partial_j H_{2(r+\epsilon)}(x-y)\,dr,
\]
where $H_s(z)=(4\pi s)^{-1}\exp(-|z|^2/(4s))$ is the Euclidean
two-dimensional heat kernel.  Consequently its $y_\ell$ derivative on
the diagonal equals
\[
 4\epsilon\operatorname{ad}(b_j(x))
        \int_0^\infty
           \frac{\delta_{j\ell}}{32\pi(r+\epsilon)^2}\,dr
     =\frac1{8\pi}\operatorname{ad}(b_\ell(x)).
\]
The identity tensor on the one-form slot gives $\delta_{ij}$.

The omitted terms vanish on the diagonal in the limit.  An order-zero
insertion, a first-order coefficient increment, or the first omitted
heat-parametrix term gains at least one power of the heat length.  After the one diagonal derivative its
absolute contribution, including any fixed number of derivatives along
the diagonal, is bounded by
\[
 C_m\epsilon\left(1+
                  \int_0^1(r+\epsilon)^{-3/2}\,dr\right)
       \leq C_m\sqrt\epsilon.
\]
Gaussian off-diagonal bounds treat the complements of the normal
neighbourhoods, and the massive large-time part is $O(\epsilon)$ in
every smooth norm.  These estimates also justify Duhamel integration
and diagonal differentiation before taking the limit.

Finally,
$\sum_{a,b}[e_a,e_b](\operatorname{ad}v)^{ab}
 =\sum_b[[v,e_b],e_b]=\mathcal C_{\rm ad}v$.
This gives \eqref{gnt:finite-bracket-anomaly}.
Summing over $j$ in $2\delta_{ji}b_j-\delta_{jj}b_i$ gives
$(2-\dim\Sigma)b_i$ and proves \eqref{gnt:two-dimensional-ward}.  In particular the tensor limit in
\eqref{gnt:finite-tensor-anomaly} must not be discarded before this
contraction is performed.
\end{proof}

\subsection{A kernel estimate with predictable coefficients}

Fix $0<\kappa<1/16$ and put $\alpha=2-\kappa$.  Let $u$ be a
predictable gauge, $U=\operatorname{Ad}_u$, and assume on a stopped time
interval that
\begin{equation}
 \|U\|_{L^\infty_T\mathcal C_x^\alpha}
 +\|U^{-1}\|_{L^\infty_T\mathcal C_x^\alpha}
 +\|\partial_tU\|_{L^\infty_T\mathcal C_x^{\alpha-2}}
       \leq R.
 \label{gnt:gauge-norm}
\end{equation}
Here the derivative is the distributional time derivative represented
by an essentially bounded Bochner integrable function. We always use
the absolutely continuous representative in
$\mathcal C_x^{\alpha-2}$. In particular, every spatial smoothing of
$U$ is absolutely continuous in time. We take $u(0)$ smooth and deterministic and extend
$u$ constantly to negative times.  This convention makes stationary
linear objects available without an anticipative extension.  The same
proof with zero-start linear objects is described below.
When \eqref{gnt:gauge-norm} is obtained up to a stopping time
$\sigma$, use $U_{t\wedge\sigma}$ thereafter.  This terminal-value
extension preserves the spatial bound and the almost-everywhere weak
time-derivative bound.  An extension by the identity with a jump at
$\sigma$, although harmless for merely identifying a rotated Wiener
process, must not be used in the commutator argument.

Define $H=U\nabla_B U^{-1}-\nabla_C$ on the adjoint bundle.
Its values lie in the inner derivations since $U$ takes values
in the adjoint group. Write $H=\operatorname{ad}h$ using the
unique representative orthogonal to the centre. For spatially
differentiable $u$ this is the projection of $u\cdot B-C$.
The connection transformation formula gives
\begin{equation}
 \|\operatorname{ad}h\|_{L^\infty_T\mathcal C_x^{1-\kappa}}
 +\|\partial_t\operatorname{ad}h\|_{L^\infty_T\mathcal C_x^{-1-\kappa}}
       \leq C_{B,C,R}.
 \label{gnt:h-norm}
\end{equation}
Indeed, $\operatorname{ad}h$ contains one spatial derivative of $U$, and its time
derivative is a sum of products of $\nabla\partial_tU$ with $U^{-1}$
and of $\nabla U$ with $\partial_tU^{-1}$.  Both products are defined
by the ordinary H\"older product theorem, with
$\partial_t\operatorname{ad}h$ in the negative space displayed above.
Only this adjoint coefficient is used below.  A central component of $h$ is invisible
to both the commutator and $\mathcal C_{\rm ad}$ and need not be
controlled by a norm of $U$.
In operator and paraproduct estimates below, writing $h$ as a
multiplier abbreviates this adjoint coefficient.  Lie-algebra-valued
expressions such as $\mathcal C_{\rm ad}h$ retain their literal meaning.

\begin{lemma}[The remainder of the spatial heat commutator]
\label{gnt:kernel-hs}
Define the predictable operator
\[
 D_\epsilon(t)=U_tS_{B,\epsilon}U_t^{-1}-S_{C,\epsilon}.
\]
There is a decomposition, interpreted as an identity of operators on
the noise space,
\begin{equation}
 D_\epsilon\,dW
   =\sum_j\operatorname{ad}(h_j)\prec
                     (2\epsilon\nabla_jS_{C,\epsilon}\,dW)
                           +E_\epsilon\,dW.
 \label{gnt:kernel-decomposition}
\end{equation}
For a spatial dyadic block $\Delta_m$, $m\geq0$, its remainder satisfies
the Hilbert--Schmidt evaluation bound
\begin{equation}
 \sup_x\|\Delta_m E_\epsilon(t;x,\cdot)\|_{L^2(\Sigma)}
  \leq C_{B,C,R}
       \min\{\epsilon^{(\alpha-1)/2},
                                      2^{-m(\alpha-1)}\}.
 \label{gnt:dyadic-hs}
\end{equation}
All bundle indices are included in the Hilbert--Schmidt norm.  The
bound is pathwise and uniform over predictable $U$ satisfying
\eqref{gnt:gauge-norm}.
\end{lemma}

\begin{proof}
In a radial $C$-frame, compare the two heat kernels before applying
them to a distribution.  Their scalar principal Gaussian and one-form
identity are the same.  Taylor expansion of their relative parallel
transport gives
\[
 U(x)H^B_\epsilon(x,y)U^{-1}(y)-H^C_\epsilon(x,y)
   =-\operatorname{ad}(h_j(x))(x-y)^j H_\epsilon(x-y)
                         +\mathscr R_\epsilon(x,y).
\]
The leading term is $2\epsilon\operatorname{ad}(h_j)\nabla_j
H^C_\epsilon$, up to a remainder of the same admissible size.  A
Taylor remainder of $U$ is $O(d(x,y)^\alpha)$, and the first heat
coefficient remainder is $O(\epsilon)$.  Gaussian moment estimates
therefore give
\begin{equation}
 \sup_x\|\mathscr R_\epsilon(x,\cdot)\|_{L^2_y}
                  \leq C_R\epsilon^{(\alpha-1)/2},\qquad
 \|\mathscr R_\epsilon\|_{\mathcal C_x^{\alpha-1}(L^2_y)}
                  \leq C_R.
 \label{gnt:taylor-hilbert}
\end{equation}
We prove the second estimate by taking difference quotients of $U$.  For $d(x,x')\geq\sqrt\epsilon$
it follows from the first estimate.  For
$d(x,x')<\sqrt\epsilon$, subtract the two first-order Taylor
remainders.  The increment of $\nabla U$ is
$O(d(x,x')^{\alpha-1})$.  The differentiated Gaussian terms are bounded
using
$d(x,x')\epsilon^{(\alpha-2)/2}
 \leq d(x,x')^{\alpha-1}$.
The term involving the increment of $h$ has the same bound since
$\|2\epsilon\nabla H^C_\epsilon(x,\cdot)\|_{L^2_y}\leq C$.
This proves \eqref{gnt:taylor-hilbert} in each chart.  Parallel transport
and changes of frames add only bounded smooth coefficients.

Put $G_\epsilon=2\epsilon\nabla S_{C,\epsilon}$ and let $\Delta_N$
be a local spatial block of frequency $N\geq1$. For every integer $L>0$,
\[
 \sup_x\|\Delta_NG_\epsilon(x,\cdot)\|_2
 \lesssim_L \min\{\epsilon N^2,(\epsilon N^2)^{-L}\}=:b_N .
\]
For the first estimate move the derivative onto the block kernel.
Its differentiated row has $L^2$ norm $O(N^2)$ in two dimensions
and the heat operator is bounded on $L^2$. For the second, use
block cancellation of order $2L$ and the heat derivative bound
$\|\nabla_x^{2L}G_\epsilon(x,\cdot)\|_2\lesssim\epsilon^{-L}$.
Smooth cutoffs and frame coefficients obey the same estimates.
Set $a=\alpha-1$. The omitted terms in the low--high product
have coefficient frequency $M\gtrsim N$. Their summed row norm is
\[
 C_R\sum_N b_N\sum_{M\gtrsim N}M^{-a}
       \lesssim_R\epsilon^{a/2}.
\]
At each $M$ the row norm is at most
$C_R M^{-a}\sum_{N\lesssim M} b_N\lesssim_R M^{-a}$.
These terms have frequencies $\lesssim M$ before multiplication
by smooth localisations. Summing $M\gtrsim 2^m$ bounds the output
block by $C_R2^{-ma}$. This proves both bounds for the replacement.
Applying a block to the two estimates in
\eqref{gnt:taylor-hilbert} proves \eqref{gnt:dyadic-hs}.
\end{proof}

\begin{lemma}[A stochastic convolution of the kernel remainder]
\label{gnt:stochastic-remainder}
Under the preceding assumptions, for every $p<\infty$ and
$0<\beta<\alpha-1$, with an arbitrarily small $\nu>0$ satisfying
$\beta+\nu<\alpha-1$,
\begin{equation}
 \left(\mathbb E\left\|\mathcal K_C(E_\epsilon\,dW)
                          \right\|_{C_T\mathcal C_x^{1+\beta}}^p
                    \right)^{1/p}
       \leq C_{p,R,T,\beta,\nu}
                    \epsilon^{(\alpha-1-\beta-\nu)/2}.
 \label{gnt:bdg-remainder}
\end{equation}
The same process tends to zero in parabolic
$\mathcal C_{\mathfrak s}^{1-\kappa}$, after a further arbitrarily
small loss if necessary.  No Gaussian assumption on $E_\epsilon$ is
made.
In addition, for $0<\gamma<1$ and every sufficiently small
$\nu>0$, the same proof gives the faster low-norm estimate
\begin{equation}
 \left(\mathbb E\left\|\mathcal K_C(E_\epsilon\,dW)
                           \right\|_{C_T\mathcal C_x^\gamma}^p
                  \right)^{1/p}
       \leq C_{p,R,T,\gamma,\nu}
                         \epsilon^{(\alpha-1-\nu)/2}.
 \label{gnt:bdg-low-norm}
\end{equation}
\end{lemma}

\begin{proof}
Use a spectral dyadic resolution for $A_C$, so that the output block commutes
with the heat flow.  The estimate \eqref{gnt:dyadic-hs} holds in this resolution
as well since uniform $L^1$ bounds for the block kernels preserve the small
$L^\infty_x(L^2_y)$ bound, while their cancellation gives $2^{-m(\alpha-1)}$ from
the Hilbert-valued $\mathcal C_x^{\alpha-1}$ bound proved above.  The
frequency-localised heat kernel has $L^1$ norm at most $Ce^{-c2^{2m}r}$.  It\^o
isometry
and BDG therefore give, at a fixed point and time,
\[
 \left\|\Delta_m\mathcal K_C(E_\epsilon\,dW)(t,x)
                                      \right\|_{L^p(\Omega)}
 \leq C_pR\,2^{-m}
       \min\{\epsilon^{(\alpha-1)/2},2^{-m(\alpha-1)}\}.
\]
Time increments follow by splitting the stochastic integral at the
earlier time and using the difference of the two heat semigroups in
the remaining integral.  Spatial increments follow from localised
kernel derivatives.  Kolmogorov's estimate, with the moment order
chosen sufficiently large, costs at most $2^{\nu m}$ in taking the
space--time supremum.  For $2^m\leq\epsilon^{-1/2}$ the weighted
bound is
$C\epsilon^{(\alpha-1)/2}2^{(\beta+\nu)m}$.  For
$2^m\geq\epsilon^{-1/2}$ it is
$C2^{-(\alpha-1-\beta-\nu)m}$.  Summation proves
\eqref{gnt:bdg-remainder}.  The temporal estimate gives every exponent below
$1/2$.  Together with the spatial estimate, it yields the stated parabolic
regularity $1-\kappa$, with the allowed loss.
For \eqref{gnt:bdg-low-norm}, use the first term of the minimum in
\eqref{gnt:dyadic-hs}.  The sum of
$2^{-(1-\gamma-\nu')m}$ is finite when the Kolmogorov loss
$\nu'>0$ is sufficiently small.  This proves even the rate without
$\nu$.  The displayed weakened rate is convenient for subsequent
localisation estimates.
\end{proof}

\subsection{Moving the low--high coefficient through the heat equation}

Let $X_\epsilon=\mathcal K_CS_{C,\epsilon}\xi$ be stationary and put
$\eta_\epsilon^j=2\epsilon\nabla_jX_\epsilon$.  For every $\rho>0$,
standard heat covariance estimates give a positive power of
$\epsilon$ in
\begin{equation}
 \|\eta_\epsilon\|_{C_T\mathcal C_x^{1-\rho}}
       +\|\eta_\epsilon\|_{\mathcal C_{\mathfrak s}^{1-\rho}}
                      \longrightarrow0
                  \quad\hbox{in every finite }L^p.
 \label{gnt:eta-small}
\end{equation}
More precisely, if $X=\mathcal K_C\xi$ is bounded in
$C_T\mathcal C_x^{-\rho_0}$, heat smoothing gives
\begin{equation}
 \|\eta_\epsilon\|_{C_T\mathcal C_x^s}
       \leq C\epsilon^{(1-s-\rho_0)/2}
                        \|X\|_{C_T\mathcal C_x^{-\rho_0}},
 \qquad -1<s<1-\rho_0.
 \label{gnt:eta-rate-scale}
\end{equation}
Here $\rho_0>0$ can be chosen as small as needed independently of
the regularity loss $\kappa$ in the gauge norm.
The covariant derivative commutes with the compatible
Laplace-type operators up to a first-order operator. We keep
this term in the product equation below.

\begin{proposition}[Expansion for a predictable smooth-initial gauge]
\label{gnt:linear-expansion}
Define
\[
 Z_\epsilon=\mathcal K_C(D_\epsilon\,dW),\qquad
 \widetilde X_\epsilon=X_\epsilon+Z_\epsilon.
\]
Then
\begin{equation}
 Z_\epsilon
       =\sum_j\operatorname{ad}(h_j)\prec\eta_\epsilon^j
                                 +R_\epsilon,
 \qquad
 R_\epsilon\longrightarrow0
                  \quad\hbox{in }C_T\mathcal C_x^{2-2\kappa},
 \label{gnt:linear-expansion-formula}
\end{equation}
locally in probability and in every finite $L^p$ under stopped
bounds.  Also $Z_\epsilon\to0$ in
$\mathcal C_{\mathfrak s}^{1-\kappa}$ and in
$C_T\mathcal C_x^{1-\kappa}$.  The convergences have a positive
power of $\epsilon$, with constants depending on the stopped gauge
norm.
For $0<\nu<\kappa/4$ the weaker norm also satisfies
\begin{equation}
 \|R_\epsilon\|_{C_T\mathcal C_x^{1/2}}
       +\|Z_\epsilon\|_{C_TL^\infty_x}
       =O_{L^p}\bigl(\epsilon^{(1-\kappa-\nu)/2}\bigr).
 \label{gnt:fast-low-norm}
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{gnt:stochastic-remainder} with
$1+\beta=2-2\kappa$ and $0<\nu<\kappa$.  It remains to consider
the low--high term in \eqref{gnt:kernel-decomposition}.  Every low
spatial block of $h$ has finite variation in time.  It\^o's product
formula for that block and the stochastic heat equation for
$\eta_\epsilon$ therefore has no quadratic covariation term.
For $\eta_\epsilon=2\epsilon\nabla X_\epsilon$ the exact formula is
\begin{align*}
 (\partial_t+A_C)(h\prec\eta_\epsilon)
  & = h\prec(2\epsilon\nabla S_{C,\epsilon}\xi)
       +(\partial_th)\prec\eta_\epsilon
       +\mathcal C_A(h,\eta_\epsilon)\\
  &\quad +2\epsilon h\prec
          \bigl((A_C^{(1)}\nabla-\nabla A_C)X_\epsilon\bigr),
\end{align*}
where $A_C^{(1)}$ is the compatible operator on $T^*\Sigma\otimes E$
and $\mathcal C_A(h,\eta)=A_C(h\prec\eta)-h\prec A_C^{(1)}\eta$.
The curvature term in the last line has size $O_{L^p}(\epsilon)$ in
$L^\infty_T\mathcal C_x^{-1-\rho_0}$ by the first-order commutator
bound. In $L^\infty_T\mathcal C_x^{-\kappa}$ it has size
$O_{L^p}(\epsilon^{(1+\kappa-\rho_0)/2})$ by smoothing
$X_\epsilon$ to $\mathcal C_x^{1-\kappa}$. After heat integration
these bounds suffice respectively in $\mathcal C_x^{1/2}$ and
$\mathcal C_x^{2-2\kappa}$, with the required rates.

For instance, commuting a smooth principal coefficient $a$ past
a block of frequency $N$ costs one derivative rather than two.
On input frequencies comparable to $N$, use
$\|[a,\Delta_N]\|_{\infty\to\infty}\lesssim N^{-1}\|\nabla a\|_\infty$
before the factor $N^2$ from the differentiated input. Separated
frequencies force a block of $a$ at least as large as the larger
frequency and hence give arbitrarily rapid decay. This applies
to the common scalar principal part on the two tensor bundles.

Take $\rho>0$ in \eqref{gnt:eta-small} much smaller than $\kappa$.
The paraproduct places the time derivative in the low frequencies.
This gives
\[
 \|S_{m-2}\partial_th\|_\infty
       \leq C_R2^{(1+\kappa)m},\qquad
 \|\Delta_m\eta_\epsilon\|_\infty
       \leq o(1)2^{-(1-\rho)m}.
\]
Its $m$th block is bounded by $o(1)2^{(\kappa+\rho)m}$,
and heat integration contributes $2^{-2m}$.  The terms involving
$A h$ and $\nabla h$ have the same bound.  A small exponent loss
in the deterministic Schauder estimate puts their integrals in
$C_T\mathcal C_x^{2-2\kappa}$, with convergence to zero.  This is
the specific frequency summation that permits
$\partial_th\in\mathcal C_x^{-1-\kappa}$.

For the faster low norm, use \eqref{gnt:eta-rate-scale} with
$s=-\rho$, where $\rho,\rho_0>0$ are much smaller than
$\kappa$.  The same commutator forcing now belongs to
$\mathcal C_x^{-1-\kappa-\rho}$ with size
$O_{L^p}(\epsilon^{(1+\rho-\rho_0)/2})$.  Heat integration places
it in $C_T\mathcal C_x^{1/2}$, with that rate, since
$1-\kappa-\rho>1/2$.  Combine this with
\eqref{gnt:bdg-low-norm}.  Finally use
\eqref{gnt:eta-rate-scale} at a sufficiently small positive $s$
to bound $h\prec\eta_\epsilon$ in $L^\infty$.  This proves
\eqref{gnt:fast-low-norm}.  This rate controls the low--high product
of $R_\epsilon$ with $\nabla X_\epsilon$ in
$\mathcal C_x^{-2\kappa}$.

For the parabolic assertion, the kernel expansion before taking
paraproducts gives $\sup_x\|D_\epsilon(t;x,\cdot)\|_2\le C_R$.
The same spectral-block argument as in
Lemma~\ref{gnt:stochastic-remainder} bounds a block of $Z_\epsilon$
of frequency $N$ at a point by $C_{p,R}N^{-1}$ in $L^p(\Omega)$,
and its time increment by
$C_{p,R}N^{-1}\min\{1,N|t-s|^{1/2}\}$.
Spatial Bernstein and the time Sobolev embedding thus give uniform
bounds in $\mathcal C_{\mathfrak s}^{1-\kappa/2}$.
Indeed a time Sobolev exponent $(1-\kappa/4)/2$ costs
$N^{1-\kappa/4}$, and the spatial supremum costs $N^{2/p}$,
so the series converges for $p>8/\kappa$. For the spatial bound use a time Sobolev exponent strictly
between $1/p$ and $\kappa/8$, increasing $p$ if necessary. Interpolation with \eqref{gnt:fast-low-norm} gives a
positive rate in $\mathcal C_{\mathfrak s}^{1-\kappa}$.
The constant extension to negative times makes the product identity
valid for the whole causal massive integral without an initial
boundary term.  Alternatively use zero-start $X^0_\epsilon$ and
$\eta^0_\epsilon=2\epsilon\nabla X^0_\epsilon$.  Then
$\eta^0_\epsilon(0)=0$ and again no initial product occurs.  If one
uses a stationary $\eta_\epsilon$ together with a zero-start defect,
the term $-e^{-tA_C}(h(0)\prec\eta_\epsilon(0))$ must be retained.
The first two conventions eliminate this initial boundary term.
\end{proof}

\subsection{The Gaussian resonance and the contracted enhancement}

\begin{lemma}[A disappearing resonance with a nonzero mean]
\label{gnt:gaussian-resonance}
For stationary $X_\epsilon$ and
$\eta_\epsilon^\ell=2\epsilon\nabla_\ell X_\epsilon$, the centred
products
\[
 X_{\epsilon,i}^a\,\nabla_k\eta_{\epsilon,j}^{\ell,b}
       -\mathbb E[X_{\epsilon,i}^a\,
                              \nabla_k\eta_{\epsilon,j}^{\ell,b}],
 \qquad
 \eta_{\epsilon,i}^{\ell,a}\,\nabla_kX_{\epsilon,j}^b
       -\mathbb E[\eta_{\epsilon,i}^{\ell,a}\,
                                      \nabla_kX_{\epsilon,j}^b]
\]
tend to zero in $C_T\mathcal C_x^{-\sigma}$ for every
$\sigma>0$, in every finite $L^p$, with a positive power of
$\epsilon$.  Their means satisfy
\begin{align}
 \mathbb E[X_{\epsilon,i}^a\,
                    \nabla_k\eta_{\epsilon,j}^{\ell,b}]
      &=-\frac1{16\pi}\delta_{ij}\delta_{k\ell}\delta^{ab}
                                                    +o(1),
                                                     \label{gnt:mean-one}\\
 \mathbb E[\eta_{\epsilon,i}^{\ell,a}\,
                              \nabla_kX_{\epsilon,j}^b]
      &=\frac1{16\pi}\delta_{ij}\delta_{k\ell}\delta^{ab}
                                                    +o(1).
                                                     \label{gnt:mean-two}
\end{align}
The remainders tend to zero in every smooth spatial coefficient
norm.  For the zero-start $\eta^0_\epsilon$, paired with stationary
$X_\epsilon$, replace $1/(16\pi)$ by
$t/(16\pi(t+\epsilon))$.  The spatial remainder still tends uniformly
to zero on bounded time intervals.
\end{lemma}

\begin{proof}
Wick's formula bounds the equal-time covariance of either centred
product, at spatial distance $r$, by
\[
 C\epsilon^2(r+\sqrt\epsilon)^{-4}
                    \bigl(1+|\log(r+\sqrt\epsilon)|\bigr).
\]
This function has spatial $L^1$ norm at most
$C\epsilon(1+|\log\epsilon|)$, and the pointwise variance is at
most $C(1+|\log\epsilon|)$.  Consequently a spatial block of scale
$2^m$ has pointwise second moment bounded by
\[
 C\min\{\epsilon2^{2m},1\}(1+|\log\epsilon|).
\]
The two terms in Wick's formula use respectively
$C_\epsilon\,\epsilon^2\nabla^4 C_\epsilon$ and
$\epsilon^2(\nabla^2 C_\epsilon)^2$.
These bounds follow from the heat covariance representation and its
Gaussian derivative estimates, so they remain valid in local bundle
frames.  The smooth off-diagonal terms are smaller.

Gaussian hypercontractivity supplies all finite moments.
Write $F_\epsilon$ for either centred product,
$L_\epsilon=1+|\log\epsilon|$ and
$a_N=\min\{1,N\sqrt\epsilon\}$. For $r=0,1,2$ the linear time
increment has pointwise $L^p$ bound
\[
 \|\nabla^r(X_\epsilon(t)-X_\epsilon(s))(x)\|_{L^p}
 \lesssim_p \epsilon^{-r/2}(|t-s|/\epsilon)^{1/2}.
\]
This follows by integrating the differentiated heat covariance
over an interval of length $|t-s|$ starting at $2\epsilon$.
For zero start one may also subtract the independent past
convolution, an orthogonal projection in the first chaos.
The product difference estimate, uniform block $L^1$ bounds
and the preceding fixed-time estimate give
\[
 \|\Delta_N(F_\epsilon(t)-F_\epsilon(s))(x)\|_{L^p}
 \lesssim_p L_\epsilon
       \min\{a_N,(|t-s|/\epsilon)^{1/2}\}.
\]
Use the geometric interpolation of these two bounds with weight
$2d$ on the second, and take $1/p<d'<d<1/2$. The time embedding
$W^{d',p}\subset C$ and spatial Bernstein give
\[
 \|\Delta_N F_\epsilon\|_{L^p(\Omega;C_T L^\infty)}
 \lesssim_{p,T,d,d'} L_\epsilon N^{2/p}
               a_N^{1-2d}\epsilon^{-d}.
\]
Choose $0<s<\min(\sigma/2,1/2)$, $d<s/4$, and $p$ sufficiently
large. Since $a_N^{1-2d}\le (N\sqrt\epsilon)^s$, the sum with
weights $N^{-\sigma}$ is $O(L_\epsilon\epsilon^{s/2-d})$.
Increasing the moment order proves the result in every finite moment.

For the means, the covariance is
$\frac12\int_{2\epsilon}^\infty H_r\,dr$.  At a normal radial
diagonal, two derivatives on the same variable of the principal heat
kernel give $-\delta_{k\ell}/(8\pi r^2)$, whereas one derivative on
each variable gives the opposite sign.  Multiplication by
$2\epsilon$ yields \eqref{gnt:mean-one}--\eqref{gnt:mean-two}.
The first omitted diagonal term is $O(r^{-1})$, hence contributes
$O(\epsilon(1+|\log\epsilon|))$.  For zero start the integral ends
at $2\epsilon+2t$, giving the displayed factor.  The statement about
smooth coefficient derivatives follows by diagonal differentiation
of the heat parametrix.
\end{proof}

\begin{lemma}[The equation-generated finite model]
\label{gnt:equation-model-factorization}
The coupled Yang--Mills fixed point factors through the following
equation-generated finite model.  Retain the noise and jet sectors,
$X$, $X_1=\nabla\mathcal K_C\xi$, the Wick-square and Wick-cube
sectors, and the contracted forcing symbol
\[
 \mathsf Q=\mathfrak q_C(X,X_1),\qquad
 Y=\mathcal K_C\mathsf Q,\qquad
 Y_1=\nabla\mathcal K_C\mathsf Q.
\]
Here $\mathfrak q_C$ is the algebraic contraction of a solution
slot and a derivative slot in
\eqref{eq:exact-quadratic-coefficient}.  Retain also the one-noise
responses of $\mathfrak q_C(v,X_1)$ and $\mathfrak q_C(X,w)$ for smooth solution and derivative
jets $v,w$, their required planted responses $\Psi$, and the four
critical contractions
\[
 \mathfrak q_C(X,Y_1),\quad \mathfrak q_C(Y,X_1),\quad
 \mathfrak q_C(X,\Psi_1),\quad \mathfrak q_C(\Psi,X_1).
\]
Include their jet multiples, reexpansion descendants, and the two
planted kernel types in the finite forcing and solution windows
of the singular fixed-point theorem.  Denote this collection by
$\mathfrak T_{\rm YM}$.
The outer contractions and one-noise responses are polarised over
the finite tensor coefficient families of solution and derivative
jets.  In particular an endomorphism acting on a $Y$ or $\Psi$
slot is retained.  The inner pure two-noise vertex remains the
fixed contraction $\mathsf Q=\mathfrak q_C(X,X_1)$.

This collection is closed under reexpansion and under every
truncated product and integration used by the fixed point on its
closed affine Picard subspace, on which the coefficients of $X$ in $U$
and of $X_1$ in $U_1$ are fixed to the identity.  The restricted
model and the solution map on this subspace are locally Lipschitz
functions of this contracted finite enhancement.  In particular,
the free tensor component $X\otimes\nabla X$ is not needed
separately.  A finite shift
\begin{equation}
 (X\otimes\nabla X)_{ij,k}^{ab}
       \longmapsto (X\otimes\nabla X)_{ij,k}^{ab}
                        +\delta_{ij}(\operatorname{ad}v_k)^{ab}
 \label{gnt:invisible-shift}
\end{equation}
does not change any equation-generated component, provided its
descendants are formed after the Yang--Mills contraction.
\end{lemma}

\begin{proof}
We restrict the finite construction to the equation-generated
symbols.  The bracket and metric contractions in $Q_C$ are
parallel for the chosen tensor-product connections.  They commute with bundle
transport and its covariant jet operations.  In this construction
one first contracts to the $E$-valued forcing slot and then applies
the original heat kernel on $E$, or its differentiated kernel.
No commutation of a contraction with heat kernels on different
tensor bundles is asserted.  The precision corrections are those
of this integration operator on contracted inputs.  The contraction of
\eqref{gnt:invisible-shift} is zero pointwise by
$2\delta_{ji}v_j-\delta_{jj}v_i=0$.  Any outer jet or bundle
endomorphism multiplies this zero after contraction.

First consider reexpansion without jet decorations.  The negative linear symbols $X,X_1$ have no jet subtraction.
In the paired solution sectors, reexpansion of higher planted
symbols contributes only jets and higher planted descendants.
Thus the coefficients of $X$ in $U$ and of $X_1$ in $U_1$ remain
the identity.
Reexpanding $Y$ or a one-noise response
$\Psi_v$ adds its canonical jet and, for $\Psi_v$, reexpands the
coefficient jet $v$.  Hence reexpanding $\mathfrak q_C(Y,X_1)$ adds only
$\mathfrak q_C(j,X_1)$, while reexpanding $\mathfrak q_C(X,Y_1)$ adds only
$\mathfrak q_C(X,j_1)$.  These are precisely the one-noise jet-labelled
terms already retained.  The same argument applies to
$\Psi,\Psi_1$.  Reexpanding the cubic contraction adds only its
retained Wick-square and one-noise jet-labelled terms.  For
decorated symbols the jet product rule gives this same finite
list with all retained jet degrees.  The bundle precision defect has
the same form, since the two integration extensions act linearly
on that contracted $E$-valued input.  Thus the staged
integration and reexpansion proof of the model-construction theorem
restricts to $\mathfrak T_{\rm YM}$, with the same precision
bounds and local Lipschitz estimates.

More explicitly write $U=X+H$, $U_1=X_1+H_1$ at the symbol
level, with the initial heat lifts included in $H,H_1$.
The first possible degrees of $H,H_1$ are $0$ and
$-2\kappa-\vartheta$, respectively. All four terms in
\[
 \mathfrak q_C(U,U_1)=\mathsf Q+\mathfrak q_C(H,X_1)
       +\mathfrak q_C(X,H_1)+\mathfrak q_C(H,H_1)
\]
are truncated at $\bar\gamma$. The two remainders contain no
leading noise symbol even after reexpansion, because the linear
symbols have exact reexpansion and the higher responses acquire
only jets and reexpanded higher responses. Thus the first term
has constant scalar coefficient one and cancels from differences
of iterates. Each other term uses a jet or a higher response,
both before and after reexpansion. Applying the product estimates
to these three terms separately proves the same difference
estimate on the affine subspace.
The leading quadratic term produces $Y$. The jet terms produce
the $\Psi$ families, and the next multiplications are precisely
the four retained contractions. The cubic projection in
Section~\ref{sec:analysis} uses only Wick powers and
their jet multiples.
The restriction does not define arbitrary products of two
independently matrix-weighted leading noise symbols.  Those
products are unnecessary for the additive equation.  This proves
the factorisation and the assertion about
\eqref{gnt:invisible-shift}.
\end{proof}

\begin{theorem}[Predictable transport of the Yang--Mills enhancement]
\label{gnt:predictable-transport}
Let $u$ satisfy \eqref{gnt:gauge-norm}, with smooth deterministic
initial value.  Let $X_\epsilon$ be the stationary linear object
driven by $S_{C,\epsilon}\,dW$, and let
$\widetilde X_\epsilon$ be driven by
$U S_{B,\epsilon}U^{-1}\,dW$, using the constant past extension
specified above.  Then, locally in probability,
\begin{equation}
 Q_C(\widetilde X_\epsilon,\widetilde X_\epsilon)
           -Q_C(X_\epsilon,X_\epsilon)
          \longrightarrow0
                 \quad\hbox{in }C_T\mathcal C_x^{-2\kappa}.
 \label{gnt:quadratic-transport}
\end{equation}
Its heat integral converges to zero in
$\mathcal C_{\mathfrak s}^{2-3\kappa}$ and in
$C_T\mathcal C_x^{2-3\kappa}$, with the usual initial lift when
stationary objects are used.  The Wick powers, jet-response
resonances, and the two three-noise derivative resonances needed for
the Yang--Mills fixed point have the same limits for the two noises.
The corresponding models on $\mathfrak T_{\rm YM}$ converge to
each other in their working model norms with any positive
homogeneity slack.
The same deterministic local subtraction coefficients are used on
both sides.  The assertion holds uniformly under stopped bounds for
families $u=u_\epsilon$ satisfying \eqref{gnt:gauge-norm}.

This is a statement for the contracted Yang--Mills equation and its
required jet responses.  It does not assert equality of the limits
of all uncontracted quadratic tensor components.
\end{theorem}

\begin{proof}
Insert \eqref{gnt:linear-expansion-formula}.  First check the
low--high term which has the least favourable output regularity.
Heat smoothing and the uncut Gaussian bound give
\[
 \|\nabla X_\epsilon\|_{C_T\mathcal C_x^{-2\kappa}}
       \leq C\epsilon^{-(1-2\kappa+\rho_0)/2}
                          \|X\|_{C_T\mathcal C_x^{-\rho_0}}.
\]
Consequently \eqref{gnt:fast-low-norm} implies
\begin{equation}
 \|Z_\epsilon\prec\nabla X_\epsilon\|_
                                      {C_T\mathcal C_x^{-2\kappa}}
       =O_{\mathbb P}
              \bigl(\epsilon^{(\kappa-\nu-\rho_0)/2}\bigr)
                    \longrightarrow0,
 \label{gnt:bad-low-high}
\end{equation}
where $\nu+\rho_0<\kappa$. Conversely,
$(\nabla X_\epsilon)\prec Z_\epsilon$ tends to zero in
$C_T\mathcal C_x^{-\kappa-\rho_0}$ by the negative low-frequency
bound. The resonance $X_\epsilon\circ\nabla R_\epsilon$ tends
to zero since $1-2\kappa-\rho_0>0$. Estimate
\eqref{gnt:bad-low-high} also treats
$R_\epsilon\prec\nabla X_\epsilon$.  The other two Bony pieces
of $R_\epsilon\nabla X_\epsilon$ have positive regularity sum,
because $(2-2\kappa)+(-1-\rho_0)>0$, and tend to zero using the
high norm of $R_\epsilon$.  In $X_\epsilon\nabla Z_\epsilon$,
both nonresonant paraproducts tend to zero in
$\mathcal C_x^{-2\kappa}$ directly from
$\nabla Z_\epsilon\to0$ in $\mathcal C_x^{-\kappa}$ and
the Gaussian loss $\rho_0<\kappa$.
For $Z_\epsilon\nabla Z_\epsilon$ the two regularities
$1-\kappa$ and $-\kappa$ have positive sum.

Put $H_\ell=\operatorname{ad}(h_\ell)$. Choose
$0<\rho_0<\rho<\kappa/4$ and $0<s<\kappa/2$.
In local coordinates the difference
$\nabla(H\prec\eta)-H\prec\nabla\eta$ is small in
$\mathcal C_x^{1-\kappa-\rho}$, since the top remaining term
is $(\nabla H)\prec\eta$ and the frame terms have order zero.
Its product with $X_\epsilon$ therefore tends to zero.
The spatial commutator
\[
 (a\prec b)\circ c-a(b\circ c)
\]
maps exponents $(A,B,D)$ into $A+B+D$ when $0<A<1$ and
$B+D<0<A+B+D$. Indeed,
$R_i=\Delta_i(a\prec b)-a\Delta_i b$ has sup norm
$O(2^{-i(A+B)})$ on the unit balls. This follows by commuting
the low factor through the block using its $A$-H\"older increment
and bounding its discarded high tail by $O(2^{-iA})$.
The commutator is $\sum_{i\sim j}R_i\Delta_j c$.
At output frequency $2^k$, terms with $i\ge k-O(1)$ are
summable with bound $C2^{-k(A+B+D)}$. For $i<k-O(1)$ only
$-a\Delta_i b\Delta_j c$ contributes, with the frequency of
$a$ comparable to $2^k$. The sum is then bounded by
$C2^{-kA}\sum_{i<k}2^{-i(B+D)}\lesssim2^{-k(A+B+D)}$.
Here the two exponent triples are
$(1-\kappa,-\rho,-\rho)$ and
$(1-\kappa,1-\rho,-1-\rho)$. The commutators tend to zero
by \eqref{gnt:eta-small}.

To use Lemma~\ref{gnt:gaussian-resonance}, we must pass from
the remaining resonances to full products. The nonresonant terms
of $X_\epsilon\nabla\eta_\epsilon$ and the term
$(\nabla X_\epsilon)\prec\eta_\epsilon$ tend to zero in
$C_T\mathcal C_x^{-2\rho}$ by the negative-exponent
paraproduct estimates. For the other term,
\[
 \|\eta_\epsilon\prec\nabla X_\epsilon\|_{C_T\mathcal C_x^{-2\kappa}}
 \lesssim \|\eta_\epsilon\|_{C_T\mathcal C_x^s}
           \|\nabla X_\epsilon\|_{C_T\mathcal C_x^{-2\kappa}}
 =O_{L^p}\bigl(\epsilon^{(2\kappa-s-2\rho_0)/2}\bigr).
\]
Here \eqref{gnt:eta-rate-scale} gives the first factor. Since
$1-\kappa>2\kappa$, multiplication of the errors by $H_\ell$
is continuous. The resulting principal tensor, before taking
the bracket, is
\[
  \frac{\delta_{ij}}{16\pi}
    \bigl((H_k)^{ab}-(H_k)^{ba}\bigr)
     =\frac{\delta_{ij}}{8\pi}(H_k)^{ab}.
\]
The first term comes from $\eta_i\nabla X_j$ and the second
from $X_i\nabla\eta_j$. Skew adjointness gives the last equality.
The errors vanish in $C_T\mathcal C_x^{-2\kappa}$ under the
stopped bounds. No conditioning on the random coefficient is
used. Taking the bracket gives
$\delta_{ij}\mathcal C_{\rm ad}h_k/(8\pi)$, and
\eqref{eq:exact-quadratic-coefficient} cancels it.
At zero start the scalar factor $1/(8\pi)$ becomes
$t/(8\pi(t+\epsilon))$. In either case the spatial contraction
is proportional to $2\delta_{ji}h_j-\delta_{jj}h_i=0$, with
summation over $j$. This proves \eqref{gnt:quadratic-transport}.
The spatial bound controls the parabolic distribution norm by
integrating each rescaled spatial test in time.

On every negative unit time interval the same estimates hold
with a uniform moment bound, by the constant past extension.
The far past contribution to the heat response is bounded
in any fixed smooth norm by their exponentially weighted sum.
Applying the local heat estimate on the remaining cylinder
therefore gives the asserted convergence of $\delta Y$, also
at its initial trace.

To compare the remaining singular products, write $\delta X=Z_\epsilon$
and $\delta Y$ for the quadratic response difference.  The factors in their differences have the following
parabolic regularity sums, using an arbitrarily small Gaussian loss
$\rho>0$
\[
\begin{array}{c|c}
 \text{product}&\text{sum of parabolic regularities}\\ \hline
 \delta X\,\nabla Y &(1-\kappa)+(-2\rho)>0\\
 X\,\nabla\delta Y &-\rho+(1-3\kappa)>0\\
 \delta Y\,\nabla X &(2-3\kappa)+(-1-\rho)>0\\
 Y\,\nabla\delta X &(1-2\rho)+(-\kappa)>0\\
 :X^2:\,\delta X &-2\rho+(1-\kappa)>0.
\end{array}
\]
Thus the differences are classical parabolic products. In
particular the last row uses the spacetime Wick square and
requires no time restriction of the quadratic forcing.
These estimates are uniform over each retained finite tensor
polarisation of the outer coefficient slots.  Only the inner
two-noise vertex required the Yang--Mills Ward identity.
The term $\delta Y\,\nabla X$ can still have regularity
$-1-\rho$ globally. Its pointed estimate uses the subtraction
of the transported value of $\delta Y$.
In a rescaled parabolic unit ball at $z$ of radius $\lambda$,
the $\mathcal C_{\mathfrak s}^{1+2\rho}$ norm of
$\delta Y(\cdot)-\tau_{\cdot\leftarrow z}\delta Y(z)$ is at most
$C\lambda\|\delta Y\|_{\mathcal C_{\mathfrak s}^{2-3\kappa}}$.
Indeed the constant term vanishes, the scaled spatial gradient
has a factor $\lambda$, and all higher seminorms have at least
that gain. The rescaled $\mathcal C_{\mathfrak s}^{-1-\rho}$
norm of $\nabla X$ is bounded by $C\lambda^{-1-\rho}$ times
its original norm. Multiplication on the unit ball gives the
claimed $o_{\mathbb P}(1)\lambda^{-\rho}$ pointed estimate,
since $1+2\rho>1+\rho$. The argument also applies to
$\delta\Psi$. The terms with $\nabla Z$ already have the
global bound of degree $-\kappa$, which suffices for either
outer critical degree.

For a smooth solution-jet coefficient $v$, the difference of its
response is
$\mathcal K_C\{Q_C(v,\delta X)+Q_C(\delta X,v)\}$ and has
regularity $2-\kappa$ up to an arbitrarily small loss.  The same
product check treats both jet resonances.  The deterministic
logarithmic subtractions multiply either the same surviving jet on
both sides or $\delta X$.  The latter contribution tends to zero
because \eqref{gnt:linear-expansion-formula} has a positive power
rate.  Wick-square corrections in the cubic difference are handled
in the same way.  This covers the finite forcing and solution window
in Lemma~\ref{gnt:equation-model-factorization}, including its
pointed and jet decorations.  That lemma shows that these restricted data determine the model and
solution map.  The argument uses only this restriction of the
free-tensor construction. Uniformity here means that the
supremum, over the stopped inputs with bound $R$, of the
probability of exceeding any fixed tolerance tends to zero.
All coefficient estimates are pathwise with deterministic
constants on this class. The stochastic bounds use predictable
integrands and uniform moment estimates.

It remains to verify convergence in the model norms.  For the noise
leaf, the distributional identity
\[
 D_\epsilon\xi=(\partial_t+A_C)Z_\epsilon
               \longrightarrow0
                   \quad\text{in }\mathcal C_{\mathfrak s}^{-1-\kappa}
\]
follows from Proposition~\ref{gnt:linear-expansion}.  This is stronger
than its assigned white-noise degree.  The linear planted leaf
and differentiated leaf follow in the same way.

For the precision defects, apply
Lemma~\ref{mod:jet-commutator} to differences.  An inner quadratic
source difference is in $\mathcal C_{\mathfrak s}^{-2\kappa}$,
one order better than the original quadratic source.  An inner
one-noise response source difference is in
$\mathcal C_{\mathfrak s}^{-\kappa}$, again one order better.
Multiplication by a coefficient remainder vanishing to parabolic
order $N$, followed by either of the two heat kernels and its
prescribed jet subtraction, therefore obeys the original
precision table with at least its original slack.  At a critical
outer vertex the differences are the classical products in the
displayed table.  The pointed value subtraction was checked
explicitly above.  Root coefficient remainders and several
coefficient slots are handled by the same finite telescoping
identity as in the model-assembly proof.  For the inner decorations of positive order $m$ the same
argument uses $N=m$ in \eqref{mod:commutator-product}, with
$a=\rho$ or $2\rho$ and $b=\rho$. In a telescoping difference
the changed inner input tends to zero in the weaker
$\mathcal C_{\mathfrak s}^{-1-a}$ norm, or the outer difference
tends to zero in $\mathcal C_{\mathfrak s}^{1-i-b}$. In the
basic pointed product use the rescaled estimate above. Thus
both the degree-$m$ gain and the top polynomial for $i=2$
persist. The local logarithmic
terms cause no loss because
$|\log\epsilon|Z_\epsilon\to0$ in its stated norms.

Thus both the realisation bounds and the
$\Pi_q\Gamma_{q,p}-\Pi_p$ precision bounds converge on
$\mathfrak T_{\rm YM}$.  The staged deterministic integration
extension first adds $Y,\Psi$ and their differentiated kernel
types.  Its local Lipschitz estimate gives their $\Gamma$ bounds.
Multiplicative reexpansion then gives the $\Gamma$ bounds for
the retained critical products, and the last integration
extension gives the terminal responses.  This proves convergence in all three model seminorms.
\end{proof}

\begin{corollary}[The fixed drift is independent of the smooth heat
cutoff connection]
\label{gnt:cutoff-universality}
Fix the DeTurck drift with reference $B$ and initial data in the class
of the fixed-reference local existence theorem.  For any smooth
connection $C$, replacing $S_{B,\epsilon}\,dW$ by
$S_{C,\epsilon}\,dW$ in its bare approximation gives the same local
limit.  The convergence is in the local topologies of that theorem.
\end{corollary}

\begin{proof}
Apply Theorem~\ref{gnt:predictable-transport} with constant gauge
$u=1$ and interchange the names of the drift and cutoff references.
The contracted quadratic difference tends to zero, and the proof
checks every remaining forcing symbol.  Continuity of the coupled
singular fixed point and its initial lift gives the conclusion.
The finite tensor contribution in
\eqref{gnt:finite-bracket-anomaly} vanishes after the
Yang--Mills contraction. This corollary concerns spatial heat
regularisation.  It does not identify schemes with a temporal
mollifier.
\end{proof}

\subsection{Stability when the rotated Brownian motion also varies}

\begin{lemma}[Stability of canonical enhancements under rotation]
\label{gnt:rotated-brownian-stability}
Let $V_n,V$ be predictable orthogonal multipliers and write
$dW^{(n)}=V_n\,dW$, $dW^{(\infty)}=V\,dW$. Suppose
$V_n\to V$ in probability in operator supremum norm on each
compact time interval. Then the canonical enhanced data of
Section~\ref{sec:causal-flow} converge in probability in their
local working norms. The same conclusion holds jointly for
any fixed finite collection of deterministic-kernel iterated
It\^o integrals of finite $L^2$ norm.
\end{lemma}
\begin{proof}
Use $\mathsf U=H^{-m}(E)$ with $m>2$, and adjoin the same
independent Wiener past when the motions start at zero.
For $I:L^2(E)\hookrightarrow\mathsf U$,
\[
 \mathbb E\sup_{t\le T}
    \|W^{(n)}_t-W^{(\infty)}_t\|_{\mathsf U}^2
 \le 4\|I\|_{\rm HS}^2
     \mathbb E\int_0^T\|V_n(s)-V(s)\|_{\rm op}^2\,ds
 \longrightarrow0
\]
by the uniform bound $2$ on the integrand before squaring.
The two-sided paths converge in probability in the locally
uniform topology and have the same Wiener law $\mu$.
By Lemma~\ref{causal:regular-set}, the canonical enhanced tuple
has a Borel version on path space with values in the separable
metric space $\mathfrak Z$. The It\^o integrals likewise have
Borel versions by step-kernel approximation in $L^2(\mu)$.
For each $\delta>0$, Lusin's theorem gives a compact set of
$\mu$-measure above $1-\delta$ on which this joint map is
uniformly continuous. The probability that either input lies
outside the set is at most $2\delta$. Convergence of the inputs
in probability and then $\delta\downarrow0$ prove the assertion.
\end{proof}

The finite term in Proposition~\ref{gnt:fixed-cutoff-contraction}
is the heat-kernel analogue of the tensor correction in the
torus analysis of Bringmann and Cao
\cite[Lemma~7.60 and Proposition~7.58 in the cited preprint]{BringmannCao2026}.
A smooth initial comparison gauge gives the additional spatial
derivative used above.  For rough initial gauges the direct
Hilbert--Schmidt summation in Lemma~\ref{gnt:stochastic-remainder}
does not give the required remainder regularity.  Section~7.2 of the same preprint treats an
additional causal product.  In Section~\ref{rft:section} we remove
the cutoff for each smooth gauge before passing to the rough
initial gauge.  Spatial, predictable regularisation is essential
to the finite-variation It\^o calculation above.  Space--time
regularisations have additional finite covariance corrections, as
demonstrated in \cite[Section~7]{ChandraChevyrevHairerShen2022}.

\section{Reference covariance of the local continuum flow}
\label{sec:reference-flow-transport}
\label{rft:section}

The comparison gauge transforms a smooth cutoff solution into an equation with
the desired drift and a conjugated noise cutoff.  The preceding section
identifies the limiting enhancement of this noise.  Continuity of the singular
solution map will therefore identify the transformed limit with the solution in
the new reference.  We take this cutoff limit for each smooth initial gauge
before passing to rough initial gauges.

The solutions are the bare spatial-heat limits
of Theorem~\ref{thm:fixed-reference-continuum}, with the finite
normalisation fixed there.  Write
$A_B(t;A_0,W)$ for the solution with reference $B$, initial
connection $A_0$, and cylindrical Brownian motion $W$.
The gauge convention is
$u\cdot A=uAu^{-1}-(du)u^{-1}$.

\begin{theorem}[Pathwise comparison with a smooth initial gauge]
\label{rft:smooth-initial}
Let $0<\kappa<1/16$, let $B,C$ be smooth connections on a fixed
principal bundle over the closed surface, and suppose
$A_0-B\in\mathrm c^{-\kappa}(E)$.  Let $u_0$ be a smooth
deterministic gauge.  On the filtered probability space of
$A_B=A_B(\,\cdot\,;A_0,W)$, solve the comparison equation
\eqref{rg:gauge-equation} with initial gauge $u_0$, and write
$U=\operatorname{Ad}_u$.  Define the predictable rotation
\begin{equation}
 d\widetilde W_t=U_t\,dW_t.
 \label{rft:rotated-noise}
\end{equation}
Then $\widetilde W$ is a cylindrical Brownian motion for the
original filtration, after a predictable orthogonal extension
beyond the comparison lifetime.  On each bounded stopping interval
use the terminal-value extension of $U$.  An arbitrary predictable
orthogonal extension beyond the maximal lifetime supplies a full
driving Brownian motion.  Almost surely,
\begin{equation}
 A_C(t;u_0\cdot A_0,\widetilde W)
                 =u(t)\cdot A_B(t;A_0,W)
 \label{rft:pathwise-identity}
\end{equation}
until $\tau_B\wedge\tau_C$, the minimum of the two canonical
representative lifetimes.  The comparison gauge cannot terminate
strictly earlier while both representatives are alive.  The approximation and identification
hold in probability in the local state topology, and in every
finite moment on the bounded localisations of the fixed-point
theorem.

No equality of the maximal lifetimes of different DeTurck
representatives is part of this statement.
\end{theorem}

\begin{proof}
\emph{The exact approximation identity.}
Set $A_0^\epsilon=B+S_{B,\epsilon}(A_0-B)$, as in the
fixed-reference approximation, and let $A_B^\epsilon$ be the
bare cutoff solution with that initial value.  Let
$u^\epsilon$ solve the comparison equation along this path,
with initial value $u_0$.  The fixed-reference convergence and
Theorem~\ref{rg:local-gauge} imply, on every common bounded
localisation,
\begin{align}
 A_B^\epsilon&\longrightarrow A_B
                         &&\text{in }C_T\mathrm c^{-\kappa},
                                                      \notag\\
 u^\epsilon&\longrightarrow u
                         &&\text{in }C_T\mathrm c^{2-\kappa},
                                                      \notag\\
 \partial_tu^\epsilon&\longrightarrow\partial_tu
                         &&\text{in }C_T\mathrm c^{-\kappa}.
 \label{rft:strong-gauge-approximation}
\end{align}
The gauges have finite variation in the last spatial space.  At
positive cutoff and away from the initial time the fields are
spatially smooth, so the classical time-dependent gauge identity
and It\^o's product rule apply.  The gauge factor has no
quadratic covariation with the driving noise.  Passing to the
initial time by continuity in $\mathrm c^{-\kappa}$ gives
\begin{align}
 \widehat A^\epsilon&=u^\epsilon\cdot A_B^\epsilon,
 &d\widetilde W^\epsilon&=U^\epsilon\,dW,\notag\\
 d\widehat A^\epsilon
   &=\mathcal V_C(\widehat A^\epsilon)\,dt
       +U^\epsilon S_{B,\epsilon}(U^\epsilon)^{-1}
                                    d\widetilde W^\epsilon,
 &\widehat A^\epsilon(0)&=u_0\cdot A_0^\epsilon.
 \label{rft:exact-cutoff-equation}
\end{align}
This equation has the bare drift $\mathcal V_C$.  Its initial
connection converges to $u_0\cdot A_0$ in
$\mathrm c^{-\kappa}$.  The initial-data continuity estimate therefore applies to these
transformed initial values as well as to the $C$-heat smoothing of
$u_0\cdot A_0$.

\emph{Convergence of the noise models.}
We first remove the conjugation defect with the rotated noise held fixed.
For this noise we next remove the canonical heat cutoff.  Only then
do we pass to the limit in the rotated Brownian motion.  Each comparison concerns
the equation-generated model, including its finite subtractions.

Here is an explicit choice of stopping intervals. For fixed $T$
stop the limiting pair $(A_B,u)$ at the first time the sum of
its $\mathrm c^{-\kappa}$ state norm relative to $B$ and its
$\mathrm c^{2-\kappa}$ gauge norm reaches $R$, or at $T$.
Write $\sigma_R$ for this stop, with $R$ larger than the
initial size, and define $\sigma^\epsilon_{R+1}$ analogously
for the cutoff pair. The gauge equation bounds the weak time
derivative up to these exits. Freeze each gauge at its own
stop. By Lemma~\ref{causal:deterministic-restart} and
Theorem~\ref{rg:local-gauge}, the cutoff pair converges on
$[0,\sigma_R]$ in probability in these norms and survives
there with probability tending to one. Indeed every subsequence
admits a further almost surely convergent subsequence of enhanced
data, to which deterministic continuation applies on this compact
interval. In particular
$\mathbb P(\sigma^\epsilon_{R+1}<\sigma_R)\to0$.
Freezing the cutoff gauge also at $\sigma_R$ therefore gives a
predictable extension converging uniformly in probability to
the frozen limiting gauge. Use a common independent Wiener
past for the rotated motions. The bounded model events in the
deterministic contraction estimates enter only after these
predictable extensions have been made. On the original prefix,
Proposition~\ref{causal:prefix} identifies the limiting solution
with that for any other extension having the same increments.
The rotation estimate is thus applied once from time zero up to
each chosen stop. Only the deterministic solution estimates
are restarted inside this interval, so no smoothness of the
limiting gauge at intermediate times is required.
Each $\widetilde W^\epsilon$ is a Brownian motion for the original
filtration.  The family $U^\epsilon$ satisfies the stopped bounds
\eqref{gnt:gauge-norm} by
\eqref{rft:strong-gauge-approximation}.  Extend a stopped gauge by
its terminal value, as required in
Section~\ref{sec:gauge-noise-transport}.  Theorem~\ref{gnt:predictable-transport},
applied with noise $\widetilde W^\epsilon$, shows that the
equation-generated model for the noise in
\eqref{rft:exact-cutoff-equation} differs by $o_{\mathbb P}(1)$
from the model for $S_{C,\epsilon}\,d\widetilde W^\epsilon$.
The same deterministic local subtractions are used in the two
models.  In particular this step does not appeal to Gaussianity
of the joint pair $(U^\epsilon,\widetilde W^\epsilon)$.

Second, the model for $S_{C,\epsilon}\,d\widetilde W^\epsilon$
converges to the canonical model built from
$\widetilde W^\epsilon$.  Although this Brownian motion varies
with $\epsilon$, the convergence estimate is uniform because the pair
of canonical cutoff and limiting models is a fixed measurable
function of its white-noise argument, whose law is the same for
every $\epsilon$.

Third, \eqref{rft:strong-gauge-approximation} implies convergence
of $U^\epsilon$ to $U$ in the operator supremum norm on space
and time.  Lemma~\ref{gnt:rotated-brownian-stability} therefore
shows convergence of the canonical models of
$\widetilde W^\epsilon$ to that of $\widetilde W$.  This is the
required enhancement stability.  Convergence of the rotated noises
as distributions alone would not suffice.

\emph{Identification of the nonlinear limit.}
The diagonal identity of Proposition~\ref{mod:affine-equation}
extends to these inputs
by a pathwise approximation at fixed $\epsilon$. The field
$\widetilde X_\epsilon$ belongs locally to
$C_T\mathcal C_x^{2-2\kappa}\cap
\mathcal C_{\mathfrak s}^{1-\kappa}$ by
\eqref{gnt:linear-expansion-formula}, since the high factor
$\eta_\epsilon$ is spatially smooth at this fixed scale.
Smooth the realised field in time and by the spatial $C$-heat
operator, and take $(\partial_t+A_C)$ of the result as the
smooth input. With the terminal extension and the constant
past convention these smoothings commute with the massive
convolution. The fields converge in the indicated spaces with
arbitrarily small losses. In particular the spatial exponent
remains above one, so each fixed-cutoff product and its heat
response converge by ordinary multiplication and Schauder
estimates. Keep the prescribed deterministic subtraction
tensors fixed throughout. The same jet and integration
formulas pass to the limit, including the initial lift.
This argument concerns realised distributions only. In particular, we never integrate
a time-smoothed random rotation against white noise.
Applied to \eqref{rft:exact-cutoff-equation}, the model with the
prescribed subtractions reconstructs the drift
$\mathcal V_C-\mathfrak C_C^\epsilon$.  Adding
$\mathfrak C_C^\epsilon$ to the modelled equation reconstructs
exactly the bare drift in
\eqref{rft:exact-cutoff-equation}.  These deterministic affine
coefficients converge, and no extra finite term survives the
Ward cancellation.  Lemma~\ref{gnt:equation-model-factorization}
and the local two-model fixed-point estimate now identify the
limit of $\widehat A^\epsilon$ as
$A_C(\,\cdot\,;u_0\cdot A_0,\widetilde W)$.

On the other hand, continuity of the rough gauge action and
\eqref{rft:strong-gauge-approximation} identify the same limit as
$u\cdot A_B$.  This proves \eqref{rft:pathwise-identity} on the
first common local interval.  Uniform local estimates and
restart prove it on each compact common interval.  Exhausting
bounded localisations and rational terminal times makes the
identity simultaneous almost surely.  The Brownian assertion
follows from predictability, orthogonality, and the cylindrical
L\'evy characterisation, as in
Proposition~\ref{rg:noise-rotation}.

To verify the asserted lifetime range, suppose the comparison
gauge ended before both canonical representatives.  Those two
paths are bounded in the state norm on a compact neighbourhood
of that time.  Their equality up to the gauge lifetime and
\eqref{rg:gauge-from-two-states} bound the gauge in
$\mathcal G^{1-\kappa}$.  This contradicts
\eqref{rg:gauge-explosion}.  The identity therefore holds up
to $\tau_B\wedge\tau_C$, without any assertion that these two
lifetimes are equal.
\end{proof}

\begin{theorem}[Comparison for a rough initial gauge]
\label{rft:rough-initial}
Theorem~\ref{rft:smooth-initial} remains valid for
$u_0\in\mathcal G^{1-\kappa}(P)$, with the weighted comparison
gauge of Theorem~\ref{rg:local-gauge}.  In particular the identity
\eqref{rft:pathwise-identity} includes the initial time in the
state topology $\mathrm c^{-\kappa}$.
\end{theorem}

\begin{proof}
Choose smooth gauges $u_{0,n}\to u_0$ in
$\mathcal G^{1-\kappa}$.  Such approximation follows from the
definition of the little H\"older gauge group, using ambient
smoothing followed by a fibrewise tubular retraction.  Solve the
comparison equations $u_n$ along the same limiting path $A_B$.
The rough comparison theorem gives a uniform initial existence
interval on bounded data sets and
\[
 u_n\longrightarrow u
       \quad\text{in }C_T\mathcal G^{1-\kappa},
 \qquad
 u_n\cdot A_B\longrightarrow u\cdot A_B
       \quad\text{in }C_T\mathrm c^{-\kappa},
\]
with the weighted stronger convergence at positive times.
Moreover $u_{0,n}\cdot A_0\to u_0\cdot A_0$ in
$\mathrm c^{-\kappa}$.
For each fixed $n$, the smooth-initial identity first holds
locally.  It extends throughout a chosen compact interval on
which $A_B$ and $u_n$ are bounded, since their product is bounded in
the state norm, so the $C$-solution cannot terminate there by
\eqref{causal:state-explosion}.  The uniform rough-gauge bounds
therefore supply a common interval for these identities even
when $\|u_{0,n}\|_{\mathrm c^{2-\kappa}}$ tends to infinity.

Put $d\widetilde W^n=\operatorname{Ad}_{u_n}\,dW$ and
$d\widetilde W=\operatorname{Ad}_u\,dW$.  The rotations converge
uniformly in space and time in probability on the common
localisations.  Lemma~\ref{gnt:rotated-brownian-stability} gives
convergence of their canonical enhancements.  The initial-data
and two-model fixed-point estimates therefore yield
\[
 A_C(\,\cdot\,;u_{0,n}\cdot A_0,\widetilde W^n)
       \longrightarrow
 A_C(\,\cdot\,;u_0\cdot A_0,\widetilde W)
               \quad\text{locally in probability in }
                          C_T\mathrm c^{-\kappa}.
\]
For every fixed $n$ the left-hand side equals $u_n\cdot A_B$
by Theorem~\ref{rft:smooth-initial}.  Taking $n\to\infty$
proves the result.  The two-representative argument at the end
of the smooth-initial proof gives the same lifetime range.
We have taken the heat cutoff to zero for each fixed smooth initial gauge.  Only
the subsequent limit uses the uniform $\mathrm c^{1-\kappa}$ comparison bounds
and Brownian-model stability.
\end{proof}

\begin{proposition}[Composition of gauges and rotated noises]
\label{rft:noise-cocycle}
Let $u$ compare references $B$ and $C$ along $A_B$, and let $v$
compare $C$ and $D$ along $u\cdot A_B$.  On a common existence
interval, their composition $vu$ is the comparison gauge from
$B$ to $D$ with initial value $v_0u_0$.  The corresponding
Brownian rotations satisfy
\begin{equation}
 \int_0^t\operatorname{Ad}_{v_s}\,d\widetilde W_s
       =\int_0^t\operatorname{Ad}_{v_su_s}\,dW_s.
 \label{rft:rotation-cocycle}
\end{equation}
The inverse gauge gives the inverse rotation.
\end{proposition}

\begin{proof}
The deterministic comparison identity telescopes, giving
\begin{align*}
 (\partial_t(vu))(vu)^{-1}
  &=(\partial_tv)v^{-1}
                       +\operatorname{Ad}_v((\partial_tu)u^{-1})\\
  &=\chi_D(vu\cdot A_B)
                       -\operatorname{Ad}_{vu}\chi_B(A_B).
\end{align*}
The weighted rough products are justified by the comparison
theorem, or by smooth approximation.  Its uniqueness proves the
gauge assertion.  Equation~\eqref{rft:rotation-cocycle} is the
associativity of It\^o integration for bounded predictable
orthogonal multipliers.  Applying the same argument to $u^{-1}$
proves the inverse statement.
\end{proof}

\begin{corollary}[Reference-independent local orbit laws]
\label{rft:reference-independence}
Let $\pi$ denote the rough gauge-orbit map on
$\mathcal A_\kappa(P)$.  If $A_0'=u_0\cdot A_0$ with
$u_0\in\mathcal G^{1-\kappa}(P)$, then for any smooth
references $B,C$ the two local solutions starting from $A_0,A_0'$
admit a coupling by cylindrical Brownian motions such that
\[
 \pi A_B(t;A_0,W)
          =\pi A_C(t;A_0',\widetilde W)
\]
on their common comparison interval, almost surely.  In
particular their local orbit-path laws are consistent under
restriction to common coupled stopping intervals and depend only on the initial
rough gauge orbit.  The composition of these local comparisons
is consistent for three or more references.
\end{corollary}

\begin{proof}
Use Theorem~\ref{rft:rough-initial} and apply $\pi$ to
\eqref{rft:pathwise-identity}.  The rotated driving motion has
the same white-noise law, so each marginal is the prescribed
fixed-reference continuum solution law.  The local cocycle in
Proposition~\ref{rft:noise-cocycle} gives consistency of repeated
reference changes.  The statement identifies local orbit germs, equivalently
these common stopped comparisons.  It does not compare laws
killed at reference-specific explosion times.  Section~\ref{om:section}
continues them by measurable changes of representative to obtain
the maximal local orbit process and its intrinsic lifetime.
\end{proof}

All assertions have a conditional version at a stopping time.
The gauge at that time is measurable with respect to the past,
and the future Brownian increments are independent of that past.
An independent auxiliary negative-time noise can be used for
the stationary model at the restart.  The causal solution map
removes dependence on this auxiliary choice.  Conditioning on
the initial sigma-field and applying the same stopped estimates
then gives the local comparison and noise cocycle after restart.

\section{Abelian dynamics in every topological sector}
\label{sec:abelian-complete}

Let $\Sigma$ be a connected, closed, oriented Riemannian surface, and put
$V=\operatorname{Vol}(\Sigma)$.  We identify $\mathfrak u(1)$ with
$\mathbb R$ by the isometry $r\mapsto-ir$.  Thus a real local connection form $a$
represents the unitary connection form $-ia$, its real curvature is $da$,
and parallel transport contributes $\exp(i\int a)$.  In this convention
the degree of a Hermitian line bundle is $(2\pi)^{-1}\int_\Sigma F_A$.
All Laplacians below are nonnegative.

Fix an integer $m$ and a Hermitian line bundle $L_m\to\Sigma$ of degree
$m$.  There is a smooth unitary connection $A_m$ with real curvature
\begin{equation}
 F_{A_m}=\frac{2\pi m}{V}\,\mathrm{vol}_g.
 \label{eq:abelian-reference-curvature}
\end{equation}
Indeed, if $B$ is any smooth connection, the two-form
$F_B-(2\pi m/V)\mathrm{vol}_g$ has zero integral.  Hodge theory gives a
smooth one-form $b$ with $db=F_B-(2\pi m/V)\mathrm{vol}_g$, and $B-b$
has the required curvature.  The difference of any two connections on
$L_m$ is a globally defined real one-form.  Hodge decomposition will
separate this difference into a gauge translation, a coexact field
with linear restoring drift, and a harmonic coordinate on a compact
torus.  The degree fixes the background curvature.  The two remaining
coordinates carry the diffusion.

\subsection{A complete state space for the Abelian gauge quotient}

Write $\Delta_q$ for the Hodge Laplacian on real $q$-forms and
$\mathcal H=\ker\Delta_1$.  Define the lattice
\begin{equation}
 \Lambda=\left\{h\in\mathcal H:
       \int_\gamma h\in2\pi\mathbb Z
       \text{ for every smooth closed curve }\gamma\right\},
 \qquad
 J_g=\mathcal H/\Lambda.
 \label{eq:abelian-jacobian}
\end{equation}
The quotient $J_g$ carries the flat metric induced by the $L^2$ inner
product on $\mathcal H$.  In genus zero, $J_g$ is a single point.

For $s>0$, let $H^{-s}_{\mathrm{coex}}$ be the coexact subspace of
$H^{-s}(\Sigma;T^*\Sigma)$.  Our state space in degree $m$ is
\begin{equation}
 \mathcal E_{m,s}=H^{-s}_{\mathrm{coex}}\times J_g.
 \label{eq:abelian-state}
\end{equation}
It is Polish for the product of the Sobolev and flat torus metrics.
The Hodge decomposition identifies the exact component with gauge
translations and the harmonic ambiguity with the period lattice.

\begin{proposition}[Completion of the smooth Abelian gauge quotient]
\label{prop:abelian-completed-quotient}
Every $a\in H^{-s}(\Sigma;T^*\Sigma)$ has a unique decomposition
\begin{equation}
 a=d\phi+a_{\mathrm c}+h,
 \qquad
 \int_\Sigma\phi\,\mathrm{vol}_g=0,
 \quad \phi\in H^{1-s},\quad
 a_{\mathrm c}\in H^{-s}_{\mathrm{coex}},\quad h\in\mathcal H.
 \label{eq:abelian-hodge-state}
\end{equation}
The translation subgroup
\[
 \mathcal K_s=dH^{1-s}(\Sigma;\mathbb R)+\Lambda
 \subset H^{-s}(\Sigma;T^*\Sigma)
\]
is closed.  The map
\begin{equation}
 [A_m+a]\longmapsto (P_{\mathrm{coex}}a,[P_{\mathcal H}a])
 \label{eq:abelian-quotient-map}
\end{equation}
is a homeomorphism from the quotient by $\mathcal K_s$ onto
$\mathcal E_{m,s}$.  The subgroup $\mathcal K_s$ is the closure, in
$H^{-s}$, of the translations induced by smooth $U(1)$ gauge
transformations.  For smooth connections, the equivalence relation in
\eqref{eq:abelian-quotient-map} is precisely smooth gauge equivalence.
\end{proposition}

\begin{proof}
Let $G_0$ be the inverse of $\Delta_0$ on functions of mean zero.  The
formula $\phi=G_0d^*a$ gives the exact component, and the remaining
components are the bounded Hodge projections.  Elliptic regularity
gives $\phi\in H^{1-s}$, with continuous dependence on $a$.

The exact subspace is the range of the bounded projection
$dG_0d^*$.  It is closed.  If $d\phi_n+\lambda_n$ converges in $H^{-s}$,
its harmonic projections $\lambda_n$ converge in the finite-dimensional
space $\mathcal H$.  The lattice $\Lambda$ is discrete, so this sequence
is eventually constant.  This proves that $\mathcal K_s$ is closed.
The continuous Hodge projections identify its quotient with
\eqref{eq:abelian-state}.  The inverse sends $(a_{\mathrm c},[h])$ to
$[A_m+a_{\mathrm c}+h]$.  This inverse is continuous by the quotient
topology of the finite-dimensional lattice action.

The adjoint action of $U(1)$ is trivial, so gauge transformations of
any $L_m$ are canonically maps $u:\Sigma\to U(1)$.
For a smooth gauge, its real logarithmic derivative
has periods in $2\pi\mathbb Z$ and is closed.  It therefore has the
form $d\phi+\lambda$, with $\phi$ smooth and $\lambda\in\Lambda$.
Conversely, any such one-form is a logarithmic derivative.  Integrate the form along a path
from a fixed base point and exponentiate the result.  The period condition makes
the resulting circle-valued function single-valued.  Smooth functions
are dense in $H^{1-s}$, which proves the closure assertion.  Finally,
if a smooth one-form equals $d\phi+\lambda$ with $\phi\in H^{1-s}$,
then $\Delta_0\phi=d^*(a-\lambda)$ is smooth.  The mean-zero potential
$\phi$ is smooth by elliptic regularity.  Thus no additional
identifications of smooth connections have been introduced.
\end{proof}

Smooth connections modulo smooth gauges are dense in
\eqref{eq:abelian-state}.  This completion gives a state space for
the diffusion, but its Sobolev norm alone does not define circulation
along a curve.  The Gaussian covariance will supply these traces.
Section~\ref{sec:holonomy-reconstruction} then recovers the state
from them on a full-measure Borel domain.

\subsection{The global diffusion and its invariant measure}

Let $(e_j)_{j\ge1}$ be an $L^2$-orthonormal eigenbasis of coexact real
one-forms, with $\Delta_1e_j=\lambda_je_j$ and $\lambda_j>0$.
The positive scalar and coexact spectra agree with multiplicities.
Indeed $f\mapsto\lambda^{-1/2}*df$ is an isometry from the
scalar $\lambda$-eigenspace into the coexact one for $\lambda>0$.
Every coexact eigenform is $*df$ with $f$ of mean zero.
Commuting $*d$ with the Laplacians shows that
$\Delta_0 f-\lambda f$ is constant, hence zero by the mean condition.  In particular, Weyl's law on a surface gives
$\lambda_j\asymp j$ for large $j$.

Let $(\beta_j)_{j\ge1}$ be independent real Brownian motions, and let
$B^{\mathcal H}$ be an independent Brownian motion on $\mathcal H$
whose covariance is the $L^2$ inner product.  For
$x=(a_0,[h_0])\in\mathcal E_{m,s}$, define
\begin{align}
 a_t&=e^{-t\Delta_1}a_0+X_t,
 &X_t&=\sqrt2\sum_{j\ge1}
       \left(\int_0^t e^{-\lambda_j(t-r)}\,d\beta_j(r)\right)e_j,
 \label{eq:abelian-ou}\\
 [h_t]&=[h_0+\sqrt2 B^{\mathcal H}_t].
 \label{eq:abelian-harmonic-brownian}
\end{align}
These are the gauge quotient equations for the Abelian Yang--Mills
Langevin dynamics with action $\frac12\|F_A\|_{L^2}^2$ and noise
amplitude $\sqrt2$.  Indeed, the constant-curvature reference satisfies
$d^*F_{A_m}=0$, and on coexact forms
$d^*d=\Delta_1$.  The exact noise is removed by the completed gauge
quotient.  The harmonic noise remains as Brownian motion on $J_g$.

\Needspace{8\baselineskip}
\begin{theorem}[Global dynamics in a fixed degree]
\label{thm:abelian-global}
For every $m\in\mathbb Z$ and $s>0$, equations
\eqref{eq:abelian-ou}--\eqref{eq:abelian-harmonic-brownian} define a
continuous, global, strong Markov process on $\mathcal E_{m,s}$.
Its transition semigroup is strong Feller and topologically
irreducible.  Its unique invariant probability measure is
\begin{equation}
 \mu_{m,s}=\nu_s\otimes\mathrm{Haar}_{J_g},
 \qquad
 \nu_s=\operatorname{Law}\left(
       \sum_{j\ge1}\lambda_j^{-1/2}\zeta_je_j\right),
 \label{eq:abelian-invariant-measure}
\end{equation}
where the $\zeta_j$ are independent standard normal random variables.
The process is reversible with respect to $\mu_{m,s}$, and its law
from every initial state converges weakly to $\mu_{m,s}$ as
$t\to\infty$.
\end{theorem}

\begin{proof}
Each coexact coordinate is an Ornstein--Uhlenbeck process.  The
noise amplitude fixes its covariance since the $j$th coordinate of $X_t$
has variance
\begin{equation}
 q_j(t)=\frac{1-e^{-2t\lambda_j}}{\lambda_j}.
 \label{eq:abelian-covariance-eigenvalue}
\end{equation}
Consequently,
\[
 \mathbb E\|X_t\|_{H^{-s}}^2
 =\sum_{j\ge1}(1+\lambda_j)^{-s}q_j(t)<\infty.
\]
For $0\le u\le t\le T$, independence of Brownian increments gives
\[
 \mathbb E\|X_t-X_u\|_{H^{-s}}^2
 \le C\sum_{j\ge1}(1+\lambda_j)^{-s}\lambda_j^{-1}
                 \min\{1,\lambda_j(t-u)\}.
\]
For every $0<\theta<\min\{s,1\}$ the right-hand side is at most
$C_{s,\theta,T}|t-u|^\theta$.  The Gaussian moment inequality and
Kolmogorov's continuity theorem give a continuous $H^{-s}$-valued
version.  The deterministic semigroup is strongly continuous on
$H^{-s}$, so the full process is continuous at zero as well.

The explicit formulas give pathwise uniqueness and the restart
identity at every deterministic time.  They also give it at stopping
times since the countable family of Brownian motions together with
$B^{\mathcal H}$ has independent future increments after a stopping
time, and the semigroup identity rewrites the continuation using these
increments and the current state.  This proves the strong Markov
property.  The construction is defined for every $t\ge0$, so there is
no finite lifetime.

For the strong Feller property, the squared Cameron--Martin norm
of the change in the mean of the coexact transition law is
\[
 \sum_{j\ge1}\frac{e^{-2t\lambda_j}(a_j-b_j)^2}{q_j(t)}
 \le C_{s,t}\|a-b\|_{H^{-s}}^2,
\]
because
\[
 \sup_{\lambda\ge\lambda_1}
 \frac{\lambda(1+\lambda)^s e^{-2t\lambda}}
      {1-e^{-2t\lambda}}<\infty.
\]
The Cameron--Martin change-of-mean formula implies continuity in total
variation as $a\to b$.  More explicitly, for a Cameron--Martin shift
$v$, the density with respect to the unshifted Gaussian measure has
second moment $\exp(\|v\|_{\mathrm{CM}}^2)$.  Cauchy--Schwarz therefore
bounds the total variation difference by a constant times
$(\exp(\|v\|_{\mathrm{CM}}^2)-1)^{1/2}$.  Brownian motion on the
finite-dimensional torus has a smooth heat kernel, and its translated
transition densities vary continuously in $L^1$.  The product kernel
therefore maps bounded Borel functions to continuous functions.

Each coexact coordinate has positive variance at $t>0$, and the
Gaussian covariance is trace class in $H^{-s}$.  Its support is all of
$H^{-s}_{\mathrm{coex}}$ since a finite-dimensional projection can enter
any prescribed ball with positive probability, while an independent
tail has arbitrarily small second moment.  The torus heat kernel is
strictly positive.  This proves irreducibility.

The series in \eqref{eq:abelian-invariant-measure} converges in
$L^2(\Omega;H^{-s})$.  Each of its coordinates is the stationary law
of the corresponding Ornstein--Uhlenbeck equation, and Haar measure
is stationary for torus Brownian motion.  Independence proves
invariance.  The one-dimensional Ornstein--Uhlenbeck kernels are
symmetric with respect to their centred Gaussian laws, and the torus
heat kernel is symmetric with respect to Haar measure.  Finite
products are reversible.  Cylinder approximation gives reversibility
of the full process.

Finally, $e^{-t\Delta_1}a_0\to0$ in $H^{-s}$.  On a common sequence of
normal variables, the centred transition law and $\nu_s$ can be
coupled by coefficients $q_j(t)^{1/2}$ and $\lambda_j^{-1/2}$.
Dominated convergence of the weighted square sum shows convergence in
$L^2(\Omega;H^{-s})$.  The torus heat kernel converges to Haar measure.
Thus every pointwise transition law converges weakly to
$\mu_{m,s}$.  If $\widetilde\mu$ were another invariant probability
measure, apply this convergence to any bounded continuous function
and integrate against $\widetilde\mu$.  Dominated convergence yields
$\widetilde\mu=\mu_{m,s}$.
\end{proof}

The two coordinates relax at different rates.  The coexact rates
come from the surface Laplacian, while the harmonic rates come
from the dual period lattice.  The slower of these gives the gap.

\begin{proposition}[The sharp spectral gap]
\label{prop:abelian-gap}
Let $\lambda_{\mathrm c}$ be the first positive coexact Hodge
eigenvalue.  Let
\[
 \Lambda^*=\{k\in\mathcal H:
             \langle k,\lambda\rangle_{L^2}\in2\pi\mathbb Z
             \text{ for every }\lambda\in\Lambda\},
 \qquad
 \lambda_J=\min_{k\in\Lambda^*\setminus\{0\}}\|k\|_{L^2}^2,
\]
with $\lambda_J=+\infty$ if $\mathcal H=\{0\}$.  The $L^2(\mu_{m,s})$
spectral gap of the process is
\begin{equation}
 \rho_g=\min\{\lambda_{\mathrm c},\lambda_J\}.
 \label{eq:abelian-gap}
\end{equation}
In particular, if $\int F\,d\mu_{m,s}=0$, then
\[
 \|P_tF\|_{L^2(\mu_{m,s})}
 \le e^{-\rho_g t}\|F\|_{L^2(\mu_{m,s})}.
\]
\end{proposition}

\begin{proof}
On a function depending on finitely many coexact coordinates and on
the harmonic torus, the generator is
\[
 \mathcal L=\sum_j(\partial_{a_j}^2-\lambda_ja_j\partial_{a_j})
             -\Delta_{J_g}.
\]
Products of Hermite polynomials in the normalised Gaussian
coordinates and Fourier characters on $J_g$ form a complete
orthogonal basis in $L^2(\mu_{m,s})$.  Their nonnegative decay rates
are
\[
 \sum_j n_j\lambda_j+\|k\|_{L^2}^2,
 \qquad n_j\in\mathbb N_0\text{ finitely supported},\quad
 k\in\Lambda^*.
\]
The smallest nonzero rate is \eqref{eq:abelian-gap}.  It is attained
by a first coexact coordinate, or by a first nonconstant torus
character, according to which term is smaller.
\end{proof}

\begin{remark}[Topological sectors]
The integer $m$ is conserved by the dynamics.  The uniqueness in
Theorem~\ref{thm:abelian-global} is a statement in a fixed sector.
On the disjoint union over all degrees, every probability mixture
$\sum_m p_m\mu_{m,s}$ is invariant.  A choice of weights between
topological sectors is additional data and is not selected by this
diffusion.
\end{remark}

\subsection{Independence of the reference connection}

\begin{proposition}[Affine change of reference]
\label{prop:abelian-reference-independence}
Let $B=A_m+b$ be any smooth reference connection on $L_m$, and write
$b=d\phi+b_{\mathrm c}+b_{\mathcal H}$.  The change of coordinates
\begin{equation}
 T_b(a,[h])=(a-b_{\mathrm c},[h-b_{\mathcal H}])
 \label{eq:abelian-reference-translation}
\end{equation}
is an affine homeomorphism of the completed gauge quotients.  In
$B$-coordinates the process satisfies
\begin{align}
 d\widetilde a_t
   &=\bigl(-\Delta_1\widetilde a_t-d^*F_B\bigr)\,dt
                       +\sqrt2 P_{\mathrm{coex}}\,dW_t,
 \label{eq:abelian-general-reference}\\
 [\widetilde h_t]&=[\widetilde h_0+\sqrt2 B_t^{\mathcal H}].
\end{align}
Its invariant coexact law has mean $-b_{\mathrm c}$ and covariance
$\Delta_1^{-1}$ on the coexact subspace.  The transition semigroups
and invariant measures in the two references are conjugate by $T_b$.
\end{proposition}

\begin{proof}
The exact term $d\phi$ is a gauge translation.  Since
$F_B=F_{A_m}+db_{\mathrm c}$ and $b_{\mathrm c}$ is coexact,
\[
 d^*F_B=d^*db_{\mathrm c}=\Delta_1b_{\mathrm c}.
\]
Subtracting the fixed vector $b_{\mathrm c}$ from
\eqref{eq:abelian-ou} gives \eqref{eq:abelian-general-reference}.
Subtracting $[b_{\mathcal H}]$ translates the harmonic torus.
The stated assertions follow directly from these identities.  In
particular, two constant-curvature references differ by a closed
one-form.  Their coexact difference is zero.
\end{proof}

\subsection{Gaussian line traces and Wilson loops}

To define a Wilson loop, we first control the variance of the
regularised circulation.  Its finiteness is a Sobolev estimate for
the curve current.  We use closed curves whose nonconstant pieces
are regular $C^2$ arcs, with finitely many pieces.  Self-intersections
and repeated traversal are allowed.  Their one-currents are defined by
\[
 \langle J_\gamma,\omega\rangle=\int_\gamma\omega,
 \qquad \omega\in C^\infty(\Sigma;T^*\Sigma).
\]

\begin{lemma}[Sobolev regularity of a curve current]
\label{lem:abelian-current-regularity}
For every such curve $\gamma$ and every $r\in(1/2,1)$,
$J_\gamma\in H^{-r}(\Sigma;T^*\Sigma)$.  Consequently,
\begin{equation}
 Q(\gamma,\eta)
 :=\left\langle
       \Delta_1^{-1/2}P_{\mathrm{coex}}J_\gamma,
       \Delta_1^{-1/2}P_{\mathrm{coex}}J_\eta
    \right\rangle_{L^2}
 \label{eq:abelian-current-covariance}
\end{equation}
is finite for every pair of such curves.
\end{lemma}

\begin{proof}
Cover the finitely many arcs by finitely many coordinate
neighbourhoods in which each arc is a $C^2$ graph.  A $C^2$ change of
coordinates straightens the graph and acts boundedly on $H^r$ for
$0<r<1$.  On a straight segment, the trace estimate
$\|v(\cdot,0)\|_{L^2}\le C_r\|v\|_{H^r(\mathbb R^2)}$ holds for
$r>1/2$.  One proves it by Fourier transformation in the tangential
coordinate and Cauchy--Schwarz in the normal frequency, using the
integrability of $(1+\eta^2)^{-r}$.  Multiplication by the smooth
localisation functions and by the $C^1$ tangent coefficients
preserves this estimate.  Summing over the finite cover proves the
current bound.  The operator $\Delta_1^{-1/2}P_{\mathrm{coex}}$ has
order $-1$, so it maps $H^{-r}$ into $H^{1-r}\subset L^2$.
\end{proof}

Set $P_\varepsilon=e^{-\varepsilon\Delta_1}$.  For $t>0$, define the
regularised coexact trace
\begin{equation}
 I_{\gamma,\varepsilon}(t)=
           \langle J_\gamma,P_\varepsilon a_t\rangle.
 \label{eq:abelian-regularized-trace}
\end{equation}

\begin{theorem}[Positive-time Wilson observables]
\label{thm:abelian-wilson-existence}
Fix $x\in\mathcal E_{m,s}$ and a curve $\gamma$ as above.  For every
$0<\delta<T<\infty$ and $p<\infty$, the traces
\eqref{eq:abelian-regularized-trace} converge in
$L^p(\Omega;C([\delta,T];\mathbb R))$ as $\varepsilon\downarrow0$.
Denote the limit by $I_\gamma(t)$.  It has a version locally
$\theta$-H\"older in positive time for every $\theta<1/4$.
The random variables
\begin{equation}
 \mathcal W_{\gamma,n}(t)
   =\operatorname{Hol}_\gamma(A_m)^n
     \exp\!\left(in I_\gamma(t)+in\int_\gamma h_t\right),
 \qquad n\in\mathbb Z,
 \label{eq:abelian-wilson-definition}
\end{equation}
are well defined, independent of the representative of $[h_t]$, and
independent of the chosen reference connection under
\eqref{eq:abelian-reference-translation}.  For any fixed countable
family of curves, the construction can be made simultaneously on a
single event of probability one.  If the initial state has law
$\mu_{m,s}$, the same convergence and time continuity hold on
$[0,T]$.
\end{theorem}

\begin{proof}
Put $c_{\gamma,j}=\langle J_\gamma,e_j\rangle$.  For each
$r\in(1/2,1)$, Lemma~\ref{lem:abelian-current-regularity} gives
\begin{equation}
 \sum_j(1+\lambda_j)^{-r}|c_{\gamma,j}|^2<\infty.
 \label{eq:abelian-current-sum}
\end{equation}
The deterministic part
$\langle J_\gamma,e^{-t\Delta_1}a_0\rangle$ is smooth in $t>0$,
and its heat regularisations converge uniformly with all time
derivatives on $[\delta,T]$.

For the centred stochastic part, write
$Y_\gamma(t)=\sum_jc_{\gamma,j}X_{t,j}$.  The series converges in
$L^2(\Omega)$ at each time because
\[
 \sum_j\frac{|c_{\gamma,j}|^2}{\lambda_j}<\infty.
\]
The scalar Ornstein--Uhlenbeck covariance gives
\begin{equation}
 \mathbb E|Y_\gamma(t)-Y_\gamma(u)|^2
 \le C\sum_j|c_{\gamma,j}|^2\lambda_j^{-1}
                       \min\{1,\lambda_j|t-u|\}.
 \label{eq:abelian-trace-time-bound}
\end{equation}
For every $0<\beta<1/2$, choose $r>1/2$ with $\beta<1-r$.
Using $\min\{1,z\}\le z^\beta$ and
\eqref{eq:abelian-current-sum}, the right-hand side is bounded by
$C_{\gamma,\beta}|t-u|^\beta$.  Gaussian moments and Kolmogorov's
theorem give every time exponent below $1/4$.

Uniform convergence follows from a quantitative bound on the
regularisation error.  Choose $q>0$ and $\beta>0$ with
$2q+\beta<1/2$, and then choose
$r\in(1/2,1-2q-\beta)$.  The multiplier bound
$|1-e^{-\varepsilon\lambda}|\le C_q\varepsilon^q\lambda^q$
and the preceding covariance calculation imply
\[
 \mathbb E\left|
 (Y_{\gamma,\varepsilon}-Y_\gamma)(t)
 -(Y_{\gamma,\varepsilon}-Y_\gamma)(u)
 \right|^2
 \le C\varepsilon^{2q}|t-u|^\beta,
\]
as well as
$\mathbb E|(Y_{\gamma,\varepsilon}-Y_\gamma)(t)|^2
 \le C_T\varepsilon^{2q}$.
Indeed the relevant series is bounded by
$\sum_j|c_{\gamma,j}|^2\lambda_j^{2q+\beta-1}$, which converges by
\eqref{eq:abelian-current-sum}.  Apply the Gaussian moment inequality
with a moment order larger than $2/\beta$, followed by the quantitative
Kolmogorov estimate.  This proves convergence in every finite
$L^p(\Omega;C([0,T]))$ for the centred stochastic part.  The stationary
centred process satisfies the same estimates, since its increment
variance in coordinate $j$ is
$2\lambda_j^{-1}(1-e^{-\lambda_j|t-u|})$.

For $\lambda\in\Lambda$, the number $\int_\gamma\lambda$ is in
$2\pi\mathbb Z$.  Hence the harmonic exponential in
\eqref{eq:abelian-wilson-definition} is a character of $J_g$.
Its sample paths are continuous.  The relation between the classical
holonomies of two references is
\[
 \operatorname{Hol}_\gamma(B)
 =\operatorname{Hol}_\gamma(A_m)
       \exp\!\left(i\int_\gamma b\right).
\]
Subtracting $b_{\mathrm c}$ and $b_{\mathcal H}$ from the random
coordinates cancels this factor.  The exact part of $b$ integrates to
zero.  This proves reference independence.

The regularisation bounds imply almost sure uniform convergence
along $\varepsilon=2^{-k}$ by Markov's inequality and
Borel--Cantelli.  Intersect the corresponding events over a
countable family of curves and intervals $[1/N,N]$.  This gives the
simultaneous assertion.  The stationary version includes time zero
by the same argument on $[0,N]$.
\end{proof}

\begin{remark}[Measurability and the scope of the trace construction]
For a fixed curve, each heat-regularised Wilson expression is a continuous
function on $\mathcal E_{m,s}$.  Its limit along
$\varepsilon=2^{-k}$, assigned an arbitrary fixed value when the
limit fails to exist, is therefore a bounded Borel function.
Theorem~\ref{thm:abelian-wilson-existence} identifies this Borel
function with the Gaussian Wilson observable almost surely under
every positive-time transition law and under the invariant law.
This first construction applies to each specified finite or
countable family of curves.  Section~\ref{sec:uniform-regular-curves}
proves a simultaneous extension to all piecewise regular $C^2$
loops on an explicitly specified, pathwise invariant Borel domain,
using uniform estimates on bounded regular curve families.
No line trace is assigned to every negative Sobolev connection.
\end{remark}

\subsection{Exact joint Wilson formulas}

For a finite integral combination of closed curves, write
\[
 J=\sum_{\ell=1}^N n_\ell J_{\gamma_\ell},\qquad n_\ell\in\mathbb Z,
 \qquad
 \ell_J(h)=\langle J,h\rangle\quad(h\in\mathcal H).
\]
Let $v_J\in\mathcal H$ be the $L^2$ Riesz representative of $\ell_J$.
The period condition implies $v_J\in\Lambda^*$.  The coexact and
harmonic factors can now be averaged separately.  The first gives
a Gaussian characteristic function.  At equilibrium the second
vanishes unless the combined curve has zero homology class.

\begin{proposition}[Joint characters at finite time and at equilibrium]
\label{prop:abelian-joint-wilson}
For deterministic initial state $(a_0,[h_0])$ and $t>0$,
\begin{align}
 \mathbb E_{(a_0,[h_0])}
    \prod_{\ell=1}^N\mathcal W_{\gamma_\ell,n_\ell}(t)
 &=\left(\prod_{\ell=1}^N
                  \operatorname{Hol}_{\gamma_\ell}(A_m)^{n_\ell}\right)
   \exp\!\left(i\langle J,e^{-t\Delta_1}a_0\rangle
                  +i\ell_J(h_0)\right)\notag\\
 &\quad\times
   \exp\!\left(-\frac12
       \left\langle J,
          \Delta_1^{-1}(I-e^{-2t\Delta_1})P_{\mathrm{coex}}J
       \right\rangle
       -t\|v_J\|_{L^2}^2\right).
 \label{eq:abelian-finite-time-character}
\end{align}
The quadratic pairing is interpreted through
\eqref{eq:abelian-current-covariance}.  At equilibrium,
\begin{equation}
 \mathbb E_{\mu_{m,s}}
    \prod_{\ell=1}^N\mathcal W_{\gamma_\ell,n_\ell}
 =\left(\prod_{\ell=1}^N
           \operatorname{Hol}_{\gamma_\ell}(A_m)^{n_\ell}\right)
    \mathbf1_{\{v_J=0\}}
    \exp\!\left(-\frac12
       \left\langle J,\Delta_1^{-1}P_{\mathrm{coex}}J\right\rangle
        \right).
 \label{eq:abelian-equilibrium-character}
\end{equation}
The condition $v_J=0$ is equivalent to
$\sum_\ell n_\ell[\gamma_\ell]=0$ in
$H_1(\Sigma;\mathbb Z)$.
\end{proposition}

\begin{proof}
The coexact trace is Gaussian with the mean and variance displayed in
\eqref{eq:abelian-finite-time-character}.  It is independent of the
harmonic Brownian motion.  The torus character
$[h]\mapsto e^{i\ell_J(h)}$ has generator eigenvalue
$-\|v_J\|_{L^2}^2$.  Multiplying its expectation by the Gaussian
characteristic function proves the finite-time formula.  Integration
against Haar measure annihilates every nontrivial torus character,
and the stationary coexact covariance is $\Delta_1^{-1}$, which gives
\eqref{eq:abelian-equilibrium-character}.  Harmonic one-forms separate
real homology classes, and the integral first homology of a closed
oriented surface is torsion free.  Thus $v_J=0$ is equivalent to the
stated integral homology relation.
\end{proof}

\begin{corollary}[Fixed-flux Gaussian curvature]
\label{cor:abelian-equilibrium-curvature}
Under $\mu_{m,s}$, the distributional curvature has law
\begin{equation}
 F_A=\left(\frac{2\pi m}{V}+\eta_0\right)\mathrm{vol}_g,
 \qquad
 \eta_0=\eta-\frac{\langle\eta,1\rangle}{V},
 \label{eq:abelian-gaussian-curvature}
\end{equation}
where $\eta$ is real scalar white noise on $\Sigma$.  This curvature
is independent of the harmonic coordinate, which has Haar law on
$J_g$.  In particular, the total curvature is almost surely $2\pi m$.
\end{corollary}

\begin{proof}
Choose an orthonormal basis $(f_j)$ of mean-zero scalar
eigenfunctions, $\Delta_0f_j=\lambda_jf_j$, and choose the coexact
eigenbasis $e_j=-\lambda_j^{-1/2}*df_j$.  Then
$de_j=\lambda_j^{1/2}f_j\,\mathrm{vol}_g$.  Applying $d$ to the
stationary Gaussian series gives
\[
 d\left(\sum_j\lambda_j^{-1/2}\zeta_je_j\right)
       =\left(\sum_j\zeta_jf_j\right)\mathrm{vol}_g.
\]
The equality holds in $H^{-1-s}$, and the scalar series is
mean-zero white noise.  Add \eqref{eq:abelian-reference-curvature}.
Independence follows from the product invariant law, and pairing
with the constant function gives the total curvature.
\end{proof}

For boundaries, Stokes' theorem turns the curve current into a
region indicator.  Removing the constant curvature mode then
subtracts the product of the two areas divided by the total area.
This gives the covariance and the degree-dependent phase below.

\begin{corollary}[The area covariance and the degree-dependent Wilson law]
\label{cor:abelian-area-law}
Let $D,E\subset\Sigma$ be regions with piecewise $C^2$ boundaries,
oriented by $\Sigma$.  For a boundary with several components,
$\mathcal W_{\partial D,n}$ denotes the product of their oriented
Wilson characters.  For the centred coexact process started at zero,
\begin{equation}
 \mathbb E\bigl[I_{\partial D}(t)I_{\partial E}(t)\bigr]
 =\left\langle\mathbf1_D,
          (I-e^{-2t\Delta_0})\mathbf1_E\right\rangle_{L^2}.
 \label{eq:abelian-finite-area-covariance}
\end{equation}
At equilibrium this covariance is
\begin{equation}
 Q(\partial D,\partial E)
 =\operatorname{Area}(D\cap E)
      -\frac{\operatorname{Area}(D)\operatorname{Area}(E)}{V}.
 \label{eq:abelian-stationary-area-covariance}
\end{equation}
In particular, for $n\in\mathbb Z$ and $d=\operatorname{Area}(D)$,
\begin{equation}
 \mathbb E_{\mu_{m,s}}\mathcal W_{\partial D,n}
 =\exp\!\left(i\frac{2\pi nm d}{V}
                 -\frac{n^2}{2}\left(d-\frac{d^2}{V}\right)\right).
 \label{eq:abelian-area-character}
\end{equation}
More generally, for an integral linear combination of region
indicators $f=\sum_\ell n_\ell\mathbf1_{D_\ell}$,
\begin{equation}
 \mathbb E_{\mu_{m,s}}
     \prod_\ell\mathcal W_{\partial D_\ell,n_\ell}
 =\exp\!\left(i\frac{2\pi m}{V}\int_\Sigma f\,\mathrm{vol}_g
                 -\frac12\|f-\overline f\|_{L^2}^2\right),
 \qquad
 \overline f=V^{-1}\int_\Sigma f\,\mathrm{vol}_g.
 \label{eq:abelian-region-character}
\end{equation}
\end{corollary}

\begin{proof}
With the orientation and current convention above, Stokes' theorem
gives $J_{\partial D}=-*d\mathbf1_D$, where the current is identified
with a distributional one-form by the $L^2$ pairing.  The two minus
signs cancel in each covariance.
The identities
\[
 e^{-t\Delta_1}*d=*d\,e^{-t\Delta_0},
 \qquad
 \Delta_1^{-1}*d=*d\,\Delta_0^{-1}
\]
hold on the mean-zero scalar subspace.  Therefore
\[
 \left\langle J_{\partial D},
       \Delta_1^{-1}(I-e^{-2t\Delta_1})J_{\partial E}
 \right\rangle
 =\left\langle\mathbf1_D,
       (I-e^{-2t\Delta_0})\mathbf1_E\right\rangle.
\]
The computation can first be made with smooth approximations to the
indicators.  Convergence follows from their $L^2$ convergence and from
the boundedness of $I-e^{-2t\Delta_0}$.  Letting $t\to\infty$ gives
\eqref{eq:abelian-stationary-area-covariance}.  The boundary current
has zero harmonic projection.  Moreover, the Abelian Stokes formula
for the reference connection gives
\[
 \operatorname{Hol}_{\partial D}(A_m)
   =\exp\!\left(i\int_DF_{A_m}\right)
   =\exp\!\left(i\frac{2\pi m d}{V}\right).
\]
Substitution in \eqref{eq:abelian-equilibrium-character} proves
\eqref{eq:abelian-area-character}.  Bilinearity gives
\eqref{eq:abelian-region-character}.  Adding an integer constant to
$f$ leaves the final expression unchanged since the variance is unchanged
and the phase changes by an integer multiple of $2\pi i m$.
\end{proof}

\subsection{Compact torus structure groups}

\begin{corollary}[Every principal torus bundle]
\label{cor:abelian-torus-bundles}
Let $G=\mathbb R^r/(2\pi\mathbb Z^r)$ and equip its Lie algebra with
the positive definite inner product matrix $M$.  For every Chern
vector $c\in\mathbb Z^r$, the preceding construction gives a global
strong Feller, irreducible, reversible diffusion on
\[
 H^{-s}_{\mathrm{coex}}(\Sigma;\mathbb R^r)
 \times
 \frac{\mathcal H\otimes\mathbb R^r}
      {2\pi H^1(\Sigma;\mathbb Z)\otimes\mathbb Z^r},
\]
where integral cohomology is represented harmonically.  Its invariant
coexact covariance, in the displayed real coordinates, is
$\Delta_1^{-1}\otimes M^{-1}$, and its harmonic invariant law is Haar
measure.  It is the unique invariant law in Chern sector $c$.
Equip the harmonic torus $J_{g,M}$ in the displayed state space with
the flat metric induced by $L^2\otimes M$, and let
$\lambda_{J_{g,M}}$ be its first positive Laplace eigenvalue, with
value $+\infty$ when the harmonic space is zero.  The sharp
$L^2$ spectral gap is
\begin{equation}
 \rho_{g,M}=\min\{\lambda_{\mathrm c},\lambda_{J_{g,M}}\}.
 \label{eq:abelian-torus-gap}
\end{equation}
For a character $n\in\mathbb Z^r$ and $d=\operatorname{Area}(D)$,
the equilibrium boundary Wilson expectation is
\begin{equation}
 \exp\!\left(i\frac{2\pi(n\cdot c)d}{V}
       -\frac{n^{\mathsf T}M^{-1}n}{2}
                    \left(d-\frac{d^2}{V}\right)\right).
 \label{eq:abelian-torus-character}
\end{equation}
\end{corollary}

\begin{proof}
Every principal $T^r$-bundle is the fiber product of its coordinate
circle bundles.  Their degrees are the entries of $c$, and their
constant-curvature connections combine to a reference with curvature
$(2\pi/V)c\,\mathrm{vol}_g$.  Apply Hodge decomposition to
$\mathbb R^r$-valued forms, with identity-covariance noise for the
Lie algebra metric $M$.  In the displayed real coordinates its
covariance is $M^{-1}$, giving the stated coexact covariance and
the dual character variance $n^{\mathsf T}M^{-1}n$.  The Hodge
projections act only on the surface factor, and the harmonic
Brownian motion descends to the period lattice of smooth torus
gauges.  The Gaussian and finite-dimensional torus arguments above
prove the Markov, support, invariance and trace assertions.
The coexact drift eigenvalues remain $\lambda_j$ in an orthonormal
Lie algebra basis, while the harmonic characters have the decay
rates of $\Delta_{J_{g,M}}$.  The Hermite--Fourier argument of
Proposition~\ref{prop:abelian-gap} gives
\eqref{eq:abelian-torus-gap}.
\end{proof}

\section{Separation of gauge orbits by observables}
\label{sec:orbit-separation}

A norm on connection forms need not separate gauge orbits after
minimisation over representatives.  In the example below, applying
the same rapidly oscillating gauge to both connections makes their
difference small, while their Wilson loops remain distinct.

\begin{proposition}[Collapse of the double-infimum formula]
\label{prop:nonabelian-distance-collapse}
On the flat torus $\mathbb T^2=(\mathbb R/2\pi\mathbb Z)^2$ with
structure group $SU(2)$, let $0<\alpha<1$ and $\kappa>0$.  Equip smooth
Lie-algebra-valued one-forms with the sum of the $\mathcal C^{-\kappa}$
norm and the norm
\[
 \sup_\ell\frac{|\int_\ell A|}{|\ell|^\alpha}
 +\sup_R\frac{|\int_{\partial R}A|}{|R|^{\alpha/2}},
\]
where $\ell$ runs over short straight segments and $R$ over coordinate
rectangles in a fixed finite flat atlas.  Denote this sum by
$\|\cdot\|_{\mathcal X}$.  There are smooth connections $A,B$ in
different based gauge orbits, with different Wilson loops, such that
\begin{equation}
 \inf_{u,v\in C^1_*(\mathbb T^2,SU(2))}
       \|u\cdot A-v\cdot B\|_{\mathcal X}=0.
 \label{eq:nonabelian-double-inf-collapse}
\end{equation}
The same example applies if all sufficiently small flat triangles
are included among the circulation tests.
\end{proposition}

\begin{proof}
Let $K=i\sigma_3$ and $H=i\sigma_1$, with $\sigma_1,\sigma_3$ the
Pauli matrices.  Set $A=\tfrac14H\,dx$, $B=0$, and
$u_N(x,y)=\exp(NxK)$ for positive integers $N$.  These are smooth
periodic gauges based at $(0,0)$.  Under the convention
$u\cdot A=uAu^{-1}-(du)u^{-1}$, using the same gauge in both terms
cancels the logarithmic derivatives and gives
\[
 u_N\cdot A-u_N\cdot B
 =\tfrac14\operatorname{Ad}_{u_N}H\,dx
 =\tfrac14\bigl(\cos(2Nx)H+\sin(2Nx)J\bigr)\,dx
\]
for a fixed $J\in\mathfrak{su}(2)$.  The final expression is the
exterior derivative of a periodic function of size $O(N^{-1})$.
Its circulation around every contractible closed curve is zero, and
its integral along a straight segment $\ell$ is bounded by
$C\min\{|\ell|,N^{-1}\}$.  Its segment norm is therefore at most
$CN^{\alpha-1}$.  The single-frequency Besov estimate gives a
$\mathcal C^{-\kappa}$ norm at most $CN^{-\kappa}$.  Taking $u=v=u_N$
proves \eqref{eq:nonabelian-double-inf-collapse}.

Along the fundamental $x$-circle based at $(0,0)$, the holonomies of
$A$ and $B$ are respectively
$\exp(-\frac\pi2 i\sigma_1)$ and $I$.  Their traces in the defining
representation are $0$ and $2$.  Based gauge transformations preserve
these holonomies, and all gauge transformations preserve their
traces.  Thus the two connections belong to different gauge orbits.
\end{proof}

The two representatives leave every bounded set.
Indeed $u_N\cdot0=-NK\,dx$, and their difference tends to zero
in the negative norm.  Thus the unrestricted double infimum can
identify smooth gauge classes with different Wilson values.  Estimates confined to bounded sets of representatives do not
exclude this mechanism.  We therefore complete the holonomy data
in the next section, using uniform convergence on compact families
of polygons.

\section{An intrinsic completion of polygonal holonomies}
\label{sec:intrinsic-holonomy-completion}

A polygon with a fixed number of short geodesic edges is determined
by its vertices.  Its holonomy is therefore a continuous function
on a compact parameter space.  Taking the closure of these
functions gives a completion in which the path identities survive.  Changing the frame at the base point leaves only a compact
conjugation action to quotient out.

Fix a base point $o\in\Sigma$ and a number $\rho>0$ such that every
geodesic ball of radius $\rho$ is strongly convex.  Throughout this
section $0<r<\rho/4$.  For $m\ge1$, let
\begin{equation}
 K_m^r=\left\{(x_1,\ldots,x_{m-1})\in\Sigma^{m-1}:
       d(x_{j-1},x_j)\le r\ (1\le j\le m),\quad x_0=x_m=o\right\}.
 \label{eq:polygon-parameter-space}
\end{equation}
The space $K_m^r$ is compact.  A point $p\in K_m^r$ specifies a based
loop $\gamma_p$ obtained by joining successive vertices by their
unique shortest geodesics.  Repeated vertices give constant edges.

Let $P\to\Sigma$ be a smooth principal bundle with connected compact
structure group $G$.  Choose a bi-invariant Riemannian distance $d_G$ on $G$.
If $A$ is a smooth connection and $p_o\in P_o$ is a frame, write
$h_m(A,p_o):K_m^r\to G$ for the holonomy of $\gamma_p$ expressed in
that frame.  Parallel transport depends smoothly on the endpoints of
a short geodesic, including at a constant edge.  Thus $h_m(A,p_o)$
is continuous, and is the restriction of a smooth function defined
on a neighbourhood of $K_m^r$ in the vertex manifold.

\begin{definition}[The polygonal holonomy completion]
\label{def:polygon-holonomy-completion}
Equip
\[
 \mathcal C_r=\prod_{m\ge1}C(K_m^r,G)
\]
with the metric
\begin{equation}
 d_r(h,k)=\sum_{m\ge1}2^{-m}
       \min\left\{1,\sup_{p\in K_m^r}d_G(h_m(p),k_m(p))\right\}.
 \label{eq:polygon-product-metric}
\end{equation}
Define $\mathscr H_r(P)$ as the closure in $\mathcal C_r$ of
\[
 \left\{(h_m(A,p_o))_{m\ge1}:
       A\text{ a smooth connection on }P,\quad p_o\in P_o\right\}.
\]
The structure group acts on this space by simultaneous conjugation.
The quotient is denoted by $\mathscr U_r(P)=\mathscr H_r(P)/G$.
\end{definition}

The isomorphism type of $P$ indexes the completion.  On the Abelian
reconstruction domains below, the bundle degree is itself recovered
from the holonomy family
(Corollary~\ref{cor:holonomy-degree-recovery}).

\begin{theorem}[Intrinsic Polish spaces of holonomy data]
\label{thm:intrinsic-polish-holonomy}
The following assertions hold.
\begin{enumerate}
 \item The space $\mathscr H_r(P)$ is Polish.  Every element satisfies
       the holonomy identities for reversal, concatenation,
       subdivision of an edge, insertion of a constant edge, and
       insertion of an immediately retraced path.
 \item The formula
       \begin{equation}
       D_r([h],[k])=\min_{g\in G}d_r(h,g^{-1}kg)
       \label{eq:compact-conjugation-distance}
       \end{equation}
       is a complete separable metric on $\mathscr U_r(P)$ and
       induces its quotient topology.
 \item Smooth connections with a frame at $o$, modulo
       frame-preserving bundle isomorphisms covering the identity of
       $\Sigma$, inject into
       $\mathscr H_r(P)$.  Smooth connections modulo smooth bundle
       automorphisms covering the identity of $\Sigma$ inject into
       $\mathscr U_r(P)$.  Their maps from
       the smooth connection space are continuous.
 \item For any other $0<R<\rho/4$, subdivision gives canonical
       homeomorphisms
       $\mathscr H_r(P)\simeq\mathscr H_R(P)$ and
       $\mathscr U_r(P)\simeq\mathscr U_R(P)$, agreeing with the
       identity on the holonomy data of smooth connections.
\end{enumerate}
These constructions use the metric, the bundle and the base point,
and require no coordinate atlas or reference connection.
\end{theorem}

\begin{proof}
For each compact metric space $K_m^r$, the space $C(K_m^r,G)$ is
complete and separable in the uniform metric.  To see separability,
embed the compact Lie group as a closed submanifold of a Euclidean
space and use separability of the corresponding vector-valued
continuous-function space.  A subspace of a separable metric space is
separable.  Completeness follows from uniform convergence and
closedness of $G$.  The countable product with
\eqref{eq:polygon-product-metric} is therefore Polish, and its closed
subspace $\mathscr H_r(P)$ is Polish.

Each holonomy identity is a closed equality between evaluations of
finitely many components, composed with continuous vertex maps and
group operations.  For example, subdividing the $j$th edge at its
geodesic parameter $s\in[0,1]$ gives a continuous map
$K_m^r\times[0,1]\to K_{m+1}^r$.  The values of $h_m$ and $h_{m+1}$
are equal on the associated pair of polygons.  Concatenation gives a
continuous map $K_m^r\times K_n^r\to K_{m+n}^r$.  The equalities hold
for every smooth connection and therefore on their closure.  This
also proves the assertions for reversal and retracing.

Simultaneous conjugation acts by isometries for $d_r$.  Compactness of
$G$ shows that the minimum in \eqref{eq:compact-conjugation-distance}
is attained.  A zero minimum therefore identifies two points in
the same conjugacy orbit.  The triangle inequality follows by composing
conjugations and using their isometric action.  The quotient
projection is continuous.  Conversely, if a saturated open set
contains the compact orbit of $h$, it contains a positive-radius
metric neighbourhood of that orbit, for otherwise a sequence of points
in its closed complement approaches the orbit, and compactness
produces a limiting orbit point in that complement.  This proves
that $D_r$ induces the quotient topology.

For completeness, take a $D_r$-Cauchy sequence and a subsequence with
successive quotient distances below $2^{-j}$.  Choose representatives
successively, using the minimising conjugation, so that the
$d_r$-distance between successive representatives is below $2^{-j}$.
These representatives converge in $\mathscr H_r(P)$.  Their orbits
give a limit of the subsequence, and the original Cauchy sequence
has the same limit.  The image of a countable dense subset is dense,
so the quotient is separable.

We prove the injectivity assertion for two arbitrary smooth principal
$G$-bundles $P,Q$.  Suppose framed smooth connections $(A,p_o)$ and
$(B,q_o)$ have the same based polygonal holonomies.  For each
$x\in\Sigma$, choose a piecewise short-geodesic path $c$ from $o$ to
$x$.  Send the $A$-parallel transport of $p_o$ along $c$ to the
$B$-parallel transport of $q_o$ along $c$, and extend this map by
$G$-equivariance on the fiber.  A second such path differs from the
first by a based polygonal loop.  Equality of its holonomies proves
path independence.  Locally, one may take a fixed path to a nearby
centre followed by a radial geodesic.  Smooth dependence of parallel
transport then proves that the resulting bundle map is smooth.
These local maps agree on overlaps by path independence and
therefore define a global bundle isomorphism.
It preserves parallel transport along short geodesics, hence the
connections, and takes $p_o$ to $q_o$.  Equality up to simultaneous
conjugation gives the unframed assertion.  On polygons with at most
$m$ edges, continuous dependence of the transport ODE is uniform
over paths of length at most $mr$.  Hence the map from smooth
connections is continuous in every factor and in the product topology.

Assume now $r<R$.  Choose an integer $N$ with $R/N\le r$.  Subdivide
every edge of a polygon in $K_m^R$ into $N$ equal geodesic segments.
This gives a continuous map $S_{m,N}:K_m^R\to K_{Nm}^r$.  The rule
\[
 (Sh)_m=h_{Nm}\circ S_{m,N}
\]
is continuous for the product uniform topologies.  On smooth
holonomy data it is the identity expressed at the larger radius, so
it sends $\mathscr H_r(P)$ into $\mathscr H_R(P)$.  Restriction to
$K_m^r\subset K_m^R$ defines a continuous map in the reverse
direction.  These maps are inverse on smooth data and thus on the
closures.  The same observation shows independence of the integer
$N$.  They commute with conjugation, giving the quotient
homeomorphism.  The case $R<r$ follows by interchanging the radii.
\end{proof}

\begin{corollary}[Change of base point]
\label{cor:holonomy-basepoint-independence}
Write $\mathscr H_{r,o}(P)$ and $\mathscr U_{r,o}(P)$ to display the
base point.  A fixed short-geodesic polygonal path $c$ from $o$ to
$o'$ induces a homeomorphism
$\mathscr H_{r,o}(P)\to\mathscr H_{r,o'}(P)$.  On unframed
quotients it is independent of $c$.
\end{corollary}

\begin{proof}
If $c$ has $n$ edges, insert $c$ before a based polygon at $o'$ and
$c^{-1}$ after it.  This is a continuous vertex map
$K_k^r(o')\to K_{k+2n}^r(o)$.  Precomposition defines a continuous
map $T_c$ of holonomy families.  On smooth connections it is the
change to the frame at $o'$ obtained by parallel transport along
$c$, so it maps one holonomy completion into the other.  Its inverse
is $T_{c^{-1}}$, by the retracing identities.  The maps commute with
simultaneous conjugation and therefore descend to the quotients.
For another path $d$ from $o$ to $o'$, the families $T_ch$ and $T_dh$
are simultaneously conjugate by the value of $h$ on the fixed loop
$dc^{-1}$.  This identity holds for smooth connections and extends
to the completion by continuity of evaluation and group operations.
It proves independence of the connecting path on the unframed
quotient.
\end{proof}

A point of $\mathscr H_r(P)$ is a compatible family of continuous
polygonal observables.  The compact group in
\eqref{eq:compact-conjugation-distance} changes the frame in one
fiber.  Smooth gauge classes are represented faithfully by these
data.  Section~\ref{sec:holonomy-reconstruction} reconstructs
distributional Abelian states, and Section~\ref{ros:section}
identifies the rough non-Abelian orbits on the full-heat trace
domain.
The topology controls each fixed-edge family $K_k^r$ separately.
Section~\ref{sec:uniform-regular-curves} supplies the additional
uniform subdivision estimates that extend the Abelian stochastic
observables to piecewise regular $C^2$ loops.

\subsection{Uniform estimates for polygon currents}

For the Abelian Gaussian field, a difference of holonomy phases
has variance controlled by the difference of the curve currents.
Nearby polygons bound a thin region, and its area will control
that variance.  Let $J_p$ be the real one-current of $\gamma_p$, and set
\[
 d_m(p,q)=\max_{1\le j\le m-1}d(x_j,y_j),
 \qquad p=(x_j),\quad q=(y_j).
\]
For the one-point space $K_1^r$, set $d_1=0$.  The constants in the
next lemma may depend on $m,r$ and the metric.

\begin{lemma}[Uniform current and filling estimates]
\label{lem:polygon-current-estimates}
For every $a\in(1/2,1)$,
\begin{equation}
 \sup_{p\in K_m^r}\|J_p\|_{H^{-a}}<\infty.
 \label{eq:polygon-uniform-current}
\end{equation}
There are $\delta_0,C_m>0$ such that whenever
$d_m(p,q)\le\delta_0$, the difference current is the boundary of an
integer-valued two-chain with density $w_{p,q}\in L^2(\Sigma)$ and
\begin{equation}
 J_p-J_q=\partial w_{p,q},\qquad
 \|w_{p,q}\|_{L^\infty}\le 2m,\qquad
 \|w_{p,q}\|_{L^1}\le C_m d_m(p,q).
 \label{eq:polygon-thin-filling}
\end{equation}
In particular,
\begin{equation}
 \left\langle J_p-J_q,
          \Delta_1^{-1}P_{\mathrm{coex}}(J_p-J_q)\right\rangle
 \le C_m d_m(p,q).
 \label{eq:polygon-current-covariance-increment}
\end{equation}
\end{lemma}

\begin{proof}
Any geodesic segment of length at most $r$ extends to a geodesic arc
of a fixed, slightly larger length contained in a normal
neighbourhood.  Uniform local graph representations follow from
compactness of the unit tangent bundle and the positive convexity
radius.  The trace estimate used in
Lemma~\ref{lem:abelian-current-regularity} is therefore uniform over
all these extended arcs.  Integration over a subsegment is bounded
by its length to the power $1/2$ times the $L^2$ trace norm.
Constant segments contribute zero.  Summing over the $m$ edges
proves \eqref{eq:polygon-uniform-current}.

Put $\delta=d_m(p,q)$ and join each $x_j$ to $y_j$ by its short
geodesic.  For each pair of corresponding edges, fill the
quadrilateral with vertices
$x_{j-1},x_j,y_j,y_{j-1}$ by the two oriented geodesic triangles
obtained by inserting the diagonal from $x_{j-1}$ to $y_j$.
When $\delta_0$ is sufficiently small, all these triangles lie in
strongly convex balls.  A geodesic triangle in such a ball is an
embedded disk, or is degenerate.  Its oriented indicator has absolute
value at most one.  Each of the two triangles has an edge of length
at most $\delta$ and its other edges have uniformly bounded length.
Its area is at most $C\delta$.  One direct verification is to
parametrise it by the geodesics from the opposite vertex to that
short edge.  Bounds on the differential of the exponential map on
the relevant compact set bound the area Jacobian by a constant
times the speed along the short edge.

Sum the $2m$ oriented triangle indicators.  The inserted diagonals
and the short joining edges cancel in the boundary, leaving
$J_p-J_q$.  At every point the sum has absolute value at most $2m$,
and its $L^1$ norm is bounded by the sum of the triangle areas.  This
proves \eqref{eq:polygon-thin-filling}.  The Hodge identity for a
boundary current gives
\[
 \left\langle\partial w,
             \Delta_1^{-1}P_{\mathrm{coex}}\partial w\right\rangle
 =\|w-\overline w\|_{L^2}^2.
\]
Thus the left side of
\eqref{eq:polygon-current-covariance-increment} is at most
$\|w_{p,q}\|_{L^\infty}\|w_{p,q}\|_{L^1}$, as required.
\end{proof}

\begin{lemma}[A Gaussian continuity estimate]
\label{lem:polygon-gaussian-continuity}
Let $(T,d)$ be a compact metric space with covering numbers
$N(T,d,\varepsilon)\le C\varepsilon^{-D}$ for
$0<\varepsilon\le1$.  Suppose a centred real Gaussian field
$(Z_z)_{z\in T}$ satisfies
\[
 \mathbb E|Z_z-Z_w|^2\le Ld(z,w),\qquad
 \mathbb E|Z_{z_0}|^2\le L
\]
at some fixed $z_0\in T$.  For every $\eta<1/2$ it has an
$\eta$-H\"older version.  For every $p<\infty$, its supremum and
$\eta$-H\"older seminorm have $L^p$ norm at most
$C_{T,D,C,\eta,p}L^{1/2}$.
\end{lemma}

\begin{proof}
Choose finite $2^{-n}$-nets of cardinality at most $C2^{Dn}$.
For the union of the nets at levels $n$ and $n+1$, consider every
pair whose distance is at most $6\cdot2^{-n}$.  There are at most
$C'2^{2D(n+1)}$ such pairs.  Gaussian moments imply that the $L^q$
norm of the maximum of their increments is at most
\[
 C_qL^{1/2}2^{-n/2}2^{2D(n+1)/q}.
\]
Choose $q\ge p$ so large that $\eta+2D/q<1/2$.  The sum over $n$
of these maxima, multiplied by $2^{n\eta}$, has finite $L^q$ norm,
bounded by a constant times $L^{1/2}$.  Approximate every point by
successive net points.  Their telescoping increments converge
uniformly.  For two points at distance between $2^{-n-1}$ and
$2^{-n}$, compare their level-$n$ approximations and then the two
tails.  The resulting bound is a constant times $d(z,w)^\eta$.
The variance bound makes this continuous extension a modification
of the original field.  The value at $z_0$ and the same estimates
control the supremum.  Enlarging constants covers the finitely
many scales above the diameter normalisation.
\end{proof}

\subsection{Abelian paths in the intrinsic holonomy completion}

Return to the degree-$m$ line bundle $L_m$ and the $\sqrt2$-noise
diffusion of Theorem~\ref{thm:abelian-global}.  To avoid confusing
the bundle degree with the number of polygon edges, use $k$ for the
latter.  Let
\[
 A_t^\varepsilon=A_m+e^{-\varepsilon\Delta_1}a_t+h_t,
\]
where $h_t$ is any continuous lift of its harmonic torus Brownian
motion.  Each $A_t^\varepsilon$ is a smooth connection in space, and
its closed-loop holonomies do not depend on the chosen lift.

\begin{theorem}[Uniform polygonal observables]
\label{thm:abelian-intrinsic-holonomy-paths}
For every initial state in $\mathcal E_{m,s}$, the holonomy families
of $A_t^\varepsilon$ converge, as $\varepsilon\downarrow0$, in
\begin{equation}
 L^p\!\left(\Omega;
       C([\delta,T];\mathscr H_r(L_m))\right),
 \qquad 0<\delta<T<\infty,\quad p<\infty,
 \label{eq:polygon-holonomy-process-convergence}
\end{equation}
where convergence is measured with $d_r$.  Their limit has a version
with continuous paths for $t>0$.  It is defined simultaneously for
all based short-geodesic polygons, satisfies the holonomy identities,
and agrees with the Gaussian trace observables of
Theorem~\ref{thm:abelian-wilson-existence} on each fixed polygon.
For every fixed $k$, its $k$-edge component is locally
$\eta$-H\"older in the vertices and $\theta$-H\"older in time for
all $\eta<1/2$ and $\theta<1/4$.

If the initial connection is smooth, or if the initial state has
the invariant law $\mu_{m,s}$, convergence and continuity also hold
on $[0,T]$.  The limiting holonomy family is independent of the
reference connection, and the homeomorphisms for different radii in
Theorem~\ref{thm:intrinsic-polish-holonomy} identify the resulting
limits.  The analogous statements hold for principal compact torus
bundles and for $\mathscr U_r$.
\end{theorem}

\begin{proof}
We first treat the centred coexact process $X_t$ started at zero.
For each $p\in K_k^r$, the current trace
$Y_t(p)=\langle J_p,X_t\rangle$ is the Gaussian variable defined in
Theorem~\ref{thm:abelian-wilson-existence}.  The covariance operator
\[
 Q_t=\Delta_1^{-1}(I-e^{-2t\Delta_1})P_{\mathrm{coex}}
\]
is bounded above by
$Q_\infty=\Delta_1^{-1}P_{\mathrm{coex}}$.  Hence
Lemma~\ref{lem:polygon-current-estimates} gives
\begin{equation}
 \mathbb E|Y_t(p)-Y_t(q)|^2\le C_k d_k(p,q)
 \label{eq:polygon-gaussian-spatial-increment}
\end{equation}
for nearby vertices, uniformly for $t\ge0$.  For vertex distances
bounded below by $\delta_0$, the uniform current bound absorbs the
individual variances and proves the same inequality after increasing
the constant.

Uniformly over $p\in K_k^r$, the proof of
\eqref{eq:abelian-trace-time-bound} gives, for every $\beta<1/2$,
\begin{equation}
 \mathbb E|Y_t(p)-Y_u(p)|^2\le C_{k,\beta}|t-u|^\beta.
 \label{eq:polygon-gaussian-temporal-increment}
\end{equation}
Indeed choose $a\in(1/2,1-\beta)$ in
\eqref{eq:polygon-uniform-current} and sum the resulting spectral
bound.  The same two estimates hold for the stationary coexact
process.

The vertex space $K_k^r$ is a subset of the compact manifold
$\Sigma^{k-1}$, so it has covering numbers at most
$C\varepsilon^{-2(k-1)}$.  On $[0,T]\times K_k^r$ the metric
\[
 d_k(p,q)+|t-u|^\beta
\]
therefore has covering numbers bounded by
$C\varepsilon^{-2(k-1)-1/\beta}$.  Apply
Lemma~\ref{lem:polygon-gaussian-continuity} to
\eqref{eq:polygon-gaussian-spatial-increment} and
\eqref{eq:polygon-gaussian-temporal-increment}.  It gives a jointly
continuous Gaussian version, with any vertex exponent below $1/2$
and any time exponent below $1/4$.  To obtain a specified pair of
exponents, choose a H\"older exponent $\eta'<1/2$ larger than both
the desired vertex exponent and twice the desired time exponent,
and then choose $\beta<1/2$ with $\beta\eta'$ larger than the
desired time exponent.

We next prove uniform convergence of the heat regularisations.  Put
$Z_t^\varepsilon(p)=\langle J_p,
(e^{-\varepsilon\Delta_1}-I)X_t\rangle$.  Choose $q>0$ and
$\beta>0$ with $2q+\beta<1/2$.  The spectral estimates in
Theorem~\ref{thm:abelian-wilson-existence}, now using
\eqref{eq:polygon-uniform-current}, give
\begin{align}
 \sup_{t,p}\mathbb E|Z_t^\varepsilon(p)|^2
       &\le C\varepsilon^{2q},
       \label{eq:polygon-heat-error-point}\\
 \mathbb E|Z_t^\varepsilon(p)-Z_u^\varepsilon(p)|^2
       &\le C\varepsilon^{2q}|t-u|^\beta.
       \label{eq:polygon-heat-error-time}
\end{align}
The spectral multiplier $e^{-\varepsilon\lambda}-1$ has absolute
value at most one.  Consequently the spatial increment also obeys
the bound in \eqref{eq:polygon-gaussian-spatial-increment}, while
\eqref{eq:polygon-heat-error-point} bounds it by
$C\varepsilon^{2q}$.  For any $\vartheta\in(0,1)$, interpolation of
these two bounds yields
\[
 \mathbb E|Z_t^\varepsilon(p)-Z_t^\varepsilon(q')|^2
   \le C\varepsilon^{2q\vartheta}
                 d_k(p,q')^{1-\vartheta}.
\]
Here $q'$ denotes a vertex tuple, to distinguish it from the exponent
$q$.  Together with \eqref{eq:polygon-heat-error-time}, this is an
increment estimate with coefficient $C\varepsilon^{2q\vartheta}$
for the metric
\[
 d_k(p,q')^{1-\vartheta}+|t-u|^\beta.
\]
Its covering numbers are polynomial as well.  Applying
Lemma~\ref{lem:polygon-gaussian-continuity} to this error field gives
\begin{equation}
 \left\|\sup_{0\le t\le T,\,p\in K_k^r}
              |Z_t^\varepsilon(p)|\right\|_{L^p(\Omega)}
       \le C\varepsilon^{q\vartheta}
 \label{eq:polygon-uniform-heat-error}
\end{equation}
for every finite moment order $p$.  The stationary process satisfies
the same estimate.

For deterministic initial data in $H^{-s}$, the form
$e^{-t\Delta_1}a_0$ is smooth uniformly on $[\delta,T]$.
Its heat-regularisation error has $C^0$ norm $O(\varepsilon)$ there,
and every polygon has length at most $kr$.  Thus its trace errors
converge uniformly in the vertices and time.  Its trace as a
function of the vertices and positive time is smooth.  The
holonomy family of the smooth reference $A_m$ is smooth in the
vertices.  The harmonic factor is a finite-dimensional continuous
Gaussian exponential, and integration of a fixed harmonic form
along the polygons is a smooth vertex function.  It follows that
\[
 h_k(A_t^\varepsilon)(p)
 =h_k(A_m)(p)
    \exp\!\left(i\langle J_p,e^{-\varepsilon\Delta_1}a_t\rangle
                    +i\int_{\gamma_p}h_t\right)
\]
converges in every finite moment in the uniform norm on
$[\delta,T]\times K_k^r$, with the asserted regularity of its
limit.  The harmonic factor has every time exponent below $1/2$
and does not lower the exponents already proved.

For each $\varepsilon>0$ the regularised coexact field has a
continuous version in every spatial Sobolev space, as follows from
the exponentially decaying spectral coefficients.  It therefore
defines a continuous path of smooth connections and a continuous
path in $\mathscr H_r(L_m)$.  The uniform estimates just proved
hold for every $k$.  The summable weights in
\eqref{eq:polygon-product-metric}, followed by a finite-factor
approximation, give \eqref{eq:polygon-holonomy-process-convergence}.
Along $\varepsilon=2^{-n}$, the moment estimates and
Borel--Cantelli give almost sure uniform convergence in every
factor on every interval $[1/N,N]$, simultaneously.  Since
$\mathscr H_r(L_m)$ is closed, the limiting family belongs to that
space at every positive time and satisfies all its holonomy
identities.  Uniform convergence in the product metric proves
continuity of its paths.

For a smooth initial connection the deterministic part is smooth
down to time zero.  For a stationary initial state, the stationary
Gaussian estimates above apply down to time zero.  These establish
the corresponding assertions on $[0,T]$.  Reference independence
follows from Proposition~\ref{prop:abelian-reference-independence}
and the cancellation in
\eqref{eq:abelian-wilson-definition}.  Each radius homeomorphism
agrees on the smooth approximants, so its continuity identifies the
limits.  The compact torus case follows componentwise, and projection
to $\mathscr U_r$ is continuous.
\end{proof}

Theorem~\ref{thm:abelian-intrinsic-holonomy-paths} gives continuous
holonomy observables of the strong Markov process on
$\mathcal E_{m,s}$ from Theorem~\ref{thm:abelian-global}.
To use these observables as states, Section~\ref{sec:holonomy-reconstruction}
recovers the coexact and harmonic coordinates by a Borel inverse
on a dense Borel domain.  Pathwise invariance of that domain then
transfers the strong Markov family to its holonomy image.

\section{Abelian reconstruction and the holonomy process}
\label{sec:holonomy-reconstruction}

The holonomy process will inherit the full Abelian Markov state
once the coexact and harmonic coordinates can be recovered from
its values.  Small triangles determine the curvature and hence
the coexact coordinate.  Periods along a homology basis determine
the harmonic coordinate.  We construct this inverse on a Borel
domain and prove that the diffusion preserves that domain pathwise.

Fix a degree $m$, an exponent $s>0$, and the constant-curvature
reference $A_m$.  Throughout this section the structure group is
$U(1)$.  Conjugation is therefore trivial.  Put
$E=\mathcal E_{m,s}$ and $\mathscr H=\mathscr H_r(L_m)$, and define
the continuous maps
\begin{equation}
 \mathfrak H_\varepsilon:E\longrightarrow\mathscr H,
 \qquad
 \mathfrak H_\varepsilon(a,[h])
   =\mathbf h(A_m+e^{-\varepsilon\Delta_1}a+h),
 \qquad \varepsilon>0.
 \label{eq:reconstruction-regularized-map}
\end{equation}
They are independent of the representative of $[h]$.  Continuity
follows from heat smoothing, the uniform length bound on each
$K_k^r$, and continuity of the harmonic period characters.

\begin{definition}[The reconstructible domain]
\label{def:reconstructible-domain}
Let
\begin{equation}
 E^{\mathrm{hol}}=
 \left\{x\in E:\mathfrak H_\varepsilon(x)
                    \text{ converges in }\mathscr H
                    \text{ as }\varepsilon\downarrow0\right\}.
 \label{eq:reconstructible-domain}
\end{equation}
For $x\in E^{\mathrm{hol}}$, write
$\mathfrak H(x)=\lim_{\varepsilon\downarrow0}
\mathfrak H_\varepsilon(x)$ and set
$\mathscr H^{\mathrm{rec}}_{m,s}=\mathfrak H(E^{\mathrm{hol}})$.
\end{definition}

The limit in this definition is the full heat limit.  It can be
tested using only rational positive $\varepsilon$ since the map
$\varepsilon\mapsto\mathfrak H_\varepsilon(x)$ is continuous away
from zero.  The Cauchy criterion over rational values therefore
shows that $E^{\mathrm{hol}}$ is Borel, and its limit map is Borel.
The domain contains all smooth coexact coordinates and all harmonic
coordinates.

\subsection{Local fluxes and smooth averaging kernels}

Holonomy determines a triangle flux only modulo an integral
multiple of $2\pi$.  Uniform control as the triangle shrinks will
select its small real phase.  Averaging these phases over the
base vertex then produces smooth test functions, against which
the distributional curvature can be recovered.

Choose finitely many strongly convex normal coordinate balls $U_i$,
with oriented coordinates, relatively compact concentric
subneighbourhoods $V_i$, and a smooth partition
of unity $(\chi_i)$ with $\operatorname{supp}\chi_i\subset V_i$.
Take their radii sufficiently small that any two points in $U_i$
are joined inside $U_i$ by a unique geodesic of length less than
$r$.  Fix a point $c_i\in U_i$ and a short-geodesic polygonal
path from $o$ to $c_i$.  For $z\in\overline V_i$, append the
geodesic from $c_i$ to $z$ to obtain a stem $c_i(z)$.  The number of
edges in these stems is uniformly bounded, and their vertices
depend smoothly on $z$.

Let $E_{i,1},E_{i,2}$ be the positively oriented coordinate vector
fields.  For all sufficiently small $\delta>0$, let $D_{i,z,\delta}$
be the positively oriented small geodesic triangle with vertices
\[
 z,\qquad \exp_z(\delta E_{i,1}(z)),\qquad
                 \exp_z(\delta E_{i,2}(z)).
\]
Write $b_{i,\delta}(z)$ for its area and
$\ell_{i,z,\delta}$ for the based polygon obtained by following
$c_i(z)$, traversing the triangle boundary, and returning along
$c_i(z)^{-1}$.  The map $(z,\delta)\mapsto\ell_{i,z,\delta}$ is a
continuous map into one fixed polygon space $K_{k_i}^r$, including
$\delta=0$.

\begin{lemma}[Averaging over moving geodesic triangles]
\label{lem:triangle-averaging-kernel}
For $\varphi\in C_c^\infty(V_i)$ define
\begin{equation}
 (T_{i,\delta}\varphi)(y)
   =\int_{V_i}\varphi(z)
       \frac{\mathbf1_{D_{i,z,\delta}}(y)}{b_{i,\delta}(z)}
       \,\mathrm{vol}_g(dz).
 \label{eq:triangle-averaging-operator}
\end{equation}
For small $\delta$, this is a smooth function compactly supported
in $U_i$, and
\begin{equation}
 T_{i,\delta}\varphi\longrightarrow\varphi
                  \quad\text{in }C_c^\infty(U_i)
                  \quad\text{as }\delta\downarrow0.
 \label{eq:triangle-averaging-identity}
\end{equation}
\end{lemma}

\begin{proof}
We work in the oriented coordinate chart, suppressing the index
$i$.  Parametrise the triangle by the geodesic fan
\[
 \Phi_\delta(z,u,t)
   =\exp_z\!\left(t\exp_z^{-1}q_\delta(z,u)\right),
       \qquad 0\le u,t\le1,
\]
where $q_\delta(z,u)$ is the point at parameter $u$ on the geodesic
joining the two noncentral vertices.  For $t>0$ this parametrises
the triangle once, apart from its boundary.  Its area Jacobian has
the form
\[
 J_\delta(z,u,t)=\delta^2t\,j_\delta(z,u,t),
\]
where $j_\delta$ extends smoothly to $\delta=0$ and $t=0$ and is
strictly positive for small $\delta$.  This follows directly from
smoothness of the exponential map and its derivative at the zero
section.  In coordinates,
\[
 \Phi_\delta(z,u,t)
 =z+\delta t\bigl((1-u)e_1+ue_2\bigr)+O(\delta^2),
\]
with the remainder controlled in every derivative with respect to
$z$, uniformly in $u,t$.  Consequently
\[
 b_\delta(z)=\int_0^1\!\int_0^1J_\delta(z,u,t)\,du\,dt,
 \qquad
 \frac{J_\delta(z,u,t)}{b_\delta(z)}\longrightarrow2t
\]
smoothly in $z$, uniformly on the parameter square.

For each fixed $(u,t)$, the map
$z\mapsto\Phi_\delta(z,u,t)$ is $C^1$-close to the identity on a
convex coordinate neighbourhood of the support of $\varphi$.
It is therefore injective there for small $\delta$ and has a
smooth inverse $z=z_\delta(y,u,t)$.  A support margin permits a
smooth extension of this near-identity change of variables outside
that neighbourhood.  Let $g_0(z)$ be the coordinate density of
$\mathrm{vol}_g$.  Changing variables from $z$ to $y$ in the
adjoint of the fan average gives
\begin{align*}
 T_\delta\varphi(y)
 =\int_0^1\!\int_0^1
 &\varphi(z_\delta(y,u,t))
 \frac{J_\delta(z_\delta(y,u,t),u,t)}
      {b_\delta(z_\delta(y,u,t))}\\
 &\times\frac{g_0(z_\delta(y,u,t))}{g_0(y)}
          |\det D_yz_\delta(y,u,t)|\,du\,dt.
\end{align*}
This expression is smooth in $y$.  The inverse maps tend to the
identity smoothly, the density and determinant factors tend to
one, and the normalised area factor tends to $2t$.  Differentiation
under the fixed parameter integral proves
$T_\delta\varphi\to\varphi$ in every $C^k$ norm.  The supports
remain in a fixed compact subset of $U_i$, which proves
\eqref{eq:triangle-averaging-identity}.
\end{proof}

Let $\operatorname{Arg}:U(1)\to(-\pi,\pi]$ denote the principal
argument.  For a limiting holonomy family $H\in\mathscr H$, set
\begin{equation}
 L_{i,\delta}(H,\varphi)
 =\int_{V_i}\varphi(z)
       \frac{\operatorname{Arg}H(\ell_{i,z,\delta})}
            {b_{i,\delta}(z)}\,\mathrm{vol}_g(dz).
 \label{eq:reconstruction-flux-functional}
\end{equation}
These are Borel functionals.  They can also be specified using
fixed coordinate Riemann sums.  On every sufficiently small scale,
the arguments in \eqref{eq:reconstruction-flux-functional} lie in
a common open arc and the integrands are continuous.  Thus only
countably many evaluations and limits are needed in the
reconstruction below.  Values on the finitely many larger scales
do not affect that reconstruction.

\begin{lemma}[Recovery of distributional curvature]
\label{lem:holonomy-curvature-recovery}
Let $x=(a,[h])\in E^{\mathrm{hol}}$ and $H=\mathfrak H(x)$.  Write
\[
 f_x=\frac{2\pi m}{V}+*da
\]
for the scalar distributional curvature.  For every
$\varphi\in C_c^\infty(V_i)$ and all sufficiently small $\delta$,
\begin{equation}
 L_{i,\delta}(H,\varphi)
       =\langle f_x,T_{i,\delta}\varphi\rangle.
 \label{eq:reconstruction-curvature-identity}
\end{equation}
In particular,
\begin{equation}
 \lim_{\delta\downarrow0}L_{i,\delta}(H,\varphi)
                  =\langle f_x,\varphi\rangle.
 \label{eq:reconstruction-curvature-limit}
\end{equation}
\end{lemma}

\begin{proof}
At $\delta=0$ the lasso $\ell_{i,z,0}$ consists of a stem followed
by its reverse.  Every element of $\mathscr H$ takes value one on
that loop.  Compactness of $\overline V_i$, continuity of $H$ on
$K_{k_i}^r$, and continuity of the lasso family imply
\[
 \sup_{z\in\overline V_i,\,0\le\rho\le\delta}
       d_{U(1)}(H(\ell_{i,z,\rho}),1)\longrightarrow0
                     \quad\text{as }\delta\downarrow0.
\]
Choose $\delta$ so that all these values lie in the arc with
$|\operatorname{Arg}|<\pi/4$.  Uniform convergence of
$\mathfrak H_\varepsilon(x)$ on the same polygon space puts their
values in $|\operatorname{Arg}|<\pi/2$, simultaneously in $z$ and
$0\le\rho\le\delta$, for every sufficiently small $\varepsilon$.

Let $f_{x,\varepsilon}$ be the smooth scalar curvature of
$A_m+e^{-\varepsilon\Delta_1}a+h$.  Abelian Stokes' theorem gives
\[
 \mathfrak H_\varepsilon(x)(\ell_{i,z,\rho})
      =\exp\!\left(i\int_{D_{i,z,\rho}}
                    f_{x,\varepsilon}\,\mathrm{vol}_g\right).
\]
For fixed $z,\varepsilon$, the real integral is continuous in
$\rho$, equals zero at $\rho=0$, and its exponential stays in the
displayed arc.  It is therefore the principal argument throughout
$0\le\rho\le\delta$.  This excludes any undetected multiple of
$2\pi$.  Averaging at $\rho=\delta$ now gives
\[
 L_{i,\delta}(\mathfrak H_\varepsilon(x),\varphi)
       =\langle f_{x,\varepsilon},T_{i,\delta}\varphi\rangle.
\]
The left side converges to
$L_{i,\delta}(H,\varphi)$ uniformly under the integral.  On the
right, $f_{x,\varepsilon}\to f_x$ distributionally and
$T_{i,\delta}\varphi$ is smooth by
Lemma~\ref{lem:triangle-averaging-kernel}.  This proves
\eqref{eq:reconstruction-curvature-identity}.  The approximation
identity in that lemma proves
\eqref{eq:reconstruction-curvature-limit}.
\end{proof}

\subsection{A countable Borel inverse}

Choose an orthonormal basis $(f_j)_{j\ge1}$ of mean-zero scalar
eigenfunctions, with $\Delta_0f_j=\lambda_jf_j$, and use
$e_j=-\lambda_j^{-1/2}*df_j$ as the coexact eigenbasis.  Then
$de_j=\lambda_j^{1/2}f_j\,\mathrm{vol}_g$.  Choose also
$2g$ based short-geodesic polygonal loops
$\gamma_1,\ldots,\gamma_{2g}$ representing an integral homology
basis.  Their period characters give a torus isomorphism
\begin{equation}
 \Pi:J_g\longrightarrow U(1)^{2g},
 \qquad
 \Pi([h])_\ell=\exp\!\left(i\int_{\gamma_\ell}h\right).
 \label{eq:reconstruction-period-isomorphism}
\end{equation}
In genus zero this is the unique map between one-point spaces.

\begin{theorem}[Deterministic reconstruction from completed holonomies]
\label{thm:holonomy-borel-reconstruction}
The map
$\mathfrak H:E^{\mathrm{hol}}\to\mathscr H$ is injective.  Its image
$\mathscr H^{\mathrm{rec}}_{m,s}$ is a Borel subset of $\mathscr H$,
and it has a Borel inverse
\begin{equation}
 R:\mathscr H^{\mathrm{rec}}_{m,s}\longrightarrow E^{\mathrm{hol}}.
 \label{eq:holonomy-borel-inverse}
\end{equation}
The reconstruction uses countably many curvature coefficients,
triangle scales and period characters.  The image is dense in
$\mathscr H$.
\end{theorem}

\begin{proof}
Fix a sequence $\delta_n\downarrow0$ small enough for all the local
triangle constructions.  For $H\in\mathscr H$, define the following
coefficients whenever the limits exist
\begin{equation}
 b_j(H)=\lim_{n\to\infty}
          \sum_iL_{i,\delta_n}(H,\chi_if_j),
 \qquad
 a_j(H)=\lambda_j^{-1/2}b_j(H).
 \label{eq:reconstruction-spectral-coefficients}
\end{equation}
The set on which all these real limits exist is Borel.  Impose
also the Borel condition
\[
 \sum_j(1+\lambda_j)^{-s}|a_j(H)|^2<\infty.
\]
On this domain the convergent series
$a(H)=\sum_ja_j(H)e_j$ is a Borel $H^{-s}_{\mathrm{coex}}$-valued
map.  If $H=\mathfrak H(a,[h])$,
Lemma~\ref{lem:holonomy-curvature-recovery} shows that
$b_j(H)=\sqrt{\lambda_j}a_j$.  The constant reference curvature has
zero pairing with $f_j$.  Thus $a(H)=a$.

For each basis loop, define the following circle-valued quantity
whenever its limit exists
\begin{equation}
 v_\ell(H)=\lim_{n\to\infty}
       \exp\!\left(i\langle J_{\gamma_\ell},
                         e^{-2^{-n}\Delta_1}a(H)\rangle\right).
 \label{eq:reconstruction-coexact-period}
\end{equation}
Existence of these finitely many circle-valued limits is again a
Borel condition.  When $H=\mathfrak H(a,[h])$, they exist because
the full regularised holonomies converge, while the reference and
harmonic factors are constant in the regularisation parameter.
Define
\begin{equation}
 z_\ell(H)
   =\frac{H(\gamma_\ell)}
      {\operatorname{Hol}_{\gamma_\ell}(A_m)v_\ell(H)},
 \qquad
 [h(H)]=\Pi^{-1}((z_\ell(H))_{\ell=1}^{2g}).
 \label{eq:reconstruction-harmonic-coordinate}
\end{equation}
The partial map $R_0(H)=(a(H),[h(H)])$ is Borel on its Borel
domain and satisfies $R_0(\mathfrak H(x))=x$ for every
$x\in E^{\mathrm{hol}}$.  This proves injectivity.

To show that the image is Borel, extend the partial maps by
fixed values outside their domains.  Then
\[
 \mathscr H^{\mathrm{rec}}_{m,s}
 =\{H:\ R_0(H)\text{ is defined},\quad
          R_0(H)\in E^{\mathrm{hol}},\quad
          \mathfrak H(R_0(H))=H\}
\]
is Borel.  Restricting $R_0$ gives \eqref{eq:holonomy-borel-inverse}.
Finally, all smooth connections admit smooth coexact--harmonic
coordinates modulo an exact gauge.  Their holonomy families lie
in the displayed image, and are dense in $\mathscr H$ by its
definition.
\end{proof}

\begin{corollary}[Recovery of degree and change of reference]
\label{cor:holonomy-degree-recovery}
In the common ambient polygon-family space, every reconstructed
Abelian holonomy family determines its degree by
\begin{equation}
 \deg_{\mathrm{hol}}(H)
   =\frac1{2\pi}\lim_{n\to\infty}
                  \sum_iL_{i,\delta_n}(H,\chi_i).
 \label{eq:holonomy-recovered-degree}
\end{equation}
Consequently the reconstructed images belonging to different
degrees are disjoint.  The degree is a Borel function on their
union.  Under an arbitrary smooth change of reference, the affine
coordinate transformation of
Proposition~\ref{prop:abelian-reference-independence} preserves the
full-heat reconstructible domain and its physical holonomy map.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:holonomy-curvature-recovery} with the test
functions $\chi_i$ and sum over $i$.  The limit is
$\langle f_x,1\rangle=2\pi m$, since the distributional exact
curvature $da$ pairs to zero with the constant function.  The
formula is the same in every sector and consists of Borel limits,
which proves disjointness and measurability.

For a smooth reference change $B=A_m+b$, write
$b=d\phi+b_{\mathrm c}+b_{\mathcal H}$.  The regularised
connections in the two coordinate systems differ, modulo the
exact gauge $d\phi$, by
$(I-e^{-\varepsilon\Delta_1})b_{\mathrm c}$.  Its $C^0$ norm is
$O(\varepsilon)$.  On $K_k^r$ the change of each holonomy is thus
at most $kr\|(I-e^{-\varepsilon\Delta_1})b_{\mathrm c}\|_{C^0}$.
It tends to zero in every factor and in the product metric.
Hence either full heat limit exists exactly when the other does,
and the two limits coincide.  The same estimate, with the uniform
length bound in place of $kr$, applies to the regular curve
families used below.
\end{proof}

\subsection{Full heat limits along the entire stochastic path}

To use the inverse at random times, the whole diffusion path must
lie in its domain on one event of probability one.  The domain
requires convergence for every heat parameter approaching zero.
We obtain this by controlling each dyadic parameter block uniformly,
including its internal parameter.

\begin{lemma}[Uniform heat limits over dyadic parameter blocks]
\label{lem:holonomy-full-heat-limit}
Let $X_t$ be the centred coexact process started at zero, or the
stationary centred coexact process.  For every finite $T$ and
every $k$, the Gaussian traces satisfy, almost surely,
\begin{equation}
 \sup_{0\le t\le T,\ p\in K_k^r}
  |\langle J_p,(e^{-\varepsilon\Delta_1}-I)X_t\rangle|
                   \longrightarrow0
                    \quad\text{as }\varepsilon\downarrow0.
 \label{eq:full-heat-uniform-limit}
\end{equation}
The event can be chosen simultaneously over all positive integers
$k,T$.
\end{lemma}

\begin{proof}
Choose $q,\beta>0$ with $2q+\beta<1/2$, and
$\vartheta\in(0,1)$.  On a dyadic block write
$\varepsilon=2^{-n}u$, $1\le u\le2$, and denote the corresponding
error field by $Z_n(t,p,u)$.  The proof of
\eqref{eq:polygon-uniform-heat-error} gives the point, space and
time variance bounds, uniformly over this block.  The extra
parameter has the estimate
\[
 \mathbb E|Z_n(t,p,u)-Z_n(t,p,v)|^2
       \le C_k2^{-2qn}|u-v|^{2q}.
\]
Indeed,
\[
 |e^{-2^{-n}u\lambda}-e^{-2^{-n}v\lambda}|
       \le C_q2^{-qn}\lambda^q|u-v|^q,
\]
and the uniform current bound controls the sum
$\sum_j|\langle J_p,e_j\rangle|^2\lambda_j^{2q-1}$.
After the spatial interpolation used previously, all increments
are bounded by $C2^{-2q\vartheta n}$ times the metric
\[
 d_k(p,p')^{1-\vartheta}
       +|t-t'|^\beta+|u-v|^{2q}.
\]
This compact parameter space has polynomial covering numbers.
Lemma~\ref{lem:polygon-gaussian-continuity} consequently gives
\[
 \left\|\sup_{t\le T,\ p\in K_k^r,\ 1\le u\le2}
                    |Z_n(t,p,u)|\right\|_{L^p}
        \le C_{k,T,p}2^{-q\vartheta n}
\]
for every finite moment order.  The expectations of these suprema
are summable in $n$.  Their sum is therefore finite almost surely,
which proves \eqref{eq:full-heat-uniform-limit}.  Intersecting
countably many events gives the final assertion.
\end{proof}

\begin{proposition}[Pathwise invariance of the reconstructible domain]
\label{prop:reconstructible-domain-invariance}
The invariant measure $\mu_{m,s}$ gives $E^{\mathrm{hol}}$ full
measure.  From every initial $x\in E$, the Abelian diffusion $X^x$
satisfies
\begin{equation}
 X_t^x\in E^{\mathrm{hol}}\quad\text{for every }t>0
                              \quad\text{almost surely}.
 \label{eq:reconstructible-instant-entry}
\end{equation}
For every $x\in E^{\mathrm{hol}}$ this holds also at $t=0$, and
$t\mapsto\mathfrak H(X_t^x)$ is continuous on $[0,\infty)$ in the
ambient holonomy metric.  For arbitrary $x\in E$ the same path is
continuous on $(0,\infty)$.
\end{proposition}

\begin{proof}
The stationary assertion at time zero follows from
Lemma~\ref{lem:holonomy-full-heat-limit}.  For a deterministic
initial coordinate $a$, the part $e^{-t\Delta_1}a$ is smooth
uniformly on compact intervals in positive time.  Its full heat
limits are uniform on every fixed polygon family.  The same lemma
handles the stochastic convolution simultaneously at every time,
and the harmonic factor is smooth in space.  This proves
\eqref{eq:reconstructible-instant-entry} simultaneously at every
positive time on one event of probability one.

For continuity at zero, use the exact Abelian factorisation.  Let
$\mathcal N_t$ be the holonomy factor contributed by the centred
coexact noise and the harmonic Brownian increment, with the
reference factor omitted.  The previous estimates give a
continuous path of circle-valued polygon families with
$\mathcal N_0=1$.  For $t>0$,
\begin{equation}
 \mathfrak H(X_t^x)=\mathfrak H_t(x)\,\mathcal N_t,
 \label{eq:holonomy-initial-time-factorization}
\end{equation}
where multiplication is componentwise.  To verify this identity,
first regularise the random connection and use
$e^{-\varepsilon\Delta_1}e^{-t\Delta_1}
 =e^{-(\varepsilon+t)\Delta_1}$, and then take its full heat
limit.  If $x\in E^{\mathrm{hol}}$,
$\mathfrak H_t(x)\to\mathfrak H(x)$ as $t\downarrow0$ by the
definition of the domain.  Together with $\mathcal N_t\to1$, this
proves continuity at zero.  Continuity at positive times follows
from the same factorisation and the previous uniform estimates.
\end{proof}

\begin{theorem}[The reconstructed holonomy strong Markov family]
\label{thm:abelian-holonomy-strong-markov}
On the Borel state space $\mathscr H^{\mathrm{rec}}_{m,s}$ there is
a global strong Markov family with continuous paths in
$\mathscr H_r(L_m)$, given by
\begin{equation}
 Y_t^H=\mathfrak H(X_t^{R(H)}),
 \qquad H\in\mathscr H^{\mathrm{rec}}_{m,s}.
 \label{eq:holonomy-Markov-realization}
\end{equation}
It takes values in $\mathscr H^{\mathrm{rec}}_{m,s}$ at every time.
For bounded Borel $f$ on this state space its transition semigroup
is
\begin{equation}
 (Q_tf)(H)=P_t(f\circ\mathfrak H)(R(H)),
 \label{eq:holonomy-semigroup-intertwining}
\end{equation}
where $f\circ\mathfrak H$ has a fixed bounded Borel extension outside
$E^{\mathrm{hol}}$.  Its unique invariant probability measure is
\begin{equation}
 \widehat\mu_{m,s}=\mathfrak H_*\mu_{m,s}.
 \label{eq:holonomy-invariant-law}
\end{equation}
It is reversible, and its $L^2(\widehat\mu_{m,s})$ spectral gap is
the same sharp constant $\rho_g$ as in
Proposition~\ref{prop:abelian-gap}.  These conclusions hold
componentwise for compact torus groups in each fixed Chern sector,
with the gap $\rho_{g,M}$ of \eqref{eq:abelian-torus-gap} when the
Lie algebra has metric $M$.
\end{theorem}

\begin{proof}
The Borel inverse in
Theorem~\ref{thm:holonomy-borel-reconstruction} and the pathwise
invariance in Proposition~\ref{prop:reconstructible-domain-invariance}
make \eqref{eq:holonomy-Markov-realization} well defined at all
times, with continuous paths.  These path laws are Borel in $H$ since
their finite-dimensional laws are Borel by the explicit diffusion
and the Borel maps $R,\mathfrak H$, and rational-time evaluations
generate the Borel sigma field of each continuous ambient path
space.  Formula
\eqref{eq:holonomy-semigroup-intertwining} defines Borel kernels
and gives their semigroup property.  The extension
outside the reconstructible domain has no effect, because all
positive-time transition laws are supported on that domain.

Moreover, along the entire path,
$X_t^{R(H)}=R(Y_t^H)$.  The natural filtrations of the two processes
are therefore identical, as are their usual augmentations.  A
stopping time for the holonomy process is a stopping time for the
original diffusion.  Applying its strong Markov property and then
\eqref{eq:holonomy-semigroup-intertwining} proves the strong
Markov property of $Y$.  The statement remains valid at arbitrary
finite stopping times, since the pathwise membership in the
reconstructible domain holds simultaneously at all times.

The full-measure assertion and the inverse map identify
$L^2(\widehat\mu_{m,s})$ unitarily with $L^2(\mu_{m,s})$ by
composition with $\mathfrak H$.  Invariance, reversibility and the
sharp spectral gap follow from this unitary intertwining.  If a
second invariant probability measure on
$\mathscr H^{\mathrm{rec}}_{m,s}$ existed, its pullback by $R$
would be an invariant probability measure for the original
diffusion, contradicting its uniqueness.  The vector-valued
Abelian construction uses the same reconstruction in each
component and the period isomorphism for the corresponding torus.
\end{proof}

The transition state space in
Theorem~\ref{thm:abelian-holonomy-strong-markov} is the dense Borel
domain $\mathscr H^{\mathrm{rec}}_{m,s}$, with paths continuous in
the ambient Polish completion.  From an arbitrary Sobolev initial
state, the process enters this domain simultaneously at all
positive times, including strictly positive stopping times.

\section{Uniform extension from polygons to regular curves}
\label{sec:uniform-regular-curves}

The exceptional event in a fixed-curve trace construction may
depend on the curve.  To define holonomy on all piecewise regular
$C^2$ loops at once, we control the supremum over compact families
with bounded speed and acceleration.  A countable exhaustion by
these families will give one event for all loops.  Fix an integer
$b\ge1$ and constants
$0<v<L$ and $0\le M<\infty$.  Let $\mathcal K_{b,v,L,M}$ be the space of
based loops which are $C^{1,1}$ on each interval
$[(j-1)/b,j/b]$, $1\le j\le b$, and satisfy, on each such interval,
\begin{equation}
 v\le|\dot\gamma|\le L,
 \qquad |\nabla_t\dot\gamma|\le M\quad\text{almost everywhere}.
 \label{eq:regular-curve-family-bounds}
\end{equation}
One-sided derivatives are used at the division points.  We give
this space the uniform distance
$d_0(\gamma,\eta)=\sup_{t\in[0,1]}d(\gamma(t),\eta(t))$.
Arzel\`a--Ascoli on the finitely many intervals, including the
uniformly Lipschitz derivatives in local coordinates, shows that
this is a compact metric space.  Its topology agrees with
piecewise $C^1$ convergence on this bounded family.

Let $\Pi_N\gamma$ be the polygon obtained by subdividing each of
the $b$ intervals into $N$ equal pieces and joining successive
values of $\gamma$ by shortest geodesics.  For $N$ sufficiently
large these are polygons in $K_{bN}^r$.  All constants below may
depend on $b,v,L,M$, the metric and $r$.

\begin{lemma}[Uniform geometry of regular curve families]
\label{lem:regular-family-filling}
For $\mathcal K=\mathcal K_{b,v,L,M}$ the following estimates hold.
\begin{enumerate}
 \item For every $a\in(1/2,1)$,
       \begin{equation}
       \sup_{\gamma\in\mathcal K}\|J_\gamma\|_{H^{-a}}
       +\sup_{N\ge N_0,\,\gamma\in\mathcal K}
                     \|J_{\Pi_N\gamma}\|_{H^{-a}}<\infty
       \label{eq:regular-family-current-bound}
       \end{equation}
       for a sufficiently large fixed $N_0$.
 \item Put $Q(J)=\langle J,\Delta_1^{-1}P_{\mathrm{coex}}J\rangle$.
       Then, uniformly for $N\ge N_0$,
       \begin{align}
       Q(J_\gamma-J_\eta)&\le C d_0(\gamma,\eta),
                  \label{eq:regular-curve-covariance-distance}\\
       Q(J_{\Pi_N\gamma}-J_{\Pi_N\eta})
                    &\le C d_0(\gamma,\eta),
                  \label{eq:regular-polygon-covariance-distance}\\
       Q(J_{\Pi_N\gamma}-J_\gamma)&\le C N^{-2}.
                  \label{eq:regular-polygon-current-error}
       \end{align}
 \item The covering numbers satisfy
       \begin{equation}
       \log N(\mathcal K,d_0,\delta)
           \le C\delta^{-1/2}\log(C/\delta),
                         \qquad 0<\delta<1.
       \label{eq:regular-curve-entropy}
       \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
The lower speed bound allows a common subdivision into graph arcs.
This gives both uniform current estimates and fillings whose
multiplicity is independent of the polygon resolution.
On each of the $b$ parameter intervals, subdivide further into a
fixed number of intervals, using the same parameter subdivision
for every curve, whose lengths are small in terms of
$v,L,M$ and the coordinate bounds for the metric.  Every resulting
arc is contained in a normal chart.  In that chart its velocity
changes by less than a fixed small fraction of $v$.  Its projection
onto the direction of its initial velocity is consequently
strictly increasing, with derivative bounded below.  Each arc is
therefore a graph with a uniform Lipschitz constant, and the total
number of these graph arcs is uniformly bounded.

The same assertion holds for $\Pi_N\gamma$, for all $N\ge N_0$.
The elementary interpolation estimates in normal coordinates give
\begin{equation}
 d_0(\Pi_N\gamma,\gamma)\le C N^{-2},
 \qquad
 |(\Pi_N\gamma)'(t)-\gamma'(t)|\le C N^{-1}
 \label{eq:regular-geodesic-interpolation}
\end{equation}
away from the subdivision vertices, with derivatives compared in
the chosen chart.  Choose $N_0$ so that the second error is small
relative to $v$.  The polygon arcs on the fixed larger parameter
intervals are then uniformly Lipschitz graphs as well.

Flattening a Lipschitz graph acts boundedly on $H^a$ for
$0<a<1$.  This follows directly from the Gagliardo seminorm under
a bi-Lipschitz change of variables.  The flat trace theorem for
$a>1/2$, followed by Cauchy--Schwarz along a graph, bounds its
current in $H^{-a}$.  The uniform graph constants and the fixed
number of arcs prove \eqref{eq:regular-family-current-bound}.

For the covariance estimates, fill the difference of the two loop
currents.
Suppose two loops of the types under consideration are
$\delta$-close in the uniform distance and that the corresponding
arcs are increasing graphs in the same direction.  Close each
pair of corresponding graph arcs by short connectors between
their endpoints.  In the common coordinate chart the two graph
functions differ by at most $C\delta$, because their horizontal
velocities are bounded below.  Their graph intervals have endpoints
within $C\delta$.  Extend both graph functions constantly over the
short missing endpoint intervals to obtain a common horizontal
domain.  The signed region between the extended graphs has
multiplicity at most one and area at most $C\delta$, even if the
graphs intersect.  Its boundary differs from the two original arcs
and the straight endpoint connectors only by polygons of a bounded
number of sides, each contained in a ball of radius $C\delta$.
Triangulating these endpoint caps adds bounded multiplicity and
area $O(\delta^2)$.  Finally, a straight connector and the short
geodesic with the same endpoints form, in a coordinate direction
along that connector, a graph lens of bounded multiplicity and
area $O(\delta^2)$.  This constructs an integer-valued filling of
the desired boundary with a multiplicity bound independent of
the polygon subdivision.

Sum these local fillings over the fixed graph decomposition.  The
joining connectors cancel, and the resulting density $w$ satisfies
\begin{equation}
 J_1-J_2=\partial w,
 \qquad \|w\|_{L^\infty}\le C,
 \qquad \|w\|_{L^1}\le C\delta.
 \label{eq:regular-family-strip-filling}
\end{equation}
For two curves $\gamma,\eta\in\mathcal K$, closeness in $C^0$
and their uniform second-derivative bound imply closeness of their
velocities in each piece, with bound $C\delta^{1/2}$.  This is the
usual interpolation inequality, obtained by comparing a derivative
with a difference quotient of step $\delta^{1/2}$.  One-sided
quotients handle endpoints.  Hence, for small $\delta$, the two
curves use the same graph directions.  Their polygonal
approximations do also, by
\eqref{eq:regular-geodesic-interpolation} and the choice of $N_0$.
Moreover geodesic interpolation is uniformly Lipschitz in its
endpoints, so
$d_0(\Pi_N\gamma,\Pi_N\eta)\le C d_0(\gamma,\eta)$.
This proves \eqref{eq:regular-family-strip-filling} for the first
two pairs in the statement.  Applying it to
$\gamma,\Pi_N\gamma$ gives $\|w\|_{L^1}\le C N^{-2}$.
Since $Q(\partial w)=\|w-\overline w\|_{L^2}^2$, these estimates
give \eqref{eq:regular-curve-covariance-distance}--
\eqref{eq:regular-polygon-current-error} for nearby curves.
For distances bounded below, the uniform current bound absorbs
the individual variances and gives the stated global bounds.

Finally, sample a curve at parameter spacing comparable with
$\delta^{1/2}$, including all piece endpoints.  Geodesic
interpolation changes the curve by at most $C\delta$.
Approximate each sampled point by a $\delta$-net of the surface,
of cardinality at most $C\delta^{-2}$.  The interpolation remains
within $C\delta$ of the original curve.  There are at most
$C\delta^{-1/2}$ sample points, so the logarithm of the number of
possible approximants is at most the right-hand side of
\eqref{eq:regular-curve-entropy}.  Selecting one curve from each
occupied approximation class produces a net with centres in
$\mathcal K$ and proves the estimate.
\end{proof}

\begin{lemma}[Gaussian continuity with curve-family entropy]
\label{lem:curve-entropy-gaussian}
Let $(T,d)$ be compact and suppose, for some $0<a<1$,
\[
 \log N(T,d,\varepsilon)
       \le C\varepsilon^{-a}\log(C/\varepsilon).
\]
If a centred Gaussian field satisfies
$\mathbb E|Z_z-Z_w|^2\le Ld(z,w)$ and
$\mathbb E|Z_{z_0}|^2\le L$, it has a continuous version.  For
every $\eta<(1-a)/2$ and every finite $p$, its supremum and
$\eta$-H\"older seminorm have $L^p$ norm at most $C_pL^{1/2}$.
\end{lemma}

\begin{proof}
Use dyadic nets and neighbouring pairs as in
Lemma~\ref{lem:polygon-gaussian-continuity}.  If $M$ centred
Gaussian variables have variances at most $\sigma^2$, their maximum
absolute value has $L^p$ norm at most
$C\sigma\sqrt{\log(2M)+p}$.  This follows from the Gaussian tail
bound, a union bound, and integration of that bound.  At level $n$
the increment variance is at most $CL2^{-n}$, while the logarithm
of the number of pairs is at most $Cn2^{an}$.  The maximum
increment therefore has $L^p$ norm at most
\[
 C_pL^{1/2}\sqrt{n+1}\,2^{-(1-a)n/2}.
\]
Multiplication by $2^{\eta n}$ leaves a summable series when
$\eta<(1-a)/2$.  The same telescoping construction and comparison
of neighbouring net points prove the assertion.
\end{proof}

\begin{theorem}[Uniform curve traces and polygon approximation]
\label{thm:uniform-C2-holonomy}
Fix $\mathcal K=\mathcal K_{b,v,L,M}$.  For every initial state
$x\in E$, the heat-regularised Wilson holonomies converge, almost
surely and in every finite moment, uniformly on
$[\delta,T]\times\mathcal K$, for $0<\delta<T<\infty$.
Their limit $W_t(\gamma)$ is jointly continuous in positive time
and in the uniform curve topology.  It agrees with the fixed-curve
Gaussian trace and with the polygonal holonomies already
constructed.  If the initial state is smooth or stationary, the
same statements hold on $[0,T]$.

For every $0<\theta<1/2$ and every finite $p$,
\begin{equation}
 \left\|\sup_{\delta\le t\le T,\,\gamma\in\mathcal K}
  d_{U(1)}\bigl(W_t(\Pi_N\gamma),W_t(\gamma)\bigr)
                         \right\|_{L^p}
        \le C_{x,\delta,T,p,\theta}N^{-\theta}.
 \label{eq:uniform-curve-polygon-convergence}
\end{equation}
The supremum in \eqref{eq:uniform-curve-polygon-convergence}
tends to zero almost surely as $N\to\infty$.
For any deterministic sequence of partitions respecting the piece
endpoints, the same convergence holds in every finite moment as
the maximum interval length tends to zero.
\end{theorem}

\begin{proof}
Write $Y_t(\gamma)=\langle J_\gamma,X_t\rangle$ for the centred
Gaussian trace.  The uniform current bound and the filling
estimates give
\[
 \mathbb E|Y_t(\gamma)-Y_t(\eta)|^2\le C d_0(\gamma,\eta),
 \qquad
 \mathbb E|Y_t(\gamma)-Y_u(\gamma)|^2\le C_\beta|t-u|^\beta
\]
for every $\beta<1/2$.  The first inequality uses $Q_t\le Q_\infty$.  The second is the spectral time-increment estimate with the
uniform $H^{-a}$ current norm.  The metric
$d_0(\gamma,\eta)+|t-u|^\beta$ on
$[0,T]\times\mathcal K$ has the entropy bound in
Lemma~\ref{lem:curve-entropy-gaussian} with $a=1/2$.
The time coordinate adds only a logarithmic term to the logarithm
of its covering number.  That lemma gives a jointly continuous
version, with all finite moments of its supremum.

For heat convergence choose $q,\beta>0$ with
$2q+\beta<1/2$, and $0<\vartheta<1/2$.  The error
$Z^\varepsilon_t(\gamma)
 =\langle J_\gamma,(e^{-\varepsilon\Delta_1}-I)X_t\rangle$
has point variance at most $C\varepsilon^{2q}$, spatial increment
variance at most
$C\min\{d_0(\gamma,\eta),\varepsilon^{2q}\}$, and time
increment variance at most
$C\varepsilon^{2q}|t-u|^\beta$.  Consequently its increments are
bounded by $C\varepsilon^{2q\vartheta}$ times
\[
 d_0(\gamma,\eta)^{1-\vartheta}+|t-u|^\beta.
\]
For this metric the entropy exponent is
$a=1/(2(1-\vartheta))<1$.  The Gaussian entropy lemma yields
\[
 \left\|\sup_{t\le T,\,\gamma\in\mathcal K}
                         |Z^\varepsilon_t(\gamma)|\right\|_{L^p}
                 \le C_p\varepsilon^{q\vartheta}.
\]
Include $\varepsilon=2^{-n}u$, $1\le u\le2$, as an additional
parameter.  Its increment estimate is the one in
Lemma~\ref{lem:holonomy-full-heat-limit}.  It contributes only a
polynomial factor to covering numbers, and hence does not change
the entropy exponent $a<1$.  The expectations of the resulting
block suprema are summable.  Thus the convergence is almost sure
for the full heat parameter, uniformly in time and curve.

The deterministic positive-time part and the smooth reference are
uniformly continuous on $\mathcal K$.  More precisely, the
filling in \eqref{eq:regular-family-strip-filling} bounds the
change in the integral of a smooth one-form by its curvature
supremum times $C d_0(\gamma,\eta)$.  It gives the same bound for
the change of the reference holonomy.  Harmonic periods are locally
constant in this curve topology and give continuous circle-valued
factors.  These observations, with the Gaussian convergence,
prove the first assertion.  The stationary Gaussian estimates or
a smooth initial connection include time zero.

For polygon approximation set
\[
 E_N(t,\gamma)
     =\langle J_{\Pi_N\gamma}-J_\gamma,X_t\rangle.
\]
Lemma~\ref{lem:regular-family-filling} gives point variance
$CN^{-2}$ and curve-increment variance
$C d_0(\gamma,\eta)$, uniformly in $N$.  The uniform current
bound gives time-increment variance $C|t-u|^\beta$.
Interpolation with the point variance bounds all increments by
$CN^{-2\theta}$ times
\[
 d_0(\gamma,\eta)^{1-\theta}
                  +|t-u|^{\beta(1-\theta)}.
\]
Its entropy exponent is $1/(2(1-\theta))<1$ when $\theta<1/2$.
The entropy lemma proves an $L^p$ supremum bound $C_pN^{-\theta}$.
The smooth reference and deterministic field contribute at most
$CN^{-2}$ by the $L^1$ filling estimate.  The harmonic contribution
cancels exactly, because the curve and its fine polygon are
homologous.  The circle distance is bounded by the real phase
difference, so \eqref{eq:uniform-curve-polygon-convergence} follows.
Its almost sure conclusion follows by Markov's inequality with a
moment order large enough to be summable in $N$.

For a general deterministic partition of maximum interval length
$h$, the interpolation bounds become $Ch^2$ in position and $Ch$ in
velocity.  The graph decomposition and current estimates are
unchanged.  Replacing $N^{-2}$ by $h^2$ in the preceding argument
gives the asserted moment convergence for every deterministic
partition sequence.  In every case the limit is the same heat
trace, which proves its independence of the approximation.
\end{proof}

\begin{corollary}[Simultaneous regular-loop observables at stopping times]
\label{cor:all-C2-holonomy-Markov-domain}
There is a dense Borel subset
\[
 \mathscr H^{C^2}_{m,s}\subset\mathscr H^{\mathrm{rec}}_{m,s}
\]
of full $\widehat\mu_{m,s}$ measure on which all based piecewise
regular $C^2$ loop holonomies are defined simultaneously.  The
strong Markov family in
Theorem~\ref{thm:abelian-holonomy-strong-markov} preserves this
subset along its entire path when started there.  From every
Sobolev initial state it enters this subset at all positive times
almost surely.  When started in this domain, the observables have
continuous paths in every bounded-family function space
$C(\mathcal K_{b,v,L,M},U(1))$, including at time zero.
These loop observables satisfy concatenation,
reversal and reparametrisation identities.  Along the process,
the uniform approximation statement of
Theorem~\ref{thm:uniform-C2-holonomy} holds on compact positive-time
intervals.  It includes time zero for smooth or stationary initial
states.  The restricted family retains its unique invariant law,
reversibility and sharp spectral gap.  These observables are
available at every strictly positive stopping time of the original
process.
\end{corollary}

\begin{proof}
Use the countable collection
$\mathcal K_{b,1/n,n,n}$, with $b,n$ positive integers and the
vacuous or empty cases omitted.  On the reconstructible state
space require, in addition, existence of the full heat limit in
each $C(\mathcal K_{b,1/n,n,n},U(1))$.  Each of these spaces is
Polish, and the rational-parameter Cauchy criterion makes the
additional domain Borel.  Pulling the regularised connection back
through the Borel inverse $R$ makes each heat map Borel.
Every smooth connection belongs to this domain, since heat
convergence in $C^0$ controls its line integrals uniformly on each
bounded-length family.  Smooth holonomy data are dense in the
completion, proving the density assertion.

The full heat convergence proved in
Theorem~\ref{thm:uniform-C2-holonomy}, intersected over this
countable collection and over compact positive-time intervals,
gives simultaneous membership at every positive time.  The
stationary version gives full invariant measure.  If the initial
state belongs to this domain, the Abelian factorisation
\eqref{eq:holonomy-initial-time-factorization}, now in each
curve-family function space, also gives continuity at zero and
preservation for the whole path.  The transition kernels therefore
restrict to this domain, and the strong Markov identity remains
valid at stopping times.  Its invariant law has full mass on this domain.  Pulling
back any other invariant measure through $R$ proves uniqueness,
and the same $L^2$ intertwining proves reversibility and the gap.

Every piecewise regular $C^2$ loop can be reparametrised so that
its finitely many regular pieces occupy the equal intervals for
some $b$.  Its speed has a positive lower bound on each closed
piece, and its speed and covariant acceleration have finite upper
bounds.  It consequently belongs to one of the displayed
families after reparametrisation.  Constant pieces can be removed.
At positive heat scale, holonomy is invariant under these
reparametrisations and satisfies the path identities.  Taking
the simultaneous uniform limits preserves all these identities
and makes the definitions consistent on overlapping families.
\end{proof}

\section{Non-Abelian parallel transport on regular curve families}
\label{nah:section}

For a non-Abelian connection, parallel transport depends on the
whole primitive along a curve.  A H\"older exponent greater than
$1/2$ makes its transport equation a Young equation.  This approach
is used for the torus in \cite{ChandraChevyrevHairerShen2022}.
On an arbitrary surface bundle, we first prove uniform Gaussian
primitive estimates on bounded regular curve families.  We then
add the smoother nonlinear response from
Theorem~\ref{thm:fixed-reference-continuum} and identify the resulting
transports as Borel observables of the distributional state.

Throughout, $G$ is compact and connected, $P\to\Sigma$ is an
arbitrary smooth principal $G$-bundle, and
$E=T^*\Sigma\otimes\operatorname{ad}P$.  Fix a smooth reference
connection $B$ and put $A=1+L_B$, $S_\varepsilon=e^{-\varepsilon A}$.
We use the unit-amplitude stationary Gaussian field
\[
 X_t=\int_{-\infty}^t e^{-(t-s)A}\,dW_s.
\]
Thus its covariance is $(2A)^{-1}$.  Multiplying the noise by
$\sigma$ multiplies all covariance bounds below by $\sigma^2$.
All constants may depend on a fixed compact time interval $I$.

Choose a finite family of smooth bundle charts with compact
subcharts whose interiors cover $\Sigma$.  In one such chart we
write $X=X_i\,dx^i$, with values in a fixed copy of
$\mathfrak g$.  For a curve contained in the chart set
\begin{equation}
 Z^\varepsilon_\gamma(t,u)
   =\int_0^u (S_\varepsilon X_t)_i(\gamma(s))\dot\gamma^i(s)\,ds,
 \qquad 0\le u\le1.
 \label{nah:primitive}
\end{equation}
The value at $\varepsilon=0$ will be constructed as a Gaussian
trace.  Component currents are interpreted in this fixed local
frame.  In particular a closed scalar current in that frame is
the boundary of an ordinary scalar two-chain.  No parallel
trivialisation is used in the filling estimates.

\subsection{Gaussian primitives and the entropy of short arcs}

We use Sobolev norms defined by any fixed smooth positive
Laplace-type operator.  These norms are equivalent to those
defined by $A$.  For $1/2<a<1$, functional calculus gives
\begin{align}
 \mathbb E|\langle S_\varepsilon X_t,J\rangle|^2
      &\le C\|J\|_{H^{-1}}^2,                                      \label{nah:energy}\\
 \mathbb E|\langle S_\varepsilon X_t-S_\delta X_s,J\rangle|^2
      &\le C\bigl(|t-s|^{1-a}+|\varepsilon-\delta|^{1-a}\bigr)
                       \|J\|_{H^{-a}}^2,                          \label{nah:time-heat}\\
 \mathbb E|\langle (S_\varepsilon-I)X_t,J\rangle|^2
      &\le C\varepsilon^{1-a}\|J\|_{H^{-a}}^2.                     \label{nah:heat-error}
\end{align}
These estimates hold for $0\le\varepsilon,\delta\le1$, with
$S_0=I$.  To verify them, use
\[
 \mathbb E[X_t\otimes X_s]=\tfrac12 A^{-1}e^{-|t-s|A},
 \qquad 1-e^{-r\lambda}\le C(r\lambda)^{1-a},
\]
and $(1-e^{-r\lambda})^2\le C(r\lambda)^{1-a}$.
The estimates are valid first for smooth currents and then by
completion.  In particular every current in $H^{-a}$ has a
canonical Gaussian pairing, without a pathwise restriction of an
arbitrary distribution to a curve.

Here and below a bounded regular curve family means the compact
piecewise $C^{1,1}$ family of
Lemma~\ref{lem:regular-family-filling}, with a fixed number of
pieces, a positive lower speed, an upper speed, and an upper bound
on covariant acceleration.  We permit variable endpoints when
working in a chart.  Its compactness in the uniform distance and
the equivalence with piecewise $C^1$ convergence follow by
Arzel\`a--Ascoli.  Denote its uniform distance by $d_0$ and let
$\Pi_N\gamma$ be geodesic interpolation on $N$ equal subintervals
of each piece.

\begin{lemma}[Open currents and short-arc fillings]
\label{nah:geometry}
The first two assertions hold uniformly on such a family
$\mathcal K$ and on its interpolants for $N\ge N_0$.  The third
assertion concerns the original regular arcs.
\begin{enumerate}
\item Every prefix current has bounded $H^{-a}$ norm for
      $1/2<a<1$.  A subarc of parameter length $h$, contained in
      one of a fixed number of graph charts, satisfies
      \begin{equation}
       \|J\|_{H^{-a}}^2\le C h^{2a},\qquad
       \|J\|_{H^{-1}}^2\le C h^2\log(e/h).
       \label{nah:small-current}
      \end{equation}
      A short geodesic of length $\ell$ satisfies the same
      estimates with $h$ replaced by $\ell$.
\item For prefixes with the same parameter endpoint $u$,
      \begin{align}
       \|J_{\gamma|[0,u]}-J_{\eta|[0,u]}\|_{H^{-1}}^2
          &\le C d_0(\gamma,\eta),                                \label{nah:open-distance}\\
       \|J_{\Pi_N\gamma|[0,u]}-J_{\Pi_N\eta|[0,u]}\|_{H^{-1}}^2
          &\le C d_0(\gamma,\eta),                                \label{nah:open-poly-distance}\\
       \|J_{\Pi_N\gamma|[0,u]}-J_{\gamma|[0,u]}\|_{H^{-1}}^2
          &\le C N^{-2}.                                         \label{nah:open-poly-error}
      \end{align}
\item Let $\mathcal A_h$ consist of regular arcs on an interval
      of length between $h/2$ and $h$, rescaled to $[0,1]$, with
      the same speed and acceleration bounds in the original
      parameter.  Work in a fixed compact subchart and take $h$
      sufficiently small.  Let $c_\gamma$ be the geodesic with
      the same endpoints and put
      $R_\gamma=J_\gamma-J_{c_\gamma}$.  Then
      \begin{equation}
       \|R_\gamma\|_{H^{-1}}^2\le C h^3,\qquad
       \|R_\gamma-R_\eta\|_{H^{-1}}^2
                              \le C h\,d_0(\gamma,\eta).
       \label{nah:arc-residual}
      \end{equation}
      For $0<\delta\le h^2$,
      \begin{equation}
       \log N(\mathcal A_h,d_0,\delta)
          \le C(1+h\delta^{-1/2})\log(C/\delta).
       \label{nah:small-arc-entropy}
      \end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
Use the fixed graph decomposition in
Lemma~\ref{lem:regular-family-filling}.  Its graph constants are
uniform for the interpolants, including intervals crossing their
vertices.  On each graph the distance between two points is
bounded below by a constant times their parameter distance.
The kernel of a Sobolev operator of order $-2a$ is bounded by
$C d(x,y)^{2a-2}$, and the kernel at order $-2$ is bounded by
$C\log(e/d(x,y))$.  These bounds follow by integrating the bundle
heat-kernel estimate.  Integration on a graph gives
\eqref{nah:small-current}.  Splitting at the fixed graph division
points gives the asserted uniform prefix bounds.  The factor
$\ell^{2a}$, respectively $\ell^2\log(e/\ell)$, also proves the
short-geodesic assertion at a zero-length edge by continuity.

For a locally supported filling $w$, Stokes' formula in the
chosen scalar component gives
\begin{equation}
       \|\partial w\|_{H^{-1}}\le C\|w\|_{L^2}.
       \label{nah:stokes-energy}
\end{equation}
Indeed its pairing with a smooth test one-form is the integral of
$w$ times a first derivative of that component.  The local frame
and metric introduce only bounded smooth coefficients.
Close two prefixes by short connectors at their endpoints.
The fixed graph-strip construction in
Lemma~\ref{lem:regular-family-filling} produces a filling with
bounded multiplicity and area $C\delta$, where
$\delta=d_0(\gamma,\eta)$.  The connectors have length $O(\delta)$
and hence squared $H^{-1}$ norm $O(\delta^2\log(e/\delta))$.
Equation~\eqref{nah:stokes-energy} proves
\eqref{nah:open-distance} and \eqref{nah:open-poly-distance}.
For a curve and its interpolant, the position error is $CN^{-2}$.  The same construction, including the connector at a partial
edge, proves \eqref{nah:open-poly-error}.

For a short arc, its distance from its chord is $Ch^2$ and its
length is $Ch$.  The signed graph region between them has
bounded multiplicity and area $Ch^3$.  If two such arcs are
$\delta$-close with $\delta\le c h^2$, their derivatives after
rescaling to $[0,1]$ differ by at most $C(\delta+h^2)$, by the
difference-quotient estimate.  These rescaled curves have speed
at least $ch$ and second derivative bounded by $Ch^2$.  They and
their chords consequently use a common increasing graph
direction.  The regions between the two arcs and between their
two chords have total area $Ch\delta$.  The endpoint caps have
area $C\delta^2$ and bounded multiplicity.  They identify the
difference of the two arc--chord fillings since two compactly
supported fillings with the same boundary in this coordinate
disc agree.  This proves \eqref{nah:arc-residual} by
\eqref{nah:stokes-energy}.  For $\delta\ge c h^2$, the first
bound in \eqref{nah:arc-residual} proves the second one directly.

Finally sample an arc at original-parameter spacing
$c\sqrt\delta$.  It has at most $C(1+h/\sqrt\delta)$ sample
points, and its geodesic interpolant has uniform error $C\delta$.
Quantising these points in a surface $\delta$-net gives
\eqref{nah:small-arc-entropy}, after adjusting the covering
radius by a constant.  Choosing a representative from each
occupied class puts the centres back in $\mathcal A_h$.
\end{proof}

If a centred Gaussian field has point variances at most $\sigma^2$
and its canonical metric has covering entropy
$H(q)\le Cq^{-1}\log(C/q)$, then, for every finite $p$,
\begin{equation}
 \left\|\sup|Y|\right\|_{L^p}
       \le C_p\sigma^{1/2}\sqrt{\log(C/\sigma)}
       \quad(0<\sigma\le1/2).
 \label{nah:entropy-diameter}
\end{equation}
For polynomial covering numbers the corresponding bound is
$C_p\sigma\sqrt{\log(C/\sigma)}$.  To prove these statements,
take nets at canonical scales $\sigma2^{-j}$.  The $L^p$ norm
of the largest of $M$ Gaussian increments of variance $q^2$ is
at most $Cq\sqrt{\log(2M)+p}$.  Summing this bound on successive
nets gives the assertions and a continuous version.  This is
the same chaining argument as in
Lemma~\ref{lem:curve-entropy-gaussian}.  It also applies with the
scale-dependent entropy in \eqref{nah:small-arc-entropy}.

\begin{theorem}[Uniform Gaussian Young traces]
\label{nah:gaussian-traces}
For every bounded regular curve family in a chart, every compact
time interval $I$, every $0<\alpha<1$, and every finite $p$, the
primitives \eqref{nah:primitive} have versions such that
\begin{equation}
 \sup_{t\in I,\ 0\le\varepsilon\le1,\ \gamma\in\mathcal K}
       \|Z^\varepsilon_\gamma(t,\cdot)\|_{C^\alpha}
                          \in L^p.
 \label{nah:uniform-young-norm}
\end{equation}
They depend jointly continuously on $(t,\varepsilon,\gamma)$
with values in the little $\alpha$-H\"older space.  The error over the entire interval of heat times satisfies
\begin{equation}
 \left\|\sup_{\substack{t\in I,\ \gamma\in\mathcal K\\0\le\rho\le\varepsilon}}
       \|Z^\rho_\gamma(t)-Z^0_\gamma(t)\|_{C^\alpha}\right\|_{L^p}
       \le C\varepsilon^\eta,
       \qquad 0<\eta<(1-\alpha)/8.
 \label{nah:uniform-young-heat}
\end{equation}
The same construction on geodesic interpolants satisfies
\begin{equation}
 \left\|\sup_{\substack{t\in I,\gamma\in\mathcal K\\0\le\varepsilon\le1}}
       \|Z^\varepsilon_{\Pi_N\gamma}(t)
                    -Z^\varepsilon_\gamma(t)\|_{C^\alpha}\right\|_{L^p}
       \le C N^{-\zeta},
       \qquad 0<\zeta<(1-\alpha)/2.
 \label{nah:uniform-young-polygons}
\end{equation}
The analogous assertions for a fixed finite-dimensional compact
family of short geodesics include constant edges.  Uniformly
over short geodesic segments and short coordinate segments in
compact subcharts, their limiting integrals obey
\begin{equation}
       |Z(\gamma)|\le M_\alpha\,\operatorname{length}(\gamma)^\alpha,
       \qquad M_\alpha\in\bigcap_{p<\infty}L^p.
 \label{nah:uniform-short-segments}
\end{equation}
The random constants can be chosen uniformly in $t\in I$ and
$0\le\varepsilon\le1$.
\end{theorem}

\begin{proof}
The covariance estimates and
\eqref{nah:open-distance} give a canonical metric bounded by
\[
 C\bigl(d_0(\gamma,\eta)^{1/2}+|u-v|^a
          +|t-s|^{(1-a)/2}+|\varepsilon-\delta|^{(1-a)/2}\bigr)
\]
for the primitive field.  The curve entropy from
Lemma~\ref{lem:regular-family-filling} therefore gives
$H(q)\le Cq^{-1}\log(C/q)$.  The three interval parameters add
only logarithmic terms.  Chaining yields joint continuity in
the supremum norm, including $\varepsilon=0$.

Supremum-norm continuity does not yet give the H\"older exponent
needed for Young integration.  On short arcs, subtract the geodesic
chord before taking the supremum over the curve family.  The
residual has smaller variance and a scale-dependent entropy bound.
For $Y_\gamma=\langle S_\varepsilon X_t,R_\gamma\rangle$ on
$\mathcal A_h$, \eqref{nah:arc-residual} gives point variance
$Ch^3$ and canonical distance $C(hd_0)^{1/2}$.  At canonical
scale $q\le Ch^{3/2}$, \eqref{nah:small-arc-entropy} gives
\[
 H_h(q)\le C(1+h^{3/2}/q)\log(C h/q^2).
\]
The time and heat-scale parameters contribute only logarithmic
terms.  By \eqref{nah:small-current} and \eqref{nah:time-heat},
their canonical modulus is bounded by
$C h^a(|t-s|+|\varepsilon-\delta|)^{(1-a)/2}$.
The dyadic-net sum consequently gives
\begin{equation}
 \left\|\sup_{\gamma\in\mathcal A_h,\ t\in I,\ 0\le\varepsilon\le1}
            |\langle S_\varepsilon X_t,R_\gamma\rangle|
        \right\|_{L^p}
       \le C_p h^{3/2}\sqrt{\log(e/h)}.
 \label{nah:short-residual-sup}
\end{equation}
For example at scales $q_j=C h^{3/2}2^{-j}$ the summands are
bounded by
\[
       C_p h^{3/2}2^{-j/2}\sqrt{1+|\log h|+j}.
\]
Their sum is finite.

The chords of length at most $Ch$ form a finite-dimensional
compact family.  Thin quadrilaterals and their short endpoint
connectors give a canonical modulus $C\delta^{1/2}$ in their
endpoints.  Their point variance is $Ch^2\log(e/h)$ by
\eqref{nah:small-current}.  The polynomial-entropy version of
\eqref{nah:entropy-diameter} bounds their supremum in $L^p$ by
$C_p h\log(e/h)$.  The same argument works for coordinate
segments.  Adding \eqref{nah:short-residual-sup} gives this
bound for all regular subarcs of parameter length between
$h/2$ and $h$.  Summing over $h=2^{-n}$ with weight $2^{\beta n}$
proves \eqref{nah:uniform-young-norm} for every $\beta<1$ and
proves \eqref{nah:uniform-short-segments}.  Subarcs crossing one
of the finitely many regular-piece boundaries are split there.
Interpolation between uniform convergence and this $C^\beta$
bound gives joint continuity with values in $\mathrm c^\alpha$
for $\alpha<\beta$.

For the heat error, \eqref{nah:heat-error} bounds the point
standard deviation, uniformly for $0\le\rho\le\varepsilon$, by
$C\varepsilon^{(1-a)/2}$.  Its canonical entropy has the same
bound $Cq^{-1}\log(C/q)$.  Equation~\eqref{nah:entropy-diameter}
therefore bounds its supremum norm in $L^p$ by
$C\varepsilon^\theta$ for every $\theta<(1-a)/4$.
Interpolate with the uniform $C^\beta$ bounds.  Since $a$ can
decrease to $1/2$ and $\beta$ increase to one, this proves
\eqref{nah:uniform-young-heat}.

For polygon approximation, \eqref{nah:open-poly-error} bounds
the point standard deviation by $CN^{-1}$, while
\eqref{nah:open-poly-distance} and the uniform prefix estimates
give the same entropy bound, uniformly in $N$.  Chaining gives
a supremum-norm error $C_pN^{-\theta}$ for every $\theta<1/2$.
To bound the stronger norm, apply the uniform short-geodesic
$C^\beta$ estimate on each edge.  Splitting an interval
at its polygon vertices and using
$\sum_{j=1}^n\ell_j^\beta\le n^{1-\beta}(\sum_j\ell_j)^\beta$
gives
\[
 \sup_{t,\varepsilon,\gamma}
       \|Z^\varepsilon_{\Pi_N\gamma}(t)\|_{C^\beta}
           \le C M_\beta N^{1-\beta}.
\]
H\"older interpolation gives an error exponent
$\theta(1-\alpha/\beta)-(1-\beta)\alpha/\beta$.
Letting $\theta\uparrow1/2$ and $\beta\uparrow1$ proves
\eqref{nah:uniform-young-polygons}.  H\"older's inequality in
probability justifies all the interpolated $L^p$ bounds, because
the input estimates hold at every finite moment order.

For finite-dimensional geodesic families the same proof uses
polynomial entropy.  A zero-length edge has zero current, and
\eqref{nah:uniform-short-segments} makes its inclusion
continuous.  Countably many compact time intervals and curve
families can be treated on one event of probability one.  All
versions agree with the classical primitives at positive heat
scale.  Additivity and restriction identities therefore persist
in the full heat limit.
\end{proof}

\subsection{Young transport and deterministic trace domains}

Fix a faithful unitary representation of $G$.  In a local frame
we use the convention $\nabla=d+\mathcal A$.  Smooth parallel
transport solves $dU=-dZ\,U$, where $Z=\int\mathcal A$.
For a line bundle represented by $\mathcal A=-ia$, this gives
$U=\exp(i\int a)$, agreeing with the Abelian convention above.

\begin{lemma}[Compact-group Young stability]
\label{nah:young-stability}
Let $1/2<\alpha<1$ and let $Z,W$ be $\mathfrak g$-valued
$\alpha$-H\"older paths starting at zero.  The Young equation
\begin{equation}
       U_Z(u)=1-\int_0^u dZ(s)\,U_Z(s)
       \label{nah:young-equation}
\end{equation}
has a unique solution taking values in $G$.  With a fixed
bi-invariant Riemannian distance on $G$,
\begin{align}
       [U_Z]_\alpha&\le C_\alpha[Z]_\alpha,                         \label{nah:young-size}\\
       \sup_u d_G(U_Z(u),U_W(u))
          &\le C_\alpha(1+[Z]_\alpha+[W]_\alpha)
                                      [Z-W]_\alpha.              \label{nah:young-difference}
\end{align}
\end{lemma}

\begin{proof}
The Young estimate
\[
 \left|\int_s^t f\,dg-f(s)g_{s,t}\right|
       \le C_\alpha[f]_\alpha[g]_\alpha|t-s|^{2\alpha}
\]
follows by comparing successive dyadic Riemann sums.  The sum of
the errors is geometric since $2\alpha>1$
\cite{Young1936}.  It gives a contraction for
\eqref{nah:young-equation} on intervals with
$[Z]_\alpha|t-s|^\alpha$ sufficiently small.  Concatenation gives
the unique global solution.  To pass from smooth drivers to a
general $C^\alpha$ driver, fix $1/2<\beta<\alpha$.  Extend the
driver constantly outside its parameter interval, convolve, and
subtract the initial value.  These smooth paths converge in
$C^\beta$, with uniformly bounded $C^\alpha$ seminorms.  Young
continuity in exponent $\beta$ gives uniform convergence of the
solutions, so their limit takes values in the closed group $G$.

On each sufficiently short interval the same estimate and the
uniform bound on the unitary matrices give
$[U_Z]_{\alpha;[s,t]}\le C[Z]_\alpha$ by absorption.
For longer increments, compactness of $G$ gives the same bound,
proving \eqref{nah:young-size}.  For smooth drivers interpolate
$Z_\lambda=(1-\lambda)Z+\lambda W$.  The trivialised
variation is
\[
 U_{Z_\lambda}^{-1}\partial_\lambda U_{Z_\lambda}
     =-\int \operatorname{Ad}_{U_{Z_\lambda}^{-1}}\,d(W-Z).
\]
The Young estimate and \eqref{nah:young-size} bound its supremum
by the right-hand side of \eqref{nah:young-difference}.
Integrating in $\lambda$ proves the estimate for smooth drivers.
For general drivers, apply the same convolution to both.  Their
$\alpha$ seminorms, and that of their difference, are bounded by
the corresponding original seminorms.  Uniform convergence of the
solutions in the preceding approximation passes the difference
bound to the limit.  Lower semicontinuity of the $\alpha$ seminorm
passes the size bound.  Thus the constants retain their polynomial
dependence on the original driver norms.
\end{proof}

We define a domain by requiring full-parameter convergence of
the heat-regularised line primitives.  Fix
$0<\kappa<1$ and $1/2<\alpha<1$.  In a countable compact exhaustion of each chart take
all full piecewise $C^{1,1}$ families specified by
\eqref{eq:regular-curve-family-bounds} with integer upper bounds,
reciprocal-integer lower speed and an integer number of pieces.
The endpoints may vary. Every bounded regular family is covered
by finitely many such choices after subdivision and affine
rescaling. Indeed a Lebesgue number for the smaller charts and
the common speed bound give a uniform mesh. There are finitely
many assignments of its subarcs to the charts, and the rescaled
pieces still have a common positive lower speed and bounded
acceleration.
Include fixed-length coordinate segments and fixed-length
geodesics starting in smaller compact subcharts.  Their
subsegments include all sufficiently short segments, including
the zero-length limit.

\begin{definition}[The Young trace domain]
\label{nah:trace-domain}
Let $\mathcal D^\alpha_\kappa(P)$ consist of connections
$\mathcal A=B+a$, $a\in\mathrm c^{-\kappa}(E)$, for which the
local primitives of $B+S_\varepsilon a$ converge, as the full
parameter $\varepsilon\downarrow0$, in
$C(\mathcal K;\mathrm c^\alpha)$ on every family in this
countable collection.  On a piecewise family use the finite
product of the little H\"older spaces on its pieces.
\end{definition}

For based holonomies fix a frame $p_o\in P_o$.  Changing this
frame acts by simultaneous conjugation.  The unframed values are
independent of that choice.

\begin{proposition}[Intrinsic Borel traces and distributional averages]
\label{nah:borel-domain}
The domain $\mathcal D^\alpha_\kappa(P)$ is dense and Borel in
the affine space of distributional connections.  Its definition
and its limiting parallel transports are independent of the
smooth reference connection and of the finite smooth bundle
atlas used above.  Parallel transport along each regular curve,
and its continuous family of values on each bounded regular
curve family, are Borel maps on this domain.  The based
polygonal holonomies give a Borel map
\begin{equation}
       \mathfrak H:\mathcal D^\alpha_\kappa(P)
                              \longrightarrow\mathscr H_r(P).
       \label{nah:borel-holonomy-map}
\end{equation}
They satisfy reversal, concatenation, subdivision, and smooth
change-of-frame identities.

In a coordinate rectangle, let $e_i$ be a coordinate vector and
$\gamma_{x,h}(s)=x+se_i$, $0\le s\le h$.  Its limiting local
primitive $z_{i,h}(x)$ is continuous in $x$ and satisfies
\begin{equation}
 \frac{z_{i,h}}{h}
     =\int_0^1\mathcal A_i(\,\cdot+\theta h e_i)\,d\theta
       \longrightarrow\mathcal A_i
               \quad\hbox{in }\mathrm c^{-\kappa}_{\mathrm{loc}}.
 \label{nah:coordinate-average}
\end{equation}
There is also a geodesic version.  Put
$F_s(x)=\exp_x(se_i(x))$.  Then
\begin{equation}
 \frac{1}{h}\int_{\gamma_{x,h}^{\rm geo}}\mathcal A
     =\frac1h\int_0^h
          \mathcal A(F_s(x))\bigl(\partial_sF_s(x)\bigr)\,ds
       \longrightarrow\mathcal A_i
               \quad\hbox{in }\mathrm c^{-\kappa}_{\mathrm{loc}}.
 \label{nah:geodesic-average}
\end{equation}
Both equalities are distributional identities for the continuous
trace on the left.  On compact subcharts these short primitives
are bounded by $C|h|^\alpha$, with a constant depending on the
connection in its trace domain.
\end{proposition}

\begin{proof}
For fixed $\varepsilon>0$, heat smoothing followed by local
integration is a continuous map from $\mathrm c^{-\kappa}$ into
$C(\mathcal K;\mathrm c^\alpha)$.  The target is a separable
Banach space.  The rational-parameter Cauchy criterion, together
with continuity in positive heat time, proves Borelness.
Smooth connections belong to the domain and are dense.

Let $A_0,A_1$ be the massive Laplace-type operators of two smooth
references.  Their difference has order at most one.  Duhamel's formula and
the heat bound from $\mathcal C^{-\kappa}$ to $C^1$ give
\begin{equation}
 \|(e^{-\varepsilon A_1}-e^{-\varepsilon A_0})a\|_{C^0}
    \le C\int_0^\varepsilon r^{-(1+\kappa)/2}\,dr\,
                       \|a\|_{\mathcal C^{-\kappa}}
    \le C\varepsilon^{(1-\kappa)/2}\|a\|_{\mathcal C^{-\kappa}}.
 \label{nah:reference-heat-difference}
\end{equation}
The physical approximants for different reference coordinates
also differ by the heat error of a smooth one-form.  Thus their
difference tends to zero in $C^0$.  Its primitive tends to zero
in the Lipschitz norm on every bounded-length, bounded-speed
curve family.  This proves reference independence of the domain
and of its traces.

For a smooth change of local frame, the primitive is transformed
by a Young integral with the smooth matrix coefficient evaluated
along the curve, together with the smooth inhomogeneous
connection term.  Young multiplication is continuous in these
$C^\alpha$ norms, uniformly on a bounded regular family.
The smooth cutoff identities therefore pass to the limit.
Subdividing curves into chart pieces proves atlas independence
and defines bundle parallel transport.  Lemma~\ref{nah:young-stability}
proves its continuity in each family.  The reversal,
concatenation, reparametrisation, and retracing identities follow
from the corresponding smooth identities.  Uniform short-arc
bounds include degenerate geodesic edges, so the convergence is
uniform on each $K_m^r$.  Hence the polygonal data belong to the
closed space $\mathscr H_r(P)$.  The same rational-heat limit
proves all the Borel assertions.

For fixed nonzero $h$, the smooth coordinate-segment identities
converge uniformly in $x$ by the trace-domain definition and
converge distributionally by heat convergence.  Their limits
are equal, proving \eqref{nah:coordinate-average}.  Translations
are strongly continuous on local little H\"older--Besov spaces,
as follows by smooth approximation and their uniform boundedness.
For \eqref{nah:geodesic-average}, $F_s$ is a smooth
diffeomorphism onto its image for small $s$, on a slightly larger
coordinate rectangle.  Pullback by $F_s$, contraction with the
smooth vector $\partial_sF_s$, and their localised operator norms
are uniformly bounded on $\mathcal C^{-\kappa}$ and converge on
smooth forms as $s\to0$.  Smooth approximation proves strong
convergence on $\mathrm c^{-\kappa}$.  Averaging proves the limit.
The full-heat trace identity is justified in exactly the same
way as for coordinate segments.  Finally restriction of the
uniform $C^\alpha$ primitive on fixed-length segment families
gives the bound $C|h|^\alpha$.
\end{proof}

The reference comparison in
\eqref{nah:reference-heat-difference} concerns observables of a
given distributional connection.  Nonlinear processes constructed
with different reference gauges are compared in
Section~\ref{rft:section}, using the rough comparison gauges of
Section~\ref{sec:rough-reference-gauges}.

\subsection{Application to the non-Abelian continuum flow}

\begin{theorem}[Non-Abelian observable limits on arbitrary bundles]
\label{nah:continuum-observables}
Let $a$ be the maximal fixed-reference solution of
Theorem~\ref{thm:fixed-reference-continuum}, with arbitrary
$a_0\in\mathrm c^{-\kappa}(E)$, $0<\kappa<1/16$, and lifetime
$\tau$.  The following assertions hold almost surely.
\begin{enumerate}
\item Simultaneously for every $0<t<\tau$ and every
      $1/2<\alpha<1$, the connection $B+a_t$ belongs to
      $\mathcal D^\alpha_\kappa(P)$.  Its parallel transports are
      defined on all piecewise regular $C^2$ paths.  On every
      bounded regular curve family they are jointly continuous
      in the curve and in $0<t<\tau$.
\item The based polygonal holonomies form a continuous path
      \begin{equation}
       t\longmapsto\mathfrak H(B+a_t)\in\mathscr H_r(P),
                       \qquad 0<t<\tau,
       \label{nah:holonomy-path}
      \end{equation}
      and hence a continuous path in $\mathscr U_r(P)$.
      They have the intrinsic radius and basepoint identifications
      of Theorem~\ref{thm:intrinsic-polish-holonomy} and
      Corollary~\ref{cor:holonomy-basepoint-independence}.
\item Let $a^\varepsilon$ be the classical bare heat
      approximations.  On the common bounded-data event
      $\Omega_R^\varepsilon$ of
      Theorem~\ref{thm:fixed-reference-continuum}, for
      $0<t_0<T_R$ and every bounded regular family $\mathcal K$
      of based loops,
      \begin{equation}
       \mathbb E\!\left[\mathbf1_{\Omega_R^\varepsilon}
         \sup_{\substack{t_0\le t\le T_R\\\gamma\in\mathcal K}}
           d_G\bigl(\operatorname{Hol}(B+a_t^\varepsilon,\gamma),
                    \operatorname{Hol}(B+a_t,\gamma)\bigr)^p
              \right]\longrightarrow0
       \quad(p<\infty).
       \label{nah:flow-holonomy-convergence}
      \end{equation}
      The same holds on every fixed $K_m^r$, and in the bounded
      metric $d_r$ of the holonomy completion.
\item For every $0<\zeta<1/4$, geodesic interpolation on $N$
      equal subintervals of each regular piece satisfies, on
      the limiting bounded-data event $\Omega_R=\{D\le R\}$,
      \begin{equation}
       \left\|\mathbf1_{\Omega_R}
          \sup_{\substack{t_0\le t\le T_R\\\gamma\in\mathcal K}}
          d_G\bigl(\operatorname{Hol}(B+a_t,\Pi_N\gamma),
                   \operatorname{Hol}(B+a_t,\gamma)\bigr)
       \right\|_{L^p}
            \le C_{R,t_0,p,\mathcal K,\zeta}N^{-\zeta}.
       \label{nah:flow-polygon-rate}
      \end{equation}
      In particular the interpolation converges almost surely
      along the full sequence, uniformly on these families and
      compact time intervals before $\tau$.
\end{enumerate}
All these transports commute with smooth bundle isomorphisms
covering surface isometries, when the reference, noise and
connection are transported together.  Smooth gauge transformations
give the usual endpoint conjugation law.  If, for some
$1/2<\alpha<1$, the initial connection $B+a_0$ belongs to
$\mathcal D^\alpha_\kappa(P)$, the transports are continuous at $t=0$
and the local heat-approximation convergence extends to $t=0$.
The quantitative polygonal estimate above is asserted on intervals
with $t_0>0$.  Every smooth initial connection satisfies the
trace hypothesis.
\end{theorem}

\begin{proof}
The Gaussian estimates apply to the linear field.  The nonlinear
response is more regular and can be integrated classically along
each curve.  The paired fixed point and its reconstruction separate
these two contributions
\begin{equation}
 a_t=X_t+R_t,\qquad
 R_t=S_t(a_0-X_0)+\mathcal R(U-v)(t).
 \label{nah:flow-decomposition}
\end{equation}
On compact subintervals of $(0,\tau)$ the remainder is a
continuous function with spatial regularity $1-2\kappa$.
For the comparison with approximants, any fixed
$1/2<\sigma<1-4\kappa$ suffices.  The two-model reconstruction
bound used in the proof of
Theorem~\ref{thm:fixed-reference-continuum} gives
\begin{equation}
 \mathbb E\!\left[\mathbf1_{\Omega_R^\varepsilon}
       \|R^\varepsilon-R\|_{C([t_0,T_R],\mathcal C^\sigma)}^p
                    \right]\longrightarrow0,
 \label{nah:remainder-convergence}
\end{equation}
with uniform bounds at every finite moment order.  The initial
heat terms are smooth for $t\ge t_0$ and obey the same estimate.

The primitives of $B+R$ are Lipschitz in the path parameter,
uniformly on a bounded regular family.  They are jointly
continuous in time and the curve.  Their heat errors tend to
zero in this Lipschitz norm, since
$\|S_\varepsilon R-R\|_{C^0}\le
C\varepsilon^{\sigma/2}\|R\|_{\mathcal C^\sigma}$.
Add Theorem~\ref{nah:gaussian-traces} and choose
$1/2<\alpha<1$.  Lemma~\ref{nah:young-stability} constructs the
local transports and proves their uniform full-heat convergence.
Proposition~\ref{nah:borel-domain} glues them on the arbitrary
principal bundle and identifies them as observables of $B+a_t$.
Countably many time intervals, chart families, and exponents
increasing to one give simultaneous membership and continuity at
all positive times.  This proves the first two assertions.

For the classical approximants the Gaussian coordinate is
exactly $S_\varepsilon X$.  Equations
\eqref{nah:uniform-young-heat} and
\eqref{nah:remainder-convergence} give convergence of the
drivers in the uniform $C^\alpha$ norm on the common existence
event.  The polynomial stability estimate
\eqref{nah:young-difference}, with H\"older's inequality in
probability, proves \eqref{nah:flow-holonomy-convergence}.
For a general bundle, choose a finite cover of the compact curve
family so that, on each set in the cover, a fixed parameter
subdivision places every subarc inside a bundle chart with a
positive margin.  The transition functions are smooth,
and the number of factors is bounded.  This transfers the same
estimate to the global transport.  The identical argument on
the finitely many edge charts proves convergence on $K_m^r$,
including its constant edges.  A finite-factor approximation in
the bounded product metric $d_r$ proves the completion claim.

For a prescribed $0<\zeta<1/4$, choose
$1/2<\beta<\min\{1-\kappa,1-2\zeta\}$.
Theorem~\ref{nah:gaussian-traces} gives a driver error
$O(N^{-\zeta})$ in $C^\beta$, since $\zeta<(1-\beta)/2$.
The resulting transport agrees with the one defined at any
other admissible exponent by uniqueness of the Young equation.  In a chart the position and velocity
errors of interpolation are $CN^{-2}$ and $CN^{-1}$.
Consequently the primitive error of a $C^\sigma$ one-form is
bounded in the Lipschitz norm by
$C\|B+R\|_{\mathcal C^\sigma}(N^{-2\sigma}+N^{-1})$.
Since $\sigma>1/2$, this contribution is $O(N^{-1})$.
The transition-function errors at the fixed chart division
points are $O(N^{-2})$.  Apply
\eqref{nah:young-difference} at exponent $\beta$ to
obtain \eqref{nah:flow-polygon-rate}.  Taking a sufficiently
large moment and using Borel--Cantelli gives the full-sequence
almost-sure convergence.  To extend these estimates, fix $0<t_0<T$. Restrict to
$\{\tau>T\}$ and bound the state norm up to $T$ and the enhanced
data norm on the enlarged cylinder in
Lemma~\ref{causal:deterministic-restart} by $R$. Choose a mesh
$d<\min(t_0/2,h(2R,2R)/3)$. For $t\in[jd,(j+1)d]\cap[t_0,T]$
restart at $(j-1)d$. The initial heat term then has at least
$d$ units of smoothing. The finitely many restart estimates bound
the remainder uniformly in $\mathcal C^\sigma$ on these intervals.
For sufficiently close cutoff data, iteration of the same
Lipschitz estimates keeps the approximants within the doubled
bounds and controls the remainder difference by a constant
times the initial and enhanced data errors. This proves the
localised moment estimates on the union, including the polygon
rate. The probability of the excluded cutoff errors tends to zero.
Since $d_G$ is bounded, the holonomy comparison passes to every
finite moment on survival, counting premature cutoff explosion
as a diameter error. Let $R$ increase and take rational endpoints
to obtain the pathwise interpolation assertion.

The smooth bundle-isomorphism identities hold at every cutoff
and therefore pass to these uniform limits.  Suppose now that
$B+a_0\in\mathcal D^\alpha_\kappa(P)$ for some $\alpha>1/2$.
At the initial time the heat trace of the initial state must be
kept separate from the Gaussian increment.  Write the linear part
as $(X_t-S_tX_0)+S_ta_0$.  The primitives
of the first term vanish continuously at zero by
Theorem~\ref{nah:gaussian-traces}.  The primitives of $S_ta_0$
extend continuously to zero in the uniform $\mathrm c^\alpha$
norm by the definition of the trace domain.  The nonlinear
response has positive regularity and vanishes uniformly at zero,
so its primitive vanishes in the Lipschitz norm.  This proves
observable continuity at the initial time.  For the approximants,
the initial heat term is $S_{t+\varepsilon}a_0$.  Uniform
continuity of the just-extended heat-trace path on a compact
interval gives convergence uniformly for $0\le t\le T_R$.
The two-model positive-response estimate is also valid down to
zero.  Young stability therefore proves the same local
observable convergence on $[0,T_R]$.
\end{proof}

\begin{corollary}[Observables at stopping times]
\label{nah:stopping-observables}
The maps in \eqref{nah:borel-holonomy-map}, and the regular-curve
transport maps above, may be evaluated at every stopping time
$\sigma$ with $0<\sigma<\tau$.  They agree almost surely with
the value at $\sigma$ of their continuous observable paths and
are measurable with respect to the stopped solution filtration.
\end{corollary}

\begin{proof}
The domain is Borel and is visited simultaneously at all positive
times.  Extend each observable by a fixed value off that Borel domain.
Composition with the adapted continuous connection process is
Borel and agrees, at every surviving positive time on one
event, with the continuous path constructed above.  Evaluation
at a stopping time gives the assertion.
\end{proof}

Theorem~\ref{nah:continuum-observables} constructs non-Abelian
holonomies of the local continuum process on every surface bundle.
Section~\ref{ros:section} identifies the unframed holonomy fibres
as full rough gauge orbits and gives a Borel identification of
their quotient.  Section~\ref{om:section} combines this identification
with continuum gauge comparison to construct the strong Markov
law on the realised unframed image.

\section{Rough gauge orbits and the realised holonomy space}
\label{ros:section}

The continuum gauge comparison uses gauges of positive, noninteger
H\"older regularity.  To express its orbit law in holonomy coordinates,
the Young trace domain must be invariant under these gauges, and
equal unframed holonomies must recover exactly their full orbits.
We prove both properties and construct Borel representatives.  The
same reconstruction also recovers the bundle isomorphism class.

Throughout this section choose
\begin{equation}
 0<\kappa<\frac12,\qquad
 \frac12<\alpha<\rho:=1-\kappa,
 \label{ros:exponents}
\end{equation}
and use the domain $\mathcal D^\alpha_\kappa(P)$ of
Definition~\ref{nah:trace-domain}.  The rough connection space is
$\mathcal A_\kappa(P)=\mathcal A^{-\kappa}(P)
=B+\mathrm c^{-\kappa}(E)$, with its separable
Banach topology.  The smooth reference $B$ identifies this affine space
with a vector space.  Changing $B$ is an affine homeomorphism.  Write
$\mathcal G^\rho(P)$ for the $\mathrm c^\rho$ gauge group and
$\mathcal G^\rho_*(P)$ for its closed subgroup equal to the identity
on the fibre at the chosen base point.  Their actions are the continuous
actions of Proposition~\ref{rg:action-and-continuation}.

\subsection{Heat approximation and rough gauge covariance}

Heat smoothing does not commute with a rough gauge transformation.
The commutator estimate below compares the two orders of operation
in the uniform norm, so that their line primitives have the same
limit.  Fix a faithful unitary representation and its associated vector bundle
$V$.  Extend the $B$-covariant Hodge operators to
$\operatorname{End}(V)$-valued forms.  Their restriction to
$\operatorname{ad}P$ agrees with the operators already used.  Let
$T_\varepsilon=e^{-\varepsilon(1+\Delta_B^{(0)})}$ on endomorphism
sections, and let $S_\varepsilon=e^{-\varepsilon(1+\Delta_B^{(1)})}$
on endomorphism-valued one-forms.

\begin{lemma}[A heat product commutator]
\label{ros:heat-product}
Let $0<\kappa<\rho<1$ and let $f\in\mathcal C^\rho$,
$a\in\mathcal C^{-\kappa}$ be sections with a fixed smooth
fibrewise bilinear product.  Heat operators with the same scalar
principal symbol, on the corresponding bundles, satisfy
\begin{equation}
 \|S_\varepsilon(fa)-fS_\varepsilon a\|_{C^0}
 \le C\varepsilon^{(\rho-\kappa)/2}
              \|f\|_{\mathcal C^\rho}\|a\|_{\mathcal C^{-\kappa}},
 \qquad 0<\varepsilon\le1.
 \label{ros:commutator-bound}
\end{equation}
The right and left multiplication versions have the same estimate.
For the compatible Hodge operators above,
\begin{equation}
 \|(S_\varepsilon d_B-d_BT_\varepsilon)f\|_{C^0}
       \le C\varepsilon^{(1+\rho)/2}\|f\|_{\mathcal C^\rho}.
 \label{ros:derivative-heat}
\end{equation}
\end{lemma}

\begin{proof}
Write $\ell=\sqrt\varepsilon$.  After smooth
localisation the leading heat kernel has the form
$\ell^{-2}K_x((x-y)/\ell)$, with Gaussian bounds for every
derivative of $K_x$.  The commutator pairs $a$ against this kernel
times $f(y)-f(x)$.  Littlewood--Paley duality bounds the pairing by
$\|a\|_{\mathcal C^{-\kappa}}$ times the
$B^\kappa_{1,1}$ norm of that test function.  This norm is at most
$C\ell^{\rho-\kappa}\|f\|_{\mathcal C^\rho}$.
Indeed, write this test function as $g_{x,\ell}$.
Its $L^1$ norm is at most $C\ell^\rho\|f\|_{\mathcal C^\rho}$.
For a translation $z$ with $|z|\le\ell$, splitting the difference
between the kernel and coefficient factors bounds its $L^1$
modulus by
$C\|f\|_{\mathcal C^\rho}
(|z|\ell^{\rho-1}+|z|^\rho)
\le C\|f\|_{\mathcal C^\rho}|z|^\rho$.
For $|z|\ge\ell$, use twice the $L^1$ norm instead.
The first-difference characterisation of $B^\kappa_{1,1}$ therefore
gives
\[
 \begin{aligned}
 \|g_{x,\ell}\|_{B^\kappa_{1,1}}
 &\le C\|f\|_{\mathcal C^\rho}
 \left(\ell^\rho+
       \int_0^\ell r^{\rho-\kappa}\frac{dr}{r}
       +\ell^\rho\int_\ell^1r^{-\kappa}\frac{dr}{r}\right)\\
 &\le C\ell^{\rho-\kappa}\|f\|_{\mathcal C^\rho}.
 \end{aligned}
\]
Gaussian annuli are summed with their rapidly decreasing weights.
Smooth approximation of $f$ in an exponent strictly between
$\kappa$ and $\rho$ identifies this pairing with the distributional
product, while its uniform $\mathcal C^\rho$ bounds preserve the
displayed estimate.

In bundle frames, parallel transport in the heat kernel differs from
the identity by $O(d(x,y))$.  The product compatibility error between
the two kernels is of the same order, or of order $\varepsilon$.
The identical test-function argument bounds these errors by
$C\ell^{1-\kappa}$ times the displayed norms.  This is no larger
than $C\ell^{\rho-\kappa}$.  A finite partition of unity proves
\eqref{ros:commutator-bound} for the indicated bundle products.

For the derivative, the exact identity on endomorphism sections is
\[
 \Delta_B^{(1)}d_B-d_B\Delta_B^{(0)}
       =\delta_B d_B^2=\delta_B[F_B,\,\cdot\,].
\]
It has order one with smooth coefficients.  Duhamel's formula,
boundedness of $S_t$ on $C^0$, and
$\|T_rf\|_{C^1}\le Cr^{-(1-\rho)/2}
\|f\|_{\mathcal C^\rho}$ give
\[
 \|(S_\varepsilon d_B-d_BT_\varepsilon)f\|_{C^0}
 \le C\|f\|_{\mathcal C^\rho}
           \int_0^\varepsilon r^{-(1-\rho)/2}\,dr.
\]
This is \eqref{ros:derivative-heat}.  The mass terms commute with
$d_B$ and make no change to the identity.
\end{proof}

\begin{proposition}[Invariance of the full heat trace domain]
\label{ros:domain-invariance}
Under \eqref{ros:exponents}, $\mathcal D^\alpha_\kappa(P)$ is
invariant under $\mathcal G^{1-\kappa}(P)$.  Its canonical full-heat
parallel transports satisfy
\begin{equation}
 T_{u\cdot A}(\gamma)
    =u(\gamma(1))\,T_A(\gamma)\,u(\gamma(0))^{-1}
 \label{ros:rough-transport}
\end{equation}
for every piecewise regular $C^2$ path.  The identity is uniform on
each bounded regular curve family.  In particular the unframed
holonomy map is constant on the full rough gauge orbits in this
domain.
\end{proposition}

\begin{proof}
Write $A=B+a$, $U=\operatorname{Ad}_u$, and
$k=(d_Bu)u^{-1}$.  Then $u\cdot A=B+Ua-k$.
Let $v_\varepsilon=T_\varepsilon u$.  This is a smooth section of
$\operatorname{End}(V)$, converges to $u$ in $\mathrm c^\rho$,
and is invertible for small $\varepsilon$ because it converges
uniformly to a unitary section.  It is used as an auxiliary
$GL(V)$ bundle automorphism.  Membership of $v_\varepsilon$ in the
original compact group is not needed.  Heat estimates give
\begin{align*}
 \|v_\varepsilon-u\|_\infty
      &\le C\varepsilon^{\rho/2}\|u\|_{\mathcal C^\rho},\\
 \|d_Bv_\varepsilon\|_\infty
      &\le C\varepsilon^{-\kappa/2}\|u\|_{\mathcal C^\rho},\qquad
 \|S_\varepsilon a\|_\infty
      \le C\varepsilon^{-\kappa/2}\|a\|_{\mathcal C^{-\kappa}}.
\end{align*}
The inverse sections are uniformly bounded and converge in
$\mathrm c^\rho$.  Apply Lemma~\ref{ros:heat-product} to the two
matrix multiplications in $Ua=uau^{-1}$.  It follows that
\[
 \|S_\varepsilon(Ua)
         -\operatorname{Ad}_{v_\varepsilon}S_\varepsilon a\|_\infty
        \le C_{u,a}\varepsilon^{(1-2\kappa)/2}.
\]
For the derivative term use the exact decomposition
\begin{align*}
 S_\varepsilon k-(d_Bv_\varepsilon)v_\varepsilon^{-1}
 ={}&S_\varepsilon((d_Bu)u^{-1})
                -(S_\varepsilon d_Bu)u^{-1}\\
 &+(S_\varepsilon d_Bu-d_Bv_\varepsilon)u^{-1}
       +(d_Bv_\varepsilon)(u^{-1}-v_\varepsilon^{-1}).
\end{align*}
Its first term has size $O(\varepsilon^{(1-2\kappa)/2})$ by
\eqref{ros:commutator-bound}, the second has the better size
$O(\varepsilon^{1-\kappa/2})$ by
\eqref{ros:derivative-heat}, and the last has size
$O(\varepsilon^{(1-2\kappa)/2})$ by the heat estimates above.
Consequently the physical smooth approximations obey
\begin{equation}
 \|B+S_\varepsilon(u\cdot A-B)
       -v_\varepsilon\cdot(B+S_\varepsilon a)\|_{C^0}
          \le C_{u,a}\varepsilon^{(1-2\kappa)/2}.
 \label{ros:gauge-cutoff-comparison}
\end{equation}
This comparison takes place in the ambient endomorphism-valued
one-forms and is independent of a bundle frame.

On a bounded regular curve family, restriction of
$v_\varepsilon\to u$ is uniform in $\mathrm c^\rho$.
If $Z_\varepsilon$ is the primitive of $B+S_\varepsilon a$ in a
local frame, the primitive after the auxiliary smooth gauge is
\begin{equation}
 \int \operatorname{Ad}_{v_\varepsilon\circ\gamma}\,dZ_\varepsilon
       -\int d(v_\varepsilon\circ\gamma)
                           (v_\varepsilon\circ\gamma)^{-1}.
 \label{ros:young-gauge-primitive}
\end{equation}
Young continuity applies because $\rho+\alpha>1$, $2\rho>1$,
and $\alpha<\rho$.  Thus these primitives converge uniformly
in $\mathrm c^\alpha$ on every such family.  The error in
\eqref{ros:gauge-cutoff-comparison} has primitive tending to zero
in the Lipschitz norm, since the speeds are bounded.  This proves
membership of $u\cdot A$ in the canonical trace domain for
the full family of heat times.  Applying the
same reasoning to $u^{-1}$ proves invariance.

The classical endpoint formula holds for the auxiliary smooth
$GL(V)$ gauges.  The Young integral equation is continuous on
bounded sets of matrix-valued drivers, by its local contraction
and finite concatenation.  Passing to the limit gives
\eqref{ros:rough-transport}.  The canonical limiting transports
are in $G$ because their actual heat approximants are $G$
connections.  Smooth transition laws identify the local statements
on overlaps.  All estimates were uniform on the chosen family,
which proves the uniform assertion.
\end{proof}

\subsection{Reconstruction of a rough gauge from holonomy}

\begin{theorem}[Holonomy separation in the rough trace domain]
\label{ros:orbit-separation}
Let $A,A'\in\mathcal D^\alpha_\kappa(P)$.  Their framed based
polygonal holonomies are equal if and only if
$A'=u\cdot A$ for a unique $u\in\mathcal G^{1-\kappa}_*(P)$.
Their unframed polygonal holonomies are equal if and only if they
belong to the same $\mathcal G^{1-\kappa}(P)$ orbit.

More generally, for connections in these domains on two smooth
principal $G$-bundles $P,Q$, equality of the framed polygonal
holonomies gives a unique frame-preserving
$\mathrm c^{1-\kappa}$ bundle isomorphism taking one connection
to the other.  Equality up to simultaneous conjugation gives an
unframed isomorphism.  In particular the two smooth bundles have
the same topological isomorphism class.
\end{theorem}

\begin{proof}
The implication from a rough gauge is
Proposition~\ref{ros:domain-invariance}.  For the converse, equality
of holonomies first constructs a fibre map by path independence.
Short-segment estimates then give its continuity, and difference
quotients recover its covariant derivative.  Work first on one
bundle with fixed frame at $o$.  If $c$ is any
piecewise short-geodesic path from $o$ to $x$, define an
equivariant automorphism of $P_x$ by
\begin{equation}
 u(x)=T_{A'}(c)\,T_A(c)^{-1}.
 \label{ros:recover-gauge}
\end{equation}
Here the expression means the composition of the indicated maps
between endpoint fibres.  If $c$ is replaced by a second path,
the two compositions differ by the holonomy of a based polygon.
Equality of those holonomies proves path independence.  Reversal
and concatenation hold on the trace domain, so this reasoning uses
only the established limiting transports.  It gives $u(o)=1$ and,
for every short geodesic $\gamma$ from $x$ to $y$,
\begin{equation}
 u(y)T_A(\gamma)=T_{A'}(\gamma)u(x).
 \label{ros:short-transport-identity}
\end{equation}

Uniform short-segment trace bounds on a compact chart and Young
stability imply
$\|T_A(\gamma)-1\|+\|T_{A'}(\gamma)-1\|
\le C\operatorname{length}(\gamma)^\alpha$ in its local frame.
Equation~\eqref{ros:short-transport-identity} therefore gives
$\|u(y)-u(x)\|\le C d(x,y)^\alpha$.
The locally defined matrices are compatible on overlaps by path
independence, so $u$ is a global $\mathcal C^\alpha$ gauge section.

To recover the distributional connection, apply the short-geodesic
transport identity to difference quotients.  In a smaller coordinate
rectangle let $e_i$ be a coordinate vector field,
$F_h(x)=\exp_x(he_i(x))$, and let $z_{i,h},z'_{i,h}$ be the
canonical primitives on this short geodesic for $A,A'$.
The Young equation and its sewing estimate give
\[
 T_A(\gamma_{x,h})=1-z_{i,h}(x)+O(|h|^{2\alpha}),\qquad
 T_{A'}(\gamma_{x,h})=1-z'_{i,h}(x)+O(|h|^{2\alpha}),
\]
uniformly in $x$.  Substitute in
\eqref{ros:short-transport-identity} and use the
$\alpha$-H\"older bound on $u$ once to replace $u(F_h(x))$ by
$u(x)$ in the product with $z_{i,h}$.  This yields
\begin{equation}
 \frac{u(F_h(x))-u(x)}h
   =u(x)\frac{z_{i,h}(x)}h
                -\frac{z'_{i,h}(x)}h u(x)+O(|h|^{2\alpha-1}).
 \label{ros:difference-quotient}
\end{equation}
By \eqref{nah:geodesic-average}, the two averaged primitives
converge in $\mathrm c^{-\kappa}_{\rm loc}$ to the local
connection coefficients $A_i,A'_i$.  Multiplication by the fixed
$\mathcal C^\alpha$ function $u$ is continuous on this space,
since $\alpha>\kappa$.  The error tends to zero because
$2\alpha>1$.  On the left,
$F_h(x)=x+he_i+O(h^2)$.  Its replacement by $x+he_i$ changes the
quotient by $O(|h|^{2\alpha-1})$.  The remaining coordinate
difference quotient converges distributionally to $\partial_i u$.
Consequently
\begin{equation}
 \begin{aligned}
 du&=uA-A'u,\qquad d_Bu=ua-a'u,\\
 A&=B+a,\qquad A'=B+a'.
 \end{aligned}
 \label{ros:recovered-gradient}
\end{equation}

The right side of the second identity belongs to
$\mathrm c^{-\kappa}$.  To check the little-space assertion,
choose $\kappa<\alpha'<\alpha$, approximate $u$ in
$\mathrm c^{\alpha'}$ and $a,a'$ in $\mathrm c^{-\kappa}$
by smooth sections, and use the continuous product estimate.
To obtain $u\in\mathrm c^{1-\kappa}$, apply
$(1+d_B^*d_B)^{-1}$ to
$u+d_B^*(ua-a'u)$, whose terms have regularity at least
$-1-\kappa$.  Thus \eqref{ros:recovered-gradient} is exactly the
rough gauge-action identity $A'=u\cdot A$.
The path formula \eqref{ros:recover-gauge} proves uniqueness among
based gauges.  If holonomies are simultaneously conjugate, insert
the corresponding fibre automorphism at $o$ in that formula.

For two bundles the same construction uses
$T_A:P_o\to P_x$, $T_{A'}:Q_o\to Q_x$ and the prescribed
equivariant identification $P_o\to Q_o$.  It produces a
$\mathcal C^\alpha$ section of the bundle of equivariant fibre
isomorphisms.  In local unitary frames the same difference
quotient proof gives $du=uA-A'u$.  The covariant gradient on
$\operatorname{Hom}(V(P),V(Q))$ improves it to
$\mathrm c^{1-\kappa}$.  In particular it is a continuous bundle
isomorphism.  A uniformly close smooth approximation in the ambient
homomorphism bundle, projected onto the fibre-isomorphism subbundle
in a $G\times G$-invariant tubular neighbourhood, is a smooth
bundle isomorphism.  This proves equality of the smooth topological
classes and completes the proof.
\end{proof}

\begin{corollary}[Stabilisers]
\label{ros:stabilisers}
For $A\in\mathcal D^\alpha_\kappa(P)$, evaluation at the base
point identifies its rough gauge stabiliser with the compact
centraliser in $G$ of all its based polygonal holonomies.
The based rough gauge action on this domain is free.
\end{corollary}

\begin{proof}
If $u\cdot A=A$, \eqref{ros:rough-transport} identifies $u(o)$
with a centralising element and determines $u$ everywhere.  Conversely,
each such element can be inserted at $o$ in
\eqref{ros:recover-gauge}, now with $A'=A$.  The proof of
Theorem~\ref{ros:orbit-separation} gives the resulting rough gauge.
These maps preserve multiplication.  Evaluation is continuous.
For continuity of the inverse, two reconstructed sections have
difference $v$ with $\|v\|_\infty$ bounded by the distance of
their initial matrices and $d_Bv=va-av$.  The elliptic estimate
and interpolation, with $\kappa<\beta<1-\kappa$, give
\[
 \|v\|_{\mathcal C^{1-\kappa}}
 \le C_A\bigl(\|v\|_\infty+\|v\|_{\mathcal C^\beta}\bigr)
 \le \tfrac12\|v\|_{\mathcal C^{1-\kappa}}+C'_A\|v\|_\infty.
\]
Thus the inverse is continuous.  The centraliser is a closed
subgroup of the compact group $G$, and hence is compact.  Taking
$u(o)=1$ gives the last assertion.
\end{proof}

\subsection{Closed orbits and a Borel identification}

\begin{proposition}[Compactness with two converging representatives]
\label{ros:proper-action}
Suppose $A_n\to A$ and $u_n\cdot A_n\to A'$ in
$\mathcal A_\kappa(P)$, with $u_n\in\mathcal G^{1-\kappa}(P)$.
Some subsequence of $u_n$ converges in
$\mathcal G^{1-\kappa}(P)$, and its limit $u$ satisfies
$u\cdot A=A'$.  The same holds for based gauges.  Consequently
both orbit equivalence relations are closed subsets of
$\mathcal A_\kappa(P)^2$, and all their orbits are closed.
\end{proposition}

\begin{proof}
Write $A_n=B+a_n$ and $u_n\cdot A_n=B+a'_n$.
The bound \eqref{rg:gauge-from-two-states} gives a uniform
$\mathcal C^{1-\kappa}$ norm for $u_n$.  Compact embedding on
the closed surface gives a subsequence converging in
$\mathcal C^\beta$ for $\kappa<\beta<1-\kappa$, with a
$G$-valued limit $u$.  The action identity yields
\[
 d_Bu_n=u_na_n-a'_nu_n\longrightarrow ua-a'u
                      \quad\hbox{in }\mathrm c^{-\kappa}.
\]
Together with uniform convergence of $u_n$, the covariant elliptic
gradient estimate implies that this subsequence is Cauchy in
$\mathrm c^{1-\kappa}$.  Its limit is therefore a member of that
little space, and passage to the action identity proves the
claim.  A prescribed base-point value passes to the uniform limit.
Sequential closedness is closedness in these metric spaces.
\end{proof}

The compactness argument assumes that both representatives
converge.  In Proposition~\ref{prop:nonabelian-distance-collapse},
both escape to infinity.  Closedness of the orbits therefore does
not prevent collapse of the unrestricted double infimum.

Nested balls in the complete connection space will select a limit.  Closedness
places that limit in the orbit.  For measurability we use
the additional fact that the set of orbits meeting an open ball has
an open inverse image in the connection space.

\begin{lemma}[A Borel selector for the rough orbits]
\label{ros:borel-selector}
For either the full or the based rough gauge group there is a Borel
map $s:\mathcal A_\kappa(P)\to\mathcal A_\kappa(P)$ such that
$s(A)$ belongs to the orbit of $A$, and
$s(A)=s(A')$ exactly when the two orbits agree.  Its range is Borel.
For every invariant Borel subset $D$ of the connection space,
the range of its restriction to $D$ is Borel as well.
\end{lemma}

\begin{proof}
Give the affine connection
space a complete separable metric from its Banach norm and choose a
countable basis of open balls with dense centres and rational radii.
For a basis ball $V$, the set of states whose orbit meets $V$ is
the saturation $\bigcup_u u\cdot V$, an open set because each
gauge acts by a homeomorphism.

For each orbit, choose the first basis ball of diameter at most
$1/2$ that meets it.  After a ball has been selected, choose the
first basis ball of diameter at most $2^{-n}$ whose closure is
contained in the previous ball and which meets the same orbit.
At each stage such a ball exists.  Indeed, one can choose a point of the orbit in
the previous open ball, then a sufficiently small basis ball near
that point.  Containment can, equivalently, be imposed by the strict
centre-and-radius inequality, so it is a fixed countable relation
between the basis balls.  Each selected index is a Borel function
of the input state, by the open saturation property.  The selected
centres form a Cauchy sequence.  Completeness gives their limit
$s(A)$, which is Borel as a pointwise limit of Borel maps.  Its
distance from the orbit tends to zero, and the orbit is closed by
Proposition~\ref{ros:proper-action}, so it lies in that orbit.
All choices depend only on the orbit, proving the asserted
equivalence.  In particular $s\circ s=s$, and
\[
 s(\mathcal A_\kappa(P))=\{A:s(A)=A\}
\]
is Borel.  If $D$ is invariant, $s(D)$ is the intersection of
this range with $D$, which proves the last assertion.
\end{proof}

\begin{theorem}[The realised Borel holonomy space]
\label{ros:borel-orbit-space}
Under \eqref{ros:exponents}, the subsets
\begin{align}
 \mathscr H^{\alpha,\kappa}_{\rm real}(P)
    &=\mathfrak H(\mathcal D^\alpha_\kappa(P))
                                  \subset\mathscr H_r(P),\notag\\
 \mathscr U^{\alpha,\kappa}_{\rm real}(P)
    &=[\mathfrak H](\mathcal D^\alpha_\kappa(P))
                                  \subset\mathscr U_r(P)
 \label{ros:realised-spaces}
\end{align}
are Borel.  They identify, as standard Borel spaces, respectively
the based and full rough gauge orbits in the trace domain.
There are Borel maps assigning to each realised framed or unframed
holonomy a representative connection with those data.

For any countable list of pairwise nonisomorphic surface bundles
with the same compact connected structure group, the corresponding
realised holonomy images in the common polygonal data space are
pairwise disjoint Borel sets.  Their union therefore carries a
Borel map recovering the bundle isomorphism class.
\end{theorem}

\begin{proof}
Apply Lemma~\ref{ros:borel-selector} to the two groups, and let
$S_*,S$ be their Borel ranges intersected with
$\mathcal D^\alpha_\kappa(P)$.  These are Borel because the
domain is Borel and invariant by
Proposition~\ref{ros:domain-invariance}.  The Borel holonomy map
is injective on $S_*$ by
Theorem~\ref{ros:orbit-separation}.  Its unframed version is
injective on $S$.  The Lusin--Souslin theorem for injective Borel
maps between standard Borel spaces gives Borel images and Borel
inverse maps \cite[Corollary~15.2]{Kechris1995}.  The images are exactly
\eqref{ros:realised-spaces}, because the selected representative
lies in the same orbit.  Composition with the selectors shows
that the induced identifications and their inverses are measurable
for the quotient Borel structures.  The inverse maps give the
claimed representative selections.

For distinct bundles, use the common ambient space
$\mathcal C_r$ and its compact simultaneous-conjugation quotient.
The same injective Borel maps have Borel images there.
The two-bundle part of Theorem~\ref{ros:orbit-separation} proves
that the images are disjoint.  A map constant on each of
countably many disjoint Borel pieces is Borel.  In particular all
topological sectors may be included since over a finite two-dimensional
CW complex, the obstruction classes for a connected compact Lie
group take values in its countable group $\pi_1(G)$, so there are
only countably many principal-bundle isomorphism classes.
\end{proof}

The theorem identifies the realised domain inside the intrinsic
Polish completion.  It does not equate that domain with the entire
completion, or identify the latter's topology with the quotient of
the negative H\"older norm.  It gives the measurable state
identification needed to formulate transition laws on actual
non-Abelian holonomies.  Such laws must in addition respect the
rough gauge fibres.  That is a property of the stochastic dynamics.

\begin{corollary}[Simultaneous identification along local solutions]
\label{ros:stochastic-identification}
For the local non-Abelian solution of
Theorem~\ref{thm:fixed-reference-continuum}, with
$0<\kappa<1/16$, every surviving positive-time holonomy lies
simultaneously in the realised spaces
\eqref{ros:realised-spaces}.  Its continuous unframed holonomy path
determines the full rough gauge orbit at each such time, including
every surviving positive stopping time, and recovers the fixed
topological class of $P$.
\end{corollary}

\begin{proof}
Choose $1/2<\alpha<1-\kappa$ and apply
Theorem~\ref{nah:continuum-observables},
Corollary~\ref{nah:stopping-observables}, and
Theorem~\ref{ros:borel-orbit-space}.  The first result gives positive-time membership on one event for
the whole path, so the identification applies at every surviving
positive stopping time.
\end{proof}

\section{The maximal local orbit process and its holonomies}
\label{om:section}

Fix
\[
       0<\kappa<1/16,\qquad 1/2<\alpha<1-\kappa,
\]
and a smooth principal bundle $P\to\Sigma$.  Write
\[
 \mathcal A=\mathcal A_\kappa(P),\quad
 \mathcal G=\mathcal G^{1-\kappa}(P),\quad
 D=\mathcal D^\alpha_\kappa(P),\quad
 \mathscr S=\mathscr U^{\alpha,\kappa}_{\rm real}(P).
\]
Put $\mathcal Q=\mathcal A/\mathcal G$.  Give this set the
standard Borel structure furnished by the representative range
in Lemma~\ref{ros:borel-selector}, and also retain its
topological quotient of the little negative H\"older topology.
The orbit map $\pi:\mathcal A\to\mathcal Q$ is Borel.
The subset $\mathcal Q_D=\pi(D)$ is Borel, and
Theorem~\ref{ros:borel-orbit-space} gives a Borel isomorphism
\[
       \Theta:\mathcal Q_D\longrightarrow\mathscr S.
\]
We construct the process on all of $\mathcal Q$ and then give
its holonomy realisation on this invariant subset.

A fixed-reference representative may cease to exist even when its orbit still has
a bounded representative.  We therefore select a new representative before each
fixed-reference norm reaches a finite threshold.  Measurable gauge links couple
different choices, while a uniform conditional survival bound prevents infinitely
many switches at bounded orbit size.  The resulting lifetime records continuation
of the orbit across changes of DeTurck representative.  Statements
about maximal continuation refer to the state-space quotient
topology on $\mathcal Q$.  No equality between that topology
on $\mathcal Q_D$ and the subspace topology of
$\mathscr S\subset\mathscr U_r(P)$ is needed.

\subsection{Measurable representatives and comparison gauges}

Choose a smooth reference $B$ and a Banach norm $\|\cdot\|_\kappa$
equivalent to the little H\"older norm on $\mathrm c^{-\kappa}(E)$.  Define the rough orbit size
\begin{equation}
       r_B([A])=\inf_{u\in\mathcal G}
                              \|u\cdot A-B\|_\kappa.
       \label{om:orbit-size}
\end{equation}
It is finite and gauge invariant.

\begin{lemma}[Small representatives and measurable gauge links]
\label{om:selections}
The function $r_B$ is upper semicontinuous in the quotient
topology and Borel in the specified standard Borel structure.
There is a Borel representative map
\begin{equation}
       s_B:\mathcal Q\longrightarrow\mathcal A,
       \qquad \pi(s_B(q))=q,
       \qquad \|s_B(q)-B\|_\kappa<r_B(q)+\tfrac12.
       \label{om:small-selector}
\end{equation}
There is also a Borel map on the closed orbit relation,
\begin{equation}
       \ell(A,A')\in\mathcal G,
       \qquad \ell(A,A')\cdot A=A'.
       \label{om:gauge-link}
\end{equation}
Different smooth references and equivalent Banach norms give
orbit sizes satisfying affine bounds in both directions.
\end{lemma}

\begin{proof}
Let $(g_j)$ be dense in the separable gauge group.  Continuity
of the action gives
$r_B([A])=\inf_j\|g_j\cdot A-B\|_\kappa$.
Its strict sublevel sets in $\mathcal A$ are open and invariant,
so its descent to the topological quotient is upper
semicontinuous.  Compose this Borel function with the Borel
representative from Lemma~\ref{ros:borel-selector} to obtain
its version on the standard Borel quotient.  Starting with that
representative, choose the first $g_j$ whose norm is less than
$r_B+1/2$.  This is a Borel choice and proves
\eqref{om:small-selector}.

The small representative map selects an orbit point but does not select a gauge
taking one representative to another.  For that second choice, give $\mathcal G$
the complete separable metric induced by its little H\"older norm in the ambient
endomorphism bundle.  For
a closed metric ball $K\subset\mathcal G$, the set
\[
       \{(A,A'):\text{there is }u\in K
                                  \text{ with }u\cdot A=A'\}
\]
is closed.  Indeed, for converging pairs choose corresponding
$u_n\in K$ and apply Proposition~\ref{ros:proper-action}.  A
subsequence converges in $\mathcal G$ to a gauge still in $K$.
The analogous set for an open ball is Borel, since that ball is
a countable union of closed basis balls contained in it.
For each equivalent pair, its set of linking gauges is nonempty
and closed.  Apply the nested-basis-ball construction of
Lemma~\ref{ros:borel-selector} to this closed set, using the
just-proved Borel hitting tests.  Completeness gives a Borel
limit in the fibre, which is \eqref{om:gauge-link}.

Finally, if the same norm is used for two references, the
triangle inequality gives
$|r_B-r_C|\le\|B-C\|_\kappa$.  If the norms differ, their
equivalence gives affine upper bounds for $r_B$ in terms of
$r_C$ and conversely.
\end{proof}

\subsection{Uniformly positive local segments}

The bounded-data local existence theorem supplies the following
uniform local segments.  Their norm thresholds are chosen large
enough to cover its reconstructed state bounds.

\begin{lemma}[A uniform conditional survival bound]
\label{om:duration-bound}
There are deterministic nondecreasing thresholds $K_B(R)>R+1$
and numbers $\delta_R\in(0,1]$, $p_R>0$, for integers $R\ge2$,
with the following property.  For a fixed-reference solution
starting from $A=B+a$, $\|a\|_\kappa\le R$, define
\begin{equation}
 d_B(A,W;R)
    =1\wedge\inf\{t\ge0:
            \|A_B(t;A,W)-B\|_\kappa\ge K_B(R)\}.
 \label{om:segment-length}
\end{equation}
The threshold is reached before the representative lifetime
whenever that lifetime is at most one, by the state-norm
explosion criterion.  Thus this is a strictly positive stopping
time, its endpoint is a finite state, and it precedes the
representative lifetime.

It satisfies
\begin{equation}
       \inf_{\|A-B\|_\kappa\le R}
       \mathbb P\{d_B(A,W;R)\ge\delta_R\}\ge p_R.
       \label{om:duration-probability}
\end{equation}
The same bound holds conditionally at every stopping time, for
a random initial state with the indicated norm bound and
independent future Brownian increments.
\end{lemma}

\begin{proof}
Use the common bounded-data construction of
Theorem~\ref{thm:fixed-reference-continuum} and the causal map of
Theorem~\ref{causal:strong-markov}.  The random model and
Gaussian bounds can be restricted to an event of probability at
least $3/4$, independently of the initial state in this
deterministic ball.  On that event the heat-lift estimate for
the initial datum and the fixed-point theorem supply a common
positive time $\delta_R\le1$ and a deterministic reconstructed
state bound $C_R$ throughout that interval.  Choose
\[
       K_B(R)=2+\max_{2\le j\le R}(2C_j+2j).
\]
On this event $\|A_B(t;A,W)-B\|_\kappa\le C_R<K_B(R)$ for $0\le t\le\delta_R$, so
the threshold is not reached there.  Since the deterministic cap is at least
$\delta_R$, this proves \eqref{om:duration-probability}, with $p_R=1/2$ if
desired.  The conditional assertion follows from the same
uniform construction and the Brownian strong Markov property.
\end{proof}

The endpoint is a finite connection state in either case.
If the representative lifetime is at most one, explosion of the norm
forces the path to reach the threshold strictly earlier.  Otherwise
the cap at one occurs before that lifetime.  The stopped segment, its endpoint,
and its length are jointly Borel in the initial state and the Brownian path.
This follows
from the joint Borel causal solution map and the hitting-time
functional for a closed norm threshold on a continuous state
path.  The cemetery construction in Section~\ref{sec:causal-flow}
may be used for that functional.  On $\Omega_*$ the capped segment always ends before
the cemetery value. To define the segment map everywhere, for a
future outside $\Omega_*$ assign duration one and the constant
path at the starting representative. This Borel convention applies
also in \eqref{om:pasted-process}. For each initial orbit it
changes the construction only on a null set. Indeed at every
finite switching time the future increments have Wiener law,
so the exceptional branches are null by countable induction
in the completed filtration.

\subsection{Pasting the local orbit paths}

For $q_0\in\mathcal Q$ set $T_0=0$.  At step $n$, given the
endpoint $q_n$, choose
\[
       A_n=s_B(q_n),\qquad R_n=2+\lceil r_B(q_n)\rceil.
\]
Drive the fixed-reference solution from $A_n$ by the Brownian
increments after $T_n$, and run it for
$d_n=d_B(A_n,W^{T_n};R_n)$.  Here
$W^{T_n}_t=W_{T_n+t}-W_{T_n}$.
Put $T_{n+1}=T_n+d_n$ and define, for
$T_n\le t\le T_{n+1}$,
\begin{equation}
       Z_t=\pi
          \bigl(A_B(t-T_n;A_n,W^{T_n})\bigr),
       \qquad q_{n+1}=Z_{T_{n+1}}.
       \label{om:pasted-process}
\end{equation}
There is no jump in the quotient topology at $T_n$, since the
new representative belongs to the same orbit as the preceding
endpoint.  Each segment has a continuous representative, so
the pasted $\mathcal Q$-path is continuous before any
accumulation of switching times.

Theorem~\ref{nah:continuum-observables} puts every surviving
positive-time state of the first segment in $D$, simultaneously
in time.  Its endpoints and all subsequent selected states
therefore belong to $D$ as well.  Thus $Z_t\in\mathcal Q_D$
at every surviving $t>0$.  If $q_0\in\mathcal Q_D$, this holds
also at zero.  In that case the initial-time assertion of the
same theorem gives continuity of
$H_t=\Theta(Z_t)$, including at every switching time.

Every $T_n$ is a finite stopping time and $0<d_n\le1$.
Let
\begin{equation}
       \zeta=\lim_{n\to\infty}T_n\in(0,\infty].
       \label{om:orbit-lifetime}
\end{equation}
For $t\ge\zeta$ give the process the absorbing cemetery value
$\dagger$.  The resulting process is jointly measurable in
$(t,q_0,W)$ and adapted.  At each surviving time it takes values
in $\mathcal Q$.  All these assertions follow by countable
iteration of the Borel stopped-segment map.

\begin{lemma}[No accumulation at bounded orbit size]
\label{om:no-accumulation}
Almost surely,
\begin{equation}
       \zeta<\infty
          \quad\Longrightarrow\quad
       \limsup_{t\uparrow\zeta}r_B(Z_t)=\infty.
       \label{om:orbit-explosion}
\end{equation}
In particular only finitely many switches occur on a compact
time interval on which the orbit size is bounded.
\end{lemma}

\begin{proof}
Fix an integer $L$ and restrict attention to the event
$R_n\le L$ for every $n$.  Put
$\delta=\min_{2\le j\le L}\delta_j>0$ and
$p=\min_{2\le j\le L}p_j>0$.
The index $R_n$ is $\mathcal F_{T_n}$-measurable, so the conditional survival
estimate applies before the next segment is chosen.  Whenever $R_n\le L$, it
gives
\[
       \mathbb P(d_n\ge\delta\mid\mathcal F_{T_n})\ge p.
\]
Conditional Borel--Cantelli implies that $d_n\ge\delta$
infinitely often on the event under consideration.  Explicitly,
the conditional probability of $k$ successive failures while
all the corresponding $R_n$ remain at most $L$ is bounded by
$(1-p)^k$.  Taking $k\to\infty$ and then a countable union over
the possible last success proves the assertion without an
independence assumption.  Hence $\sum_n d_n=\infty$ there.

If $r_B(Z_{T_n})$ were bounded on an outcome with finite
$\zeta$, all its $R_n$ would be bounded by some integer $L$,
which is impossible by the first part.  This proves
\eqref{om:orbit-explosion}.  The same argument after discarding
finitely many initial steps gives the compact-interval statement.
\end{proof}

\subsection{Uniqueness of the continuation law}

\begin{lemma}[Coupling different switching constructions]
\label{om:coupling}
The law of the killed path \eqref{om:pasted-process}, including
its lifetime, is independent of the
smooth reference, the representative selector satisfying
\eqref{om:small-selector}, the equivalent norm, and the
choice of positive finite caps and norm thresholds strictly above
the starting norms, selected measurably at each segment start,
provided every switch is a
stopping time, the segments have bounded representative norms,
and the rules have the
uniform positive-duration property on bounded sets of $r_B$.
The same assertion permits a first partial segment of a
previously started construction, followed by the usual rule.
\end{lemma}

\begin{proof}
To compare the killed laws and their lifetimes, couple the
constructions through every switching time.  Take two switching
constructions with references $B,C$ and the same initial orbit.  Choose their initial comparison gauge
by \eqref{om:gauge-link}.  Drive the first representative by a
Brownian motion and the second by its predictable rotation from
Theorem~\ref{rft:rough-initial}.  Their orbit paths agree until
the first switching time of either construction.

The comparison cannot terminate earlier.  Up to that switching
time both representatives obey their finite norm thresholds.
Their equality under the comparison gauge and
\eqref{rg:gauge-from-two-states} keep the gauge bounded in
$\mathrm c^{1-\kappa}$.  The restart and explosion assertions
of Theorem~\ref{rg:local-gauge} consequently extend the gauge
to the switching time.  A representative cannot reach its own
explosion time before its finite threshold has been reached.

At that time carry out whichever switches are prescribed, keep
the other representative and its remaining cap and threshold,
and choose a new linking gauge using
\eqref{om:gauge-link}.  This gauge is measurable with respect
to the joint past.  The conditional version of
Theorem~\ref{rft:rough-initial} again couples the future local
solutions.  A continuing representative may be restarted at
this common stopping time by the fixed-reference strong Markov
and causal restart identities.  Its remaining cap and threshold
are retained as past-measurable parameters.  Thus its marginal
law is exactly that of the original switching rule.

Iterate on the union of the two sequences of switching times.
The relative rotations are predictable orthogonal operators on
successive stochastic intervals.  Their stochastic integral
against the first Brownian motion, extended by the identity
after a possible accumulation time, is a Brownian motion for
the joint filtration.  Hence both full marginal constructions
retain their prescribed Brownian-driven laws.  They agree
pathwise as orbits up to the smaller of their two lifetimes.
The composition law in Proposition~\ref{rft:noise-cocycle}
ensures compatibility of the comparisons on consecutive pieces.

Suppose their lifetimes satisfy $\zeta_1<\zeta_2$ on some
outcome with $\zeta_1$ finite.  The second construction has only
finitely many segments on a compact interval containing
$[0,\zeta_1]$ and lying before $\zeta_2$.  Its representative
norms, and hence its orbit size, are bounded on that interval.
The affine comparison in Lemma~\ref{om:selections} gives a
bound for $r_B$ on the common orbit path before $\zeta_1$.
This contradicts Lemma~\ref{om:no-accumulation} for the first
construction.  Interchanging the constructions proves equality
of their lifetimes.  Their killed orbit paths therefore agree
under the coupling at every time, proving equality in law.

A first partial segment changes none of this reasoning because it has
a positive remaining cap and a finite threshold, after which
the standard rule applies.  It does not affect the
nonaccumulation argument.  The proof also works conditionally
on an initial sigma-field, because all gauge links and stopping
rules are Borel and each new Brownian future is independent of
the past.
\end{proof}

\begin{theorem}[The reference-independent maximal local orbit process]
\label{om:strong-markov}
There is a time-homogeneous strong Markov family on the
standard Borel space $\mathcal Q\cup\{\dagger\}$ with the
following properties.
\begin{enumerate}
\item From every $q\in\mathcal Q$ its lifetime $\zeta$ is
      strictly positive.  Its surviving path is continuous in
      the state-space quotient topology, including at time
      zero.  It belongs to $\mathcal Q_D$ simultaneously at
      every surviving positive time.  If its initial state
      belongs to $\mathcal Q_D$, it remains there until death.
\item Every sufficiently short local segment, represented in
      any smooth reference gauge, has the orbit law of the
      bare continuum flow starting from a representative of
      the current orbit.  The construction and the law of
      $\zeta$ are independent of the smooth reference and of
      the auxiliary switching choices.
\item A finite lifetime satisfies \eqref{om:orbit-explosion}
      for every smooth reference and every equivalent rough
      state norm.  The path has no extension through that
      lifetime which is continuous in $\mathcal Q$.  Thus the
      family is maximal among continuations of these local
      flow germs with rough-quotient-continuous paths.
\end{enumerate}
If $P_t$ denotes its transition semigroup and $\sigma$ is any
finite stopping time for its usual augmented natural filtration,
then for every bounded Borel $f$ and $t\ge0$,
\begin{equation}
       \mathbb E_q[f(Z_{\sigma+t})\mid\mathcal F_\sigma^Z]
                            =P_tf(Z_\sigma).
       \label{om:strong-markov-identity}
\end{equation}
The cemetery point is absorbing.
\end{theorem}

\begin{proof}
The Borel construction above defines Borel kernels
$P_t(q,F)=\mathbb P(Z_t^q\in F)$, including the cemetery mass.
Continuity on each segment and equality of the two orbit
values at a switch prove the path assertions before
$\zeta$.  There are only finitely many switches on each compact
interval strictly before $\zeta$, by the definition of the
increasing switching sequence.  Lemma~\ref{om:coupling} proves
choice independence and the asserted local segment laws.

Let $\sigma$ be a stopping time for the driving Brownian filtration.  On $\{\sigma<\zeta\}$ choose the
unique half-open segment $T_n\le\sigma<T_{n+1}$.  At an exact
switching time this convention uses the newly selected
representative.  Thus the remaining cap is strictly positive
and the current representative is strictly below its exit
threshold.  Condition on the
past at $\sigma$.  The current representative, its threshold,
and the remaining cap are then fixed past-measurable data.
For the displayed construction that cap is
$1-(\sigma-T_n)$.  More generally it is the cap chosen at the
segment's start minus the elapsed time.  It is not the unknown
remaining time until the actual threshold crossing.
The fixed-reference strong Markov property identifies its
future up to the next switch with a newly driven local
solution from that representative.  Brownian increments after
$\sigma$ are independent of the past.  After the next switch
the construction uses its usual rule.  This is the partial first-segment
construction allowed in Lemma~\ref{om:coupling}.  That lemma removes dependence
on the current representative, threshold, and remaining cap.  Its conditional law
therefore depends on the past only through $Z_\sigma$ and equals the law started
afresh from that orbit.  On
$\{\sigma\ge\zeta\}$ the assertion is immediate from
absorption.  This proves the conditional identity for the
Brownian filtration.  It implies the Chapman--Kolmogorov
identity by taking deterministic $\sigma$, and implies
\eqref{om:strong-markov-identity} for the usual augmented
natural filtration, which is contained in that filtration.
With an isolated cemetery point the path is right-continuous
in the quotient topology.  A left limit at $\zeta$ is not needed
for this conditional argument.

Lemma~\ref{om:no-accumulation} gives the explosion assertion,
and Lemma~\ref{om:selections} transfers it between references.
If a path had a $\mathcal Q$-continuous extension through a
finite $\zeta$, upper semicontinuity and finiteness of $r_B$
at the extended state would make $r_B$ bounded in a
neighbourhood of that time.  This contradicts
\eqref{om:orbit-explosion}.  The maximality statement is in
this rough quotient topology.  It imposes no assertion about
possible additional boundary limits in the larger holonomy
completion.
\end{proof}

\begin{corollary}[The continuous holonomy realisation]
\label{om:holonomy-realisation}
The restriction of the preceding family to
$\mathcal Q_D\cup\{\dagger\}$, transported by the Borel
isomorphism $\Theta$ and $\Theta(\dagger)=\dagger$, is a
reference-independent local strong Markov family on
$\mathscr S\cup\{\dagger\}$.  From every realised initial
holonomy its surviving paths are continuous in
$\mathscr U_r(P)$, including at zero.  The process takes values
in $\mathscr S$ simultaneously at all surviving times, and its
lifetime is the maximal orbit lifetime in
Theorem~\ref{om:strong-markov}.  Starting from any orbit in
$\mathcal Q$, the same holonomy realisation exists continuously
at all surviving positive times.
\end{corollary}

\begin{proof}
The pathwise entrance and invariance established above make
$\mathcal Q_D\cup\{\dagger\}$ invariant for the transition
kernels.  The Borel isomorphism identifies the full state at
each time, so it also identifies the two natural filtrations.
Transporting \eqref{om:strong-markov-identity} proves the strong
Markov assertion.  Holonomy continuity on each segment is
Theorem~\ref{nah:continuum-observables}, including its
initial-domain assertion.  Gauge invariance identifies the
values at switching times.  There are finitely many switches
on compact surviving intervals, which proves the claimed
continuity.  For an arbitrary initial orbit, the first segment
enters $D$ simultaneously at every positive time, and the same
argument applies on compact positive-time intervals.
\end{proof}

The realised images of different bundle isomorphism classes
are disjoint Borel sets by Theorem~\ref{ros:borel-orbit-space}.
The preceding kernels may therefore be combined over the
countably many surface-bundle classes.  They preserve the
initial topological class up to the lifetime.  Smooth bundle
isomorphisms covering isometries transport this Markov family,
by the local naturality theorem and the independence of
representative and switching choices.  No assertion of global
nonexplosion or of an invariant non-Abelian measure is required
for this local realisation.

\section{Naturality and the scope of the comparison}
\label{sec:continuum-interface}

So far we have changed the reference on a fixed bundle.  A
bundle isomorphism over an isometry changes all the data together.
In this case the heat cutoffs intertwine exactly, which gives
a pathwise identity even for the maximal representatives.

\subsection{Intrinsic noise and the affine space of states}

For $r\in\mathbb R$, the affine space
\[
 \mathcal A^r(P)=B+\mathrm c^r(T^*\Sigma\otimes\operatorname{ad}P)
\]
is independent of the smooth origin $B$, since replacing $B$ by $B+b$
changes the coordinate $a$ to $a-b$.  Smooth translation is a
homeomorphism, and the bundle Besov norms obtained from different
smooth auxiliary connections are equivalent.  In particular,
$\mathcal A^{-\kappa}(P)$ is a separable affine Banach space.

\begin{proposition}[Global noise and transition compatibility]
\label{prop:global-noise-gluing}
Let $P$ have smooth transition functions $g_{ij}$.  The local
representatives of a reference connection, its affine coordinate
and the white noise satisfy
\begin{align}
 B_i&=\Ad_{g_{ij}}B_j-(dg_{ij})g_{ij}^{-1},\notag\\
 a_i&=\Ad_{g_{ij}}a_j,
 \qquad \xi_i=\Ad_{g_{ij}}\xi_j.
 \label{eq:transition-data}
\end{align}
The noise law depends only on the fibre metric and the surface
volume.  The DeTurck operator, the heat regularisations, and the
integrated Gaussian currents satisfy the induced transition laws.
Every connection path and comparison gauge constructed here lies
on the original bundle $P$.
\end{proposition}

\begin{proof}
Let $H=L^2(T^*\Sigma\otimes\operatorname{ad}P)$.  White noise is
the isonormal Gaussian family on $L^2(\mathbb R;H)$, with covariance
given by that Hilbert inner product.  For a local construction,
take smooth functions $\rho_i$ supported in orthonormal bundle
charts with $\sum_i\rho_i^2=1$, and independent chart noises
$\xi_i^{\rm aux}$.  Extension by zero gives
$\xi=\sum_i\rho_i\xi_i^{\rm aux}$.  For test sections $f,h$,
\[
 \mathbb E[\xi(f)\xi(h)]
   =\sum_i\int\rho_i^2\langle f,h\rangle
   =\int\langle f,h\rangle.
\]
The resulting global Gaussian law is independent of the charts.
Its restrictions transform as in \eqref{eq:transition-data}.
The transformation rules for $d_B$, its adjoint, and the bracket
prove compatibility of the drift.  Functional calculus gives
compatibility of the heat kernels, and
Proposition~\ref{cur:naturality} gives that of the currents.
Reference changes are affine translations on the same bundle.  Gauge transformations are its automorphisms over the identity.
\end{proof}

\subsection{Naturality of the local continuum solution}

\begin{proposition}[Transport and auxiliary-choice independence]
\label{prop:fixed-reference-naturality}
Let $\Phi:P\to P'$ be a principal-bundle isomorphism covering an
orientation-preserving Riemannian isometry of closed surfaces.
Write $\Phi_*$ for transport of connections and $U_\Phi$ for its
linear action on adjoint-valued one-forms.  Set
\[
 B'=\Phi_*B,\qquad A'_0=\Phi_*A_0,
 \qquad W'=U_\Phi W.
\]
The fixed-reference continuum solutions of
Theorem~\ref{thm:fixed-reference-continuum} satisfy
\begin{equation}
 A^{B'}(A'_0,W')=\Phi_*A^B(A_0,W)
 \label{eq:fixed-reference-naturality}
\end{equation}
throughout their maximal lifetimes, which agree under this
transport.  In particular their transported laws agree.

For fixed $B$ and the specified additive heat approximation, the
reconstructed solution is independent of the choices of local
frames, partitions, jet realisations, and singular/smooth kernel
decompositions used in its construction, provided the finite
affine compensation of Proposition~\ref{mod:affine-equation} is
included.  Successive bundle transports compose exactly.
\end{proposition}

\begin{proof}
The map $U_\Phi$ is unitary on the noise Hilbert spaces.  It
intertwines the covariant derivatives, their adjoints and the Lie
brackets, and therefore
\[
 U_\Phi L_B=L_{B'}U_\Phi,
 \qquad
 U_\Phi e^{-\varepsilon(1+L_B)}
       =e^{-\varepsilon(1+L_{B'})}U_\Phi.
\]
The transported cylindrical Wiener process has the stated law.
Equation~\eqref{eq:geom-joint-covariance}, expressed under the
bundle isomorphism, and classical pathwise uniqueness imply at
every positive cutoff
\[
 A^{B',\varepsilon}(A'_0,W')
       =\Phi_*A^{B,\varepsilon}(A_0,W).
\]
The initial heat approximations also intertwine.  Transport is
continuous in the local solution topology.  On common bounded
data events the two sides converge by
Theorem~\ref{thm:fixed-reference-continuum}.  Uniqueness of limits
in probability gives \eqref{eq:fixed-reference-naturality} there.
The data-tail bounds exhaust the local solutions, and uniqueness
extends the equality over overlapping continuation intervals.
The transport is an isomorphism of the rough state spaces.
If one lifetime were strictly smaller, the state on the other
side would stay bounded through that time, contradicting
the explosion criterion \eqref{causal:state-explosion}.
Thus the maximal lifetimes agree.

For auxiliary choices, construct both enhanced representations
using the same Wiener process and the same heat-cutoff initial
data.  The affine reconstruction identity identifies both with
the identical classical cutoff solution.  Localise by both data
sizes and apply the same uniqueness-of-limit argument.  The
finite subtraction coefficients may change with the
representation.  The compensated reconstructed solution is
unchanged.  Finally the equality for successive transports
follows at each cutoff and passes to the limit in the same way.
\end{proof}

For a smooth gauge transformation over the identity, this result
simultaneously transports $A$, $B$ and the noise.  A comparison
that changes $B$ while keeping the geometric initial orbit fixed
is governed by the reference-change equation of
Section~\ref{sec:reference-comparison}.

\subsection{What the loop determines}

Return to the loop in the introduction.  At every surviving
positive time its transport is defined for a piecewise regular
$C^2$ parametrisation.  Under the coupling of
Theorem~\ref{main:reference-comparison}, changing the reference
conjugates the holonomies of all loops based at $o$ by the same
element $u_t(o)$ at time $t$.
Conversely, the simultaneous conjugacy class of the polygonal
holonomies determines the rough gauge orbit and the isomorphism
class of the bundle.  This converse holds on the realised Borel
image of Theorem~\ref{ros:borel-orbit-space}.  The ambient Polish
completion may contain points without such representatives.

The distinction matters at the lifetime $\zeta$.  For any finite
$T>0$, a surviving path on $[0,T]$ has compact image in the
quotient topology.  The upper semicontinuous function $r_B$ is
bounded on that image.  Conversely, Theorem~\ref{main:orbit-markov} gives, almost surely,
\[
 \zeta\le T\quad\Longrightarrow\quad
 \limsup_{t\uparrow\zeta} r_B(Z_t)=\infty.
\]
Compactness of the group bounds each individual holonomy.
It supplies no bound on the norm of a representative that
realises all the holonomies at once.  Preventing this escape
on a general non-Abelian surface bundle remains open in the
present construction.  The identification of an invariant
measure would require a further argument, as in the torus
setting of \cite{ChevyrevShen2026}.

The choice of approximation also matters.  The finite cancellation
in Section~\ref{sec:gauge-noise-transport} uses the Yang--Mills
contraction in two dimensions and spatial smoothing of additive
noise.  For the field-dependent smoother $e^{-\varepsilon\Delta_A}$
we have exact comparison at fixed $\varepsilon>0$.  Passing to
zero heat time in that equation would require uniform estimates
on a heat kernel whose coefficients contain the evolving rough
connection.  The covariant non-Markovian approximation of
\cite{BringmannEtAl2026} concerns Yang--Mills--Higgs dynamics
on the torus.  For the surface equation studied here the
continuum comparison follows instead from the vanishing of the
contracted discrepancy between the two fixed heat kernels.

\printbibliography
\end{document}